\documentclass[a4paper,11pt,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs,enumitem,array,xcolor,fancyhdr,titlesec,needspace,graphicx,etoolbox}
\usepackage[a4paper,twoside,left=26mm,right=26mm,top=26.6mm,bottom=25.8mm,headheight=15pt,headsep=18.6pt,footskip=11mm]{geometry}
\definecolor{ink}{HTML}{183653}
\definecolor{bodytext}{HTML}{172432}
\definecolor{teal}{HTML}{006B61}
\definecolor{ruleblue}{HTML}{8299A8}
\DisableLigatures{encoding=T1,family=lmtt}
\usepackage[pdfencoding=auto,psdextra,colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
  bookmarksnumbered=true,bookmarksopen=true,bookmarksopenlevel=0,
  pdftitle={Ergodic two-particle gases and equilibration without ergodicity},
  pdfauthor={Adam Henriksson},pdfsubject={On Barry Simon’s Problems 2A and 2B},
  pdfkeywords={Hamiltonian dynamics, ergodic theory}]{hyperref}
\usepackage{xurl}
\allowdisplaybreaks[1]
\setlist[enumerate]{leftmargin=1.5em,label=\arabic*.,topsep=.35em,itemsep=.43em,parsep=0pt}
\titleformat{\section}{\normalfont\Large\sffamily\bfseries\color{ink}}{\thesection.}{.56em}{}
\titleformat{\subsection}{\normalfont\bfseries\color{ink}}{\thesubsection.}{.5em}{}
\titlespacing*{\section}{0pt}{2.8ex plus .6ex minus .3ex}{1.45ex}
\titlespacing*{\subsection}{0pt}{1.95ex plus .3ex minus .2ex}{.55ex}
\newcommand{\lead}[1]{\par\addvspace{.49em}\Needspace{3.4\baselineskip}\noindent{\color{ink}\bfseries #1.}\enspace\ignorespaces}
\newcommand{\code}[1]{{\small\ttfamily\detokenize{#1}}}
\DeclareUrlCommand\decl{\urlstyle{tt}\small\Urlmuskip=0mu plus .65mu}
\newcommand{\running}[1]{{\sffamily\small\color{ink}#1}}
\newcommand{\pageno}{{\sffamily\small\ifnum\value{page}=2\color{teal}\thepage\else\hyperref[contents]{\thepage}\fi}}
\def\partnamehere{Ergodic two-particle gases and equilibration without ergodicity}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\pageno}}
\newcommand{\partid}{front}
\newcommand{\paperpart}[2]{%
 \clearpage\renewcommand{\partid}{#1}\renewcommand{\partnamehere}{#2}%
 \setcounter{section}{0}\setcounter{theorem}{0}\setcounter{equation}{0}%
 \pdfbookmark[0]{#1. #2}{paper.#1}\phantomsection\label{part:#1}%
 {\noindent\color{ink}\sffamily\bfseries\fontsize{16}{19}\selectfont
  #1.\enspace #2\par}\vspace{.67em}\noindent\ignorespaces}
\newcommand{\inpart}[1]{\hyperref[part:#1]{Part~#1}}
\newcommand{\plink}[2]{\hyperref[#1]{#2}}
\newcommand{\itemstatus}{}
\newcommand{\currentkey}{}
\newcommand{\statement}[3]{\par\addvspace{.68em}\Needspace{6.5\baselineskip}%
 \def\currentkey{#1}\def\itemstatus{#2}\belowpdfbookmark{#3}{mark.#1}}
\newtheoremstyle{gas}{.65em}{.63em}{\normalfont}{}{\color{ink}\bfseries}{.}{.45em}%
 {\hyperref[note:\currentkey]{\color{ink}\thmname{#1}\thmnumber{ #2}\itemstatus}\thmnote{\normalfont\color{bodytext}\hspace{.36em}(#3)}}
\theoremstyle{gas}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{checked}{Proposition}

\newtheorem{checkedthm}[checked]{Theorem}

\newcommand{\someproof}{\textsuperscript{\color{teal}\dag}}
\newcommand{\noproof}{\textsuperscript{\color{teal}\ddag}}
\newcommand{\scope}[1]{\par\smallskip\noindent\emph{#1}\par\smallskip}
\newcommand{\formalnote}[1]{\par\smallskip\noindent #1\par}
\newcommand{\proofindex}[5]{\par\addvspace{.73em}\Needspace{3.3\baselineskip}%
 \phantomsection\label{note:#1}\noindent
 {\bfseries\hyperref[#1]{#2}}\quad{\itshape #3}\hfill\mbox{p.~\pageref{#1}}\par\nobreak
 \begingroup\raggedright\noindent\textbf{\color{ink}#4.}\enspace #5\par\endgroup}
\newcommand{\entry}[3]{\par\addvspace{.85em}\noindent
 \hyperref[part:#1]{\textbf{#1.\enspace #2}}\hfill\pageref{part:#1}\par\nobreak
 \noindent #3\par}
\newcommand{\source}[2]{\href{https://doi.org/#1}{\emph{#2}}}
\newcommand{\sourceurl}[2]{\href{#1}{\emph{#2}}}
\newcommand{\pagelink}[1]{\hyperref[#1]{p.~\pageref*{#1}}}
\newcommand{\rheadname}[1]{\renewcommand{\partnamehere}{#1}}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\e}{\varepsilon}
\newcommand{\ph}{\varphi}
\newcommand{\one}{\mathbf 1}
\newcommand{\grad}{\nabla}
\newcommand{\lap}{\Delta}
\newcommand{\cK}{\mathcal K}
\newcommand{\dist}{\operatorname{dist}}

\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\X}{\mathcal X}
\newcommand{\U}{\mathcal U}

\newcommand{\Lam}{\Lambda}

\newcommand{\sph}{\mathbb S}

\newcommand{\sign}{\operatorname{sgn}}

\newcommand{\rr}{\mathsf r}

\newcommand{\Id}{\operatorname{Id}}
\newcommand{\tr}{\operatorname{tr}}

\newcommand{\Lstar}{L_{\star}}
\newcommand{\ab}{A_{\mathrm b}}
\newcommand{\Pe}{\mathcal P}
\newcommand{\G}{G_E}
\newcommand{\N}{\mathbb N}
\newcommand{\C}{\mathbb C}
\newcommand{\wone}{W_1}
\newcommand{\unif}{\lambda}
\newcommand{\eq}{f_{\rm eq}}

\begin{document}
\color{bodytext}
\setlength{\abovedisplayskip}{7pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{7pt plus 2pt minus 3pt}
\thispagestyle{first}
\pdfbookmark[0]{Introduction}{introduction}
\begin{center}
  \vspace*{-10.4pt}
  \includegraphics[width=\linewidth]{title.pdf}\par
  \vspace{4pt}
  {\fontsize{12.2}{14.25}\selectfont\color{ink}Adam Henriksson\par}
  {\sffamily\small\color{teal}Revised December 26, 2026\par}
\end{center}
\vspace{7.17pt}
{\fontsize{10.75}{13.25}\selectfont\noindent
\textbf{\color{ink}Abstract.}\enspace
We construct smooth repulsive interactions for which the motion of two
particles is ergodic at a given energy. We consider an interval with
reflecting endpoints and a square with periodic boundary conditions.
In the square we fix the interaction and take the energy to be the
kinetic energy of the center of mass. We determine all positive masses
and total momenta for which the motion is ergodic. We also consider $N$ equal masses on a ring
at zero total momentum. Every ergodic component has microcanonical
measure zero. For certain nonuniform initial distributions we show
that the empirical distribution of position and velocity approaches
the microcanonical prediction over a time interval that grows with $N$. We present a computer-assisted proof, verified in Lean.
The results have not been independently reviewed.\par}
\vspace{.42em}
\section*{Introduction}
Simon \cite[p.~428]{simon} asked for a class of smooth repulsive
potentials for which the motion of $N$ particles in a box is ergodic
(Problem 2A). He also asked how a large system in which the forces
are attractive at some distances can approach equilibrium if it is
not ergodic in finite volume (Problem 2B).

Consider two particles on a periodic square. If their masses are equal
and the total momentum is zero, the sum of their positions, taken
modulo the side of the square, is constant. Thus fixing the energy
and the total momentum does not suffice for ergodicity. What happens
if we change just one of the masses?

For the interaction constructed in \inpart{A}, put
$\alpha=m_1/(m_1+m_2)$ and let $P$ be the total momentum. We show in
\inpart{I} that, at energy $|P|^2/(2(m_1+m_2))$, the motion is ergodic if and only if
\[
  \alpha\notin\mathbb Q
  \quad\text{or}\quad
  k\cdot P\ne0 \quad\text{for all } k\in\mathbb Z^2\setminus\{0\}.
\]
In particular, at zero momentum a change in one mass, however small,
can give mixing of all orders. For two hard disks the distinction between
rational and irrational mass ratios goes back to Simányi and Wojtkowski
\cite{sw}. In our examples the particles can even occupy the same position.

On the ring let $x_i$ be the angular position of particle $i$. Since the
masses are equal and the total momentum is zero, $\sum_i x_i$ is
constant modulo $2\pi$. We let the number of particles increase,
keeping the number per unit length fixed. The range of the interaction
increases with the circumference of the ring. Suppose the average of $\cos x_i$ is initially
bounded away from zero. How long does it take for this average to become
small?

In \inpart{III} we give a class of initial states for which we can
estimate this time. More generally, we bound the error in replacing
the empirical distribution by the product of the uniform law on the
ring and a Gaussian velocity law. The estimates hold for every value
of the conserved sum. The initial states we use occupy an exponentially
small fraction of the surface of fixed energy and momentum.

The \hyperref[sec:formal]{index of results} gives the extent of the
formal proof. In particular the Bernoulli assertions in \inpart{I}
and the invariant curve arguments in \inpart{II} have not been formalized.
\clearpage
\pdfbookmark[0]{Contents}{overview}
\phantomsection\label{contents}
\section*{Contents}
Parts~A through IIb concern two particles and related examples. \inpart{III} can be read independently. The numbering of
sections, equations and theorems starts afresh in each part.

\entry{A}{Ergodic two-particle gases}{We use one metric on a torus for
the two problems. In the interval there is a force from the walls as well
as the repulsion between the particles. In the square we prescribe the
force in terms of the displacement alone. Both interactions can be
chosen real analytic.}

\entry{I}{Changes of time and the mass ratio}{We determine the exceptional
momenta in the square, remove the wall field in a second example on the
interval and estimate the time spent in a disk of positive curvature.
We also consider what can be obtained from a sum of three pair potentials
on a circle.}

\entry{II}{Varying the energy}{We keep the potential fixed. Decreasing
the energy in either smooth example of Part~A traps a set of positive
measure for all time, as long as all positions remain accessible.
We discuss the additional argument needed when the radial symmetry
is lost.}

\entry{IIb}{Return maps and slow correlations}{Above the original energy
we find disjoint intervals on which both elliptic and hyperbolic periodic
orbits occur in the reduced system. We estimate the lengths of the intervals and the time
for which nearby orbits remain close. For the analytic models we give a test whose correlations admit no power-law
upper bound at sufficiently high energies outside a countable set.}

\entry{III}{Equilibration on a growing ring}{The first two Fourier
coefficients of the spatial distribution determine the force. For every
fixed $0<\alpha<1$ we can bound both by a decreasing exponential up to time
$N^\alpha/8$ in units of the crossing time. With a fixed exponential bound and a fixed positive lower bound
on the initial amplitude of the first mode, the interval has length $O(N)$.}

\par\addvspace{1.1em}
\noindent\hyperref[sec:formal]{\textbf{The formal proof and index of results}}\hfill\pageref{sec:formal}\par
\noindent\hyperref[sec:references]{\textbf{References}}\hfill\pageref{sec:references}\par

\lead{Extent of the formal proof}
All results in the abstract have formal proofs. A single dagger\someproof\
marks a statement for which only specified cases or steps have been
formalized. A double dagger\noproof\ marks one without a formal proof.
An unmarked statement has a formal proof under the hypotheses given. The theorem numbers link to the index,
which specifies the extent of the proof in each case. The page numbers
in the running heads lead back here.

\paperpart{A}{Ergodic two-particle gases}
Take two particles of mass one. At fixed energy the position determines the speed in configuration space. We can therefore find the paths of the particles first and then determine how fast the particles travel along them. The same family of curves will serve for two different interactions.

\section{Two boxes and the meaning of repulsion}\label{loc:A.1}
A particle acted on by a repulsive pair potential need not accelerate away from the other particle if a wall exerts a force in the opposite direction. We impose the sign condition on the force due to the other particle. In the square we impose it on each component, using the shorter displacement in that coordinate. We shall obtain both sign conditions from the same conformal factor.

Donnay and Liverani~\cite{dl} constructed potentials on a two-torus for which the Hamiltonian flow is ergodic. For the present problem we also have to prescribe the signs of the forces. We start with the polynomial in Section~\ref{sec:polynomial} and change it near two points. The resulting caps are of the type introduced by Donnay~\cite{d1,d2} and used by Burns and Gerber~\cite{bg}.

Write $\T_L^2=\R^2/(L\Z)^2$. All particles are labeled. We disintegrate Liouville volume by energy and, in the square, also by total momentum. Ergodicity refers to the resulting normalized probability. A measurable set invariant modulo null sets at every real time must be null or conull.

\statement{thm:main}{}{Theorem 1 - Two repulsive interactions (proved)}
\begin{theorem}\label{thm:main}
For every $-3/5\le t\le27/64$ there is a family of bounded $C^\infty$ interactions with the following simultaneous properties.
\begin{enumerate}
\item On $[0,\pi]$ with specular endpoint reflections, the Hamiltonian
\[
  H_I=\tfrac12(p_x^2+p_y^2)+W(x)+W(y)+V(x,y)
\]
is ergodic at energy zero. The wall field $W$ decreases strictly up to $\pi/2$ and increases strictly thereafter. The interaction $V$ is symmetric, $V(x,x)=0$, and
\begin{equation}\label{eq:wall}
 V_x(x,y)>0,\qquad V_y(x,y)<0\qquad(0<x<y<\pi).
\end{equation}
Both inequalities reverse when the order of the particles reverses.
\item On $\T_\pi^2$ the even interaction $U$ gives a Hamiltonian
\[
 H_S=\tfrac12\bigl(|p_1|^2+|p_2|^2\bigr)+U(q_1-q_2)
\]
which is ergodic on $p_1+p_2=P$, $H_S=|P|^2/4$, for every $P$ outside a countable union of proper affine lines. On $[-\pi/2,\pi/2]^2$,
\begin{equation}\label{eq:square}
 -z_i\,\partial_i U(z)>0\qquad(0<|z_i|<\pi/2).
\end{equation}
The corresponding force component vanishes at $z_i=0$ and at both ties $z_i=\pm\pi/2$.
\end{enumerate}
Both interactions can also be chosen real analytic, with the same wall field.
\end{theorem}

\lead{The family in Theorem~\ref{thm:main}}
Fix $t$ in the closed interval. For each $M\in\R$ and all sufficiently small $\e>0$ the construction gives one smooth pair and a sequence of analytic pairs. The smooth pair and, for all sufficiently large $n$, the $n$th analytic pair have the asserted properties and satisfy
\[
             V(\pi,0)<-M,\qquad U(\pi/2,\pi/2)<-M .
\]
The interactions are bounded individually, with no bound uniform in the family. The exceptional lines may depend on the interaction. The stated energy levels are regular and every configuration is accessible. The flows are jointly measurable in time and state and preserve the specified probabilities, including at the exceptional momenta in the square.

The interval interaction may depend on the positions separately. Only its contribution to the force is required to point away from the other particle. The square interaction is translation invariant and anisotropic. Neither construction uses a hard core. We make no assertion about every energy of a fixed interaction or a central force in a three-dimensional reflecting box.

\section{One conformal factor and two force inequalities}\label{loc:A.2}\label{sec:polynomial}
On $\T_{2\pi}^2$ we seek a positive $A=e^{2\ph}$ for which $A(dx^2+dy^2)$ has ergodic geodesic flow. Put
\[
 u=\cos x,\quad v=\cos y,\quad
 b=1+uv-\frac{(u+v)^2}{6},\qquad f=b+\frac{t}{4}(u-v)^2 b^3 .
\]
Our initial choice is $A=1/f$ away from two poles. For $x=z_1+z_2$, $y=z_1-z_2$ set $X=\cos^2 z_1$, $Y=\cos^2 z_2$. Then $uv=X+Y-1$, $(u+v)^2=4XY$ and $(u-v)^2=4(1-X)(1-Y)$. Thus $f$ in the new coordinates is $p$, where
\begin{equation}\label{eq:p}
  g=X+Y-\tfrac23 XY,\qquad p=g+t(1-X)(1-Y)g^3 .
\end{equation}
Throughout the construction we preserve the two reflections, coordinate exchange and translation by $(\pi,\pi)$ in the original coordinates.

\statement{lem:poly}{}{Lemma 2 - Polynomial inequalities (proved)}
\begin{lemma}\label{lem:poly}
For the stated $t$, write $d(u)=f(u,u)=1+u^2/3$ and $\alpha(u)=f_u(u,u)=u/3$. On $[-1,1]^2$ one has
\begin{align}
 \cK(f)&=\sum_{w=u,v}\bigl[(1-w^2)(f_w^2-f f_{ww})+w f f_w\bigr]
           \ \ge\ \frac{(1+uv)^2}{100},\label{eq:K}\\
 B(u,v,t)&=\frac{f_u(u,v)d(u)^2-\alpha(u) f(u,v)^2}{v-u}
           \ \ge\ \frac{1-uv}{20} .\label{eq:B}
\end{align}
The quotient has its polynomial continuation on $v=u$. On $[0,1]^2$ one has
\begin{equation}\label{eq:P}
                  p_X\ge\tfrac14,\qquad p_Y\ge\tfrac14 .
\end{equation}
\end{lemma}
\begin{proof}[Proof by exact polynomial arithmetic]
The numerator in \eqref{eq:B} vanishes identically at $v=u$. Subtract each claimed bound and clear positive rational denominators. On an interval $[\ell/d_0,r/d_0]$ substitute
\[
         w=\frac{\ell+r Z}{d_0(1+Z)},\qquad Z\ge0 .
\]
Multiply by $[d_0(1+Z)]^m$ for degree $m$ in that variable. Repeat in all three variables. Nonnegative coefficients of the resulting integer polynomial prove the bound. The omitted upper faces follow by continuity.

For \eqref{eq:K} split both spatial variables at zero. Each same-sign quadrant gives one box. In each mixed quadrant split $t$ at $-57/640$. Keep the upper parameter box intact and split the lower one at the midpoint of the $u$-interval. This gives eight boxes. For \eqref{eq:B} and $p_X$ one box each suffices. Exchange $X,Y$ for $p_Y$.
\begin{center}\small
\begin{tabular}{@{}lcrr@{}}
\toprule
Residual & Multidegree & Boxes & Coefficient positions\\
\midrule
Curvature \eqref{eq:K} & $(15,15,2)$ & 8 & 6,144\\
Interval \eqref{eq:B} & $(16,15,2)$ & 1 & 816\\
Square \eqref{eq:P}, $X$ & $(3,4,1)$ & 1 & 40\\
\bottomrule
\end{tabular}
\end{center}
The formal proof checks the ten integer calculations by kernel reduction and establishes the evaluation identities and the covering of the boxes. The coefficient positions are those of the corresponding tensor Bernstein tables.
\end{proof}
Since $p(0,0)=0$, \eqref{eq:P} leaves just the poles $(0,\pi)$ and $(\pi,0)$ on $\T_{2\pi}^2$. Away from them $\ph=-\tfrac12\log f$ satisfies
\[
 \lap\ph=\frac{\cK(f)}{2 f^2}>0,\qquad K=-e^{-2\ph}\lap\ph<0 .
\]
Here $K$ denotes Gaussian curvature. The two mechanical prescriptions are
\begin{equation}\label{eq:potential}
\begin{aligned}
 W(x)&=-\frac1{2d(\cos x)},& V(x,y)&=-A(x,y)-W(x)-W(y),\\
 U(z)&=-A(z_1+z_2,z_1-z_2).&&
\end{aligned}
\end{equation}
On the unchanged region the identities
\[
 W'(x)=-\frac{\sin x\,\alpha(u)}{d(u)^2},\qquad
 V_x=\frac{\sin x\,(u-v) B(u,v,t)}{f^2 d(u)^2},\qquad
 U_{z_1}=-\frac{\sin(2z_1)\,p_X}{p^2}
\]
give the desired signs. The diagonal remains unchanged, so $V(x,x)=0$. The endpoint identity $B(1,1,t)=8(27-64t)/243$ shows why a larger $t$ fails for this exterior formula near a same-wall corner.

\section{Smooth caps and the geodesic flow}\label{loc:A.3}\label{sec:caps}
\subsection{The transition annulus}\label{loc:A.3.1}
In centered flat coordinates $(\xi,\eta)$ put $r^2=\xi^2+\eta^2$. At either pole
\[
 f=\tfrac12 r^2-\tfrac1{12}r^4+O(r^6),\qquad
 \ph=\ph_0+O(r^4),\qquad
 \ph_0=-\log r+\tfrac12\log 2+r^2/12 .
\]
The term $-(u+v)^2/6$ cancels the angular dependence at fourth order and the term containing $t$ starts at order six. After scaling $(\xi,\eta)=\e(\xi_0,\eta_0)$ on a fixed annulus, Taylor expansion and division by $r^2$ give a smooth bounded remainder in $(\ph-\ph_0)/\e^4$, with bounded derivatives through order two in the scaled coordinates.

Let $\chi$ be a nondecreasing smooth step, zero on $(-\infty,0]$ and one on $[1,\infty)$. Replace $\ph$ on $\e\le r\le 2\e$ by
\[
  \ph_0+\chi\bigl((r^2/\e^2-1)/3\bigr)(\ph-\ph_0).
\]
The correction to $\ph_0$, extended by zero inside, has second derivatives $O(\e^2)$. Thus the Laplacian is $1/3+O(\e^2)>0$ on this annulus.

In either the original orthonormal frame or the one rotated through $\pi/4$, the correction is even in each coordinate by reflection and exchange symmetry about the pole. Its derivative in a coordinate $l$ is therefore $O(\e^2|l|)$, by integration from the axis. Since $(\ph_0)_l=l(-1/r^2+1/6)$, the new function decreases strictly as $|l|$ increases, even arbitrarily close to the axis.

\subsection{The interior profile}\label{loc:A.3.2}
For a radial function put $h=1+r\ph_r$. Then $\lap\ph=h_r/r$ off the center. A circle of positive radius is geodesic exactly when $h=0$, since its metric radius is $re^\ph$ and the radial distance element is $e^\ph\dd r$. Put $\rho=\e/2$ and $a=\rho^2$. The inner profile is
\begin{equation}\label{eq:profile}
 s=r^2/a,\qquad h_1=\left(\frac{1-s}{1+s}\right)^2,\qquad
 \ph_1=C+\frac{2}{1+s}.
\end{equation}
The outer profile for $\ph_0$ is $h_0=as/6$. On $[1+a/8,1+a/4]$ we have $0<h_1<h_0<1$ for small $a$, and both functions increase strictly. Use
\[
 \psi=\chi\left(\frac{s-1-a/8}{a/8}\right),\qquad h=(1-\psi)h_1+\psi h_0 .
\]
Then $h_s>0$ for $s>1$ up to $r=\e$. Integrate $\ph_s=(h-1)/(2s)$ inward with value $\ph_0$ at $s=1+a/4$. This fixes $C$ in \eqref{eq:profile} and gives a smooth function at the center. Since $h<1$ for $0<r\le\e$, the radial derivative is strictly negative. Through $s=1+a/8$ we have
\[
 K=\frac{8e^{-2\ph_1}(1-s)}{a(1+s)^3},\qquad
 K_s=\frac{16e^{-2\ph_1}s(s-3)}{a(1+s)^5}.
\]
Thus $K$ decreases to zero on the disk $s\le1$ and has strictly negative outward derivative at its geodesic boundary. The remainder of the surface has negative curvature.

Use identical replacements at every lift of either pole. Write $d_0(x)=\arcsin(\sin x)$ and $r_*=(d_0(x)^2+d_0(y)^2)/\e^2$ for the folded squared radius. The sign $\cos x\cos y<0$ selects the pole charts, where $r_*=s/4$. The formulas agree with the exterior before the chart edges.

Near $(0,\pi)$, $(-A)_x>0$ for $x>0$ and $(-A)_y<0$ for $y<\pi$, while $W'(x)<0<W'(y)$ in the interior there. This proves \eqref{eq:wall} in the changed region by exchange. For \eqref{eq:square} each centered rotated coordinate measures signed distance from a tie, up to a constant factor. The signs just proved give strict repulsion and symmetry gives the zero components. Translation by $(\pi,\pi)$ and periodicity make $U$ periodic of period $\pi$ in each variable.

\subsection{Geodesic dynamics on the common cover}\label{loc:A.3.3}\label{sec:marked}
We follow Burns and Gerber~\cite{cones,bg}. Their cone argument uses the work of Wojtkowski~\cite{woj} on Lyapunov exponents and of Pesin~\cite{pesin} on the stable and unstable manifolds. We give the estimates and the construction of the arcs directly for our metrics. The base periods on the common cover are $4\pi$ and the angle period is $2\pi$. For the interval it remains to change time and fold the square. For the periodic problem we must also account for the motion of the center of mass. Here we need ergodicity. The Bernoulli conclusion for the metrics on the sphere in~\cite{bg} does not by itself give a Bernoulli theorem for either physical flow.

The key quantity is the product of a transverse displacement and its derivative along a geodesic. It increases in negative curvature for any nonzero transverse Jacobi field. We first show that the product cannot decrease across an entire cap, even though its derivative may change sign inside. Repeated gains then give contracting arcs in both time directions. To conclude ergodicity we must control what happens to null sets when these arcs cross.

Write $q=(x,y)$, $e_\theta=(\cos\theta,\sin\theta)$ and $e_\theta^\perp=(-\sin\theta,\cos\theta)$. For any smooth periodic $\ph$ the unit geodesic field and the three components of a variation $(\xi,\nu)$ are
\[
 \mathcal V=e^{-\ph}(e_\theta,\grad\ph\cdot e_\theta^\perp),\qquad
 \lambda=e^\ph e_\theta\cdot\xi,\quad J=e^\ph e_\theta^\perp\cdot\xi,\quad
 R=\nu+\ph_x\xi_y-\ph_y\xi_x .
\]
The bounded periodic field has a complete smooth flow $\Phi$. Along $D\Phi_{\sigma\tau}$, $\sigma=\pm1$, differentiation gives $\lambda'=0$ and, with $D=\sigma R$,
\begin{equation}\label{eq:J}
 J'=D,\qquad D'=-kJ,\qquad k(\tau)=K(\Phi_{\sigma\tau}z),\qquad Q=JD .
\end{equation}
The frame takes $\mathcal V$ to $(1,0,0)$. For instance, differentiating the transverse displacement along a forward variation gives
\[
 J'=\nu+(\grad\ph\cdot e_\theta)(e_\theta^\perp\cdot\xi)
       -(\grad\ph\cdot e_\theta^\perp)(e_\theta\cdot\xi)=R.
\]
Differentiating $R$ cancels the mixed terms and leaves $e^{-2\ph}(\lap\ph)J$. Conservation of the Wronskian preserves $J\wedge R$ and hence the volume $\lambda\wedge J\wedge R=e^{2\ph}\dd x\dd y\dd\theta$. On the contact plane $\ker\lambda$, $J^2+R^2$ is uniformly equivalent to squared tangent norm.

\lead{The return criterion}
Let $\mathcal U=\{m<0\}$ for a continuous periodic function $m\ge K$. Assume $\mathcal U$ is path connected, almost every orbit visits it at some real time, and every solution of \eqref{eq:J} in either time direction satisfies
\begin{equation}\label{eq:return}
 Q(l)\le Q(b)\qquad(l<b,\ \Phi_{\sigma l}z,\Phi_{\sigma b}z\in\mathcal U).
\end{equation}
We call these endpoints marked. Sections~\ref{sec:rates}--\ref{sec:hopf} show that the flow is ergodic under these hypotheses. We first verify them for the smooth caps with $m=K$. Disjoint closed disks have path connected exterior on the torus, as one sees by detouring around slightly larger disks. Taking the product with the angle circle preserves this property.

\lead{Passage through a cap}
Center the coordinates at the pole. Along a unit geodesic,
\[
 S=e^{2\ph}q\cdot q',\qquad S'=1+q\cdot\grad\ph=h_1,\qquad
 s'=2e^{-2\ph}S/a,\qquad S''=-kS
\]
on the cap, by \eqref{eq:profile}. An orbit avoiding the exterior stays in one disk. A nonzero $S$ would force unbounded change in $s$ in one time direction by monotonicity. Thus $S\equiv0$ and $s\equiv1$, a null condition. On a component $(l,b)$ of $s<1$ between visits, $S$ increases strictly from negative to positive, $S'=k=0$ at the ends, and $k'S\le0$, strictly somewhere.

Suppose $Q(l)>Q(b)$. Constancy of $S'J-SD$ implies $S(l)D(l)=S(b)D(b)$, so $D(b)\ne0$. The solution
\[
 Y=D(b)\big[(J(b)-J(l))S-(S(b)-S(l))J\big]
\]
has $Y(l)=Y(b)=-S(l)(Q(l)-Q(b))>0$ and $Y'(b)<0$. Thus $S'Y-SY'>0$ is constant. The ratio $Y/S$ decreases on either side of the zero of $S$. The endpoint signs and the Wronskian at the zero give $Y>0$ everywhere. But $S'Y'+kSY$ vanishes at both ends and has derivative $k'SY\le0$, strictly negative somewhere. This contradiction proves the passage inequality.

Where $k\le0$, $Q'=D^2-kJ^2\ge0$. On the closed set of those times between visits, maximize $Q(\tau)+\gamma\tau$ for $\gamma>0$. Any maximizer before the last endpoint is excluded by a nearby point to the right or by jumping over a gap as above. Let $\gamma\downarrow0$. This proves \eqref{eq:return} even with infinitely many gaps.

\subsection{Recurrence and exponential estimates}\label{loc:A.3.4}\label{sec:rates}
Fix $\sigma$, take $T=\Phi_\sigma$ and denote the normalized invariant volume by $\mu$. We work at almost every $z\in\mathcal U$. For $h=1/(i+1)$, $i\ge0$, let $W_h$ consist of the points where $m(\Phi_{\sigma\tau}z)\le-h$ throughout $[0,h]$. These windows cover $\mathcal U$ by continuity.

\lead{Returns with controlled gaps}
For almost every point of $W_h$ some $d=1/(l+1)>0$ gives at least $dn$ visits to $W_h$ among the first $n$ iterates, starting at time zero, for every $n\ge1$. Indeed the functions
\[
 F_0=0,\qquad F_{n+1}=(d-\one_{W_h}+F_n\circ T)_+
\]
increase in $n$ and dominate the deficit $dn-\sum_{j<n}\one_{W_h}\circ T^j$. On $\{F_n>0\}$ the recursion gives $F_n-F_n\circ T\le d-\one_{W_h}$, and elsewhere the difference is nonpositive. Integration gives $\mu(W_h\cap\{F_n>0\})\le d$. Take the increasing union in $n$ and let $d\downarrow0$.

For fixed $h,d$ call the subset satisfying all the visit bounds $B$. For almost every $z\in B$, the times $\mathcal S=\{j\ge0:T^jz\in B\}$ have sublinear gaps. Indeed, writing $\tau_B$ for first positive return, the sets $T^n(B\cap\{\tau_B>n\})$ are pairwise disjoint. Thus $\sum_n\mu(B\cap\{\tau_B>n\})\le1$. For any integer $m_0>0$ and $0\le i<m_0$, apply Borel--Cantelli to $T^{m_0 k+i}z\in B$ with next return later than $k$ steps. Eventually every such gap is at most $k$. Consequently, for any $\gamma>0$ each $n$ admits $j\in\mathcal S$ with $0\le n-j\le C_\gamma+\gamma n$.

\lead{Two transverse directions}
Write $E=J^2+D^2$ and $C_0=\sup|1-K|$. Globally $|E'|\le C_0 E$. On a window, $Q'\ge hE\ge2h|Q|$. Hence at its start $j$,
\[
 Q(j+h)\ge e^{\pm 2h^2}Q(j),\qquad Q(j+h)-Q(j)\ge\beta E(j),
 \qquad\beta=h^2 e^{-C_0h}.
\]
Both signed bounds hold. Count the disjoint windows from $j\in\mathcal S$ to any marked $b\ge j+2$ and use \eqref{eq:return} between them. With $c=h^2d$ this gives $Q(b)\ge e^{\pm c(b-j)}Q(j)$.

Choose a unit contact vector $v$ with $Q_v\le0$ at every future mark. For a finite list pull back the line $\lambda=J=0$ from the last mark, normalize and use compactness. Reversing time with its own window gives $w$ with $Q_w\ge0$ at zero and hence at all future marks. Both initial signs are strict by the window gains. At good returns $\beta E_v\le-Q_v$, so the directions are uniformly separated. For any rescalings put $u=v+w$. Expanding $0\le Q_w$ yields $\beta E_v\le\sqrt{E_v E_u}+E_u/2$. Young's inequality gives $E_v\le(1+\beta)E_u/\beta^2$, hence
\[
 E_v+E_w\le \bigl(3(1+\beta)/\beta^2+2\bigr)E_{v+w}.
\]
For $j\le l$ in $\mathcal S$ the gains give $E_v(l)\le e^{2c}\beta^{-1}e^{-c(l-j)}E_v(j)$ and $E_w(j)\le(1+1/\beta)E_w(l)$, using the first window at $j$ for the latter bound when $j<l$.

Transport the splitting $\R v\oplus(\R w+\R\mathcal V)$ by $DT^j$. Denote projection at time $m$ onto the first and second summands, followed by transport to $n$, by $P_{nm}$ and $Q_{nm}$ respectively. In particular $P_{nn}+Q_{nn}=I$. With $\eta=c/12$ and a point-dependent constant $B_0$,
\begin{equation}\label{eq:split}
 \begin{aligned}
 \norm{P_{nm}}&\le B_0 e^{\eta m-3\eta(n-m)} &&(m\le n),\\
 \norm{Q_{nm}}&\le B_0 e^{\eta m} &&(n\le m).
 \end{aligned}
\end{equation}
Indeed, project at the last good return before or at $m$. The separation bound and the invariant contact coordinate control both projections there. Use the preceding inequalities between the last good returns for $m$ and $n$, and $|E'|\le C_0 E$ on the two gaps. The extra factors are bounded by a constant times $\exp(C_1\gamma(m+n))$, including the change in the decay exponent. Taking $\gamma$ small gives \eqref{eq:split} from the intervening norm decay $e^{-c(n-m)/2}$ in the first case and the uniform backward bound in the second.

\subsection{Stable and unstable arcs}\label{loc:A.3.5}\label{sec:arcs}
Use Euclidean lifts with the maximum norm. At $z_j=T^jz$ set
\[
 R_j(u)=T(z_j+u)-T(z_j)-DT(z_j)u .
\]
There is a uniform bound $\norm{R_j(u)-R_j(v_0)}\le L\max(\norm u,\norm{v_0})\norm{u-v_0}$ by smoothness and periodicity. To find an orbit following $z_j$, solve
\begin{equation}\label{eq:perron}
 u_n=P_{n0}(bv)+\sum_{j<n}P_{n,j+1}R_j(u_j)
                    -\sum_{j\ge n}Q_{n,j+1}R_j(u_j).
\end{equation}
In the norm $\sup_n e^{2\eta n}\norm{u_n}$ the two sums together have Lipschitz bound $B_0e^{3\eta}Lr/(1-e^{-\eta})$ on the ball of radius $r$, by \eqref{eq:split}. Take it below $1/2$ and $|b|\le r/(2B_0)$. The fixed point satisfies $z_{n+1}+u_{n+1}=T(z_n+u_n)$ by cancellation of the two series and $P_{nn}+Q_{nn}=I$.

The derivative in $b$ solves the same equation with initial term $P_{n0}v$ and remainders replaced by $DR_j(u_j)$ applied to the unknown sequence. Its linear operator has norm at most $1/2$. The quadratic Taylor error in the original equation gives an $O(|\Delta b|^2)$ error after subtracting this linearization, and the derivative is Lipschitz by the same series bound. Thus $\gamma(b)=z+u_0(b)$ is $C^{1,1}$, with $\gamma'(0)=v$. Bounded derivatives for the fractional time give
\[
 \norm{\Phi_{\sigma\tau}\gamma(b)-\Phi_{\sigma\tau}\gamma(b')}
 \le C_z e^{-2\eta\tau}|b-b'|\qquad(\tau\ge0).
\]
Its tangents are contact by invariance of $\lambda$ and decay. The two signs of $\sigma$ give stable and unstable arcs.

\lead{Uniform lengths after pulling back}
Group the base points by common bounds on the arc, its derivative and Lipschitz constant, a common domain and tracking constants. Use a countable choice of bounds. On compact coordinate boxes the resulting existence sets can be taken compact by Arzelà--Ascoli applied to arcs and derivatives. The requirement $m<0\Rightarrow Q_v\le0$ at each future time is closed. We apply recurrence to each block intersected with the half ball below.

Fix a marked point $p$ and a small ball of radius $r$ with a common window $[0,h]$ in both directions. Set $\ell_\sigma=J_p-\sigma R_p$ as a fixed linear functional and $W_\sigma=\sqrt{-\sigma JR}$ in the negative cone. A nonzero contact tangent satisfying $Q(h)\le0$ has $Q(0)<0$ by strict gain. Compactness of the unit tangents therefore gives some $0<\alpha<1$ with
\[
 W_\sigma\ge\alpha\norm v,\quad
 |\ell_\sigma(v)|\ge\alpha\max(W_\sigma,\norm v),\quad
 |\ell_{-\sigma}(v)|\le(1-\alpha)|\ell_\sigma(v)|.
\]
Here the inequalities at $p$ follow from $J$ and $\sigma R$ having opposite signs. By shrinking $r$ they persist, with $\alpha$ reduced if needed, and $|\lambda_p(v)|\le\epsilon|\ell_\sigma(v)|$ for any prescribed $\epsilon>0$.

At a late return to the same block in the half ball, take two short sides of uniform size through the returning point. A slightly later mark gives $Q(h)<0$ at the base, uniformly by compactness. The common derivative bounds retain $Q(h)\le0$ on both sides. Pull them back through successive returns to the block and half ball, translating by deck vectors and truncating at the first exit from the ball. If the time between returns is $t_0\ge1$, the retained tangents at the earlier visit satisfy
\[
  0\ge Q(t_0)\ge Q(h)\ge e^{-2h^2}Q(0).
\]
Thus an uncut side gains a factor $e^{h^2}$ in $\int W_\sigma$ under pullback. A cut side has $\int W_\sigma\ge\alpha r/2$ by its displacement. Starting sufficiently late produces both sides of at least this length, with exponential tracking preserved by every finite pullback.

\lead{Local crossing}
The coordinate $\ell_\sigma$, measured from the base, parametrizes the two sides together over at least $[-\alpha^2r/2,\alpha^2r/2]$. Their Lipschitz bound is $1/\alpha$ and the slope in $\ell_{-\sigma}$ is bounded by $\kappa=1-\alpha$. The signs of the initial tangents are opposite. For stable $\gamma$ and unstable $\delta$ based sufficiently near $p$, solve
\[
 H(b,u,t)=\gamma(b)-\Phi_t\delta(u)=0,\qquad
 A_0=(\ell_+,-\ell_-,-\lambda_p).
\]
In these coordinates $\zeta\mapsto\zeta-A_0 H(\zeta)$ has Lipschitz constant at most $\kappa+3\epsilon$ on a sufficiently small cube. The three principal terms cancel the identity. The two cross slopes contribute at most $\kappa$, the two contact errors at most $2\epsilon$, and the remaining short-time flow error at most $\epsilon$ by continuity of its derivative. Choose $\epsilon=(1-\kappa)/4$. Moving the bases close enough to $p$ makes the image of the origin smaller than the unused fraction of the cube radius. The fixed point gives an intersection after a time shift.

\subsection{Absolute continuity at a crossing}\label{loc:A.3.6}\label{sec:holonomy}
An intersection alone does not ensure that a statement valid almost everywhere holds there. We give the distortion estimate and both null-set arguments. Write $\pi_q$ for projection onto the two position coordinates. For every small $\epsilon>0$, almost every lifted marked point $x$ admits $B\ge1$ and scales $a_n=\norm{DT_x^n w}/\norm w$, $a_0=1$, satisfying for $j\le n$
\[
 a_j\le B e^{\epsilon j}a_n,\qquad a_{j+1}\ge a_j/B,\qquad
 \norm{DT^{n-j}_{T^jx}}\le B e^{\epsilon j}a_n/a_j .
\]
Use the good-return bounds with $c$ replaced by any $0<c'\le c$ and take arbitrarily small gap exponents. For the last inequality, resolve at $j$ into the stable, complementary contact and flow directions. The norms of these projections grow subexponentially in $j$. Up to this factor the stable and flow contributions are bounded, while the complementary direction expands by exactly $a_n/a_j$. The step bound follows from bounded inverse derivative.

For $d=x'-x$ either $\norm d\le B\norm{\pi_q d}$ or, increasing $B$ as needed,
\begin{equation}\label{eq:shift}
 \norm{DT_x^n d+b\mathcal V(T^n x)}\ \ge\ a_n\norm d/B
 \qquad(n\ge0,\ b\in\R).
\end{equation}
Indeed, an almost vertical $d$ has $|(J\wedge R)(v,d)|$ bounded below by a positive multiple of $\norm d$ since $J(v)\ne0$. Area preservation and boundedness of $DT^nv$ first give a lower bound proportional to $\norm d$ for the shifted vector. Its contact-coordinate value is bounded by a constant times its norm. Subtract the flow component and the transported stable component, the latter bounded by a constant times $\norm d$. The remainder is a multiple of $DT^nw$ with coefficient of absolute value $|(J\wedge R)(v,d)/(J\wedge R)(v,w)|$. This proves \eqref{eq:shift}.

Take countably many compact blocks for these estimates, fixing $\epsilon$ in a sequence decreasing to zero and taking integer $B$. Closedness follows by retaining the scales as auxiliary variables, bounded above at each fixed $n$ by the derivative norm and below by $1/B$. On a block use the relation $x\mathrel{\mathcal R} y$ if there exists $|\theta|\le r_0$ with
\[
  \norm{T^n y-T^n\Phi_\theta x}\le r_0 e^{-4\epsilon n}\qquad(n\ge0).
\]
For $r_0$ small enough, related pairs $(x,y)$ and $(x',y')$ satisfy
\begin{equation}\label{eq:hol}
 \norm{x-x'}\le C\max\bigl(\norm{\pi_q(x-x')},\norm{y-y'}\bigr).
\end{equation}
We justify this estimate with the shift present, since the crossing just constructed includes an unknown real time.

\lead{Proof of \eqref{eq:hol}}
Use \eqref{eq:shift} in the only case requiring proof and assume $x'\ne x$. Apply the inverse of the first time shift to both $y$ and $y'$. The Lipschitz constant of this map is uniformly bounded. We may thus compare $y$ with $x$ and $y'$ with $\Phi_\theta x'$, with the new shift and tracking errors as small as needed. Stop at the first $n$ for which either pair $(x,x')$ or $(y,y')$ has separation at least $8\delta e^{-2\epsilon n}$ under $T^n$.

Before this time both pairs lie within $9\delta e^{-2\epsilon j}$ of $T^jx$ at step $j$. For either pair with initial difference $d_0$, the error of its difference at time $n$ from $DT_x^n d_0$ is bounded by
\[
 \Lambda a_n\norm{d_0},\qquad
 \Lambda=\frac{18 B^3 e^\epsilon L\delta}{1-e^{-\epsilon}}\le\frac1{2B}.
\]
Indeed use the inductive bound $2Ba_j\norm{d_0}$ for the difference at step $j$. Multiply it by $9L\delta e^{-2\epsilon j}$ for the Taylor error and transport from $j+1$ to $n$ by the derivative bound on the block. The geometric sum gives the displayed estimate and closes the induction for sufficiently small $\delta$. If there were no stopping time, \eqref{eq:shift} with $b=0$ and $a_n\ge1/B$ would contradict vanishing separation.

At the stopping time put $p=T^n x$, $q=T^n x'$ and $A_1=a_n\norm{x'-x}/(2B)$. We have
\[
 A_1\le\norm{q-p+b\mathcal V(p)}\quad(b\in\R),\qquad \norm{q-p}\le4B^2 A_1 .
\]
Since the speed is bounded away from zero, $|\theta|+\norm{q-p}$ is bounded by a constant times $\norm{q-p+\theta\mathcal V(p)}$. The error in replacing $\Phi_\theta q-q$ by $\theta\mathcal V(p)$ is $O(|\theta|(|\theta|+\norm{q-p}))$. Choose the shift small enough that this error is at most $\tfrac14\norm{q-p+\theta\mathcal V(p)}$. Take each tracking error at most $\delta e^{-2\epsilon n}/(4B^2)$. If the first pair reaches the threshold, the sum of the two errors is at most $A_1/4$. Otherwise the second pair already exceeds $\norm{q-p}\ge A_1$. In either case
\[
 A_1/2\le\norm{T^ny'-T^ny}\le2Ba_n\norm{y'-y},
\]
as required. For almost every marked base, recurrence to these blocks covers every exponentially following point together with a short interval of its flow translates. Indeed take $4\epsilon$ below the tracking rate, then shift both points to a sufficiently late return, using a common deck translation. The tracking bound then holds for all subsequent iterates.

\lead{Null sets on a stable arc}
Lift an invariant null set $D$ from the torus. For any two-coordinate projection $\rho$, the map $(y,\pi_q x)\mapsto(x,\rho y)$ on related pairs is well defined and Lipschitz by \eqref{eq:hol}. Its image for $y\in D$ is null in dimension five. Fubini gives, for almost every $x$, a null projection $\rho\{y\in D:x\mathrel{\mathcal R}y\}$.

Discard the countably many preimages of exceptional bases under integer times and deck shifts. Sweep a stable side by $(s,t)\mapsto\Phi_t(\Phi_{\sigma n}\gamma(s)+w)$ in a return chart. The side's nonzero contact tangent is independent of the flow direction. Some projected two-dimensional derivative is therefore invertible locally. Apply the preceding null conclusion in the return charts, then pull it back using these local inverses. All chart choices are countable. If a parameter is bad, invariance makes a whole interval of flow times bad. Fubini thus gives a null set of bad parameters on every such side at almost every marked base.

\lead{Avoidance by unstable arcs}
Fix a Lipschitz curve $\gamma$ and a null parameter set $E$. Use the reverse time direction. On $x\mathrel{\mathcal R}\gamma(s)$ the map $(\pi_q x,s)\mapsto x$ is Lipschitz by \eqref{eq:hol}. Its image for $s\in E$ is null. This excludes every unstable follower of almost every base from $\gamma(E)$, even after an arbitrary time shift. Indeed, if $\Phi_t y=\gamma(s)$, take a rational $q$ so close to $t$ that $t-q$ is in the allowed interval. At return time $n$ the test curve is $\Phi_{\sigma n-q}\gamma(s)+w$ with $w$ a deck vector. These choices are countable.

\subsection{The Hopf argument}\label{loc:A.3.7}\label{sec:hopf}
We use the Hopf argument in the form of Burns and Gerber~\cite[Section~\ref{loc:A.3}]{cones}. We shall compare membership in an invariant set along a stable arc and then along an unstable arc. The point where the arcs meet must belong to a prescribed set of full measure, possibly after a shift in time.

For any conull set $G$, choose a measurable conull $G_0\subset G$ and set
\[
 H=\{x:\Phi_t x\in G_0\text{ for almost every }t\in\R\}.
\]
This is exactly invariant and conull by Fubini. In a crossing neighborhood fix one typical stable base $x\in G$. Its two sides miss $H$ only on null parameter sets. Apply unstable avoidance to these two fixed sets. For almost every unstable base $y$ in the neighborhood the crossing lies in $H$. A further shift gives a point $z\in G$. The pair $x,z$ approaches exponentially forward in time, and $y,z$ backward, each with a fixed offset of time. This order of choices avoids needing a measurable selection of arcs.

Let $D$ be a measurable set invariant modulo null sets at every time. The same operation used to define $H$, applied to $D$, gives an exactly invariant representative by Fubini. Use that representative. Choose compact $K_n\subset D$ and $L_n\subset D^c$ with respective errors at most $2^{-n}$. The compact sets $\Phi_{[-n,n]}K_n$ and $L_n$ are disjoint. Let $\Delta_n>0$ be a lower bound for their separation and choose $t_n\ge n$ with $e^{-t_n/(n+1)}<\Delta_n$.

By invariance of volume and Borel--Cantelli there is a conull $G$ on which both images at $\pm t_n$ eventually lie in $K_n\cup L_n$. Two points of $G$ approaching exponentially in either direction with a fixed time offset must agree in membership in $D$. Otherwise their images would violate the separation for large $n$, since the offset lies in $[-n,n]$ and the exponential rate eventually exceeds $1/(n+1)$. If necessary interchange the two points and reverse the offset.

The crossing through $z$ now makes membership almost everywhere constant in a neighborhood of each marked point. Nonempty open overlaps have positive volume. By connectedness and a countable subcover the same constant works throughout $\mathcal U$ almost everywhere. Almost every orbit visits $\mathcal U$ at a rational time by openness. This proves ergodicity and completes the return criterion.

\Needspace{6.5\baselineskip}
\section{Mechanical flows and invariant measures}\label{loc:A.4}\label{sec:mech}
\subsection{Disintegration on the specified shells}\label{loc:A.4.1}
For $H=c|p|^2-B(q)$ with $p\in\R^2$, $c>0$, write $p=r e_\theta$. Since $r\dd r=\dd E/(2c)$ at fixed $q$, the unnormalized shell measure acts by
\begin{equation}\label{eq:shell}
 \nu_E(g)=\frac1{2c}\int_{B(q)+E>0}\int_0^{2\pi}
 g\left(q,\sqrt{\frac{B(q)+E}{c}}\,e_\theta\right)\dd\theta\dd q .
\end{equation}
For every nonnegative measurable test $f$, integrating $f(H(q,p),q,p)$ against $\dd q\dd p$ gives $\int \nu_E(f(E,\cdot))\dd E$. We use the explicit formula at the prescribed levels and verify its agreement with the normalized quotient laws there. An almost-everywhere identity in $E$ alone would leave the law at a single energy undetermined.

In the interval, $c=1/2$, $B=A$ and $E=0$. The mass is $2\pi^3$. The law is uniform in $(x,y)$ with independent uniform angle and $p=\sqrt{2A}\,e_\theta$.

In the square take product Haar probability on the positions and write $p_1=P/2+p$, $p_2=P/2-p$. This change has absolute determinant one. Apply \eqref{eq:shell} with $c=1$, $B=-U(q_1-q_2)$ and relative energy $E-|P|^2/4$, integrating also in $P$. The joint law in $\dd P\dd E$ thus has factor $1/2$. At zero relative energy the mass is $\pi$, the positions have product Haar law and $p=\sqrt{-U}\,e_\theta$ with independent uniform angle. In the formal proof the positions in the square are measured in units of $\pi$ and the momenta in physical units.

\subsection{The mechanical clock}\label{loc:A.4.2}
For $H_0=c|p|^2-A(q)$ the shell $H_0=0$ is the level $G=1$ of $G=c|p|^2/A$ and there $\dd G=\dd H_0/A$. To compare with the \emph{unit-speed} geodesic, put $k=\sqrt c$. At $p=e^\ph e_\theta/k$ Hamilton's equations give
\[
  \dot q=2ke^\ph e_\theta,\qquad
  \dot\theta=2ke^\ph\grad\ph\cdot e_\theta^\perp .
\]
Thus the mechanical flow $\Psi$ satisfies
\[
 \Psi_\tau z=\Phi_{\alpha_z(\tau)}z,\qquad
 \alpha_z'(\tau)=b(\Psi_\tau z),\qquad \alpha_z(0)=0,\qquad b=2kA .
\]
The two clocks are global smooth inverses along each orbit because $b$ is bounded above and bounded away from zero.

The geodesic flow preserves $b\dd q\dd\theta$. For a continuous $f$ and any $t$, differentiate the function $z\mapsto\int_0^t f(\Psi_u z)\dd u$ along geodesic time at zero. The result is $(f(\Psi_tz)-f(z))/b(z)$. It is continuous and bounded, so its integral against geodesic volume is zero by invariance and differentiation under the integral. This gives invariance of $\dd q\dd\theta$ under $\Psi$.

If a measurable set is invariant modulo null sets at every mechanical time, Fubini gives agreement of membership along almost every orbit at almost every time. Changing clocks preserves those time-null sets and the two volumes are equivalent. Thus membership agrees at almost every geodesic time for almost every base point. By Fubini the set of times for which agreement holds almost everywhere is conull. It is a subgroup by preservation of measure, hence all of $\R$. Geodesic ergodicity now gives mechanical ergodicity.

\subsection{The reflecting interval}\label{loc:A.4.3}
First descend to the $2\pi$-periodic quotient, which sends normalized geodesic volume to the corresponding volume there. Ergodicity passes to a factor by taking inverse images of invariant sets. Use the mechanical clock with $c=1/2$. Reflection of $x$ changes $\theta$ to $\pi-\theta$ and reflection of $y$ changes $\theta$ to $-\theta$. These symmetries commute with the mechanical dynamics. Fold each position $a$ to $\arccos(\cos a)$ and send its momentum component $u$ to
\[
 \begin{cases}
  \operatorname{sgn}(\sin a)\,u,&\sin a\ne0,\\
  \cos a\,|u|,&\sin a=0 .
 \end{cases}
\]
This gives the outgoing velocity at each wall, including both components at a corner. The fibers are exactly the reflection orbits. Choosing the folded representative gives a measurable inverse on the quotient. The four branches away from the boundary give the uniform law of \eqref{eq:shell} after normalization. The resulting action is jointly measurable and ergodic.

For a component hitting a wall, the right position derivative equals the recorded velocity and the left derivative is its negative. In the interior both Hamilton equations hold. Upstairs, grazing and corner states lie in countably many lines in $(x,y,\theta)$. Sweeping each line by the differentiable flow gives a null image from dimension two into dimension three. Almost every orbit therefore avoids all such states at every time. Infinitely many hits in a compact time set would have an accumulation point and hence a grazing contact by differentiation of the unfolded position.

Every configuration admits momenta of magnitudes $\sqrt A$ in each component, with signs chosen inward at walls. The momentum differential $v\mapsto p\cdot v$ is onto on the shell since $|p|^2=2A>0$. This is regularity in ambient momentum variables, including at a corner.

\subsection{The periodic square}\label{loc:A.4.4}\label{sec:square}
Use center $s\in\T_\pi^2$ and lifted displacement $z\in\T_{2\pi}^2$. The map
\[
 q_1=s+z/2,\qquad q_2=s-z/2\pmod\pi
\]
is four-to-one, with identifications generated by $(s,z)\mapsto(s+\pi e_i/2,z+\pi e_i)$ for the two standard basis vectors. The momentum one-form is $P\cdot\dd s+p\cdot\dd z$, so
\[
 H_S=|P|^2/4+|p|^2+U(z),\qquad \dot s=P/2,\quad
 \dot z=2p,\quad \dot p=-\grad U(z).
\]
Thus in physical lifts $\dot q_i=p_i$ and $\dot p_1=-\dot p_2=-\grad U(q_1-q_2)$.

\lead{The additional double cover}
Put
\[
 R=\begin{pmatrix}1&1\\1&-1\end{pmatrix},\qquad
 X=(x,y)\in\T_{4\pi}^2,\qquad z=RX/2\bmod 2\pi,\qquad \xi=Rp/2 .
\]
Since $R^T=R$ and $R^2=2I$, the position map $X\mapsto z$ has degree two in absolute value, $p\cdot\dd z=\xi\cdot\dd X$, and $p=R\xi$. The lifted relative Hamiltonian is
\[
 H_{\rm rel}=2|\xi|^2-A(X).
\]
Use the clock of Section~\ref{loc:A.4.2} with $c=2$. At zero relative energy $\xi=\sqrt{A/2}\,e_\theta$ and $p=\sqrt A\,e_{\pi/4-\theta}$. This relative flow is ergodic by the argument on the common cover.

The full position map is $q_{1,2}=s\pm RX/4\bmod\pi$. Its fibers are generated by
\[
 (X,s)\longmapsto(X+\pi(1,1),s+\tfrac{\pi}{2}e_1),\qquad
 (X,s)\longmapsto(X+\pi(1,-1),s+\tfrac{\pi}{2}e_2).
\]
The two commuting generators have order four and equal squares, giving the eight identifications of the composite cover. The angle stays fixed. The deck transformations commute with the product dynamics by the symmetries of $A$. The position map is a surjective homomorphism, so normalized Haar pushes to product Haar. Reflection of angle preserves its uniform law. This gives exactly the shell probability in Section~\ref{loc:A.4.1}.

Taking representatives of the positions, lifting their sum and difference, and recovering the angle from the nonzero relative momentum gives a measurable inverse into the quotient. Thus the product descends to a jointly measurable measure-preserving action for every $P$. The preceding equations apply to every physical orbit. Each configuration is accessible since $|p|=\sqrt{-U}>0$. The joint differential in momenta,
\[
 (v_1,v_2)\longmapsto(v_1+v_2,\ p_1\cdot v_1+p_2\cdot v_2),
\]
is onto, since variations $(v,-v)$ change energy by $2p\cdot v$ at fixed total momentum.

\lead{Exceptional momenta}
Let $\Sigma$ consist of the real frequencies $\lambda$ of nonzero complex $L^2$ eigenfunctions $F\circ\Psi_\tau=e^{i\lambda\tau}F$ for the mechanical relative flow on the $4\pi$ cover. Distinct frequencies have opposite phases at some time, so corresponding unit eigenfunctions have distance at least one by invariance and the triangle inequality. Separability makes $\Sigma$ countable. Exclude the countable union of proper null lines
\begin{equation}\label{eq:lines}
 \bigcup_{0\ne m\in\Z^2}\ \bigcup_{\lambda\in\Sigma}\{P:m\cdot P=-\lambda\}.
\end{equation}

Indeed, the center character $e^{2i m\cdot s}$ acquires the factor $e^{i(m\cdot P)\tau}$. The $m$-th center Fourier coefficient of a bounded invariant function on the product must therefore have relative frequency $-m\cdot P$ if nonzero. Off \eqref{eq:lines} every nonconstant mode vanishes, and the zero mode is constant by relative ergodicity. Fourier completeness gives constancy almost everywhere. Ergodicity descends to the physical quotient. This proves the smooth assertion. The exclusion is sufficient and need not be minimal.

\section{Real analytic interactions}\label{loc:A.5}\label{sec:analytic}
Keep the small positive $\e$ fixed. We now construct analytic approximants to the smooth metric. We need both a force estimate at the zeros of the force and a passage estimate uniform over near-tangencies. We give the interpolation and stability arguments for the present tori directly, following the strategy of \cite{bg}.

\subsection{Interpolation along all boundary circles}\label{loc:A.5.1}
To preserve the diagonal, set
\[
 H=(\cos x-\cos y)^4,\qquad A_*=(f+H)^{-1},\qquad A=A_*+HF .
\]
The denominator is positive everywhere. Near $H=0$ the construction leaves $A=1/f$, so $F$ extends smoothly there as $1/[f(f+H)]$. For $q=(x,y)$ and $j=(m,l)\in\Z^2$ put
\[
 b_j=\pi(1+m+l,m-l),\quad r_j=|q-b_j|^2,\quad
 D_j=(r_j-a)^4,\quad B_j=\exp\left(2C+\frac{4a}{r_j+a}\right).
\]
Here $r_j$ denotes squared distance. The $b_j$ are exactly the lifts of the two poles. By \eqref{eq:profile} we have $B_j=A$ on an open collar of $r_j=a$. Off the circles put
\[
 S=\sum_j\frac1{D_j},\qquad B=\sum_j\frac{B_j}{D_j},\qquad
 \omega=(1+H^2 S)^{-1},\qquad R_0=F+H(AS-B).
\]
At the $j$-th circle set $\omega=0$ and omit the identically vanishing local term $(A-B_j)/D_j$ in $R_0$. Thus $R_0$ is smooth.

To justify analytic summation put $d_j=2+|b_j|^2$. The sequence $((r_j-a)/d_j)_j$ is a polynomial in $q$ with values in $\ell^\infty$. Away from its zeros it is invertible there, since its entries tend to one. Analytic inversion, the same computation with $r_j+a$ and the exponential give the bounded sequence functions needed for the two sums. Summation with weights $d_j^{-4}$ is continuous linear because these weights are summable on the lattice. The argument also applies with one center omitted.

Average the smooth remainder by the normalized trigonometric kernel
\[
 Q_n(q)=
 \frac{\displaystyle\int_{[-\pi,\pi]^2}(2+\cos u+\cos v)^n R_0(q+(u,v))\dd u\dd v}
      {\displaystyle\int_{[-\pi,\pi]^2}(2+\cos u+\cos v)^n\dd u\dd v}.
\]

Translating the integral over a period puts the variable $q$ into the kernel, so $Q_n$ is a trigonometric polynomial. The kernel base has unique maximum four at the origin on this box. The normalized mass outside any fixed neighborhood tends to zero geometrically by comparison with a smaller neighborhood. Derivatives commute with averaging. Uniform continuity of each derivative gives $Q_n\to R_0$ in every fixed $C^k$ norm.

Now put
\[
 F_n=F+\omega(Q_n-R_0),\qquad A_n=A_*+H F_n .
\]
Write $S_j,B^{(j)}$ for the sums omitting $j$. On a neighborhood meeting no other circle, cancellation gives
\[
 F_n=
 \frac{D_jQ_n+H\big[B_j-A_*+D_j(B^{(j)}-A_*S_j)\big]}
 {D_j(1+H^2 S_j)+H^2}.
\]
The denominator is positive since $H\ne0$ on $r_j=a$. The same denominator gives $\omega$ with numerator $D_j$. This proves real analyticity across each circle and at ordinary points. The errors $F_n-F$ and $A_n-A$ vanish to at least fourth order transverse to the circle. In particular values, first derivatives and full second derivatives agree there.

The lattice sums respect the reflections, interchange and translation by $(\pi,\pi)$. The kernel respects the first two symmetries and averaging commutes with translations. Thus the approximations retain all three. Smooth periodicity of the multipliers gives convergence in every fixed $C^k$, in particular $C^6$. For large $n$, $A_n>0$ by compactness, and $L=\tfrac12\log A_n$ converges to $\ph$ with the same second-order matching. The same estimates hold on the common cover.

\subsection{Force margins at the zeros}\label{loc:A.5.2}\label{sec:force}
The factor $H$ keeps the wall field and diagonal data fixed. The smooth model obeys
\begin{equation}\label{eq:margin}
 V_x(x,y)\ge\frac{\sin x\,(\cos x-\cos y)^3}{2560}
 \quad(0<x<y<\pi).
\end{equation}
In the exterior use \eqref{eq:B}, $(u-v)^2\le2(1-uv)$, $f\le4$ and $d\le2$. At the modified pole near $(0,\pi)$, $(-A)_x\ge0$, so $-W'(x)$ alone suffices since $\cos x\ge1/2$ there. For the square there is a $c_0>0$ with
\[
 -U_z(z,w)\ge c_0\sin(2z)\qquad(0<z<\pi/2,\ 0\le w\le\pi/2).
\]
In the exterior this follows from \eqref{eq:P}. Near a tie the partial derivative divided by its centered coordinate extends with strict sign to the axis by \eqref{eq:profile} and $h<1$ off the center. The annular derivative estimate gives the same conclusion through the join. Compactness gives a uniform margin for the fixed $\e$.

For $E=F_n-F$ make $|E|\le\eta$ and the pure second derivatives in the original coordinates and in $(z,w)\mapsto(z+w,z-w)$ at most $2\eta/\pi$ in absolute value. Integrate from the nearest reflection axis, using $\sin v\ge2v/\pi$ on $[0,\pi/2]$. This gives
\[
 |E_x|\le\eta\sin x,\qquad
 |\partial_z E(z+w,z-w)|\le\eta\sin(2z)
\]
on the respective ranges. Consequently $|\partial_x(HE)|\le6\eta\sin x\,|u-v|^3$. Since $H(z+w,z-w)=16\sin^4z\sin^4w$, the rotated product derivative is bounded by $48\eta\sin(2z)$. Taking $\eta$ small preserves both strict signs even at $t=27/64$. Symmetry supplies the remaining components and the exact zeros.

\subsection{The marked exterior for the analytic metrics}\label{loc:A.5.3}\label{sec:enlarged}
The approximating metric can lose rotational symmetry. Enlarge each disk to $s\le1+c$, where $s=r_j/a$ and $c=\min(1/2,a/16)$. These disks are disjoint and lie inside the region of \eqref{eq:profile}. Their open exterior is path connected on the cover. With $r_*$ as in Section~\ref{loc:A.3.2} put $m_0=\min(-\cos x\cos y,1+c-4r_*)$. Then $m_0<0$ precisely on this exterior. Use $m=\max(m_0,-e^{-2L}\lap L)$ in the return criterion.

Fix $a\le1$ and $\eta>0$. In each enlarged disk, for all sufficiently large $n$ we have
\begin{equation}\label{eq:jet}
 |L-\ph|\le\eta|s-1|^3,\quad
 |\partial_i(L-\ph)|\le\eta|s-1|^2,\quad
 |\lap(L-\ph)|\le\eta|s-1|.
\end{equation}
Use equality of the second jets on $s=1$, the uniform third derivative bound on the error and Taylor expansion from the nearest point of that circle. The distance is $\sqrt a\,|\sqrt s-1|\le\sqrt a\,|s-1|$. Since $\lap\ph=8(s-1)/(a(1+s)^3)$ here, the new curvature has the sign of $1-s$. Global $C^2$ convergence keeps it strictly negative on the complement of the interiors of the enlarged disks.

For a unit-speed geodesic $q(\tau)$, set
\[
 M=e^{2L}(q-b_j)\cdot\dot q,\qquad
 \dot M=1+(q-b_j)\cdot\grad L,\qquad \dot s=2e^{-2L}M/a .
\]
The middle identity follows from the geodesic equation, with no symmetry assumption. By \eqref{eq:jet}, $|\dot M-h_1|\le4\eta(s-1)^2$. Thus for $\eta\le1/100$,
\begin{equation}\label{eq:drift}
              (s-1)^2/10\le\dot M\le2(s-1)^2 .
\end{equation}
A complete orbit avoiding the exterior stays in one disk. As before, boundedness of $s$ in both time directions forces $M\equiv0$ and then $s\equiv1$. The initial points on these circles have zero volume. Thus almost every orbit has a marked visit.

\subsection{Passages of arbitrarily small depth}\label{loc:A.5.4}\label{sec:limit}
Consider a passage through an enlarged disk. If $\min s\ge1$ then $Q$ is nondecreasing. Otherwise let $\delta=1-\min s\in(0,1]$. Since $M$ is nondecreasing, $s$ decreases to its minimum and increases thereafter. Cut the passage at $s=1+c\delta$ on either side of the minimum. The outer pieces have nonpositive curvature.

Let $b_0$ be the duration of the middle interval, and parametrize it affinely by $x\in[0,1]$. Put
\[
 T=b_0\sqrt\delta,\qquad w=(s-1)/\delta,\qquad u=M/\delta^{3/2}.
\]
Divide $(J,b_0\dot J)$ by its initial Euclidean norm and call the resulting pair $(Y,D)$. A zero initial pair gives the zero solution, so we may assume the norm positive. The sign of the endpoint change in $YD$ is the sign of the change in $J\dot J$. In the new variable,
\begin{equation}\label{eq:trial}
 \begin{aligned}
 w'&=T(2e^{-2L}/a)u,& u'&=T V_0,& V_0&=\dot M/\delta^2,\\
 Y'&=D,& D'&=-T^2e^{-2L}R_1Y,& R_1&=-\lap L/\delta .
 \end{aligned}
\end{equation}
The range of $w$ is $[-1,c]$, its endpoint values are $c$, and $(w,u)=(-1,0)$ at the turn. Writing $s=1+\delta w$, the three functions $(L,V_0,R_1)$ differ from
\[
 \left(C+\frac{2}{1+s},\quad\frac{w^2}{(1+s)^2},\quad
                    \frac{-8w}{a(1+s)^3}\right)
\]
by at most $(\eta,4\eta,\eta)$ respectively. These bounds are uniform down to zero depth.

\lead{Duration bounds}
Write $0<l\le2e^{-2L}/a\le h$ with uniform constants. In time $Tx$ start at the turn and move outward on either side. After one unit, if that side lasts so long, either $w$ has stayed below $-1/2$, giving $|u|\ge1/40$ by \eqref{eq:drift}, or $w$ has risen by at least $1/2$, giving $|u|\ge1/(2h)$ by monotonicity of $|u|$.

In either case $|u|$ stays at least $j_0=\min(1/40,1/(2h))$. The remaining time on that side is at most $2/(l j_0)$. Thus $T\le2(1+2/(l j_0))$. Conversely $V_0\le2$ and $u=0$ at the turn give $|u|\le2T$, so the excursion of $w$ implies $1\le 2hT^2$.

\lead{Compactness including zero depth}
Suppose for arbitrarily late indices there is a middle interval on which $YD$ fails to increase strictly. Choose a sequence of such failures with $\eta\to0$. The duration estimates and \eqref{eq:trial} bound $w,u$ and their derivatives uniformly. The coefficient of $Y$ in $D'$ is uniformly bounded. An exponential bound on $Y^2+D^2$ starting from one therefore gives uniform bounds and Lipschitz constants for both components.

Take a common limit of $T,\delta,w,u,Y,D$, with uniform convergence for the four functions on $[0,1]$. Equivalently, the formal proof uses a single ultrafilter extending the tail filter and the common Lipschitz bounds. The coefficient errors tend uniformly to zero, so passing to the integral equations yields \eqref{eq:trial} with the exact displayed coefficients and $0\le\delta\le1$. In particular when $\delta=0$, $s=1$ but $R_1=-w/a$ still varies with $w$. The limiting pair has $Y(0)^2+D(0)^2=1$ and $Y(1)D(1)\le Y(0)D(0)$.

Put $k=T^2e^{-2L}R_1$ in this exact system. The identity
\[
 \frac{\mathrm d}{\mathrm dw}\left(\frac{w^2}{(1+s)^2}\right)
   =\frac{4w}{(1+s)^3}
\]
gives $u''=-ku$ without dividing by the limiting depth. Moreover
\[
  \frac{\mathrm dk}{\mathrm dw}
    =-\frac{16T^2 e^{-2L}s(3-s)}{a(1+s)^5}.
\]
On each component of $w<0$ the field $u$ increases strictly from negative to positive, with $u'=k=0$ at the ends. We have $k'u\le0$, strictly somewhere, by the formula for $w'$. Thus the Wronskian argument in Section~\ref{sec:marked} applies with $u$ in place of $S$. On the closed remainder $(YD)'=D^2-kY^2\ge0$. This derivative is strictly positive near entry since $w(0)=c>0$ and the initial pair has norm one. The closed-set argument now gives $Y(1)D(1)>Y(0)D(0)$, a contradiction.

Consequently every sufficiently late metric has the passage inequality for all fields. Join the middle and outer pieces, then apply closed-set gluing between marked visits, allowing tangencies and arbitrarily many passages. The same calculation holds in reverse time. This proves \eqref{eq:return} on the enlarged exterior. The curvature in the Jacobi equation throughout this argument is the actual curvature of $A_n$. The function $m$ only determines which endpoints are marked and supplies a negative upper bound on the windows.

The criterion, mechanical clocks and quotient arguments now give both analytic assertions, with \eqref{eq:lines} computed for the new mechanical flow. At each fixed small $\e$ the construction works for the entire tail of the sequence.

\lead{Distinct interactions}
Fix $M$. Choose $0<z<\pi/2$ so close to $\pi/2$ that $1/f(\cos(2z),1)>M+2$. For all sufficiently small $\e$ this point is unchanged. Apply \eqref{eq:square} in the two coordinates in succession to get $A(\pi,0)>A(2z,0)>M+2$. As $W(\pi)=W(0)=-3/8$, we have
\[
 V(\pi,0)=-A(\pi,0)+3/4<-M,\qquad
 U(\pi/2,\pi/2)=-A(\pi,0)<-M.
\]
At each fixed $\e$, uniform convergence gives $A_n(\pi,0)>M+1$ for every sufficiently late $n$. Thus the same two strict bounds hold for the analytic pairs. This proves Theorem~\ref{thm:main}. \hfill$\qedsymbol$

\Needspace{12\baselineskip}
\section{Prescribing a center velocity}\label{loc:A.6}\label{sec:cor}
The exceptional lines in the proof of Theorem~\ref{thm:main} have nonzero integer normals. This arithmetic information gives a useful rescaling argument.

\statement{cor:scale}{}{Corollary 3 - Prescribed momentum (proved)}
\begin{corollary}\label{cor:scale}
Fix $P$ with $m\cdot P\ne0$ for every $0\ne m\in\Z^2$. For any square interaction $U$ constructed above, the conclusion of Theorem~\ref{thm:main} for the square at this $P$ holds for $c^2U$ for all but countably many $c>0$.
\end{corollary}
\begin{proof}
Start on the shell with momentum $P/c$ and potential $U$. Keep positions fixed, multiply both momenta by $c$, and evaluate the original trajectory at time $c\tau$. The resulting trajectory has momentum $P$, potential $c^2U$ and energy $|P|^2/4$. This identification preserves the product of the uniform angle law and Haar measure on positions. The inverse divides momenta by $c$, so ergodicity transfers. Each exceptional line $m\cdot Q=d$ meets $Q=P/c$ at most once, since $m\cdot P\ne0$. Taking the countable union proves the bound.
\end{proof}
If $m\cdot P=0$ for a nonzero integer vector $m$, the function
\[
             \exp\bigl(2i m\cdot(q_1+q_2)\bigr)
\]
is well defined on the physical square and is a first integral because $\dot q_1+\dot q_2=P$. It is nonconstant under the product Haar position law. Thus a resonant momentum precludes ergodicity on the physical square.

In \plink{cor:old}{Corollary~3 of Part~I} we shall see that for the present family there are no exceptional positive strengths at a nonresonant momentum. The point is to exclude all nonzero eigenfrequencies of the relative flow.

\paperpart{I}{Changes of time and the mass ratio}
Consider equal masses on the square and fix a momentum $P$ with $k\cdot P\ne0$ for every nonzero $k\in\Z^2$. By \plink{cor:scale}{Corollary~3 of Part~A} the system is ergodic for all but countably many positive strengths of the interaction. We shall show that the exceptional set is empty. To prove this we need more information about the flow in physical time.

\section{The mass ratio and the change of time}\label{loc:I.1}
Changing the speed on an orbit leaves the invariant sets unchanged once we adjust the measure. It can change the eigenfrequencies. This matters even for ergodicity on the square. An eigenfrequency of the relative motion can cancel an eigenfrequency of the center motion.

We use labeled particles and kinetic energy $\sum_i |p_i|^2/(2m_i)$, $m_i>0$. We disintegrate Liouville measure over the specified constraints and normalize the resulting measure. We call a flow Bernoulli if its time-one map is Bernoulli. This implies mixing of all orders. We shall also prove mixing of all orders directly for the examples of Part~A. The direct proof has been formalized.

\lead{Common choice of interaction}
As in \inpart{A}, take the shape parameter in $[-3/5,27/64]$ and prescribe a depth $M_0\in\R$. For each sufficiently small scale $\e>0$ we choose one smooth metric and one sequence of analytic approximations. The two test values $V(\pi,0)$ and $U(\pi/2,\pi/2)$ are below $-M_0$ for the smooth member and all sufficiently large indices in the analytic sequence. The conclusions for the original models below and the shifted results of \inpart{IIb} refer to these same choices. The wall-free interaction is a separate choice at the same scale.
In particular, we can choose the masses and total momentum on the square after choosing the potential.

Oliveira, Emidio and Beims~\cite{oeb} used a triangular billiard to study three particles with soft interactions on a ring. For our three-particle problem the corresponding configuration space, after removing translations, is a flat torus. The restrictions on a sum of ordinary pair potentials on this torus are considered in Section~\ref{sec:obstruction}.

We start with the interval. We omit the one-particle field and allow the interaction to depend on both positions separately. Rescaling the length gives any finite interval.
\statement{thm:interval}{\someproof}{Theorem 1 - An interval without a wall field (partly proved)}
\begin{theorem}[Reflecting interval]\label{thm:interval}
For any two positive masses on $[0,\pi]$, there is a bounded real analytic interaction $V$ for which the specular flow of $H=p_1^2/(2m_1)+p_2^2/(2m_2)+V(x,y)$ is Bernoulli at $H=1$. Every configuration is accessible, $V(x,x)=0$, and the interaction satisfies $V_x>0>V_y$ for $0<x<y<\pi$, with the reverse signs for $y<x$ in the interior. For equal masses $V$ is symmetric.
\end{theorem}
\scope{For unit masses we prove mixing of all orders and positive entropy at every positive time in Section~\ref{sec:interval}. The formal proof does not give a Bernoulli isomorphism or treat unequal masses here.}

\subsection{Translation-invariant systems}\label{loc:I.1.1}
Let $G=\R^d/\Lam$ be a rectangular torus, with $\Lam=\prod_{j=1}^d L_j\Z$. The two cases will be $(N,d)=(2,2)$ and $(3,1)$. In the second normalize $L_1=2\pi$. Write
\[
 M=\sum_i m_i,\qquad P=\sum_i p_i,\qquad
 H=\sum_i\frac{|p_i|^2}{2m_i}+U(q_1,\ldots,q_N),\qquad H=\frac{|P|^2}{2M}
\]
where the last equality specifies the energy. Call the masses \emph{commensurable} if $m_i/M=a_i/b$ for positive integers $a_i$ with $\gcd(a_1,\ldots,a_N)=1$ and $b=\sum_i a_i$. Let $\Lam^*=\{\ell:\ell\cdot\Lam\subset\Z\}$ be the dual lattice.

\statement{thm:periodic}{\someproof}{Theorem 2 - Periodic gases (partly proved)}
\begin{theorem}[Periodic gases]\label{thm:periodic}
For each of these boxes and any positive masses there are bounded, strictly negative, real analytic, translation-invariant potentials $U$ with the following properties simultaneously for every $P$.
\begin{enumerate}
\item For $N=2$, $U$ depends only on $z=q_1-q_2$, is even in each coordinate, and $-z_j U_{z_j}>0$ for $0<|z_j|<L_j/2$ in the minimum-image rectangle. The component vanishes at zero and the two ties. A single potential works for all masses.
\item For $N=3$ there is a function $F$ real analytic near $[0,2]^3$, with every $F_{d_{ij}}>0$ on that cube, such that
\[
 U=-F(d_{12},d_{23},d_{31}),\qquad d_{ij}=1-\cos(q_i-q_j).
\]
For equal masses $F$ can be chosen symmetric. Each pair contributes opposite forces of magnitude $F_{d_{ij}}|\sin(q_i-q_j)|$, directed apart on the shorter arc.
\item The relative flow is Bernoulli. If the masses are incommensurable, the entire physical flow is Bernoulli, including at $P=0$.
\item For commensurable masses the whole eigenfunction factor is
\begin{equation}\label{eq:center}
 W=\sum_i a_i q_i\in G,\qquad W(t)=W(0)+btP/M.
\end{equation}
The flow is ergodic exactly when $\ell\cdot P\ne0$ for every $0\ne\ell\in\Lam^*$. Its ergodic components are indexed by $W$ modulo the closure of the center translation orbit. It is mixing of all orders relative to $W$ in the sense of Section~\ref{sec:components}.
\end{enumerate}
\end{theorem}
\scope{For the square of side $\pi$ the formal proof gives the force conditions, the description in part~4 and mixing of all orders in the irrational case. The extension to other rectangles, the three-particle dynamics and the Bernoulli assertions are outside that proof.}
The three-particle potential is a many-body interaction. The coefficient of the force between two particles can depend on the third. We prove a local obstruction to obtaining the same cap geometry from a sum of three ordinary pair potentials in Section~\ref{sec:obstruction}. These results concern a specified energy, with no assertion for general particle number or for a three-dimensional reflecting container.

\statement{cor:old}{\someproof}{Corollary 3 - The interval and the square (partly proved)}
\begin{corollary}[The original two models]\label{cor:old}
For each parameter and every sufficiently small cap scale in \plink{thm:main}{Theorem~1 of Part~A}, the smooth interval model and every sufficiently late analytic interval model are Bernoulli in physical time. The corresponding physical square models with equal masses are ergodic if and only if $k\cdot P\ne0$ for every $0\ne k\in\Z^2$. The full square is never weakly mixing in this equal-mass case.
\end{corollary}
\scope{Only the assertion that the interval flow is Bernoulli goes beyond the formal proof. For the interval we obtain mixing of all orders and positive entropy at time one.}
In particular the countable exceptional set of \emph{positive interaction strengths} in \plink{cor:scale}{Corollary~3 of Part~A} may be taken empty at any nonresonant $P$. The change $U\mapsto c^2U$ simply scales relative momenta by $c$ and relative time by $c$, leaving $P$ fixed.

\subsection{What has to be proved}\label{loc:I.1.2}
A positive-curvature cap can hold a geodesic close to a flat boundary circle for a very long time. Thus the existence of stable arcs for the geodesic clock alone gives no uniform control over their time shifts for a second clock. We prove an integrable bound on the derivative along these arcs. It permits a continuous representative of a measurable eigenfunction on an open set. The obstruction to an eigenvalue then comes from two homotopic loops traversed in opposite time directions. This argument also treats a phase acquired when the lift of a particle displacement changes by a period.

Sections~\ref{sec:metrics} and~\ref{sec:clock} treat the passage through a cap and the change of time. For the original examples the reader can go directly to Section~\ref{sec:checkedclock} for the mixing argument and to Section~\ref{sec:quotient} for the mass ratio. Sections~\ref{sec:models}--\ref{sec:interval} concern the choice of interaction. In Sections~\ref{sec:tails} and~\ref{sec:sharp} we estimate the duration of a visit to a cap and the contraction along a visit. In Section~\ref{sec:window} we vary the energy.

\section{A class of metrics with slow passages}\label{loc:I.2}\label{sec:metrics}
Work on a flat Euclidean torus $B=\R^2/\Gamma$ with metric $|dq|^2$. Any constant positive mass metric takes this form after a linear change. Let $A=e^{2L}>0$ be smooth and periodic. The unit geodesic flow $\Phi_t$ for $A|dq|^2$ acts on $\X=B\times\sph^1$, with velocity $e^{-L}e_\theta$, $e_\theta=(\cos\theta,\sin\theta)$. Its invariant volume and curvature are
\[
  \dd\mu_g=e^{2L}\dd q\dd\theta,\qquad K=-e^{-2L}\lap L .
\]
We normalize finite measures when taking probabilities. A positive smooth clock $\rr$ gives a flow $\Psi$ by
\begin{equation}\label{eq:time}
  \tau_x(t)=\int_0^t\rr(\Phi_v x)\dd v,\qquad
  \Psi_{\tau_x(t)}x=\Phi_t x,\qquad
  \dd\mu_\rr=\frac{\rr\dd\mu_g}{\int_\X\rr\dd\mu_g}.
\end{equation}
The new generator is the old one divided by $\rr$, which proves the invariant density by integration against smooth tests. The clock may depend on the angle. At energy zero for $H=c|p|^2-A$, $c>0$, write $p=\sqrt{A/c}\,e_\theta$. Hamilton's equations give $\dot q=2\sqrt{cA}\,e_\theta$ and $\dot\theta=2\sqrt{cA}\,\grad L\cdot e_\theta^\perp$. Hence
\begin{equation}\label{eq:mechanical}
       \rr=(2\sqrt c\,A)^{-1},\qquad \dd\mu_\rr\ \propto\ \dd q\dd\theta.
\end{equation}
This is precisely the microcanonical law, since $|p|\dd|p|=\dd H/(2c)$ at fixed position and angle.

\lead{Local model}
Use finitely many disjoint closed disks, each in an embedded Euclidean chart with center $b$. Constants may differ between disks. Take $0<a\le1$, $0<w\le1/2$, and write
\[
 u=|q-b|^2/a-1,\qquad L_0=C+\frac{2}{2+u}\qquad(-1\le u\le w).
\]
The disk $u\le w$ includes the cap $u\le0$ and an outer collar. In particular $u=0$ is an interior circle of the disk.

Assume $K<0$ off the disk interiors, with a possible finite set $Z$ of exterior base points where $K=0$. On each disk suppose $L=L_0$, or that $L$ agrees with $L_0$ through derivatives of order three along $u=0$ and is sufficiently close in $C^3$ on the disk. In particular
\begin{equation}\label{eq:error}
       |\partial^j(L-L_0)|\le \eta |u|^{3-j}\quad(0\le j\le 2)
\end{equation}
for any prescribed small $\eta$ given sufficient closeness, by Taylor's formula from the circle. We fix the disk parameters before imposing this smallness.

\statement{thm:clock}{\someproof}{Theorem 4 - Positive changes of time (partly proved)}
\begin{theorem}[Positive clocks]\label{thm:clock}
For the metrics just described, every smooth positive clock in \eqref{eq:time} gives a Bernoulli flow of positive entropy. This holds on every connected finite torus cover, for arbitrary smooth positive clocks there. No symmetry of the clock under velocity reversal is required.
\end{theorem}
\scope{The formal result for the metrics of Part~A is given in Section~\ref{sec:checkedclock}. It treats continuous clocks for ergodicity and positive entropy, and imposes an integral condition for mixing of all orders. We give the additional argument for the Bernoulli property separately.}
We first prove the geodesic estimates. We include the passage argument to specify exactly which two endpoints can be compared in the perturbed metric. This distinction matters for the change of time.

\subsection{Turns and the comparison across the middle}\label{loc:I.2.1}\label{sec:turns}
Along a unit geodesic in either orientation use a dot for geodesic time and put
\[
 S=e^{2L}(q-b)\cdot\dot q,\quad H_0(q)=2e^{-2L}/a,\quad
 \dot u=H_0 S,\quad \dot S=1+(q-b)\cdot\grad L.
\]
The last formula follows from $\frac{\mathrm d}{\mathrm dt}(e^{2L}\dot q)=\grad L$. For $L=L_0$ one has
\[
 \dot S=\frac{u^2}{(2+u)^2},\qquad K/H_0=-\frac{4u}{(2+u)^3}.
\]
The errors for $L$ in these two identities are $O(\eta u^2)$ and $O(\eta |u|)$ by \eqref{eq:error}. Thus $\dot S\asymp u^2$ and $K$ has the sign of $-u$. At $S=u=0$ the tangent geodesic stays on the circle by first-jet matching and uniqueness. Any complete orbit confined to the disk has $S=0$ and $u=0$, since a nonzero $S$ would force unbounded change in $u$ in one time direction.

A finite excursion through $u<w$ has one turn at $S=0$ with $u=m\ne0$. Indeed $S$ is strictly increasing along it, and entry and exit have opposite signs of $S$. On the monotone branches,
\begin{equation}\label{eq:speed}
 \frac{\mathrm d(S^2)}{\mathrm du}=\frac{2\dot S}{H_0},\qquad
 S^2\asymp u^3-m^3,\qquad |\dot u|\asymp\sqrt{u^3-m^3}.
\end{equation}
On an infinite inward visit $S$ must increase to zero and $u$ decrease to zero, since $\dot S\asymp u^2$. Then \eqref{eq:speed} holds with $m=0$. The estimates use Cartesian coordinates and include the possibility of a finite passage through the center.

\statement{lem:middle}{\someproof}{Lemma 5 - Comparison across a passage (partly proved)}
\begin{lemma}[Middle comparison]\label{lem:middle}
For a scalar normal field $\ddot J=-KJ$ put $Q=J\dot J$. If $m=-\delta<0$, then $Q$ at the second crossing of $u=w\delta$ is at least its value at the first. On all remaining parts of every excursion $\dot Q\ge0$.
\end{lemma}
\scope{The formal comparison uses the cap estimates for our two constructions. We give the argument in the more general setting above.}
\begin{proof}
The last assertion follows from $\dot Q=\dot J^2-KJ^2$ on $u\ge0$. For the first assertion suppose there are failures with $\eta\to0$. On the indicated middle interval let $b_0$ denote the duration, and change time affinely to $x\in[0,1]$. Put
\[
  T=b_0\sqrt\delta,\qquad v=u/\delta,\qquad p=S/\delta^{3/2}.
\]
By \eqref{eq:speed} the number $T$ is bounded above and bounded away from zero, by comparison with $\int_{-1}^w(1+v^3)^{-1/2}\dd v$.

Normalize $(J,b_0\dot J)$ by its initial norm and write the result as $(Y,Y')$ in the new time. This does not change the sign of the product difference. We have
\[
 v'=T H_0p,\qquad
 p'=T\,\dot S/\delta^2,\qquad
 Y''=-T^2(K/\delta)Y.
\]
Here $-1\le v\le w$, $p$ is bounded by \eqref{eq:speed}, and $K/\delta$ is uniformly bounded. Grönwall gives uniform bounds on $Y,Y'$ and consequently all four components are uniformly Lipschitz.

Take a uniformly convergent subsequence, with $T$ and $\delta$ also converging. In the limit put $s=1+\delta v$, $L_*=C+2/(1+s)$ and $H_*=2e^{-2L_*}/a$. The errors above vanish uniformly. Passing to the integral equations yields
\[
 v'=T H_*p,\quad p'=\frac{Tv^2}{(1+s)^2},\quad
 Y''=-kY,\qquad k=-\frac{4T^2H_*v}{(1+s)^3}.
\]
Even at limiting $\delta=0$, the last coefficient retains its dependence on $v$. Direct differentiation gives
\[
 p''=-kp,\qquad \frac{\mathrm dk}{\mathrm dv}
       =-\frac{8T^2H_*s(3-s)}{(1+s)^5}.
\]
On each component $(l,r)$ of $v<0$, $p$ increases strictly from negative to positive, $p'=k=0$ at the ends, and $k'p\le0$, strictly somewhere. The endpoint signs follow from $v'=TH_*p$ and uniqueness at $(v,p)=(0,0)$.

Here is the scalar comparison in full. Write $D=Y'$. If $Y_lD_l>Y_rD_r$, the constant Wronskian $p'Y-pD$ gives $p_lD_l=p_rD_r$ and $D_r\ne0$. The solution
\[
 Z=D_r\big[(Y_r-Y_l)p-(p_r-p_l)Y\big]
\]
has $Z_l=Z_r=-p_l(Y_lD_l-Y_rD_r)>0$ and $Z'_r<0$. Thus $p'Z-pZ'>0$ is constant. The ratio $Z/p$ decreases on either side of the zero of $p$. Using the two endpoint signs and the Wronskian at the zero shows $Z>0$ throughout. But $p'Z'+kpZ$ is zero at both ends and has derivative $k'pZ\le0$, strictly negative somewhere. This contradiction proves the comparison.

On $v\ge0$, $(YY')'\ge0$. Since $v(0)=v(1)=w>0$ and $Y(0)^2+Y'(0)^2=1$, the gain is strict near entry. There is at most one negative interval, by monotonicity of $p$. Combining gives $Y(1)Y'(1)>Y(0)Y'(0)$, contradicting the chosen failures. The same proof with zero errors covers the exact model.
\end{proof}

\subsection{The geometric input from Burns and Gerber}\label{loc:I.2.2}\label{sec:BG}
Write $\U$ for the open exterior of the closed disks with the exceptional fibers over $Z$ removed, including all angles over each remaining point. It is connected, as is its lift to any connected torus cover. Almost every orbit visits it. In fact the only complete orbits confined to a disk are the two orientations of the boundary geodesic $u=0$, and a finite set of exterior positions cannot carry an orbit.

Take the contact plane, the kernel of the unit geodesic contact form. In the orthonormal moving frame a contact tangent has coordinates $(J,D)$, the scalar normal Jacobi field and its covariant derivative. Along forward time its equations are $\dot J=D$, $\dot D=-KJ$. In reverse time change the sign of $D$. The frame has uniformly bounded norm and inverse on a compact surface. Thus $Q=JD\ge0$ defines a continuous transverse cone. By Lemma~\ref{lem:middle} it is forward invariant between visits to $\U$, and strictly so for nonzero vectors by the negative curvature just after departure.

There are only finitely many disk excursions on a bounded time interval. At exit $S\ge0$ and $\dot S>0$ uniformly on a slightly larger annulus, so the geodesic must leave this annulus before coming back. The other disks are separated and the speed is bounded. This gives a uniform lower bound on the exterior gaps.

\lead{Application of the cone theorem}
For the particular metrics of \inpart{A} we constructed the stable and unstable arcs and proved absolute continuity directly. For the general class considered here we can now apply the continuous-cone theorem of Burns and Gerber~\cite[Theorems~1.1, 2.1 and~2.2]{cones}. Thus $\Phi$ is ergodic and has one positive and one negative transverse Lyapunov exponent almost everywhere. The changed flow is ergodic as well, by equivalence and the orbit clocks in \eqref{eq:time} (see also Section~\ref{sec:sharp}).

\section{Uniform control in physical time}\label{loc:I.3}\label{sec:clock}
Almost-everywhere exponential contraction has a point-dependent rate and constant. We prove a uniform polynomial bound and give the sharp endpoint in Section~\ref{sec:sharp}.

\statement{lem:contraction}{\someproof}{Lemma 6 - Contracting tangents (partly proved)}
\begin{lemma}[Contracting tangents]\label{lem:contraction}
Fix a compact subset of $\U$ and $0<p<3/2$. Suppose $v$ is a contact vector based there and $\norm{D\Phi_{\sigma t}v}\to0$ as $t\to+\infty$, for one sign $\sigma=\pm1$. Then
\begin{equation}\label{eq:poly}
       \norm{D\Phi_{\sigma t}v}\le C_p (1+t)^{-2p}\norm v,\qquad t\ge0.
\end{equation}
The constant is uniform over these vectors. In particular for each $1/3<\beta\le1$ the integral of the $\beta$-th power is bounded by $C_\beta\norm v^\beta$.
\end{lemma}
\scope{The formal estimate concerns returning Jacobi fields for the metrics of Part~A. The distinction matters for trajectories asymptotic to the boundary. See Section~\ref{sec:sharp}.}

\begin{proof}
Use the chosen orientation and $D=\dot J$. Take $1<p<3/2$, which suffices for all smaller $p$ as well. Write $E=J^2+D^2$ and $P_0=-JD$. Delete the open middle intervals of Lemma~\ref{lem:middle}. On the remainder $JD$ is nondecreasing, including across deletions. There are arbitrarily late remaining times, even for an infinite final visit. Since $JD\to0$, we have $P_0\ge0$ there. Along each retained interval $|J|$ and $|D|$ are nonincreasing, by $(J^2)'=2JD$ and $(D^2)'=-2KJD$.

\lead{The entrance estimate}
We work in one disk with a turn at $m$. Let
\[
 d=B|m|\quad(m\ne0),\qquad d=0\quad\text{for an infinite visit},
\]
where $B\ge2$ will be large. On the incoming part $d\le u\le w$, $u>0$, one has $|\dot u|\asymp u^{3/2}$ by \eqref{eq:speed}. For a fixed metric, matching three derivatives gives, as $u\to0$,
\[
 \dot S=u^2/4+O(|u|^3),\quad -K/H_0=u/2+O(u^2),
 \qquad \dot L=O(|\dot u|+|u|^3).
\]
In fact the first derivative error is $O(|u|^3)$ and the Laplacian error is $O(u^2)$ by smoothness and the matching. Write $H_b$ for the constant value of $H_0$ on $u=0$. Integrating \eqref{eq:speed} more precisely gives
\[
 \dot u^2=\frac{H_b}{6}(u^3-m^3)(1+O(u)),\qquad
 \ddot u=H_0\dot S-2\dot L\dot u=H_b(u^2/4+O(u^3)).
\]
The estimates are uniform for $u\ge B|m|$ near zero. Inserting these into the derivative of $u^p$ gives
\[
 \frac{\partial_t^2(u^p)}{H_b u^{p+1}}
   \le \frac p4+\frac{p(p-1)}6(1+B^{-3})+O(u).
\]
Since $p/4+p(p-1)/6<1/2$, choose $B$ large and then $0<\rho<w$ small. Throughout $d\le u\le\rho$ we have $\partial_t^2(u^p)\le(-K)u^p$ and $-K\ge c_0 u$.

Write $J_e$ for $|J|$ at entry. For $d\le h\le\rho/2$, $h>0$, run the inbound segment backwards from the level $h$ to $\rho$. Choose the sign so that $Y=\pm J\ge0$. In this reversed time $Y$ is nondecreasing and convex. The time to $2h$ is at least $c/\sqrt h$. Therefore $\dot Y(2h)\ge c'\sqrt h\,Y(h)$, with the arguments denoting levels. Since $\dot u(2h)\le C h^{3/2}$, at $2h$ both $Y$ and its derivative dominate those of $\gamma Y(h)(u/h)^p$ for a uniform small $\gamma>0$. This comparison persists to $\rho$ by integrating $Z''\ge(-K)Z$ twice for the difference $Z$. Thus $Y(h)\le C h^p J_e$. Using convexity and the estimate at $2h$ gives
\begin{equation}\label{eq:entrance}
 |J(h)|\le C h^p J_e,\qquad |D(h)|\le C h^{p+1/2}J_e
                  \qquad(d\le h\le\rho/4).
\end{equation}

\lead{Through the turn}
Let $t_e$ be the entry time. At inbound level $h\ge d$ the elapsed time is at most $C h^{-1/2}$ by \eqref{eq:speed}. Thus \eqref{eq:entrance} gives
\begin{equation}\label{eq:onevisit}
 \sqrt{E(t)}\le C(1+t-t_e)^{-2p}\sqrt{E(t_e)}
\end{equation}
on the incoming part, using the bounded travel time above $\rho/4$. This proves the infinite-visit case. If $0<d\le\rho/4$, the remaining duration is at most $C|m|^{-1/2}$ since
\[
  \int_m^w\frac{\dd u}{\sqrt{u^3-m^3}}
    =|m|^{-1/2}\int_{\sign m}^{w/|m|}\frac{\dd v}{\sqrt{v^3-\sign m}} .
\]
For $m>0$ the two absolute values continue to decrease. For $m<0$ apply \eqref{eq:entrance} at $d$ and evolve to the second crossing of $d$. In time scaled by $\sqrt{|m|}$ the pair $(J,D/\sqrt{|m|})$ satisfies a system with bounded coefficients since $|K|\le C B|m|$ there. Grönwall bounds both rescaled components by $C|m|^pJ_e$. Beyond that crossing, both absolute values again decrease. This proves \eqref{eq:onevisit} to the exit. If $d>\rho/4$, the whole visit has uniformly bounded duration and ordinary Grönwall suffices.

\lead{Summing the visits}
Let $e_j$ be the start of exterior gap $j$, with $e_0=0$. Each gap ending in entry has length at least a uniform $\ell>0$, using the initial compact set for the first gap. Every exterior segment of length $\ell$ satisfies
\[
  P_0(t)-P_0(t+\ell)
     =\int_t^{t+\ell}(D^2-KJ^2)\dd v
     \ge c_1\big(E(t)+E(t+\ell)\big).
\]
Indeed the integral is positive on the compact set of such segments with normalized nonzero data. Vanishing would force $D=0$ throughout and $J=0$ on a negative-curvature subinterval, which exists because a moving base point cannot stay in $Z$. The same lower bound up to a constant follows for either endpoint by $|E'|\le C E$.

Consequently $P_0$ contracts by a fixed factor in each full step, and $\sqrt E$ on a gap of length $g_j$ is at most $C e^{-\lambda(t-e_j)}\sqrt{P_0(e_j)}$, using the last full step for the remainder. For a finite following visit of length $b_j$ we have, with some $\xi<1$,
\[
 \sqrt{P_0(e_{j+1})}\le
 \min\bigl\{\xi, C e^{-\lambda g_j}(1+b_j)^{-2p}\bigr\}\sqrt{P_0(e_j)} .
\]
The first bound uses nonincrease of $P_0$ across a visit. The second uses \eqref{eq:onevisit}. The partial last gap and visit satisfy the second bound with $\sqrt E$ on the left and elapsed lengths. Of $j+1$ successive pieces (each a gap and its visit), one has length at least $t/(j+1)$. Use polynomial decay there, contraction on the other complete pieces and the bounded partial estimate if necessary. Since $(j+1)^{2p}\xi^{j-1}$ is bounded, this proves \eqref{eq:poly}. The integral assertion follows on choosing $2p\beta>1$.
\end{proof}

\subsection{Measurable phases on the exterior}\label{loc:I.3.1}\label{sec:phase}
Write $\U^*=\bigcup_{t\in\R}\Phi_t\U$. This open set omits just the two oriented boundary orbits for each cap. It contains every direction off the boundary circles.

\statement{prop:phase}{\noproof}{Proposition 7 - Continuous phases (not proved)}
\begin{proposition}\label{prop:phase}
Let $g:\X\to\R$ be $\beta$-Hölder, $1/3<\beta\le1$. If a measurable circle-valued function $f$ satisfies, for each $t$ almost everywhere,
\begin{equation}\label{eq:phase}
 f(\Phi_t x)=\exp\left(i\int_0^t g(\Phi_v x)\dd v\right) f(x),
\end{equation}
then it has a locally $\beta$-Hölder version on $\U^*$ satisfying \eqref{eq:phase} everywhere there.
\end{proposition}
\scope{We have no formal proof on the whole saturation in this generality. For the winding argument in Section~\ref{sec:checkedclock} it suffices to have a continuous representative near one closed geodesic.}

\begin{proof}
Use a bounded Borel version. For almost every $x$ the function of $t$ obtained by multiplying $f(\Phi_t x)$ by the inverse phase in \eqref{eq:phase} is essentially constant, by Fubini. The set with this property is measurable and exactly invariant by translation of $t$. Taking that constant as the new value of $f(x)$ gives exact covariance on this set for all real times.

Choose a Lusin compact where this version is continuous, of normalized geodesic measure greater than $1/2$. Let $G_0$ be the invariant conull set where covariance holds and the forward and backward proportions of geodesic time in this compact both converge to its measure. This uses ergodicity and the continuous-time Birkhoff theorem. Two points of $G_0$ on a common strong stable arc have arbitrarily late simultaneous visits to the compact. The analogous statement holds backwards on an unstable arc.

\lead{Local intersections}
We spell out the local absolute continuity step since a geometric intersection could otherwise lie in an exceptional set. Use the strong stable and unstable curves of the geodesic flow on a small ball about a point in $\U$, with closure in $\U$. The following properties are the local ingredients of the Burns--Gerber proof \cite[Corollary~2.7, Proposition~2.8 and Section~3]{cones}.
\begin{enumerate}
\item Through almost every base in a smaller ball, each curve has two sides reaching a fixed distance in the larger ball. The curves are $C^1$ and their tangents are in separated stable and unstable cones in the contact planes. At arclength-almost every point the tangent contracts in the relevant direction.
\item Fix a typical stable base $x\in G_0$ whose stable curve is in $G_0$ up to an arclength-null set. For almost every nearby unstable base $y\in G_0$, there are points $x'$ on the chosen stable arc and $y'$ on the unstable arc through $y$ with $y'=\Phi_h x'$ and $x',y'\in G_0$.
\end{enumerate}
For the second assertion sweep the stable arc by a short flow interval. The part outside $G_0$ has surface measure zero by invariance and Fubini. For almost every unstable base \emph{no} crossing hits this null set. Indeed move a global segment backwards to a late integer return of its base to a Pesin block where it is a density point. The segment shrinks into the local plaque by \cite[Theorems~2.3(vi) and~2.4]{cones}. At a hit, shrink the transported patch to a transversal. Block plaques vary continuously in $C^1$ and are embedded, so uniqueness and transversality persist locally. Apply \cite[Theorem~2.5]{cones} between the patch and parallel transversals near the base, then Fubini. A countable subcover in base and hit coordinates, followed by pullback over the countable return times and blocks, proves the assertion as in \cite[Lemma~3.2]{cones}.

The needed quantitative form of the crossing is
\begin{equation}\label{eq:cross}
    \operatorname{length}[x,x']+\operatorname{length}[y,y']+|h|
               \le C\dist(x,y).
\end{equation}

To see this, freeze $J-D,J+D$ and the contact form at the center as linear coordinates on a lift. On a common short negative-curvature window the stable directions satisfy $JD<0$ with a uniform strict margin on unit vectors. Indeed at the end they satisfy $JD\le0$, and the window gives a uniform gain. Use the reversed statement for unstable directions. These conclusions hold first at regular points, then along typical arcs by continuity and absolute continuity. Parametrize each arc by its principal coordinate. After shrinking the ball the other transverse slope has absolute value $\le\kappa<1$, the contact slope is arbitrarily small, and arclength is bounded by a constant times the change in the principal coordinate. In the three equations for the two parameters and the flow shift, move the principal linear terms to the left. The remainder is a contraction in the maximum norm, of constant at most $\kappa+3\epsilon<1$ by the two contact errors and uniform continuity of the short-time flow derivative. On a common small cube its value at zero is $O(\dist(x,y))$. This proves local existence, uniqueness and \eqref{eq:cross}.

\lead{Uniform phase comparison}
For a subarc $\gamma$ in the preceding ball, of length $\ell$ and with the indicated contracting tangents almost everywhere, integrate \eqref{eq:poly} in arclength at each fixed time. For $1<p<3/2$ with $2p\beta>1$,
\[
 \operatorname{length}(\Phi_{\sigma t}\gamma)\le C(1+t)^{-2p}\ell .
\]
Therefore the integral over $t\ge0$ of the absolute difference of $g$ on the two evolving endpoints is at most $C_g\ell^\beta$. On the simultaneous visits to the Lusin compact the two values of $f$ approach each other. Equation~\eqref{eq:phase} then bounds their initial difference by $C_g\ell^\beta$. The time shift at a crossing contributes at most $\norm g_\infty |h|$. By \eqref{eq:cross}, for the fixed typical $x$ and almost every $y$,
\[
                       |f(x)-f(y)|\le C'\dist(x,y)^\beta .
\]
To compare any two typical stable bases, take common good unstable bases tending to the second of them. This avoids any joint measurable choice of arcs. We obtain a Hölder extension by density, unique on overlapping balls because volume is positive on open sets. A countable cover gives a version on $\U$. For each $t$ the identity extends by continuity on $\U\cap\Phi_{-t}\U$. Transport along the flow gives consistent locally Hölder extensions to all of $\U^*$, as claimed.
\end{proof}

\subsection{Periods with a spatial phase}\label{loc:I.3.2}\label{sec:twist}
Let $\widetilde\X=\R^2\times\sph^1$ and let $\chi:\Gamma\to\sph^1$ be a character. We use the natural lifts of both flows. Measurability and almost-everywhere identities on this space refer locally to lifted volume.

\statement{prop:twist}{\someproof}{Proposition 8 - Twisted eigenfunctions (partly proved)}
\begin{proposition}[Exclusion of twisted eigenfunctions]\label{prop:twist}
For any positive $\beta$-Hölder clock, $1/3<\beta\le1$, suppose $F$ is measurable, nonzero on a set of positive measure and satisfies
\[
  F(q+\gamma,\theta)=\chi(\gamma)F(q,\theta),\qquad
  F(\Psi_t x)=e^{i\omega t}F(x)
\]
almost everywhere for each $\gamma\in\Gamma$ and $t\in\R$. Then $\omega=0$, $\chi=1$, and $F$ is constant almost everywhere.
\end{proposition}
\scope{The formal proof on the relative cover uses a diagonal geodesic. The proof for a general lattice below uses minimizing geodesics instead.}
\begin{proof}
The modulus descends and is invariant, so normalize it to one by ergodicity. Choose a real covector $\xi$ with $\chi(\gamma)=e^{i\xi\cdot\gamma}$. The function $f=e^{-i\xi\cdot q}F$ descends. Changing to geodesic time gives \eqref{eq:phase} with
\[
             g(q,\theta)=\omega\rr(q,\theta)-\xi\cdot e^{-L(q)}e_\theta .
\]
The passage from almost-everywhere identities to the variable time $\tau_x(t)$ uses the same Fubini construction as above, first in the mechanical clock with its spatial phase included. Its exact conull set is a union of full orbits. The measures are equivalent. Proposition~\ref{prop:phase} therefore gives continuous phases at every point of $\U^*$.

Every nonzero $\gamma\in\Gamma$ has a closed geodesic representative avoiding all the cap circles. Indeed remove just the open caps $u<0$. A loop of the given torus class survives by detours around disks. Minimize its length among loops in the remaining compact surface in that ambient class. Constant-speed compactness, lower semicontinuity and preservation of class under uniform limits give a minimizer. The exterior is locally geodesically convex. Near a geodesic boundary a short minimizing chord between exterior points cannot cut inside, since the chord between its two boundary intersections would compete with a short geodesic boundary arc in a convex normal ball. Thus local replacements show the loop is an ambient geodesic. A boundary contact would force tangency, hence the whole loop would be the contractible boundary circle.

Over the same increasing base path take the velocity of this geodesic and its negative. The resulting loops are homotopic in $\U^*$ by rotating the velocity through $\pi$. One follows positive mechanical time and the other follows negative mechanical time. Write $T_+,T_->0$ for the respective durations in absolute value. The windings of $f$ on these loops are
\[
     \frac{\omega T_+-\xi\cdot\gamma}{2\pi}
     \quad\text{and}\quad
     \frac{-\omega T_- -\xi\cdot\gamma}{2\pi}.
\]
They are equal, so $\omega=0$. Since each winding is integral, $\chi(\gamma)=1$. Repeat on a lattice basis and apply ergodicity.
\end{proof}

\begin{proof}[Bernoulli assertion in Theorem~\ref{thm:clock}]
The trivial character in Proposition~\ref{prop:twist} gives weak mixing. For smooth $\rr$, the derivative on the quotient by the flow line is unchanged except for the elapsed time. Indeed differentiating the variable-time map adds only a vector parallel to the flow. Since the rates are bounded above and below, the two nonzero transverse exponents persist, and smooth invariant volume gives positive entropy by Pesin's formula.

We use the classification of Ledrappier, Lima and Sarig \cite[Theorem~1.4 and Section~8]{lls}. Our flow is smooth and nonsingular on a compact three-dimensional manifold without boundary. To see that the invariant volume is an equilibrium measure for the geometric potential, integrate the negative infinitesimal expansion in the unstable direction. The result is minus the entropy by Pesin's formula~\cite{pesin}. Ruelle's inequality~\cite{ruelle} gives the corresponding upper bound for competing measures on the hyperbolic locus. This is the argument in their proof of Corollary~1.5. As our measure is ergodic and has positive entropy, their theorem gives the Bernoulli property up to a circle rotation. Weak mixing excludes the rotation. The entire argument applies on every connected finite torus cover.
\end{proof}
For a positive Hölder clock with exponent greater than $1/3$, the weak mixing conclusion still holds. The Bernoulli assertion above uses smoothness.

\subsection{The proof for the metrics of Part A}\label{loc:I.3.3}\label{sec:checkedclock}
We give the argument for the smooth metrics of Part~A and their sufficiently late analytic approximations. It does not use a classification of Bernoulli flows.

Write $\X_N$ for the bundle over the square of side $2\pi N$, with angle period $2\pi$. Thus $\X_2$ is the common relative cover at $N=2$. The cover theorem also allows any finite-index sublattice of $(2\pi\Z)^2$ in position, with the full angle period. Such a lattice contains $(2\pi N\Z)^2$ for some $N>0$. We first work on the cover $\X_N$ and then project, pulling the given clock up along the same projection. This covers nonsquare fundamental domains of the original metric. Prescribing a new force law by minimum-image coordinates on an arbitrary rectangle is a separate problem.

\lead{The invariant probability}
For a positive continuous clock the elapsed time in \eqref{eq:time} is a strictly increasing bijection with Lipschitz inverse, by the positive minimum and finite maximum of the clock. The elapsed-time cocycle gives the group law after inversion. Integrating a test over a changed-time interval and substituting the geodesic parameter introduces the factor $\rr$. Stationarity of geodesic volume gives the law proportional to $\rr e^{2L}$ against Haar measure. To see this, integrate a bounded test along a long geodesic segment using the new time. Shifting both endpoints by $h$ in this time changes the integral by at most $2|h|$ times the supremum norm of the test. Divide by the geodesic duration and average over starting points. Invariance of a set modulo null sets passes to geodesic time by Fubini, equivalence of the measures and the bi-Lipschitz substitution on each orbit. Strong continuity extends the resulting identity from almost every time to every time. Ergodicity now follows from the geodesic result of \inpart{A} on the integer covers.

\lead{Time errors on crossing arcs}
For the original metrics the estimate proved in Section~\ref{sec:sharp} bounds the length of a contracting arc launched in the exterior by $C\ell(1+t)^{-3}$, where $\ell$ is its initial length. Here one uses the returning directions in the almost-everywhere local crossing construction. In the two time orientations, the total discrepancy of elapsed clocks between the endpoints is bounded by
\[
  \int_0^\infty \Omega(C\ell(1+t)^{-3})\dd t
    =\frac{(C\ell)^{1/3}}3
       \int_0^{C\ell}\Omega(s)s^{-4/3}\dd s .
\]
The right side tends to zero under \eqref{eq:Dini}. In the formal condition $\Omega$ is nondecreasing on $[0,\infty)$ and bounds the oscillation of the lifted clock in the norm of the lifted state space. The inverse time change is Lipschitz with constant at most the reciprocal of the minimum clock speed. Thus two nearby points on such an arc remain close in the appropriate changed-time direction, with an error tending to zero with $\ell$. The estimate is uniform in the final time.

\lead{Opposite traversals}
The crossing argument in \plink{sec:holonomy}{Section~3.6 of Part~A} compares measurable phases along the two directions with this uniformly small time error. For a time eigenfunction this gives a continuous version near the states over the diagonal of the original square, which lies outside the caps. A full diagonal circuit on the cover is a closed geodesic by exchange symmetry. Rotate the chosen direction through $\pi$ while keeping the base circuit fixed. The two loops of states are homotopic in that region, hence the phase has equal winding on them. If their positive traversal times are $T_+$ and $T_-$ and the frequency is $\omega$, their windings along the fixed base orientation are $\omega T_+/(2\pi)$ and $-\omega T_-/(2\pi)$. Consequently $\omega=0$. Ergodicity gives constancy. This proves weak mixing without requiring the two clock times to coincide.

\lead{Removing the deck multiplier on $\X_2$}
We first apply a bounded injective radial transform of the eigenfunction, equivariant under unit complex scalars. The almost-everywhere identities can be made exact along complete typical orbits by averaging out the time phase. On the full lifted state space the deck multiplier includes the angular period. For each positive integer $n$, represent its $n$th power by the exponential of a linear form $\xi_n$ with coefficients uniformly bounded, reducing each coefficient modulo the dual period. Multiply the $n$th power of the lifted function by $\exp(-i\xi_n(x))$. The product descends. For $\omega\ne0$ its phase derivative along the geodesic vector field $X$ is
\[
           n\omega\left(\rr-\frac{\xi_n(X)}{n\omega}\right).
\]
The subtracted term is uniformly small for large $n$ and has a Lipschitz modulus on the lifted state space. The bracket is again a positive Dini clock. This would give an ordinary eigenfunction at nonzero frequency $n\omega$, which the diagonal argument excludes. At frequency zero the lift is invariant, so the rigidity result of \inpart{A} gives constancy. Since the function is nonzero, all deck multipliers are one.

\lead{From weak mixing to all orders}
There is a second use of the crossings. Coudène, Hasselblatt and Troubetzkoy~\cite{cht} use the Hopf argument to obtain multiple mixing from weak hyperbolicity. We describe how to make the comparisons here when the clock depends also on the direction. Consider two sequences of observations, one made on orbit segments escaping into the future and the other on segments escaping into the past. Each observation has a common continuity estimate in the supremum distance over its segment. Suppose their difference tends to zero almost everywhere. Given $\epsilon>0$, there is a fixed positive-measure set on which the backward observations eventually lie within $\epsilon$ of numbers $k_n$ for almost every point. Indeed a local crossing compares one observation on the contracting arc, the other on the oppositely contracting arc, and agreement identifies the values at intermediate typical points. The clock estimate keeps the comparisons uniform in segment length. The numbers $k_n$ may vary with $n$.

For two-time mixing, persistent centered correlations would give translates at arbitrarily late times whose pairing with a fixed test is bounded below by a positive constant, after a possible sign change. In each tail take a finite convex combination nearly minimizing squared $L^2$ norm. For two such combinations $u,v$ the identity
\[
 \norm{u-v}^2=2\norm u^2+2\norm v^2-4\norm{(u+v)/2}^2
\]
makes the near-minimizers Cauchy as the increasing infima converge. Write these operators as $A_n$ and their limit on the centered test as $A_nf\to v\ne0$. All $A_n$ and their adjoints commute, are contractions, and satisfy $\norm{(A_i-A_j)^*f}=\norm{(A_i-A_j)f}$. Therefore $A_i^*A_jf$ tends to a common limit $w$ as $i,j\to\infty$, and $\langle w,f\rangle=\norm v^2>0$. Choose $j=j(i)$ so late that every time in $A_j$ exceeds every time in $A_i$ by at least $i$. The products $A_i^*A_j$ and $A_j^*A_i$ now average in opposite directions and have the same limit on $f$.

Pass to a subsequence giving almost-everywhere agreement. The local comparison gives a positive-measure patch on which every translate of $w$ has small essential oscillation, with the center of the range allowed to depend on the translation. If $w$ had separated low and high sets of positive measure, ergodicity of the product action would send a positive-measure subset of the patch squared to their product at some common time. This contradicts the oscillation bound. Hence $w$ is constant, impossible since $\langle w,f\rangle>0$ and $f$ is centered.

For higher orders, center the earliest continuous test and regard the product of the other tests as one function of a later orbit segment. Telescoping the product gives a common modulus independent of the distance between its first and last times. If decorrelation failed, the same convex minimization for these blocks, at two successively separated scales, would give close $L^2$ approximants. Translate the time origin into the gap so that their segments escape in opposite directions. On the resulting patch the moving translates of the common limit have small oscillation outside sets of measure tending to zero. Two-time mixing forces these translates to sample every fixed positive-measure low and high set, contradicting any separation between their values. Hence the limit is constant, excluding the persistent pairing with a centered test. Removing the earliest observation inductively and approximating bounded measurable tests in $L^2$ gives
\[
  \int\prod_{j=1}^k f_j\circ\Psi_{t_j}\dd\mu_\rr
       \ \longrightarrow\ \prod_{j=1}^k\int f_j\dd\mu_\rr
       \qquad\left(\min_{i\ne j}|t_i-t_j|\to\infty\right).
\]
The assertions descend through each finite projection by pulling back tests. The proof on the irrational physical square uses the same argument for the skew product in Section~\ref{sec:quotient}.

\subsection{A finite partition with positive information growth}\label{loc:I.3.4}
For the original interval and square we use the time-one map. This includes the square with commensurable masses, even when the flow is nonergodic.

For the time map $T$ of the relevant probability space $(X,\mu)$ there are a measurable finite-range code $c$ and $d>0$ such that, for all sufficiently large $n$,
\[
 \int_X-\log\mu\{y:c(T^iy)=c(T^ix)\text{ for }0\le i<n\}\dd\mu(x)
 \ \ge\ dn .
\]
The left side is the entropy of the length-$n$ word partition. This witnesses positive metric entropy directly.

First take the geodesic map. On a small region of strict negative curvature a transverse quadratic form expands on returns. The cone estimate controls the intermediate passages. Taylor's estimate gives an analogous inequality for pairs of actual points provided their initial separation is exponentially small in the return gap. Record the required precision as a countable label. The number of digits needed is bounded by a constant times one plus the gap, whose return-set integral is finite by the return-time inequality. The resulting label has finite mean information. A word with repeated visits forces its atom to be narrow along a fixed expanding direction. Packing disjoint translates bounds its volume by an exponentially decreasing function of the number of visits. Integrating the logarithm and summing the expected visits gives a linear information bound. Truncating the labels loses at most $n$ times the one-step discarded information by the chain rule, so a finite truncation retains a positive coefficient.

For a continuous clock the proof groups observations into long blocks. It uses a fine partition and records the coarse inverse-time increment modulo four to keep track of the geodesic sampling times. Compact continuity recovers the old finite labels outside a set of small measure. The extra information for the time tags per step tends to zero with increasing block length. Bounding the loss on the exceptional set preserves a strictly positive coefficient. For a finite projection, local separation of the sheets allows a fine projected word with initial branch information to recover the lifted itinerary up to controlled error. In the physical quotients the branch labels are the finitely many reflection or relative representatives. The square also has the relative motion as a factor before the finite identification. Thus the information estimate survives both physical projections. This proof uses neither a Bernoulli isomorphism nor an entropy formula for Lyapunov exponents.

\section{Center motion and the physical quotient}\label{loc:I.4}\label{sec:quotient}
For the periodic systems let $\alpha_i=m_i/M$ and take $z_i=q_i-q_N$ for $i<N$. On local position lifts set
\[
 s=q_N+\sum_{i<N}\alpha_i z_i,\quad
 p_i=\alpha_i P+\pi_i\ (i<N),\qquad
 p_N=\alpha_N P-\sum_{i<N}\pi_i.
\]
Then $\sum_i p_i\cdot\dd q_i=P\cdot\dd s+\sum_{i<N}\pi_i\cdot\dd z_i$. With the dot products in each spatial coordinate understood, we have
\begin{equation}\label{eq:mass}
 H=\frac{|P|^2}{2M}+\frac12\pi^t B\pi-A(z),\qquad
 B_{ij}=\frac{\delta_{ij}}{m_i}+\frac1{m_N},\qquad \dot s=P/M .
\end{equation}
Here $A=-U$, and $\pi$ in the quadratic form denotes the vector of relative momenta. The matrix acts identically in all spatial directions. The positive definite metric $B^{-1}$ on relative positions will be called the mass metric.

Take Euclidean variables $X=B^{-1/2}z$, $\zeta=B^{1/2}\pi$ on the resulting flat two-torus. The relative kinetic energy is $|\zeta|^2/2$. At zero relative energy $\zeta=\sqrt{2A}\,e_\theta$. Both the momentum split and the position split have absolute Jacobian one. With $P$ fixed the change from $\pi$ to $\zeta$ contributes only a constant determinant. Polar disintegration gives product Haar probability on the original positions and independent uniform $\theta$. These are regular joint levels since $\zeta\ne0$, so relative momentum variations can vary energy at fixed $P$. The angular law also follows by integrating any nonnegative measurable test first in $P$ and relative energy.

\subsection{The mass-ratio dichotomy}\label{loc:I.4.1}
Assume the relative metric belongs to Section~\ref{sec:metrics} in the mass coordinates. Denote the mechanical relative flow on the displacement torus by $Y_t$ and use the same letter for its lift. On $s\in G$, $z\in(\R^d)^{N-1}$ the flow is the product
\[
           (s,z,\theta)\longmapsto(s+tP/M,\ Y_t(z,\theta)).
\]
To recover the physical state, set $q_N=s-\sum_{i<N}\alpha_i z_i$ and $q_i=q_N+z_i$ modulo $\Lam$. Its identifications are exactly
\begin{equation}\label{eq:deck}
 (s,z,\theta)\ \sim\
 \left(s+\sum_{i<N}\alpha_i n_i,\ z+n,\ \theta\right),\qquad n_i\in\Lam .
\end{equation}
This holds also for irrational ratios. The use of a noncompact lift introduces no infinite-measure ergodicity assumption. On a fundamental box of $z$ the variables $s$ and $(z,\theta)$ have product law.

Lift an $L^2$ eigenfunction of the physical flow, of frequency $\nu$ in the convention $f\circ\Psi_t=e^{i\nu t}f$. Take the Fourier coefficient $F_k$ of $e^{2\pi i k\cdot s}$, $k\in\Lam^*$. Fubini, translation of Haar measure and \eqref{eq:deck} give
\begin{align}
  F_k(z+n,\theta)
    &=\exp\left(-2\pi i\sum_{j<N}\alpha_j k\cdot n_j\right)F_k(z,\theta),\label{eq:char}\\
  F_k\circ Y_t&=\exp\left(i(\nu-2\pi k\cdot P/M)t\right)F_k .\label{eq:freq}
\end{align}
Proposition~\ref{prop:twist} in the Euclidean coordinates, with the character transported by the linear change, implies that every nonzero coefficient is constant and satisfies
\[
       \alpha_j k\in\Lam^*\quad(j<N),\qquad \nu=2\pi k\cdot P/M .
\]
The condition also holds for $j=N$ by summation.

If some $\alpha_j$ is irrational, a nonzero integral coordinate of $k$ in a dual basis is impossible. Hence only the constant eigenfunction survives. For commensurable masses, Bézout's identity gives exactly $k\in b\Lam^*$. The allowed center modes descend to $e^{2\pi i\ell\cdot W}$ with $\ell=k/b$, where $W$ is given by \eqref{eq:center}. Conversely every such character is an eigenfunction. Thus the frequency set is exactly
\[
                      \{2\pi b\ell\cdot P/M:\ell\in\Lam^*\}.
\]
The eigenfunctions at any one frequency are the closed linear span of the modes at that frequency. This proves the claimed eigenfunction and ergodicity statements, including the necessity of the exclusions. For three commensurable masses on a circle, ergodicity is equivalent simply to $P\ne0$. For equal masses on the original square of side $\pi$ the frequencies are $2k\cdot P$, $k\in\Z^2$.

\lead{Physical square of side $\pi$}
We now apply this argument to the physical square. We give the time and momentum scalings explicitly since no exceptional value of the mass ratio is needed in the construction.
In physical coordinates put $\alpha=m_1/M$, $\mu=m_1m_2/M$ and $\lambda=(2\mu)^{-1/2}$. The relative lift uses $X=(z_1+z_2,z_1-z_2)$ with periods $4\pi$ on $\X_2$. Relative time is multiplied by $\lambda$ and the equal-mass relative momentum is divided by $\lambda$. Indeed in \eqref{eq:mass} the relative coefficient is $\lambda^2$ in $z$ and $2\lambda^2$ in $X$. Reconstruct $p_1$ by adding the rescaled relative momentum to $\alpha P$ and put $p_2=P-p_1$. With second position $q_2$ as the compact fiber coordinate its increment is
\[
  tP/M-\alpha\bigl(z(t)-z(0)\bigr)\pmod{\pi\Z^2}.
\]
The increment uses the continuous lift. Differentiation gives both velocities $p_i/m_i$ and opposite force equations. Haar probability in $q_2$ and the normalized relative measure give the physical law. The local translation coordinate $s=q_2+\alpha z$ used above removes the displacement term and picks up the indicated deck character.

Here we use the absence of nonconstant eigenfunctions for the relative flow and the rigidity on the cover proved in \inpart{A}. For $\alpha=i/b$ in lowest terms the angular frequencies are $2b\,k\cdot P/M$ for $k\in\Z^2$. The full criterion is
\[
  \text{ergodic}\quad\Longleftrightarrow\quad
  \alpha\notin\mathbb Q
  \quad\text{or}\quad
  k\cdot P\ne0\ \text{for all }0\ne k\in\Z^2 .
\]
For rational $\alpha$ a nonconstant center character survives even if its frequency is zero, excluding weak mixing. For irrational $\alpha$ the product action is ergodic. To obtain all-orders mixing, apply the comparison of Section~\ref{sec:checkedclock} to the compact skew product. In a lifted crossing the extra relative displacement in the fiber is a difference of endpoint displacements times $-\alpha$. The common drift cancels and the same two-direction estimate controls these displacements. The mixing argument then passes through the physical projection. Thus strong mixing and weak mixing each hold exactly for irrational $\alpha$, with all orders also at $P=0$ in this case.

\lead{The hard-disk precedent}
This distinction between rational and irrational mass ratio is classical for two hard disks on a torus. Simányi and Wojtkowski \cite{sw} proved the Bernoulli conclusion for irrational ratio and analyzed the rotation factor for rational ratio. We use the same compact-extension principle. For the present Hamiltonians we must exclude every eigenfunction with a nontrivial twist, even though all relative positions are accessible. Equations~\eqref{eq:char}--\eqref{eq:freq} show why one irrational fraction suffices for three particles. See also the hard-ball discussion in \cite[Remark~2, p.~94]{ss}.

\subsection{Bernoulli extension and ergodic components}\label{loc:I.4.2}\label{sec:components}
The next two paragraphs use the Bernoulli assertion of Theorem~\ref{thm:clock}. They are outside the formal proof, even for the square.
In the incommensurable case the absence of nonconstant eigenfunctions is weak mixing for the flow and for its time-one map. Indeed, if the Koopman operators on mean-zero $L^2$ satisfy $U_1 v=e^{i\theta}v$ for $v\ne0$, then $t\mapsto e^{-i\theta t}U_t v$ is periodic. Some Fourier coefficient is nonzero and translation of the integral gives a flow eigenvector of frequency $\theta+2\pi n$. This is impossible.

In global coordinates $(z,\theta,q_N)$ the time-one map is a measurable translation extension of the relative time-one map by the compact group $G$. In fact the increment of $q_N$ is $P/M-\sum_{i<N}\alpha_i(z_i(1)-z_i(0))$ modulo $\Lam$, using continuous displacement lifts. The product law was verified above. By the Bernoulli assertion of Theorem~\ref{thm:clock} the base is a Bernoulli automorphism. Rudolph's theorem on weakly mixing isometric extensions of Bernoulli shifts \cite{rudolph,sw} now gives the Bernoulli conclusion for the entire physical system.

\lead{Commensurable masses}
For the physical square the construction below and the $L^2$ limit in \eqref{eq:relmix} have formal proofs. They use mixing of all orders on the relative cover. The analogous three-particle construction has not been formalized.
Take the finite cover with $z$ modulo $(b\Lam)^{N-1}$ and $s$ modulo $\Lam$. This is a product of the relative flow on that cover and the translation by $tP/M$. On the square one can use the further cover $\X_{2b}$, where all-orders mixing is available. Write $K_P\subset G$ for the closure of this one-parameter subgroup. It is connected and $bK_P=K_P$. For a fixed $s_0$, take the relative probability times Haar probability on $s_0+K_P$ and project by \eqref{eq:deck}. This measure is ergodic since the relative flow is weakly mixing and the translation is ergodic on its orbit closure.

The resulting measure is supported over $W\in bs_0+K_P$. If two such labels coincide, the difference of the two center representatives is a sum of an element of $K_P$ and a $b$-torsion element. Each torsion translation is realized by \eqref{eq:deck}, by the coprimality of $a_1,\ldots,a_{N-1},b$. These translations preserve the lifted relative probability. The projected law thus depends only on the label, weakly continuously by compact quotient. Its Haar average is the physical law. This gives the ergodic decomposition. On the square, the law for a class has support equal to the full preimage of that class. Indeed each nonempty relatively open neighborhood there pulls back to a set of positive relative volume times positive Haar measure on the appropriate coset. The laws for different classes are distinct. Disintegrating an invariant event gives a zero-or-one conditional probability on almost every ergodic component, so the invariant sigma-field is exactly the class sigma-field modulo null sets. In this argument invariance may first be imposed for a countable dense subgroup of times, then extended by continuity of the action on $L^2$. At $P=0$ each component mixes to all orders as a relative factor. At $P\ne0$ the moving coset has a nonconstant character, excluding strong mixing of any component.
If in addition the relative system is Bernoulli, the factor theorem of Ornstein~\cite{orn} makes every $P=0$ component Bernoulli. This last assertion is not formalized.

\lead{Relative mixing}
We can express the mixing relative to the center by a conditional expectation. We first give the statement in the general notation. The formal proof applies to the square. Write $\mathcal W$ for the sigma-field generated by $W$. For any finite family of bounded measurable $f_j$ and times with all mutual separations tending to infinity,
\begin{equation}\label{eq:relmix}
 \left\|\mathbb E\left(\prod_j f_j\circ\Psi_{t_j}\mid\mathcal W\right)
   -\prod_j\bigl(\mathbb E(f_j\mid\mathcal W)\circ\Psi_{t_j}\bigr)\right\|_{L^2}
       \longrightarrow0 .
\end{equation}
On the product cover first condition on $s$. For sums of separated functions of $s$ and the relative variable this follows from mixing of all orders on the relative factor. Approximation by uniformly bounded rectangular simple functions gives the assertion in $L^2$ by telescoping. For lifted physical functions, the conditional means are invariant under all $b$-torsion translations, so conditioning on $s$ is precisely conditioning on $W$.

\lead{An ensemble with momentum spread}
The preceding classification fixes $P$. The following consequence for an ensemble of momenta is outside the formal proof.
Give $P$ any probability density on $\R^d$ and use the above joint-level measures conditionally on $P$. For $f,g\in L^2$ one has
\[
 \int\overline f\,(g\circ\Psi_t)\dd\mu\ \longrightarrow\
 \int\overline{\mathbb E(f\mid P)}\,\mathbb E(g\mid P)\dd\mu .
\]
For incommensurable masses this is dominated convergence. Otherwise lift to the product cover. The relative motion and its law are independent of $P$. Test first on products of a bounded momentum function, a center character and a bounded relative function. Matching nonzero center modes contribute the Fourier transform of an $L^1$ function with phase factor $\exp(2\pi i t\ell\cdot P/M)$, which tends to zero by the Riemann--Lebesgue lemma. The zero mode follows by mixing. Density finishes the proof. Thus a spread of momenta removes the persistent oscillations in two-time averages even though each commensurable system retains its rotation.

\section{Building the metrics}\label{loc:I.5}\label{sec:models}
In \inpart{A} the polynomial fixes the dimensions of the square. We give a separate construction to allow other side lengths. This construction and the assertion for arbitrary rectangles have not been formalized.
We give a construction that separates the sign conditions on the forces from the curvature inequality. Every gradient and Laplacian in this section refers to the flat metric used for the kinetic energy.

\subsection{From a height function to a conformal factor}\label{loc:I.5.1}
Suppose $\psi$ on a flat two-torus is smooth and has finitely many global maxima of common value $t_*$. Suppose each is nondegenerate. At every other critical point assume $\lap\psi>0$, except possibly for finitely many points $Z$ where $\lap\psi=0$ and $\lap\psi>0$ in a punctured neighborhood.

\lead{Making the maxima radial}
In a ball about each maximum replace $\psi$ by
\[
 (1-\chi(r))\psi+\chi(r)(t_*-r^2),\qquad r=|q-b|.
\]
Here $\chi=1$ in a smaller ball and is zero outside the original ball. We can make $|r\chi'(r)|$ arbitrarily small by spreading the transition over a long interval of $\log r$. The two functions differ by $O(r^2)$ and both radial derivatives are at most $-c r$ off the center in a small ball. The replacement therefore creates no critical points. If the original function is even in each centered Cartesian coordinate $x_j$, this argument also preserves the signs of both partial derivatives. In fact $\partial_j\psi/x_j\le-c$ by integration from the axis and the extra derivative term divided by $x_j$ is $O(\sup |r\chi'|)$. Denote the new function by $\psi_0$.

\lead{Positive Laplacian outside}
Put $L=G(\psi_0)$ away from the maxima. For $d=t_*-t$ small prescribe
\[
 G(t)=C_0-\tfrac12\log d+d/12,\qquad
 g(t)=G''(t)/G'(t)=1/[d(1-d/6)] .
\]
This gives $L=C_0-\log r+r^2/12$ and $\lap L=1/3$. Extend $g$ smoothly to lower heights so that $G'>0$ and
\begin{equation}\label{eq:height}
 \lap L=G'(\psi_0)\big(\lap\psi_0+g(\psi_0)|\grad\psi_0|^2\big)>0
\end{equation}
off the maxima and $Z$. Indeed, take a small $d_0$ so that $d\le 2d_0$ occurs only in the radial regions. Use a sufficiently large positive constant for $d\ge 2d_0$. Off neighborhoods of the critical points with nonnegative Laplacian the gradient there is bounded below, and inside them strict positivity already holds away from $Z$. In the band $d_0\le d\le 2d_0$ interpolate by a convex combination with the constant chosen $>1/d_0$. The needed inequality there is $g>1/d$. Integrating $(\log G')'=g$ and matching values gives $G$.

\lead{Inserting a cap}
Choose $a>0$ small, set $s=r^2/a$ and write $h=1+rL_r$. In the radial region $h=as/6$. Keep this formula for $s\ge1+a/4$ and use
\[
       h=\left(\frac{1-s}{1+s}\right)^2\qquad (s\le1+a/8).
\]
Blend on the intervening band by a smooth nondecreasing step from the inner formula to the outer. Both functions are increasing there and the outer is larger, so $h_s>0$. Also $h<1$ near the join. Integrate $L_s=(h-1)/(2s)$ backwards, matching the outer value. The inner expression is exactly $C+2/(1+s)$, smooth at the center. Since $\lap L=h_r/r$ off the center, the disks with $w=a/16$ meet Section~\ref{sec:metrics}.

This change amounts to replacing the high end of $G$. Its derivative stays strictly positive up to $t_*$, with $G'(t_*)=2/a$, so it also has an increasing smooth extension to any larger finite interval (extend the positive derivative). An additive constant in $G$ is free. If $G$ is fixed at a lower height, the maximum of $A=e^{2G(\psi_0)}$ tends to infinity as $a\downarrow0$, already by the value at the outer join.

\subsection{Analytic interpolation on a flat torus}\label{loc:I.5.2}\label{sec:interpolation}
Approximation alone could destroy all the geodesic boundary circles. We use a version of the interpolation in \plink{loc:A.5}{Section~5 of Part~A} that works on an arbitrary lattice and allows vanishing along a prescribed collision set.

\statement{lem:interpolation}{\someproof}{Lemma 9 - Analytic interpolation (partly proved)}
\begin{lemma}\label{lem:interpolation}
Suppose $A=A_*+H F$ for a constant $A_*$, a nonnegative real analytic function $H$ positive on the cap circles, and a smooth function $F$. Assume $A$ has the exact cap form in Section~\ref{sec:metrics} in a neighborhood of each circle. There are real analytic $F_n\to F$ in $C^\infty$ such that $A_n=A_*+HF_n$ matches $A$ through order three on the circles. The approximation preserves any common isometries of the flat torus preserving the functions and the collection of disks with their parameters.
\end{lemma}
\scope{We have formal proofs of the particular interpolations in \inpart{A} and Section~\ref{sec:interval}. We give the general lattice argument here for comparison.}
\begin{proof}
Index all lifted disks in the plane by $j$, including their lattice translates. Write
\[
 D_j=(|q-b_j|^2-a_j)^4,\qquad
 B_j=\exp\left(2C_j+\frac{4a_j}{|q-b_j|^2+a_j}\right).
\]
Thus $A=B_j$ near the corresponding circle. Off the circles set
\[
 S=\sum_j D_j^{-1},\qquad B_{\rm sum}=\sum_j B_j D_j^{-1},\qquad
 \omega=\frac{1}{1+H^2S},\qquad R=F+H(AS-B_{\rm sum}).
\]
The two sums are periodic and real analytic off the circles. Indeed, complexify the squared norm as a sum of squares. On a complex neighborhood of any compact real set the distant summands are bounded by $C(1+|b_j|)^{-8}$ and the remaining summands are analytic locally away from the indicated poles. Near a circle omit just its two singular summands to get analytic remainders. There $R$ is smooth since its singular terms cancel. Multiplication by $D_j$ in numerator and denominator shows that $\omega$ is analytic and vanishes to order four, since the new denominator equals $H^2$ on the circle.

Let $Q_n$ be the flat heat evolution of $R$ at time $1/n$. Its Fourier multipliers $\exp(-4\pi^2|k|^2/n)$ on the dual lattice give real analyticity and convergence in $C^\infty$ by rapid decay of the coefficients of $R$. Define
\[
 F_n=F+\omega(Q_n-R).
\]
Off the circles the same function equals
\[
              \frac{Q_n+H(B_{\rm sum}-A_* S)}{1+H^2 S}.
\]
Clearing $D_j$ again proves real analyticity through each circle. The first formula proves convergence and matching. All operations commute with the stated isometries, including the heat evolution.
\end{proof}
For applications with $H=1$, take $A_*=0$. When $Z$ is empty, the sign of the curvature away from the open disks persists by compactness, and positivity of $A_n$ is automatic for large $n$. For the interval we shall control the two points of $Z$ separately. All approximation thresholds are taken after fixing $a$.

\subsection{Two particles on a rectangular torus}\label{loc:I.5.3}\label{sec:rectangle}
In the relative coordinate $z=q_1-q_2$ use the ordinary flat metric. The relative kinetic energy already has the form $c_0|p|^2$, with $c_0=(m_1^{-1}+m_2^{-1})/2$. For a parameter $c>1$ set
\[
 t_j=2\pi z_j/L_j,\qquad
 \psi(z)=\sum_{j=1}^2\log(c-\cos t_j),\qquad \lambda_j=(2\pi/L_j)^2 .
\]
The only critical points have each angle zero or $\pi$. The derivative and second derivative of the individual summand in its angle are
\begin{equation}\label{eq:angle}
        h(t)=\frac{\sin t}{c-\cos t},\qquad
        h'(t)=\frac{c\cos t-1}{(c-\cos t)^2}.
\end{equation}
The common tie $(\pi,\pi)$ is the unique maximum and is nondegenerate. A zero angle contributes $\lambda_j/(c-1)$ to the Laplacian, a tie contributes $-\lambda_j/(c+1)$. Choose $c$ close enough to one that the Laplacian is positive at all three remaining points.

The radial patch at the common tie preserves the independent coordinate reflections and the signs of both derivatives. Composition with the increasing function $e^{2G}$ preserves these signs. More precisely, for $0<t_j<\pi$ we have
\[
                 \partial_{t_j} A\ge c_1\sin t_j,\qquad c_1>0 .
\]
This follows from \eqref{eq:angle} off the patch and the uniform derivative bound divided by the centered coordinate on it. The analytic approximation with $H=1$ preserves the bound with $c_1/2$. Indeed the first derivative of the error vanishes on both axes $t_j=0,\pi$, so integration from the nearer one bounds it by a constant times $\sin t_j$ times the $C^2$ error.

This gives $U=-A$ or $-A_n$ and proves the two-particle assertion of Theorem~\ref{thm:periodic} by Sections~\ref{sec:clock} and~\ref{sec:quotient}. Neither the choice of $c$ nor the approximation depends on the masses. A scalar change in kinetic energy changes only the constant in \eqref{eq:mechanical}.

\lead{The square of side $\pi$}
There the displacement torus has periods $\pi$ and the Jacobi factor is $A(Rz)$, with $Rz=(z_1+z_2,z_1-z_2)$. In coordinates $X=Rz$, the lattice is generated by $(\pi,\pi)$ and $(\pi,-\pi)$ and the relative kinetic coefficient is twice that in $z$. Exchange of the two arguments of $L$ changes the sign of $z_2$, and their simultaneous negation changes the signs of both $z_j$. Thus $U$ is even in each physical coordinate. The lifted disks at $(0,\pi)$ and $(\pi,0)$ and their $2\pi$-translates become one embedded disk on this torus for sufficiently small radius. The curvature condition holds by \plink{sec:polynomial}{Sections~2--3} and \plink{sec:analytic}{5 of Part~A}, with at most isolated zeros away from the disks. Its analytic interpolation has error divisible by the fourth power of the squared-radius difference, giving the required matching. Hence the same proof applies on the displacement torus itself. For equal masses $W=q_1+q_2$, with velocity $P$. This proves the square claim of Corollary~\ref{cor:old}.

\lead{Attraction and repulsion in one potential}
The following variation of the potential is outside the formal proof.
There is also a simple family with attractive forces. Replace $U(z)$ by $U(kz)$ for any integer $k\ge2$. The new relative torus in the coordinate $kz$ is a connected finite cover with kinetic coefficient $k^2c_0$. All conclusions about the relative flow, the point spectrum and the ergodic components therefore persist. For $k=2$ each force component is repulsive for $0<|z_j|<L_j/4$ and attractive for $L_j/4<|z_j|<L_j/2$. This gives a potential minimum at an interior separation in the minimum-image rectangle. The construction permits crossing of the minimum in both directions. It does not impose a turning wall at the minimum or at a collision. This is a finite-particle example related to the role of attraction in Simon's Problem 2B. For a separate fixed-density mean-field scenario see \inpart{III}.

\Needspace{6\baselineskip}
\section{Three particles on a circle}\label{loc:I.6}\label{sec:three}
The construction of the three-body interaction and the dynamical assertions for it have not been formalized. The restrictions on pair potentials in Section~\ref{sec:obstruction} have an independent formal proof.
For cyclic differences $\delta_1=q_2-q_3$, $\delta_2=q_3-q_1$, $\delta_3=q_1-q_2$ put $d_i=1-\cos\delta_i$. A point on the shape torus is a triple of differences summing to zero modulo $2\pi$. Use the metric of \eqref{eq:mass}. For $c>1$ let
\[
             \psi=\sum_{i=1}^3 \log(c-1+d_i).
\]
We require positivity of the three partial derivatives on the entire cube of independent $d_i$, even though only a surface is physically realized.

\subsection{Critical points on the shape torus}\label{loc:I.6.1}
At a critical point the three $h(\delta_i)$ of \eqref{eq:angle} are equal. If they vanish, the differences are all zero or two are $\pi$ and one zero. The mass Laplacian is
\[
       \lap\psi=\sum_{i=1}^3
        (m_{i+1}^{-1}+m_{i+2}^{-1})h'(\delta_i)
\]
with indices taken cyclically. Indeed each difference covector annihilates translations and has this squared norm for the inverse mass metric. At the listed points the sum is positive for $c$ close enough to one, since a zero difference contributes a positive multiple of $(c-1)^{-1}$.

Otherwise reverse all signs if necessary so that all three representatives belong to $(0,\pi)$. Their sum is $2\pi$. The function $h$ increases up to $\arccos(1/c)<\pi/2$ and then decreases strictly. Two angles on the increasing part would make the sum too small. If just one is on that part, write it as $\alpha$ and the other two as $\pi-\alpha/2$. Setting $x=\cos(\alpha/2)$ and canceling $\sin(\alpha/2)$ in the equality of $h$ gives
\[
          4x^2+2cx-c-1=(2x-1)(2x+c+1)=0 ,
\]
which is impossible since $x>1/2$. Thus the remaining configurations are the two orientations of the equally spaced triple. At both the Hessian is negative definite on the difference plane since $h'(2\pi/3)<0$. They are the global maxima, with common value $t_*$.

\subsection{A radial patch with three positive partial derivatives}\label{loc:I.6.2}
Near $d_i=3/2$ use cube coordinates
\[
      \tau_i=\arccos(1-d_i)-2\pi/3,\qquad
      \Pi\tau=\tau-\tfrac13\big(\textstyle\sum_i\tau_i\big)(1,1,1).
\]
On each of the two shape charts the coordinates lie in $\sum_i\tau_i=0$. They are the difference increments up to simultaneous sign. Write $r^2$ for the squared mass norm on that plane, pulled back by the inverse of the difference map on relative displacements. The form is identical on the two charts.

Replace $\psi$ near the cube point by
\[
     t_*+h(2\pi/3)\sum_i\tau_i-r^2(\Pi\tau)
\]
with a logarithmic cutoff in $|\tau|$ as in Section~\ref{sec:models}. The functions agree to first order in the full cube, so the change in gradient is $O(|\tau|)$ including the cutoff term. All partial derivatives in $d_i$ stay positive.
 On the plane the negative radial derivatives persist by equivalence of the two norms and the cutoff estimate. Hence the construction gives a smooth function $F_0=e^{2G(\psi_0)}$ on the cube, strictly increasing in all three variables, with the required metric on the shape torus.

\subsection{Extending analytic data off the shape torus}\label{loc:I.6.3}
Lemma~\ref{lem:interpolation} with $H=1$ gives analytic factors $A_n$ with the required geometry. We still have to exhibit their force coefficients. Approximation on the torus controls only tangential derivatives, and at a triple collision even the rank of the distance map drops.

Put $x=q_1-q_3$, $y=q_2-q_3$, $u=\cos x$, $v=\cos y$, $w=\cos(x-y)$. The image in $[-1,1]^3$ is exactly
\[
        D=1+2uvw-u^2-v^2-w^2=0 ,
\]
since $(w-uv)^2=(1-u^2)(1-v^2)$ and either sign is realized. Let $F_*$ denote $F_0$ in these cosine coordinates, so all three partials are strictly negative. The smooth limit of $A_n$ is $F_*$ restricted to this surface.

\lead{One analytic extension}
The $A_n$ are even under simultaneous reversal, so their real Fourier expansions use $\cos(mx+ny)$. Replace each such term by
\[
  T_{|m|}(u)T_{|n|}(v)-S_m(u)S_n(v)(w-uv),
 \quad
  T_{|m|}(\cos x)=\cos(mx),\ \ \sin x\, S_m(\cos x)=\sin(mx).
\]
Here $S_0=0$ and negative indices for $S$ change its sign. This gives extensions $B_n$ real analytic on a neighborhood of the cube. Indeed, on the complex ellipse parametrized by $(z+z^{-1})/2$, $|z|=e^\eta$, the polynomials of index $m$ have sup norm at most $(1+|m|)e^{\eta |m|}$ by the finite geometric sum. Take $\eta>0$ smaller than the exponential Fourier decay exponent for each $n$. On the real cube, Markov’s inequality for polynomials bounds derivatives of any fixed order by a polynomial in the indices. Uniform rapid Fourier decay and coefficient convergence hence give $B_n\to B_\infty$ in $C^k$ for every fixed $k$, including at the boundary.

\lead{Correction without changing the metric}
We claim $J=F_*-B_\infty$ can be approximated in $C^1$ on the cube by $D p$ with $p$ polynomial. It vanishes on $D=0$. At the four singular vertices, characterized by $uvw=1$ and $|u|=|v|=|w|=1$, its gradient also vanishes. Indeed expansion in increments $X,Y$ of the two angles gives a zero quadratic form with coefficients proportional to the three partials multiplying $X^2,Y^2,(X-Y)^2$, respectively. These forms are independent. Cutting $J$ off to zero in balls of radius $\delta$ about the vertices therefore changes it by $O(\delta)$ in $C^1$.

Elsewhere on $D=0$ at least two coordinates are interior. Solve for the third, say $w=uv\pm\sqrt{(1-u^2)(1-v^2)}$. The graph lies in the cube and $D_w\ne0$. Integration of the $w$ derivative from this graph shows that the cut-off function divided by $D$ extends in $C^1$ to the closed cube, including a face where $w=\pm1$. These local quotients agree by density and the quotient is zero near the vertices. Approximate it in $C^1$ by polynomials, for instance by the tensor Bernstein polynomials whose first derivatives are averages of first differences. This proves the claim.

For fixed sufficiently accurate $p$ and then sufficiently large $n$, $B_n+Dp$ is positive with all three partials strictly negative on the entire cube. It restricts to exactly $A_n$. Returning to the $d_i$ gives the asserted analytic $F$. For equal masses both the patch and the interpolation on the torus preserve all label permutations. Averaging this last extension over them preserves its signs and its prescribed values.

Differentiation of $U=-F$ now gives the force on particle $i$ as
\[
             \dot p_i=\sum_{j\ne i} F_{d_{ij}}\sin(q_i-q_j).
\]
Each summand changes sign under reversal of the ordered pair. This proves the claimed meaning of repulsion, including the vanishing at a tie. Section~\ref{sec:quotient} proves the remaining statements of Theorem~\ref{thm:periodic}.

\Needspace{6\baselineskip}
\subsection{Why the dependence on the third particle matters}\label{loc:I.6.4}\label{sec:obstruction}
\statement{prop:pair}{}{Proposition 10 - Pair sums (proved)}
\begin{proposition}[Pair sums]\label{prop:pair}
No sum of three smooth pair potentials on the circle, even with different summands and any positive masses, gives the boundary three-jet in Section~\ref{sec:metrics} on a single round cap. Moreover, for smooth even strictly repulsive pair potentials with a positive Jacobi factor, every pair-tie line intersects the region of strictly positive curvature.
\end{proposition}
\begin{proof}
Use Euclidean coordinates $X$ on the relative plane in mass-weighted position space, centered at the proposed disk center. The plane is perpendicular to $(\sqrt{m_i})_{i=1}^3$. The three cyclic differences have gradients
\[
          a_i=\frac{e_{i+1}}{\sqrt{m_{i+1}}}
              -\frac{e_{i+2}}{\sqrt{m_{i+2}}}
\]
in this plane. Here the $e_i$ are the ordinary coordinate vectors. Let $b_i$ be $a_i$ rotated by $\pi/2$ in the plane. Any pair sum including the energy constant has the form $A=\sum_i g_i(c_i+a_i\cdot X)$. Thus
\[
              \partial_{b_1}\partial_{b_2}\partial_{b_3} A=0.
\]
On a circle $|X|^2=a$ with the required matching this derivative equals the corresponding derivative of $f(s)=\exp(2C+4/(1+s))$, $s=|X|^2/a$. It is
\[
 \frac{8 f'''(1)}{a^3}\prod_i(b_i\cdot X)
       +\frac{4 f''(1)}{a^2}\sum_{\rm cyc}(b_i\cdot b_j)(b_k\cdot X).
\]
The second term is linear. The cubic coefficient is $-44 f(1)/a^3$. To see why four evaluations suffice, write the homogeneous cubic as $AX_1^3+BX_1^2X_2+CX_1X_2^2+DX_2^3$, absorbing the nonzero scalar and radius into the linear term. On the unit circle the values at $(1,0)$ and $(0,1)$ determine that linear term. Substitution of $(3/5,\pm4/5)$ then gives $A=C$ and $B=D$. But for the product of three linear forms,
\[
           (A-C)^2+(B-D)^2=\prod_i |b_i|^2>0,
\]
by evaluating the cubic at $(1,i)$ and taking its squared modulus. This contradiction already uses only the third derivative on the circle.

For the global assertion use $u=q_1-q_2$, $v=q_3-q_2$. Write $A=E+f(u)+g(v)+h(v-u)$ with all three summands even, periodic, $C^2$ and strictly increasing on $(0,\pi)$. Set $J(u)=\int_0^{2\pi}\log A(u,v)\dd v$. At $u=\pi$, differentiating twice and integrating $h''(v-\pi)/A$ by parts gives
\[
 J''(\pi)=f''(\pi)\int_0^{2\pi}\frac{\dd v}{A}
             +\int_0^{2\pi}\frac{g'(v)h'(v-\pi)}{A^2}\dd v<0 .
\]
Indeed $f'(\pi)=0$, $f''(\pi)\le0$, and the product in the last integrand is nonpositive. On $(0,\pi)$ the set where $g'>0$ is open dense by continuity and strict increase. So is the set where $h'(v-\pi)<0$ by evenness and strict increase. Their intersection contains an open interval. This gives strict negativity even when individual derivatives have nontrivial zero sets. The flat mass Laplacian has constant coefficients in these coordinates. All terms with a $v$ derivative integrate to zero, so the integral of $\lap\log A$ along this tie is strictly negative. Now $K=-(2A)^{-1}\lap\log A$. Relabeling proves the other two assertions.
\end{proof}
The first obstruction concerns the specific matching condition. The second excludes confining all positive curvature to tiny neighborhoods of the equilateral triples, even with noncircular boundaries. Neither rules out ergodicity by other mechanisms.

\lead{Even two matched derivatives restrict the masses}
Suppose only the second-order data agree with the radial profile. Apply $\partial_{b_j}\partial_{b_k}$ for distinct $i,j,k$. The pair side depends only on $a_i\cdot X$. On the circle the radial side is a constant plus a nonzero multiple of $(b_j\cdot X)(b_k\cdot X)$. This product must be invariant under reflection in the $a_i$ axis. In coordinates based on this axis write $a_j=(u,v)$, $a_k=(w,-v)$ using $\sum a_i=0$. Since $v\ne0$, the mixed coefficient $v(u-w)$ vanishes only if $u=w$. Thus $a_i\cdot a_j=a_i\cdot a_k$. As $a_i\cdot a_j=-1/m_k$, cycling forces all masses equal.

\lead{Local converse for equal masses}
For $m_1=m_2=m_3=m$ and $0<a<m/2$, center the disk at triple coincidence. The three differences $z_i=a_i\cdot X$ satisfy $\sum z_i=0$, $\sum z_i^2=3|X|^2/m$ and $\sum z_i^4=(\sum z_i^2)^2/2$. The common polynomial
\[
 p(z)= e^{2C+2}\left(1-\frac{m}{a}z^2+
                         \frac{2m^2}{9a^2}z^4\right)
\]
therefore sums to $f(1)(3-3s+s^2)$, the Taylor polynomial of $f$ through order two at $s=1$. Since $|z_i|\le\sqrt{2a/m}<1$ on the disk, a smooth even $2\pi$-periodic extension agreeing with $-p$ on $(-1,1)$ gives a common pair potential at energy zero. This converse imposes neither a global positivity condition on the factor nor a repulsive force condition on the potential.

\Needspace{6\baselineskip}
\section{Removing the wall field in the interval}\label{loc:I.7}\label{sec:interval}
\subsection{The unit-mass construction}\label{loc:I.7.1}
In this case the interaction is symmetric. We give the construction at energy one, first for the smooth potential and then for its analytic approximations.

For $m_1=m_2=1$ write $u=\cos x$, $v=\cos y$. The exterior logarithmic factor and the physical potential are
\[
 B(u,v)=1-\left(\frac{u-v}2\right)^2+
               \frac{(u^2-v^2)^2}{48},\qquad
 L_{\rm ext}=-\tfrac12\log B,\qquad V=1-e^{2L}.
\]
Here $L$ agrees with $L_{\rm ext}$ outside the patches at opposite walls. The denominator $B$ is positive except at the two opposite corners. Differentiation and a polynomial sign estimate on $[-1,1]^2$ give
\[
 \lap L_{\rm ext}\ \ge\ \frac{1-uv}{12},\qquad
 -\partial_xL_{\rm ext}\ \ge\ \frac{\sin x\,(u-v)}{12}
             \quad (0<x<y<\pi)
\]
where the Laplacian bound holds throughout the nonsingular exterior. The proof of the first estimate clears $B^2$ and checks a polynomial inequality. At each corner corresponding to opposite walls we use the exact radial profile on the disk of squared radius $\e^2/4$ and join it smoothly to the exterior in rescaled coordinates. The joined function is even in each coordinate and invariant under exchange. Its strictly negative radial coordinate derivatives away from the axes retain the force margin, up to a change in the positive constant. The same-wall corners are the only remaining exterior curvature degeneracies.

\lead{Collision and analytic approximation}
Near the diagonal,
\[
 1-B=(u-v)^2\left(\tfrac14-\tfrac1{48}(u+v)^2\right).
\]
Put $z=1-B$. Since $-\log(1-z)/(2z)$ extends smoothly across zero and the modified disks miss $u=v$, we can write $L=(u-v)^2G$ with $G$ smooth and symmetric. To interpolate, we remove the singular cap data, take trigonometric averages of the smooth remainder and restore the prescribed data. Multiplying the interpolated quotient by $(u-v)^2$ gives $L_n$. The resulting error has the collision factor times a small smooth function, and has the required order of vanishing on the cap circles. Reflection symmetry bounds the $x$ derivative of the small factor by $o(1)\sin x$. The error in the force estimate is thus $o(1)\sin x\,|u-v|$. The Laplacian error at the same-wall corners is $o(1)(1-uv)$, using $\sin^2x+\sin^2y\le 2(1-uv)$ and $(u-v)^2\le2(1-uv)$. Both margins survive for sufficiently late analytic approximants. Consequently $V_n(x,x)=0$ and $V_{n,x}>0>V_{n,y}$ for $0<x<y<\pi$, with the reverse signs in the other triangle. The same statements hold for $V$. At any prescribed depth the scale can be taken so small that $V(\pi,0)<-M_0$, also eventually for $V_n$.

\lead{The same-wall corners}
At the two flat exterior points the strict negative-curvature estimate used away from the disks needs a correction. For a geodesic $q$ and positive scaling constant $B_0$, we use a bounded nonnegative function $a(t)$, vanishing where $\cos x\cos y\le0$, with
\[
 a'\le-\epsilon+\tfrac12 B_0\min(1,-K/B_0^2)
\]
outside the disks $u<w$ of Section~\ref{sec:metrics}. One cuts off a function of position and velocity having strictly negative orbital derivative at each corner. Compactness gives the same strict sign nearby. On the rest of the support the curvature is bounded away from zero. Multiplying the cutoff by a sufficiently small positive constant gives the stated inequality there as well. In the scaled Jacobi coordinates $D=\dot J/B_0$, $JD<0$, the derivative of $\sqrt{-JD}$ is at most
$-\tfrac12 B_0\min(1,-K/B_0^2)(|J|+|D|)$. Since $|J|$ is nonincreasing there, addition gives
\[
                 \frac{\mathrm d}{\mathrm dt}
                 \bigl(\sqrt{-JD}+a|J|\bigr)\le-\epsilon|J|.
\]
The correction vanishes near the disks, so the exterior inequalities sum with the cap passage inequalities. The resulting integrated displacement bound suffices for the smooth physical clock. The corner crossing estimates and the clock comparison give mixing of all orders, by the two-direction argument above.

\lead{Physical law and threshold}
At $H=1$ the momentum radius is $\sqrt{2}\,e^L$. Polar disintegration gives uniform position on $[0,\pi]^2$ and independent uniform angle. Simultaneously folding each coordinate and its momentum selects the outgoing state at impact. The resulting action satisfies the interior equations and reflection law. Almost surely there are only finitely many contacts on any compact time interval, with no grazing or corner hits. Pulling back products gives all-orders mixing. For every time $t>0$ the argument with finite partitions gives a partition of positive entropy for the time-$t$ map.

For the smooth member and $0<E<1$, every configuration remains accessible because $V\le0$. Put $s=|q-b|^2/a$ in an exact disk with squared radius $a$. With $h=E-1<0$ and $A(s)=e^{2L(s)}$, set $p(s)=as(A(s)+h)$. The angular momentum $l=(q-b)\wedge p_{\rm mech}$ obeys $l^2/2\le p(s)$ and is conserved while in the radial patch. Since $p'(1)=ah<0$, values $s<1$ near one admit an open set with $l^2/2>p(1)$. Such a trajectory cannot reach $s=1$. Taking all reflected copies gives a positive-measure invariant set with positive-measure complement. Uniqueness for the prescribed folded solutions transports this obstruction to every solution of that model. Thus among $0<E\le1$ the smooth example is ergodic exactly at one. For the analytic approximants the formal result at lower positive energies gives elliptic returns in the reduced system. We do not have a formal proof of a corresponding nonergodicity threshold.

\subsection{The construction for general masses}\label{loc:I.7.2}
We now allow the two masses to differ. The construction below and the argument for the Bernoulli property have not been formalized.
Unfold to coordinates $x,y$ of period $2\pi$. Write $\mu=1/m_1$, $\nu=1/m_2$. The flat Laplacian in the mass metric is $\mu\partial_x^2+\nu\partial_y^2$. The heights used in Section~\ref{sec:models} must now have a whole curve of minima. The two endpoints of the collision diagonal require special care when the ratio $\mu/\nu$ is large.

\lead{A height with controlled degeneracy}
Choose an integer $k\ge2$ with $(2k-1)\min(\mu,\nu)>\mu+\nu$. Put $u=\cos x$, $v=\cos y$ and let $h$ be the polynomial with $h(0)=0$ and $h'(u)=(1-u^2)^{k-1}$. For a small number $\delta>0$ define
\[
           \psi=(u-v)^{2k}+\delta(h(u)-h(v))^2.
\]
For $u>v$ we have $\psi_u>0>\psi_v$, and the reverse signs for $u<v$. Thus off the diagonal $u=v$ only the opposite corners $u=-v=\pm1$ are critical, and both are nondegenerate maxima in the original coordinates by the nonzero derivatives in $u,v$. On the diagonal except at $u=v=\pm1$, the second term gives a strictly positive Laplacian. At the two exceptional points both the gradient and the Laplacian vanish.

We check the sign near these points. The Laplacian of the first term equals
\begin{equation}\label{eq:corners}
 2k(u-v)^{2k-2}
 \left[(2k-1)(\mu\sin^2 x+\nu\sin^2 y)-(u-v)(\mu u-\nu v)\right].
\end{equation}
Use centered angle coordinates $X,Y$ at either corner and put $r=(X^2+Y^2)^{1/2}$. The bracket is at least $c r^2$ near the corner, by the choice of $k$ and $|u-v|\le r^2/2$. Consequently the leading homogeneous term in \eqref{eq:corners}, of degree $4k-2$, is nonnegative and vanishes on the unit circle only where $X^2=Y^2$.

Since $\frac{\mathrm d}{\mathrm dx}h(\cos x)=-\sin^{2k-1}x$, the leading polynomial in the second square before applying the Laplacian is
\[
                    (X^{2k}-Y^{2k})^2/(4k^2).
\]
Its Laplacian is strictly positive in the missing directions on the unit circle. It stays so in neighborhoods of them. On the compact complement the leading polynomial of \eqref{eq:corners} has a positive minimum. Choosing $\delta$ small and then shrinking the neighborhoods of the corners therefore gives
\begin{equation}\label{eq:lower}
                 \lap\psi\ge c_\delta r^{4k-2}.
\end{equation}
All norms here are equivalent to the corresponding mass norms. This proves the height hypotheses with $Z$ consisting of the two same-wall corners.

\lead{Normalization}
Make the two radial patches in mass coordinates $(\sqrt{m_1}x,\sqrt{m_2}y)$, respecting both reflections and, for equal masses, exchange. Choose their supports disjoint from $u=v$. The sign estimates in Section~\ref{sec:models} give the required signs in both coordinates, including when one lies much closer to its axis than the other. Normalize the resulting function by $G(0)=0$. Then
\[
     A=e^{2G(\psi_0)}\ge1,\qquad V=1-A,\qquad
     H-1=\frac{p_1^2}{2m_1}+\frac{p_2^2}{2m_2}-A.
\]
We have $V(x,x)=0$ and $V_x>0>V_y$ for $0<x<y<\pi$ since $u>v$ there. The collision curve was unchanged, so $(A-1)/\psi$ extends smoothly and positively through it by division in the scalar variable $\psi$. This is the reason for retaining the original height as a factor in the approximation.

\subsection{The analytic force and curvature inequalities}\label{loc:I.7.3}
Apply Lemma~\ref{lem:interpolation} with $A_*=1$ and $H=\psi$. Thus
\[
                   A_n=A+\psi E_n,\qquad E_n\to0\ \text{in } C^\infty.
\]
In particular $A_n\ge1$ for large $n$. We verify both sign conditions quantitatively. The symmetry of $E_n$ under both reflections gives
\[
                 |(E_n)_x|\le o(1)|\sin x|,\qquad
                 |(E_n)_y|\le o(1)|\sin y|
\]
by integrating from the nearest axis. We claim
\begin{equation}\label{eq:derivheight}
          \psi\le C|\psi_u|,\qquad \psi\le C|\psi_v| \quad(-1\le u,v\le1).
\end{equation}
For $d=|u-v|$ and $D=|h(u)-h(v)|$, along the intervening segment $1-s^2\le 1-u^2+2d$. Thus $D\le C d(h'(u)+d^{k-1})$. Multiplying by $D$ and using $Cd^k D\le D^2/2+C'd^{2k}$ gives
\[
             D^2\le C''(h'(u)D+d^{2k}).
\]
Since $|\psi_u|=2k d^{2k-1}+2\delta h'(u)D$, this proves the first inequality and the second follows by exchange. Consequently $|(\psi E_n)_x|\le o(1)|\psi_x|$ and likewise in $y$. Off the radial patches $A_x$ is a uniformly positive multiple of $\psi_x$. In each patch both have the sign of the negative centered coordinate and $|A_x|\ge c|\psi_x|$ by the patch estimate and smooth evenness. This proves persistence of the force signs.

For curvature at the same-wall corners, $\psi=O(r^{4k})$ with derivatives of orders one and two of sizes $O(r^{4k-1})$ and $O(r^{4k-2})$. Hence
\[
       \lap(\log A_n-\log A)=o(1)r^{4k-2}.
\]
The lower bound \eqref{eq:lower} and \eqref{eq:height} give $\lap\log A\ge c r^{4k-2}$ there. Compactness gives strict positivity elsewhere outside the open disks. Inside them Lemma~\ref{lem:interpolation} gives the required matching. This proves the analytic assertions on the cover.

\subsection{Folding and the original interval}\label{loc:I.7.4}
For the Bernoulli assertion we need the change of time in Theorem~\ref{thm:clock}. The formal results for the two intervals are given in Corollary~\ref{cor:old} and Section~\ref{sec:interval}.
In mass coordinates the unfolding is a system of the form \eqref{eq:mechanical} with $c=1/2$. The Bernoulli assertion of Theorem~\ref{thm:clock} would make it Bernoulli. The reflections negate a coordinate and its momentum together and commute with the flow. Their quotient folds the positions into $[0,\pi]$, reversing the corresponding momentum at each hit. Record the outgoing value at a wall. Almost surely there are no corner or grazing hits, since their unfolded states are finite unions of smooth curves and sweeping them by the flow has three-dimensional measure zero. A finite accumulation of hits would give a grazing hit by differentiation.

The four sheets over the interior give uniform positions in the box and independent uniform momentum angle in mass coordinates. This is the microcanonical disintegration by the constant determinant and \eqref{eq:mechanical}. The quotient is a factor of the Bernoulli time-one map, hence Bernoulli by \cite{orn}. This finishes the argument for Theorem~\ref{thm:interval}.

The same folding argument applies to the interval in \inpart{A}. There $A$ absorbs both the wall and pair terms at energy zero. On the unfolded torus the smooth cap expression, the analytic matching, and negativity off the enlarged disks apart from at most finitely many points follow from \plink{sec:polynomial}{Sections~2--3} and \plink{sec:analytic}{5 of Part~A}. The clock is again \eqref{eq:mechanical}. This gives the argument for the remaining claim of Corollary~\ref{cor:old}.

\section{Long visits and the speed of mixing}\label{loc:I.8}\label{sec:tails}
For the mechanical clock the slow motion near a cap boundary can be quantified in the invariant probability itself. We count visits using the unique turn as a section. Fix one disk $D=\{u<w\}$ on the cover. Let $b(x)$ be the total duration in mechanical time of the visit containing $x$ and $R(x)$ its remaining duration. Set both to zero off $D$. Write
\[
  Z_*=\int_\X \rr\,e^{2L}\dd q\dd\theta,\qquad
  L_b=L|_{u=0},\quad H_b=2e^{-2L_b}/a,\quad \rr_b=(2\sqrt c\, e^{2L_b})^{-1}.
\]
Let $\sigma$ be the flux measure of turns per unit mechanical time. For $\epsilon=\pm1$ set
\begin{equation}\label{eq:D}
 D_\epsilon=2\rr_b\sqrt{6/H_b}
          \int_{\epsilon}^{\infty}\frac{\dd v}{\sqrt{v^3-\epsilon}},
 \qquad c_*=\frac{\pi\sqrt a\,e^{L_b}}{2Z_*}.
\end{equation}

\statement{thm:tail}{\someproof}{Theorem 11 - Excursion tails (partly proved)}
\begin{theorem}[Excursion tails]\label{thm:tail}
For every metric of Section~\ref{sec:metrics} in mechanical time,
\[
 \lim_{T\to\infty} T^6\sigma\{b>T\}
      =\frac{c_*}{3}(D_+^6+D_-^6),\qquad
 \lim_{T\to\infty} T^5\mu_\rr\{R>T\}
      =\frac{c_*}{15}(D_+^6+D_-^6).
\]
Here $D_+$ and $D_-$ denote the two values in \eqref{eq:D}. Both constants are finite and positive.
\end{theorem}
\scope{The formal proof concerns one specified cap on the common cover with its mechanical clock. Section~\ref{sec:checkedtail} gives that proof, including the normalization of the constants.}
\begin{proof}
At a turn write $m=u$ and use the polar angle $\alpha$ of $q-b$ and either tangent orientation. For $m$ near zero, since $S=e^L|q-b|\cos(\theta-\alpha)$,
\[
       \dd q=(a/2)\dd m\dd\alpha,\qquad
       |\partial_\theta S|=e^L\sqrt{a(1+m)} .
\]
Contract the invariant volume with the mechanical vector field and restrict to $S=0$. The clock cancels, giving in each orientation
\begin{equation}\label{eq:flux}
          \dd\sigma=\frac{\sqrt a\,e^L}{2Z_*\sqrt{1+m}}\,
                       \dot S\dd m\dd\alpha ,
\end{equation}
where the dot is still in geodesic time. The expansion $\dot S=m^2/4+O(|m|^3)$ shows that the density in $m$ after summing and integrating is $c_*m^2(1+O(|m|))$.

Write $m=\epsilon\delta$, $\delta>0$. On either branch \eqref{eq:speed} gives, for fixed $v>\epsilon$ and $u=\delta v$,
\[
      \delta^{-3}\dot u^2\ \longrightarrow\
               (H_b/6)(v^3-\epsilon).
\]
Indeed integrate $2\dot S/H_0$ from $m$ to $u$ using the uniform Taylor coefficients and multiply by $H_0(u)^2$, evaluated along that branch. The convergence is uniform in turn angle and orientation.

In $\sqrt\delta\int_m^w\rr\dd u/|\dot u|$ the scaled integrand, extended by zero beyond $w/\delta$, is bounded by $C(v^3-\epsilon)^{-1/2}$ by \eqref{eq:speed}. This function is integrable at both ends. Adding the two branches gives $\sqrt\delta\, b\to D_\epsilon$ uniformly. For $|m|$ bounded below, \eqref{eq:speed} bounds the duration uniformly. Integrating \eqref{eq:flux} up to $\delta\sim D_\epsilon^2/T^2$, with upper and lower bounds from the uniform limit, proves the first assertion.

Almost every visit is finite in both directions by ergodicity and the positive measure of the exterior. Turns through the center have null sweep by dimension. The section and elapsed time therefore parametrize almost all of the disk, with measure $\dd\sigma$ times elapsed time measure by flow invariance. Hence
\[
  \mu_\rr\{R>T\}=\int (b-T)_+\dd\sigma=\int_T^\infty\sigma\{b>s\}\dd s .
\]
This gives the second constant.
\end{proof}

\subsection{The residence law on the common cover}\label{loc:I.8.1}\label{sec:checkedtail}
We now compute the constants in the two limits and deduce the integrability thresholds.
Use a single open disk on $\X_2$, with $a=\e^2/4$, $w=\min(1/2,a/16)$ and $-1\le u<w$. The measure is normalized flat volume and the reference mechanical clock is $\rr=1/(2\sqrt2\,e^{2L})$, so $Z_*$ is the total flat volume divided by $2\sqrt2$. The calculation on the cover is the same for the wall-free family with this choice of clock. The physical clock of the reflecting system differs by a constant factor.

Write $H(T)$ for the stationary probability that a lift stays in the disk throughout $[0,T]$. For $s>0$ the probability of staying throughout $[s,s+T]$ without staying throughout $[0,s]$ is $H(T)-H(T+s)$ by stationarity. Its ratio to $s$ tends to an entrance rate $J(T)$ as $s\downarrow0$, for each $T>0$. With
\[
           A_0=\frac{c_*}{15}\left(D_+^6+D_-^6\right)
\]
the limits on this cover are $T^5H(T)\to A_0$, $T^6J(T)\to5A_0$, and $T^5\Pr(b>T)\to6A_0$.

\lead{Centering and scaling}
By stationarity put the observation at the middle of the requested interval. Let $h=H_b$, $d=\rr_b$, $c_u=6d^2/h$, $c_S=6d^3/h^2$. In physical time set
\[
          u=c_u T^{-2}X,\qquad S=c_ST^{-3}Y,\qquad t=T\tau .
\]
The derivatives $u'=H_0 S/\rr$ and $S'=(u^2/4+O(|u|^3))/\rr$ in physical time give the limiting system
\[
          X_\tau=Y,\qquad Y_\tau=\tfrac32X^2.
\]
The matching jets make the error uniform on bounded rescaled sets for both smooth and analytic members. The interior estimates from the radial equations confine a surviving midpoint to bounded $X,Y$. One bounds the maximum of the radial displacement weighted by the squared distance to the nearer endpoint, then uses monotonicity of radial momentum on a shorter interval. On strict interior time intervals Grönwall comparison and continuation give convergence up to any bounded portion of a limiting orbit. For the reverse inclusion shrink the target interval slightly. The dilation $(X,Y)\mapsto(\lambda^2X,\lambda^3Y)$ scales the flow time by $\lambda^{-1}$ and area by $\lambda^5$. Sending $\lambda$ to one squeezes the upper and lower areas. This avoids any assumption that the exit-time function is continuous on the separatrix.

\lead{Area of the limiting survivors}
Off the null curve $X^3=Y^2$, put $X^3-Y^2=m^3$, $X=m+r^2$ and $Y=rW$, where $W^2=X^2+Xm+m^2$. The absolute Jacobian in $(m,r)$ is $3m^2/W$ and $\dd\tau=2\dd r/W$. Thus area along an orbit is $(3m^2/2)\dd m\dd\tau$. For $m$ of sign $\epsilon$, its complete limiting duration is $d_\epsilon/\sqrt{|m|}$ with
\[
        d_\epsilon=2\int_\epsilon^\infty
                      \frac{\dd v}{\sqrt{v^3-\epsilon}}.
\]
The length of the segment that can contain an interval of length one centered at the sampled instant is the positive part of this duration minus one. Its area contribution is
\[
       \tfrac32\int_0^{d_\epsilon^2}
          m^2\left(d_\epsilon m^{-1/2}-1\right)\dd m
             =d_\epsilon^6/10 .
\]
The limiting density in $(u,S)$, after integration in the polar angle and summation over the two spin signs, is $4d\,c_*$ by the Jacobian in the proof of Theorem~\ref{thm:tail}. Scaling supplies $c_uc_ST^{-5}$. Since $D_\epsilon=d\sqrt{6/h}\,d_\epsilon$, the contribution to $T^5H(T)$ is exactly $c_*D_\epsilon^6/15$ for each sign.

\lead{From occupation to intensity}
For fixed $s>0$ the new-entry event decreases with $T$, so $H(T)-H(T+s)$ decreases. The resulting convexity of $H$ gives the right derivative $-J$ and $H(T)=\int_T^\infty J(v)\dd v$. For $\lambda>1$,
\[
 \frac{H(T)-H(\lambda T)}{(\lambda-1)T}
       \le J(T)\le
 \frac{H(T/\lambda)-H(T)}{(1-\lambda^{-1})T}.
\]
Multiply by $T^6$ and let $\lambda\downarrow1$ after taking limits at infinity. This gives $5A_0$. Conversely integration of the intensity asymptotic recovers $A_0$. For every real $q$, the integrals of $T^qH(T)$ and $T^qJ(T)$ at infinity are finite exactly for $q<4$ and $q<5$, respectively, with divergence at equality.

\lead{An actual section}
Almost every occupied visit has a finite past and future endpoint. Monotonicity and uniqueness select exactly one zero of the radial momentum between them. Weight the restricted observation law by $1/b$ and send each state to that turn. This gives a measurable, sigma-finite law $\sigma_{\rm turn}$. Flowing its product with time measure on the admissible strip recovers the observation law. Restricting the strip to times with more than $T$ remaining gives $H(T)=\int(b-T)_+\dd\sigma_{\rm turn}$. Right differentiation yields $\sigma_{\rm turn}\{b>T\}=J(T)$ for every $T>0$. Sampling by occupancy instead weights a visit by $b$, so
\[
             \Pr(b>T)=H(T)+T J(T).
\]
This explains the coefficient $6A_0$.

\lead{Continuous clocks}
The following argument on $\X_2$ applies to the original and the wall-free examples.
Any positive continuous clock on this compact space has positive lower and finite upper bounds. The changed measure and durations are therefore comparable to the reference ones. The fifth-power lower bound follows from a small box of initial displacements and radial momenta of widths $T^{-2}$ and $T^{-3}$, respectively. Such a box can be confined to any open neighborhood of one oriented critical circle contained in the disk. The upper bound follows by inclusion in the whole disk. The secant argument with a sufficiently large fixed $\lambda$ gives $J(T)\asymp T^{-6}$ from $H(T)\asymp T^{-5}$. Reconstruction, the equivalence of the two limits if either exists, and the same two integrability thresholds follow. No common numerical coefficient is asserted for arbitrary clocks.

\subsection{Slow correlations for smooth observables}\label{loc:I.8.2}
For real functions write
\[
  C_t(f,g)=\int f(g\circ\Psi_t)\dd\mu_\rr
                 -\int f\dd\mu_\rr\int g\dd\mu_\rr .
\]
Choose any fixed smooth norms on the compact energy surface.

\statement{thm:rates}{\someproof}{Theorem 12 - Physical rates and deviations (partly proved)}
\begin{theorem}\label{thm:rates}
For each integer $r\ge0$ and all sufficiently large $T$,
\begin{equation}\label{eq:lowercorr}
       \sup_{\|f\|_{C^r}\le1,\ f\in C^\infty}
               |C_T(f,f)|\ \ge\ c_r T^{-5-5r/2},\qquad c_r>0 .
\end{equation}
For each positive sequence $a_n$ decreasing faster than every power, a dense $G_\delta$ set of $C^\infty$ observables satisfies
\[
             \limsup_{n\to\infty}|C_n(f,f)|/a_n=\infty .
\]
These conclusions hold on the relative and unfolded systems, on the reflecting quotients with smooth invariant lifts, and on the full periodic systems.
\end{theorem}
\scope{The formal proof covers the two physical models in \inpart{A}, with arbitrary positive masses and total momentum on the square. On the relative cover we can also vary the clock. The other geometries are outside the formal proof.}
\begin{proof}
Near one oriented boundary orbit use $(u,S,\alpha)$ as smooth coordinates. The probability density is bounded above and below by positive constants there. For constants $C$ independent of $T$, mechanical derivatives satisfy
\[
       |u'|\le C |S|,\qquad |S'|\le C u^2 .
\]
Take $|u(0)|\le\eta T^{-2}$, $|S(0)|\le\eta T^{-3}$. In time $s=t/T$ the variables $U=T^2u$, $V=T^3 S$ satisfy $|U'|\le C|V|$, $|V'|\le C U^2$. While $|U|+|V|\le1$, Grönwall gives $|U|+|V|\le 2\eta e^{2C}$ up to $s=1$. Fix $\eta$ small so this is strictly less than one. The initial set has measure at least $c T^{-5}$.

Take a nonnegative smooth cutoff $f_T$ equal to one for $|u|,|S|\le h$ on this orientation and zero outside twice that tube, with $h=\delta T^{-5/4}$. It can be chosen at most one with $\|f_T\|_{C^r}\le C_r h^{-r}$. Both endpoints from the initial set are inside the inner tube for large $T$. The squared mean is at most $C h^4=C\delta^4 T^{-5}$. Choose $\delta$ sufficiently small and normalize the norm to obtain \eqref{eq:lowercorr}. For finite quotients sum nonnegative cutoffs over representatives, adjusting $\delta$. Then lift through the relative projection where required.

In the appropriate Fréchet space the closed sets
\[
        \{ f: |C_n(f,f)|\le k a_n\text{ for all }n\ge1\},\qquad k\in\mathbb N,
\]
have empty interior. Indeed an interior point $f_0$ would admit all perturbations $\pm\epsilon h$ in some $C^r$ unit ball, for some $\epsilon>0$. Adding the bounds for $f_0\pm\epsilon h$ and subtracting the central quadratic value twice gives $|C_n(h,h)|\le 2k a_n/\epsilon^2$, contradicting \eqref{eq:lowercorr}. The Baire theorem finishes the proof.
\end{proof}

\lead{Physical projections and simultaneous estimates}
For each physical projection of Part~A we sum a nonnegative lifted cutoff over sixteen representatives. The identity term retains the lower bound. The square of the mean changes by at most a fixed factor, absorbed by decreasing $\delta$. Affine representative changes control the derivatives by the chain rule, and the constant time rescaling only alters the coefficient. In the reflecting case the test space consists of observables with smooth invariant unfolded lifts. In the square case its chart uses the three relative variables and the two coordinates of the second particle. In particular, perturbing by a relative cutoff proves density in the space allowing center dependence.

The Baire argument applies also to a countable list of positive superpolynomial rates. At a fixed square mass pair and momentum one may impose the estimates simultaneously for countably many component and center-fiber labels in the rational case. For a moving fiber the expression subtracts the square of the initial mean, and the fiber law need not be stationary. On $\X_2$ there is also a simultaneous version for countably many admissible metric and positive continuous clock choices. For each choice one can prescribe countably many sequences of times $\tau_n\to\infty$ and rates $v_n>0$ satisfying $v_n\tau_n^k\to0$ for every integer $k\ge0$. Use the lower bound at $\tau_n$ in the quadratic perturbation argument and intersect the resulting countable family of dense open sets.

\lead{Large deviations for one fixed test}
On the unfolded or relative system let $f$ be continuous, centered and strictly positive on one oriented boundary orbit. Then for some $d,c>0$ and all large $T$,
\[
       \mu_\rr\left\{T^{-1}\int_0^T f(\Psi_t x)\dd t>d\right\}\ge cT^{-5}.
\]
Indeed the entire trajectory of the initial set above stays in the positivity neighborhood. Such tests can be real analytic and depend on position alone, by trigonometric approximation of a cutoff around the projected circle followed by centering. Consequently for every $p>10$ the $p$-th absolute moment of $T^{-1/2}\int_0^T f\circ\Psi_t\dd t$ grows at least as $c d^p T^{p/2-5}$. This does not decide convergence in distribution.

In the reference model the explicit test is $\cos(2x)$, with $x$ the first lifted relative coordinate, or the unfolded first position for the interval. Its mean is zero by the uniform coordinate law. It descends through the identifications and exceeds $1/2$ throughout the selected small cap. For the physical interval and square of Part~A the probability of a time average exceeding $1/2$ is at least $cT^{-5}$. For every $p\ge0$ the absolute moment after normalization by $\sqrt T$ is at least $c2^{-p}T^{p/2-5}$ for sufficiently large $T$.

With a general positive continuous clock on $\X_2$, centering the same cosine need not preserve its sign on the cap. One uses
\[
       f=\bigl(m-(1-\cos(2x))^n\bigr)/2^n,
       \qquad m=\int(1-\cos(2x))^n\dd\mu_\rr .
\]
The measure gives positive mass to a region where the base of the power exceeds its cap supremum. Hence large $n$ gives strict positivity on the cap. For this centered analytic test, and more generally for continuous tests positive on the oriented critical orbit, the event in the preceding deviation estimate also proves failure of uniform integrability at order ten. For any cutoff, eventually the tenth power there exceeds it and its integral over the event is at least $cd^{10}$. This endpoint claim concerns the changed-clock cover.

\Needspace{6\baselineskip}
\subsection{Arbitrarily slow mixing for analytic position measurements}\label{loc:I.8.3}
There is a second mechanism for slow mixing. In Theorem~\ref{thm:periodic} the center translation disappears as an eigenfunction factor at incommensurable masses. Almost rational masses can still produce nearly conserved phase information. The following conclusion involves fixed observables at a fixed mass vector.

\statement{thm:analyticrate}{\someproof}{Theorem 13 - Analytic tests and slow mixing (partly proved)}
\begin{theorem}\label{thm:analyticrate}
Let $a_n>0$ tend to zero at any prescribed rate. For a dense $G_\delta$ set of mass fractions in the open simplex, the full periodic gases of Theorem~\ref{thm:periodic} are Bernoulli for every momentum. For each such mass vector and each $P$, a dense $G_\delta$ set of real entire periodic position observables satisfies
\[
           \limsup_{n\to\infty}|C_n(f,f)|/a_n=\infty .
\]
Here the observables are real on real positions and holomorphic on the entire complexified position space, with the topology of uniform convergence on compact sets. One and the same interaction can be used throughout the two-particle assertion.
\end{theorem}
\scope{For the square of side $\pi$ the formal proof gives the slow correlations and mixing of all orders. It does not settle the Bernoulli assertion or cover the other geometries.}
\begin{proof}
For each integer $b\ge1$ choose $n_b\ge b$ so large that $a_n\le e^{-b^2}$ for every $n\ge n_b$. Use fractions $\alpha_1,\ldots,\alpha_{N-1}$ with positive entries of sum less than one. The conditions
\begin{equation}\label{eq:massapprox}
        \max_{i<N}|b\alpha_i-p_i|<n_b^{-2}
                   \quad\text{for some }(p_i)_{i<N}\in\Z^{N-1}
\end{equation}
hold for infinitely many $b$ on a dense $G_\delta$. Indeed the union for $b$ beyond any bound is open and contains every rational point. Remove the countable set of commensurable fractions. This construction does not involve the potential or $P$.

Fix such masses, a nonzero $\ell\in\Lam^*$ and a successful $b$. Consider
\[
   f_b=\cos(2\pi\ell\cdot(bq_N+\textstyle\sum_{i<N}p_i z_i)).
\]
On continuous lifts the vector in parentheses equals $bs+\sum_{i<N}(p_i-b\alpha_i)z_i$. Since the relative velocities on a fixed shell are bounded, its phase increment up to time $2n_b$ differs from $2\pi bt\,\ell\cdot P/M$ by $O(n_b^{-1})$. Integration in the initially uniform $q_N$ gives mean zero and
\[
   C_t(f_b,f_b)=\tfrac12\cos(2\pi bt\,\ell\cdot P/M)+O(n_b^{-1}).
\]
At either $t=n_b$ or $2n_b$ the absolute cosine is at least $1/2$, since $\cos(2x)=2\cos^2x-1$.

On every fixed complex strip of width $j$ the sup norm of $f_b$ is at most $e^{C_j b}$. If one of the closed sets in the proof of Theorem~\ref{thm:rates} had interior in this real Fréchet space, the same second difference on a fixed strip unit ball would imply $|C_t(f_b,f_b)|\le C e^{2C_j b-b^2}$ at both test times. This contradicts the preceding lower bound. Baire's theorem applies since locally uniform limits remain holomorphic, periodic and real on the real slice.
\end{proof}

\lead{The residual set on the square}
We first impose open conditions on the mass fraction. We shall then take a countable intersection in the space of tests.
On the square we use the perturbations $f_{i,b}=\cos(2(iq_{1,1}+(b-i)q_{2,1}))$, $b\ne0$. Given an integer threshold $K$ and a neighborhood of zero in the space recording an entire function and its derivative, take $\epsilon f_{i,b}$ in that neighborhood. Require $n\ge K$,
\[
  2Ka_n<\epsilon^2/8,\qquad 2Ka_{2n}<\epsilon^2/8,\qquad
                  4Kn\,|i-b\alpha|<1/8.
\]
The union of these strict conditions over the choices is open and contains every rational fraction. At a rational fraction first take exact integer weights, then a small amplitude, then sufficiently large $n$. Intersect over $K$ and a countable neighborhood basis and discard rational fractions. In a fixed model, take $K$ larger than the relative velocity bound. The phase estimate at $n$ and $2n$ gives an absolute autocorrelation of the unscaled cosine at least $1/8$ at one of these times. Applying the second difference to the scaled perturbation forces arbitrarily late violations of every proposed ratio bound. This proves density even with derivative control and gives the asserted residual result for the compact-open topology on entire observables. The all-orders mixing conclusion ensures decay at each irrational fraction.

\lead{Order of quantifiers}
Here genericity in Theorem~\ref{thm:analyticrate} is topological. A set of mass fractions can be residual and still have Lebesgue measure zero. The approximations \eqref{eq:massapprox} have summable simplex volumes since $n_b\ge b$, so almost every mass fraction satisfies only finitely many of them. The residual set of observables may depend on $P$. For countably many rates first intersect the mass sets. Then intersect the observable sets for those rates and any countable list of momenta.

The bound \eqref{eq:lowercorr} holds without arithmetic assumptions. It limits decay estimates at a fixed differentiability order. By itself it would allow bounds of each polynomial order with a loss of derivatives depending on that order.

\section{A sharp contraction estimate and less regular clocks}\label{loc:I.9}\label{sec:sharp}
The strict exponent inequality in Lemma~\ref{lem:contraction} can be removed. This yields a criterion for clocks at the limiting Hölder exponent with a logarithmic improvement.

\statement{prop:sharp}{\someproof}{Proposition 14 - Cubic contraction (partly proved)}
\begin{proposition}\label{prop:sharp}
Equation~\eqref{eq:poly} holds with $2p=3$. The power is best possible under the stated assumptions. If a positive continuous clock has a nondecreasing modulus of continuity $\Omega$ such that
\begin{equation}\label{eq:Dini}
        \int_0^1\frac{\Omega(s)}{s^{4/3}}\dd s <\infty ,
\end{equation}
then Proposition~\ref{prop:twist} holds for that clock, in particular the changed flow is weakly mixing.
\end{proposition}
\scope{For the metrics of Part~A the upper bound has been formalized for returning fields, and the matching lower bound for the smooth examples. We distinguish these estimates from the assertion for all decaying data below.}
\begin{proof}
On the incoming part of a visit, in the notation of Lemma~\ref{lem:contraction}, write $\mathcal L y=\ddot y+Ky$. For $u\ge B|m|$ and $q=1/2,3/2,5/2$ one has
\[
  \frac{\mathcal L(u^q)}{H_b u^{q+1}}
    = \frac{q}{4}+\frac{q(q-1)}6\left(1-\frac{m^3}{u^3}\right)
                 -\frac12+O(u).
\]
For $B$ large and $\rho$ small, the expressions for $q=1/2,5/2$ are bounded above by a negative constant and below by a positive constant, respectively. For $q=3/2$ the expression is $-m^3/(8u^3)+O(u)$. Consequently
\[
             F(u)=u^{3/2}+C_1|m|u^{1/2}-C_2u^{5/2}
\]
satisfies $\mathcal L F\le0$. Indeed after division by $H_b u^{5/2}$ the second term absorbs $|m/u|^3/8$ and the third absorbs the $O(u)$ term, by choosing fixed large $C_1,C_2$. Shrinking $\rho$ if necessary gives $F\asymp u^{3/2}$ and $0<F'\le C\sqrt u$.

In the reversed entrance comparison use $\gamma Y(h)F(u)/h^{3/2}$ instead. At $2h$ it and its time derivative are bounded above by $C\gamma Y(h)$ and $C\gamma\sqrt h\,Y(h)$. Thus the comparison works verbatim with small $\gamma$. The turn estimate and summation give \eqref{eq:poly} with exponent three.

For sharpness, use an exact radial disk. Launch an inward ray at $u=w$ with conserved angular momentum $\sqrt a\,e^{L_b}$ in geodesic time. The function $r e^{L(r)}$ is strictly increasing on $0<u\le w$, since $1+rL_r=u^2/(2+u)^2$. Therefore this ray approaches $u=0$ without a turn. In fact $S^2=r^2e^{2L}-ae^{2L_b}\asymp u^3$, whence $u\asymp t^{-2}$. The normal part of the rotational Killing field gives $J=\pm S$, so $|J|\asymp t^{-3}$ and $|\dot J|=O(t^{-4})$. Extend backwards a short time to the open exterior and use these Jacobi data as a contact tangent. This is a contracting vector which attains the claimed power.

For continuous positive clocks the law in \eqref{eq:time} follows by uniform smooth approximation. The inverse clocks converge uniformly on compact time intervals since all speeds are bounded away from zero. Invariance passes by continuous tests. Ergodicity transfers by Fubini, since the bi-Lipschitz change of orbit time transfers invariance for almost every time to the geodesic flow, then strong continuity gives all times. Use the proof of Proposition~\ref{prop:phase} with modulus $C(\Omega(s)+s)$ for the phase. The accumulated error for arc length $\ell$ tends to zero by dominated convergence applied to $\int_0^\infty \Omega(C\ell(1+t)^{-3})\dd t$, using \eqref{eq:Dini} by substitution. In fact this integral equals $(C\ell)^{1/3}\int_0^{C\ell}\Omega(s)s^{-4/3}\dd s/3$. The Lipschitz part is integrable as well. This gives continuity on $\U^*$, sufficient for the winding argument.
\end{proof}

For instance, a modulus $s^{1/3}/(\log(1/s))^{1+\delta}$ for small $s$, with $\delta>0$, suffices. Sharpness of the derivative bound is a geometric statement about an individual orbit. The argument does not assert a failure of weak mixing at the exact exponent $1/3$.

\subsection{Cubic contraction in the returning class}\label{loc:I.9.1}
The upper estimate holds for both original families. We prove sharpness for the smooth member.

Call a point \emph{exterior} if it lies outside every open disk $u<w$, allowing equality at a rim. We consider complete geodesics that start at an exterior point and, at arbitrarily large times, remain in the exterior for an open interval about that time. Let $(J,D)$ be a Jacobi pair whose entries never vanish simultaneously and for which $J(t)D(t)\to0$. Here $D=\dot J$. There is $C>0$ such that for every such pair and every $t\ge0$,
\[
       (1+t)^3\bigl(|J(t)|+|D(t)|\bigr)
                         \le C\bigl(|J(0)|+|D(0)|\bigr).
\]

\lead{A weighted derivative on the incoming branch}
Recall $u,S,H_0$ from Section~\ref{sec:turns} and the boundary value $H_b$ from Section~\ref{sec:tails}. Choose $B_0>0$ with $B_0^2=21H_b/20$. Set $U=u$, $M=B_0 S$, $H=H_0/B_0^2$, $V=\dot S$, $K_1=K/B_0^2$ and $\widetilde D=\dot J/B_0$. Then
\[
 U'=B_0HM,\quad M'=B_0V,\quad
 J'=B_0\widetilde D,\quad \widetilde D'=-B_0K_1J.
\]
The expansions at $U=0$ give $H=20/21+O(|U|)$, $V=U^2/4+O(|U|^3)$ and $K_1=-(10/21)U+O(U^2)$. Put $\delta=|U_{\rm turn}|$ and $k=40/21$. For $U\ge4\delta$ on the incoming branch with $J\widetilde D<0$ take
\[
 \mathcal Q=\frac{|\widetilde D|}{U^2}
                 -k\,\frac{M|J|}{U^3}.
\]
Then $U^4\mathcal Q'/B_0$ equals
\[
 |J|\bigl(K_1U^2-kVU+3kHM^2\bigr)
             +(k-2H)M|\widetilde D|U .
\]
The leading cubic terms in the bracket cancel since $M^2$ has leading coefficient $1/(6H_*)$ in $U^3$, where $H_*=20/21$ is the boundary coefficient. Integrating $\dd(M^2)/\dd U=2V/H$ from the turn bounds the residual by $O(U^4+\delta^3)$. Also $k-2H=O(U)$. Multiplying $\mathcal Q$ by $\exp(C_1(U-\delta/U))$ adds a negative derivative, since $M<0$. For large fixed $C_1$ this dominates both errors using $M^2\asymp U^3$ and $\delta\le U/4$. The multiplier is bounded above and below uniformly on this branch. Thus after the level $w/2$, the two terms in $\mathcal Q$ give $|J|=O(U^{3/2})$ and $|\widetilde D|=O(U^2)$ relative to the entering norm.

\lead{From one visit to arbitrarily many}
Comparison through the turn and the bounded-time estimates for shallow visits give a pointwise cubic estimate within each visit. The endpoint estimate uses the quantity $R=\sqrt{-J\widetilde D}$, for which a whole visit of duration $\ell$ satisfies $(1+cB_0\ell)^3R_{\rm out}\le R_{\rm in}$. In the exterior the field norm is bounded by a fixed multiple of $R$ and strict exterior curvature decreases $R$ at a uniform exponential rate. Multiplying the endpoint bounds uses $\prod_i(1+s_i)\ge1+\sum_i s_i$ for nonnegative $s_i$. Thus the constant in the interior estimate is needed only for a final unfinished visit. This gives the stated uniform bound.

\lead{One witness for any finite list}
For the smooth member there exist $c>0$ and $T_0$ such that for every finite set $S\subset[T_0,\infty)$ there is one returning pair with
\[
       (1+t)^3(|J(t)|+|D(t)|)>c(|J(0)|+|D(0)|)
                \qquad(t\in S).
\]
The asymptotic critical ray above gives a decaying contact direction with the cubic lower rate, but never returns. Approximate its exterior launch by recurrent launches carrying unit returning directions. Compactness and the upper bound make each limiting direction decay at every large time. Transverse area is preserved, so two such directions are collinear. Their normalized transported norms agree at every fixed time. For each requested time, continuity and compactness now give a neighborhood where every returning unit direction satisfies a strict lower estimate. Intersect the finitely many neighborhoods, use density of recurrent launches and convert the contact norms to the Jacobi coordinates. This rules out a uniform $o(t^{-3})$ bound in the returning class. The witness may depend on $S$.

\section{Moving the energy while fixing the potential}\label{loc:I.10}\label{sec:window}
Write $E=H-1$ for Theorem~\ref{thm:interval} and $E=H-|P|^2/(2M)$ for Theorem~\ref{thm:periodic}. The following corollary depends on the extension to flat tori in \plink{other}{Corollary~2 of Part~II}. We give the calculation of the leading constant since it can also be compared with the formal result on periodic orbits in \inpart{IIb}.

\statement{cor:window}{\someproof}{Corollary 15 - Nonergodic energies (partly proved)}
\begin{corollary}[Nonergodic energies]\label{cor:window}
Take the smooth examples of Theorems~\ref{thm:interval} and~\ref{thm:periodic} with sufficiently small fixed cap scale, or a sufficiently late fixed analytic approximation. Then the following hold, in the periodic systems for every $P$.
\begin{enumerate}
\item Every $-\min A<E<0$ is nonergodic, where $A$ denotes the chosen Jacobi factor at $E=0$.
\item Let $A_b$ be its value on any chosen cap boundary. There are disjoint closed intervals of nonergodicity above zero with locations $E_j$ and lengths comparable with $j^{-18}$, where
\begin{equation}\label{eq:universal}
 \frac{E_j}{A_b}\sim \frac{\mathcal G^4}{4\pi^4 j^4},\qquad
 \mathcal G=\max_{z\in\R}\int_0^\infty
        \frac{\dd t}{\sqrt{t(1+z^2+zt+t^2/3)}} .
\end{equation}
In particular the nonergodic energies in $[s,2s]$ contain a union of intervals of total length at least $c s^{17/4}$ for every sufficiently small $s>0$.
\end{enumerate}
\end{corollary}
\scope{In part~1 the formal proof covers the smooth interval with unit masses and the smooth square of Part~A with equal masses. In part~2 one must distinguish the length of an interval of elliptic returns from the measure of the nonergodic energies. We have a formal proof only of the former, for the models of Part~A.}
\begin{proof}[Proof assuming Corollary~2 of Part~II]
The hypotheses of the flat-torus corollary in \inpart{II} hold by Sections~\ref{sec:models}--\ref{sec:interval}. In particular the entire region outside the true caps $u\le0$ has nonpositive curvature at zero in the smooth model. The isolated zeros in the interval cause no problem. The ratio $\min A/A_b$ can be made arbitrarily small before approximation by fixing $G$ at a low height and shrinking $a$. The approximation preserves the boundary values and has uniform convergence, which gives the same smallness. For periodic models lift the invariant sets from the relative base. For the reflecting quotient take the union of the reflection images of a sufficiently small positive-measure invariant set before projecting, as in \plink{loc:II.2}{Section~2 of Part~II}. The clock and the constant kinetic coefficient have no bearing on the existence of these sets.

It remains to simplify the leading constant. Write $\rho=\sqrt a$, $\beta_*=\rho\sqrt{A_b}$ and $\kappa=A_b/(4a^2)$. In the smooth calculation of \plink{loc:II.5}{Section~5 of Part~II}, the selected local maximum of the angular phase is asymptotic to
\[
  \frac{\beta_*}{a\kappa^{1/4}}\mathcal G E^{-1/4}
              =\sqrt2\,A_b^{1/4}\mathcal G E^{-1/4}.
\]
In the averaged calculation of \plink{loc:II.7}{Section~7 of Part~II}, the prefactor is $W(0,0,0)/(a_1 A_2(0,0))^{1/4}$. The three quantities are respectively $\sqrt{2\beta_*}/\rho$, $A_b/(\rho\beta_*)$ and $\rho/\beta_*$. Thus the leading coefficient is identical. Equating the angle to $2\pi j$ proves \eqref{eq:universal}. For small $s$ there are $\asymp s^{-1/4}$ locations in $[5s/4,7s/4]$, and their intervals lie in $[s,2s]$ with lengths $\asymp s^{9/2}$. Summing proves the bound.
\end{proof}

\lead{The leading coefficient}
The decimal bounds in this calculation are outside the formal proof.
Put $x=-\sqrt3\, z/\sqrt{1+z^2}$ and $m=(2+x)/4$. Substitution $t=\sqrt{3(1+z^2)}\tan^2\theta$ in \eqref{eq:universal} and the binomial series for $(1-m\sin^2(2\theta))^{-1/2}$ give
\[
  \frac{\mathcal G^4}{4\pi^4}=\max_{|x|<\sqrt3}\frac{3-x^2}{4}\,H(m)^4,
 \qquad H(m)=\sum_{k\ge0}\left[\binom{2k}{k}4^{-k}\right]^2m^k .
\]
The unique maximum follows from the differential equation in \plink{loc:II.5}{Section~5 of Part~II}. One can bound $(3-x^2)H'(m)-2xH(m)$ with opposite signs at $0.838886102084$ and $0.838886102085$, using 160 terms and geometric bounds on the two tails. Monotonicity of $H$ then gives $1.7989736643<\mathcal G^4/(4\pi^4)<1.7989736644$. This check concerns the asymptotic coefficient alone.

To compare with the centers in \plink{r:centers}{Theorem~3 of Part~IIb}, put $z=2y$ and $t=2s$ in the definition of $f(z)$ in \plink{r:profile}{Theorem~1 of Part~IIb}. This gives $L_\star=\mathcal G/\sqrt{2}$, so $C/A_b=\mathcal G^4/(4\pi^4)$. The agreement of the two coefficients does not identify the intervals or prove nonergodicity on them.

\newpage

\paperpart{II}{Varying the energy}
The interactions in \inpart{A} were constructed for one value of the energy. We now keep the interactions fixed. In the interval we write $E$ for the energy and in the square for the energy less $|P|^2/4$. We first consider the smooth interactions and then their analytic approximations.

\section{Ergodicity at nearby energies}\label{loc:II.1}
If the motion is ergodic on one energy surface, is it also ergodic on the neighboring surfaces? Even a small decrease in energy makes this impossible in the smooth examples of Part~A. The reason is that angular momentum is conserved while a particle in the geodesic problem stays in one of the circular caps. For the analytic approximations this conservation law is lost.

The Jacobi metric at energy $E$ has the form
\begin{equation}\label{metric}
 g_E=(A+E)(dx^2+dy^2).
\end{equation}
At $E=0$ two disks of positive interior curvature have geodesic boundary
and negatively curved surroundings. Their boundary circles play a central
role in the Burns--Gerber argument~\cite{bg,cones}. In the smooth model,
as $E$ decreases a local maximum of the circumference develops just
inside each circle. For small $E>0$, trajectories can wind many times
near the former circle before escaping. This winding produces elliptic
periodic orbits on infinitely many energy intervals.

The instability of ergodicity under perturbation of a focusing cap was
studied by Donnay~\cite{D}. Elliptic islands and their dependence on a
parameter also arise in generalized Sinai billiards~\cite{DS} and smooth
approximations of scattering billiards~\cite{RT}. Here the perturbation
is prescribed by~\eqref{metric}. For a fixed number of turns we can use continuity in the energy.
To obtain infinitely many intervals as $E\to0$, we need estimates
which hold as the number of turns tends to infinity.

\lead{An elliptic orbit and a set of positive measure}
One periodic orbit has measure zero. To disprove ergodicity by finding periodic orbits one still has to show that sufficiently many neighboring orbits remain trapped. In Section~\ref{loc:II.2} we prove trapping for the smooth examples at negative energies and study periodic orbits at the other energies. Sections~\ref{loc:II.3}--\ref{loc:II.8} give a further argument using invariant curves. These sections have not been formalized in full. \inpart{IIb} continues directly from Section~\ref{loc:II.2} and gives estimates which do not require the invariant curves.

\subsection{The fixed interactions}\label{loc:II.1.1}

Write $\T_L^2=\R^2/(L\Z)^2$. Our smooth $A>0$ on $\T_{2\pi}^2$ is invariant
under both coordinate reflections, interchange and translation by $(\pi,\pi)$.

The models on the specularly reflecting interval $[0,\pi]$ and on $\T_\pi^2$ are
\begin{align*}
 W(x)&=-\frac{1}{2(1+\cos^2x/3)},&
 V(x,y)&=-A(x,y)-W(x)-W(y),\\
 H_I&=\tfrac12(p_x^2+p_y^2)+W(x)+W(y)+V(x,y),&
 E&=H_I,\\
 U(z)&=-A(z_1+z_2,z_1-z_2),&
 P&=p_1+p_2,\\
 H_S&=\tfrac12(|p_1|^2+|p_2|^2)+U(q_1-q_2),&
 E&=H_S-|P|^2/4 .
\end{align*}
All particles are labeled and have unit mass. Ergodicity refers to the
normalized disintegration of Liouville volume by energy and, in the square,
by $P$ as well. We consider fully accessible regular shells $E>-\min A$.

Fix $t\in[-3/5,27/64]$ and a prescribed depth $M\in\R$. For every
sufficiently small scale $\e>0$, \inpart{A} supplies a smooth model and
analytic approximants, with $V(\pi,0)<-M$ and $U(\pi/2,\pi/2)<-M$ for the
smooth model and eventually for the approximants. The same choice
works in Parts~A and I and for the formal results here and in \inpart{IIb}.
The wall-free model in \inpart{I} uses a separate
interaction at the same scale. Its threshold is at energy one.
Here the wall field $W$ remains in place. The interval pair
force pushes distinct interior particles apart. In the square,
$-z_i\partial_i U(z)>0$ on $[-\pi/2,\pi/2]^2$ for
$0<|z_i|<\pi/2$. By~\plink{thm:main}{Theorem~1 of Part~A}, at $E=0$ the interval is ergodic
and the square is ergodic outside a countable union of lines in $P$.
These facts hold also for each sufficiently late analytic approximant
$A_n$ of~\plink{loc:A.5}{Section~5 of Part~A}.

The lifted centers are $\pi(1+m+l,m-l)$ for $m,l\in\Z$. Put
$\rho=\e/2$ and $a=\rho^2$. At Euclidean distance $r$ from any center,
\begin{equation}\label{cap}
 A=A_0(r^2),\qquad A_0(y)=\exp\left(2C+\frac{4a}{y+a}\right)
 \qquad (0\le r^2\le a(1+a/8)).
\end{equation}
The constant $C$ is fixed by the smooth extension. At $E=0$, the curvature
is strictly negative outside the closed disks $r\le\rho$, and vanishes on
their geodesic boundaries. The symmetric $A_n$ converge to $A$ in every
fixed $C^k$ norm and $A_n-A$ is smoothly divisible by $(r^2-a)^4$
near each circle. Indeed, the interpolation error in~\plink{loc:A.5.1}{Section~5.1 of Part~A}
is $H\omega(Q_n-R_0)$, where $\omega$ locally has numerator $(r^2-a)^4$
and a smooth strictly positive denominator.

\subsection{Nonergodicity for a fixed potential}\label{loc:II.1.2}
Of the four assertions below the first has a complete formal proof. In the other three the formal proof gives information on the return map. We specify the difference after the statement.

\statement{main}{\someproof}{Theorem 1 - Nonergodicity at other energies (partly proved)}
\begin{theorem}\label{main}
For every such fixed smooth $A$ the following statements hold for both
models, in the square for every total momentum $P$.
\begin{enumerate}
\item Every $-\min A<E<0$ is nonergodic.
\item There exist $c_*>0$, $0<u_1<u_2$ and a decreasing sequence
$E_j\sim c_* j^{-4}$ such that for every sufficiently large integer $j$
the entire interval
\begin{equation}\label{windows}
 I_j=[E_j-u_2 E_j^{9/2},\, E_j-u_1 E_j^{9/2}]
\end{equation}
is nonergodic. These intervals are positive and pairwise disjoint.
\item For every sufficiently late fixed $A_n$, every
$-\min A_n<E<0$ is nonergodic and part~2 holds with windows allowed to
depend on $n$. Given any finite selection of the smooth model's windows,
every sufficiently late $A_n$ is nonergodic throughout that selection.
\item For $A$ and for each sufficiently late $A_n$, all sufficiently
large positive energies are nonergodic.
\end{enumerate}
\end{theorem}
\phantomsection\label{energycases}\formalnote{\textbf{Part 1.} Theorem~\ref{smoothtrap} proves this part for every smooth
member of the family. We can prescribe the depth as in the result at
zero energy.}
\formalnote{\textbf{Part 2.} For a selected sequence the formal proof gives both offsets,
the center and spacing scales, disjointness and coexistence of elliptic and
hyperbolic reduced returns. The step from these returns to nonergodicity
on the intervals remains to be formalized.}
\formalnote{\textbf{Part 3.} For each sufficiently late analytic approximant the
formal proof gives elliptic returns and a fourth-order confinement
bound at every accessible negative shift. It also gives positive
intervals at a fixed sufficiently late index and persistence of the
returns on any finite selection of the specified smooth strips. In both ranges the argument for trapping
at all times and hence for nonergodicity is given only on paper.}
\formalnote{\textbf{Part 4.} The formal proof gives an elliptic channel for each
family. For each sufficiently late analytic model it also excludes
power-law correlation decay in both physical systems at all sufficiently
large energies outside a countable set. The formal proof does not establish nonergodicity at all large energies.}

Part~1 already excludes an interval of ergodicity immediately below zero
for the smooth model. The analogous conclusions for the other ranges
depend on the invariant curves in Sections~\ref{loc:II.3}--\ref{loc:II.8}. Neither argument
identifies maximal intervals. The centers $D_j$ in \plink{r:centers}{Theorem~3 of Part~IIb}
are selected by shooting at the levels $\pi/2+j\pi$. The centers $E_j$
in Sections~\ref{loc:II.5}--\ref{loc:II.7} below come from a full angular
phase $2\pi j$. The two sequences have the same decay exponent. We do
not assume that their terms agree.

\statement{other}{\noproof}{Corollary 2 - Other flat tori (not proved)}
\begin{corollary}[Other flat tori]\label{other}
Let $A>0$ be smooth on any flat two-torus. Suppose that a nonempty
finite family of disjoint embedded closed flat disks has the radial
profile~\eqref{cap} through a collar of each boundary, allowing the
parameters to vary with the disk. Assume $g_0$ has nonpositive curvature
outside the disks. Then parts~1 and~2 hold for the geodesic flow of
$g_E$. Consider any smooth sequence $A_n\to A$ in $C^\infty$ matching
$A$ through order three on the boundary of one fixed disk. Write
$A_b=A_0(a)$ for the value on that boundary. Part~4 holds for $A$
and each sufficiently late $A_n$. Part~3 holds with the
negative energies restricted to
\[
           -\min A_n<E<0,\qquad |E|<\eta A_b
\]
for a universal $\eta>0$. This includes the whole fully accessible negative
range for sufficiently large $n$ if $\min A/A_b<\eta$. No symmetry
outside the disks is needed.
\end{corollary}
\scope{The extension to arbitrary flat tori is outside the formal proof. In particular the curvature comparison below does not imply the conclusion of this corollary.}

The corollary concerns loss of ergodicity away from zero. It makes
no assumption or assertion of ergodicity at zero. Its proof
is collected at the end of Section~\ref{loc:II.8}.

\section{Curvature, physical trapping and reduced returns}\label{loc:II.2}

\subsection{How many energies can have geodesically bounded caps?}\label{loc:II.2.1}

\statement{budget}{\someproof}{Proposition 3 - Uniqueness of the energy (partly proved)}
\begin{proposition}\label{budget}
Let $A$ be smooth on a flat two-torus. There is at most one energy
$E>-\min A$ at which the whole set $\{K_{g_E}\ge0\}$ is a finite
disjoint union of smooth closed disks with geodesic boundaries.
\end{proposition}
\scope{Proposition~\ref{chart} gives the formal version, including the assumptions on the periods, the polar charts and the winding of the boundary tangent.}

\begin{proof}[Proof on a flat torus]
For $E_1<E_2$ in this range put $L_i=\log(A+E_i)$ and
$\theta=(A+E_1)/(A+E_2)$. The curvature densities in flat area satisfy
\[
 k_i=K_{g_{E_i}}(A+E_i)=-\tfrac12\lap L_i,\qquad
 k_2=\theta k_1-\tfrac12\theta(1-\theta)|\grad L_1|^2,
\]
by differentiation of $\grad L_2=\theta\grad L_1$. Thus
$\{k_2\ge0\}\subset\{k_1\ge0\}$. If the description holds at $E_1$,
each component has curvature integral $2\pi$ by Gauss--Bonnet. Any
nonnegative-curvature disk at $E_2$ lies in one such component and hence
has integral at most $2\pi\max\theta<2\pi$. Its boundary cannot be
geodesic. The nonnegative set is nonempty since total curvature is zero.
\end{proof}

\lead{The chart assumptions}
For a smooth function $A$ on $\R^2$, put
$F_E=\tfrac12\log(A+E)$ when $A+E>0$ everywhere. Within this subsection
$F_E$ denotes a logarithmic conformal factor. Define
$k_E=-\lap F_E$ and $\mathcal R_E=\{k_E\ge0\}$.
A disk chart for $D$ is a smooth map $Z=(X,Y)$ on the plane taking
$[0,1]\times[0,2\pi]$ onto $D$. It is injective with positive Jacobian on
the open rectangle, has $Z(0,t)$ constant and $Z(r,0)=Z(r,2\pi)$.
On the edge $r=1$ suppose
\[
 Z_t=v(\cos\theta,\sin\theta),\quad v>0,\qquad
 \theta'=v\big((F_E)_y\cos\theta-(F_E)_x\sin\theta\big),
 \qquad \theta(2\pi)-\theta(0)=2\pi ,
\]
where the gradient is evaluated at $Z(1,t)$. The differential equation is
the geodesic equation with Euclidean speed $v$. The center, seam and
boundary identities are required for all real values of their free
parameters. Write $\mathcal D(E)$ when every connected component of
$\mathcal R_E$ has such a chart.

\statement{chart}{}{Proposition S1 - Curvature on the periodic plane (proved)}
\begin{checked}[Curvature on the periodic plane]\label{chart}
If $E_1<E_2$, $A+E_1>0$ and $\mathcal D(E_1)$ holds, then
$\mathcal R_{E_2}$ contains no disk with a chart as above at $E_2$.
If $A$ has positive horizontal and vertical periods then
$\mathcal D(E)$ holds at most once among the accessible energies.
For the smooth examples and all sufficiently late analytic members
the unique such shift is zero.
\end{checked}
\begin{proof}
We evaluate the disk integral by computing the flux through its boundary. With $F=F_E$
and derivatives evaluated at $Z$, set
\[
 B_r=F_y X_t-F_x Y_t,\qquad B_t=F_x Y_r-F_y X_r.
\]
The mixed derivatives cancel in
$\partial_r B_r+\partial_t B_t=(-\lap F)\det DZ$. The boundary of the
parameter rectangle has image of planar area zero, so change of
variables on its interior gives the integral of $k_E$ on the whole disk.
The seam terms cancel after differentiation of the seam identity,
$B_r(0,t)=0$ and $B_r(1,t)=\theta'(t)$. Integration on the rectangle
therefore gives $\int_D k_E=2\pi$.

The comparison used above is valid pointwise in the plane. In the
notation $q=(A+E_1)/(A+E_2)$, differentiation gives
\[
 k_{E_2}=q k_{E_1}-
 \frac{(E_2-E_1)|\grad A|^2}{2(A+E_1)(A+E_2)^2}.
\]
Since $0<q<1$, any proposed higher disk $D$ lies in the lower
nonnegative set. Its connectedness puts it inside one component $C$.
Both are compact as chart images. With $q_0=\max_D q<1$ one has
$\int_D k_{E_2}\le q_0\int_C k_{E_1}<2\pi$, a contradiction.
On a period rectangle the two pairs of flux integrals cancel, so
$\int k_E=0$ there. Some point has $k_E\ge0$, ruling out a vacuous
second instance of $\mathcal D$.

For the examples at zero, \inpart{A} gives the exact nonnegative locus,
a union of closed disks separated by disjoint collars. A connected
component meeting a disk cannot leave it without meeting the adjoining
negative annulus. At a center $b_0$ use
$Z=b_0+\rho r(\cos t,\sin t)$. At the boundary the gradient of
$F_0$ is $-(Z-b_0)/\rho^2$, also for the approximants by the matching
derivatives. Thus $v=\rho$, $\theta=t+\pi/2$ satisfy the required
equation and winding. This gives $\mathcal D(0)$ and hence uniqueness.
\end{proof}
This obstruction concerns the curvature hypothesis alone. Ergodicity
away from zero requires a dynamical argument.

\subsection{Energy shift and the two physical quotients}\label{loc:II.2.2}

Write $F=\tfrac12\log A$ and $F^{[E]}=\tfrac12\log(A+E)$.
Here $A$ can also denote a fixed analytic member. We write
$V_F,U_F$ for the interactions defined from $F$ by Section~\ref{loc:II.1}.

\statement{shifts}{}{Proposition S2 - Shifted levels and measures (proved)}
\begin{checked}[Shift of levels and measures]\label{shifts}
Full access with nonzero speed holds exactly for $E>-\min A$.
For each such $E$ the two shells are regular in momentum variables.
Their sets and unnormalized microcanonical measures agree with those
at shift zero for $F^{[E]}$, with $P$ unchanged. The shifted description
gives the original forces, reflecting motion and square trajectories
at the prescribed energies.
\end{checked}
\begin{proof}
The minimum is positive and attained on a compact period cell.
The logarithm defining $F^{[E]}$ is smooth for all configurations in
the indicated range and retains the symmetries. Substitution gives
\[
 A_{F^{[E]}}=A+E,\qquad V_{F^{[E]}}=V_F-E,\qquad U_{F^{[E]}}=U_F-E .
\]
Here $A_G=\exp(2G)$. Subtracting a constant changes neither the
space derivatives nor the inward convention at the walls. Thus the
interval level $E$ becomes level zero. The square level $|P|^2/4+E$
becomes $|P|^2/4$.

In the interval, choose component momenta of magnitude $\sqrt{A+E}$
with inward signs at the walls. The differential of the energy in
momentum variables sends $v$ to $p\cdot v$, which is onto since
$|p|^2=2(A+E)>0$. In the square let $p=(p_1-p_2)/2$. The kinetic
energy is $|P|^2/4+|p|^2$ and $|p|^2=E-U_F(q_1-q_2)>0$. Choose any
direction to realize the prescribed shell. In $(P,p)$ the differential
of momentum and energy sends $(v,w)$ to
$(v,P\cdot v/2+2p\cdot w)$. First choose $v$, then choose the component
of $w$ parallel to $p$. This proves the claimed regularity also for
each fixed total momentum.

To compare the measures, take $H=c|p|^2-B(q)$ with $c>0$,
$e_\theta=(\cos\theta,\sin\theta)$ and configuration measure $\nu$.
The unnormalized measure at level $E$ is the image of
\[
 \frac{1}{2c}\one_{\{-B(q)<E\}}\dd\nu(q)\dd\theta
 \quad\text{by}\quad
 (q,\theta)\longmapsto
 \big(q,\sqrt{(B(q)+E)/c}\,e_\theta\big).
\]
Indeed $\dd H=2c r\dd r$ at fixed $q$ and the planar momentum element
is $r\dd r\dd\theta$. Both the indicator and the map are unchanged by
replacing $(B,E)$ with $(B+E,0)$. For the interval use interior
Lebesgue measure, $c=1/2$ and $B=A$. For the square the linear change
$(p_1,p_2)\mapsto(P,p)$ has absolute determinant one. Use the product
Haar base law, $c=1$, $B=-U_F(q_1-q_2)$, and assemble $P/2\pm p$ after
subtracting the center energy. This gives the two disintegrations of
\inpart{A} for the fixed interactions, including equality of the measures
at each indicated shift before normalization.

The construction of \plink{loc:A.4}{Part~A, Section~4} applies to the symmetric
$F^{[E]}$ for the flow, quotient and invariance assertions.
Rewriting its equations by the identities above gives the specified
physical motions. The energy change introduces no time rescaling between
these two mechanical descriptions.
\end{proof}

\statement{small}{}{Proposition S3 - Small invariant sets (proved)}
\begin{checked}[Small invariant sets]\label{small}
Suppose the unit geodesic flow of $g_E$ on $\T_{2\pi}^2$ has pointwise
invariant Borel sets of arbitrarily small positive geodesic volume.
For the symmetric interactions at an accessible $E$, both physical
flows are then nonergodic, for every $P$ in the square.
\end{checked}
\begin{proof}
On a torus use the mechanical Hamiltonian $H_c=c|\xi|^2-A(X)$ with
$c>0$. On $H_c=E$, put $\eta=\sqrt c\,\xi$. The unit-speed geodesic
Hamiltonian for~\eqref{metric} is
\[
 G_E=\frac{|\eta|^2}{2(A+E)},\qquad G_E=\tfrac12\ \text{on the shell}.
\]
In $(X,\eta)$ the mechanical vector field on this shell is
$2\sqrt c\,(A+E)$ times the geodesic vector field, by Hamilton's equations.
The multiplier is positive and bounded above and below. Disintegration of
$\dd X\dd\xi$ in polar momentum coordinates gives
$(2c)^{-1}\dd X\dd\theta$ at energy $E$, with $\theta$ the momentum angle.
Geodesic volume is proportional to $(A+E)\dd X\dd\theta$.
Thus arbitrarily small positive-volume invariant sets for one flow
give such sets for the other.

For the interval take $c=1/2$ on $\T_{2\pi}^2$ and fold each coordinate by
$x\mapsto\arccos(\cos x)$, reversing its momentum on reflected branches.
This is the quotient by the two coordinate reflections, with the inward
representative taken at a wall. It gives the stated specular flow and
pushes normalized volume to the interval law.

For the square first pull back to $\T_{4\pi}^2$. Use $c=2$ and adjoin
$s\in\T_\pi^2$ with $\dot s=P/2$. Put
\[
 D=\begin{pmatrix}1&1\\1&-1\end{pmatrix},\qquad
 q_{1,2}=s\pm DX/4\pmod\pi,\qquad p_{1,2}=P/2\pm D\xi .
\]
Then the momentum one-form pulls back to $P\cdot\dd s+\xi\cdot\dd X$
and $H_S=|P|^2/4+H_2$. The position homomorphism has eight sheets.
Indeed its kernel is generated by
$(\pi(1,1),\pi e_1/2)$ and $(\pi(1,-1),\pi e_2/2)$ in $(X,s)$,
where $e_i$ are the coordinate vectors. Each has order four and their
squares agree. These translations commute with the product flow.
The map pushes normalized Haar to normalized Haar, and $D$ acts on
angles by $\theta\mapsto\pi/4-\theta$. The resulting measure is precisely
the square law, also obtained by disintegrating in $P$ and the polar
coordinates of $(p_1-p_2)/2$.

To implement the quotient step, work first on the side-$2\pi$
position and angle space with flat volume $m$. Let $B$ be one of
the geodesic sets. In the interval take the union of the four inverse
images of $B$ under the reflection group, including the identity.
In the square both half-period displacements agree modulo $2\pi$.
Take $B$ together with its inverse image by that half-period
translation. Each union is invariant since the symmetries commute
with the flow. Pointwise invariance passes through the time change.

In either case $m$ of the union is bounded by the value at $B$ of
the sum of the corresponding pushforwards of $m$. This finite measure
is absolutely continuous with respect to geodesic volume. We can
therefore choose $B$ small enough to make that bound strictly less than
the total flat volume, retaining positive flat volume. In the square
pull the union back to the side-$4\pi$ cover and take its product with
the whole center torus. This preserves positivity on both sides.

Membership now agrees under every generator and hence under the
generated equivalence relation. The preimage of the image in the
quotient is exactly the saturated set. Thus the image is measurable
for the quotient measure and is invariant. Under the physical
measure isomorphisms of Part~A it has probability strictly between
zero and one. Proposition~\ref{shifts} transfers the assertion to the
unshifted interactions.
\end{proof}

\subsection{Trapping for the smooth model}\label{loc:II.2.3}

\statement{smoothtrap}{}{Theorem S4 - The smooth negative range (proved)}
\begin{checkedthm}[The smooth negative range]\label{smoothtrap}
For every smooth member of the construction and every $-\min A<E<0$,
there are jointly measurable, probability-preserving physical flows
with an invariant set of probability strictly between zero and one in
the reflecting interval and in the square at each $P$. They satisfy
the equations for the original interactions. Almost every reflecting
trajectory has only finitely many wall contacts in any compact time
interval, all single and transverse.
\end{checkedthm}
\begin{proof}
Define on the radial region~\eqref{cap}
\begin{equation}\label{profile}
 F_E(y)=y(A_0(y)+E),\qquad
 F'_E(y)=E+\frac{A_0(y)}{(y+a)^2}(y-a)^2 .
\end{equation}
In polar coordinates $(r,\alpha)$ let $p_r,\beta$ be the geodesic
momenta. The angular momentum $\beta$ is conserved in this region and
\begin{equation}\label{shell}
 r^2p_r^2+\beta^2=F_E(r^2).
\end{equation}
Put $A_b=A_0(a)$ and $s=r^2/a$. In these coordinates the profile is
$F_E(as)$ with derivative $aE<0$ at $s=1$. Thus there is an $s_0$
strictly between zero and one with $F_E(as_0)>F_E(a)>0$.

\lead{The open set}
For each lifted center $b_0=(b_x,b_y)$ define
\[
 J_{b_0}^2(X,\theta)
 =(A(X)+E)\big((x-b_x)\sin\theta-(y-b_y)\cos\theta\big)^2 .
\]
This is $\beta^2$ on the geodesic shell. Use the union over all centers
of the states satisfying
\[
      |X-b_0|^2<a,\qquad J_{b_0}^2>F_E(a).
\]
Both inequalities are strict. At $X=b_0+(\sqrt{as_0},0)$ and
$\theta=\pi/2$ the squared momentum attains $F_E(as_0)$,
so the set is nonempty. On the boundary $r^2=a$ the square
of the cross product with the unit direction is at most $a$, whence
$J_{b_0}^2\le F_E(a)$.

\lead{All times}
For either mechanical clock put $k=\sqrt c$ and let $\xi$ be the
canonical momentum. Then $J_{b_0}^2$ equals the square of
$k((x-b_x)\xi_y-(y-b_y)\xi_x)$. Its derivative is zero in the disk.
Indeed $\dot X=2c\xi$ contributes zero to the cross product, while
$\dot\xi=\grad A$ is radial. For an initial state in the open set,
fix a witnessing center and consider the times at which $r^2\le a$
and the squared momentum still equals its initial value. This set
of times is closed by continuity. The boundary inequality makes
$r^2<a$ at all such times. Local conservation in the interior thus
makes the set open as well. It contains zero, hence equals $\R$.
Applying this argument from any time and using the flow inverse gives
pointwise invariance in both directions.

\lead{The two physical events}
Both reflections permute the lattice of centers and reverse the sign
of the corresponding cross product. Squaring removes that sign.
The shifts $\pi(1,\pm1)$ reindex the same lattice. Thus the open set
already respects every identification on the two covers. It has
positive flat volume there, and its complement contains a nonempty
open set over the exterior near the origin. In the square take all
center positions. The last step of Proposition~\ref{small} applies
directly to these events.
Here no sequence of shrinking sets is needed.

Finally we use the flows of Part~A for $F^{[E]}$ and the shell identities of
Proposition~\ref{shifts}. In the interval the unfolded grazing and
simultaneous-contact states lie in countably many lines. Their
flow sweeps have zero three-dimensional volume. Outside this exceptional
set an accumulation of contacts on a compact time interval would force
a zero normal speed by differentiation of the unfolded position. The
square lift has center speed $P/2$ at every time. This completes the
physical conclusion.
\end{proof}

\lead{The radial argument for Corollary~\ref{other}}
For the geodesic statement alone, one embedded disk suffices. Select
a closed interval of positive length strictly between $F_E(a)$ and
$F_E(as_0)$ and restrict $\beta^2$ to this interval inside the disk.
The boundary argument gives invariance, and strict inequalities at
the chosen radius give positive volume. Shrinking the interval to a
point makes its volume tend to zero by integration in the angle,
since at any fixed $r>0$ the angular momentum is a nonconstant
sinusoid. Here we have used the hypotheses of Corollary~\ref{other}.

\subsection{An elliptic orbit throughout the negative range}\label{loc:II.2.4}

We now use estimates that survive analytic approximation. Allow
$A$ to denote either the smooth factor or one of its sufficiently late
analytic approximants. Write $F=\tfrac12\log A$, $G=F^{[E]}$,
$o=(\pi,0)$ and $A_b=A_0(a)$ for the common boundary value.
In units of length $\rho$ and geodesic time $\ell=\rho\sqrt{A_b}$ put
\[
 Z=(X-o)/\rho,\quad S=|Z|^2,\quad H=A/A_b,\quad
 \delta=E/A_b,\quad v=(H+\delta)^{-1/2},\quad
 \omega=\frac{H}{H+\delta}.
\]
All gradients in $Z$ below refer to composition with $X=o+\rho Z$.
A dot in this subsection denotes differentiation in the new time
$\tau$, so geodesic time equals $\ell\tau$.

\statement{negativeEll}{}{Theorem S5 - Negative elliptic return (proved)}
\begin{checkedthm}[Negative elliptic return]\label{negativeEll}
For all sufficiently small scales and every sufficiently late fixed
approximant, as well as for the smooth member, let $-\min A<E<0$
and $b=\sqrt{-E/A_b}$. There is an orbit returning to its lifted
position with heading increased by $2\pi$. Its period in scaled units
and its transverse derivative $L$ satisfy
\[
 \frac\pi{10}\le T\le256,\qquad \det L=1,\qquad
 1<\operatorname{tr}L<2,\qquad
 \frac{bT^2}{800}\le 2-\operatorname{tr}L\le4000bT^2 .
\]
The two mechanical clocks give the same reduced derivative. The interval
path is periodic. In the square the relative path is periodic and each
lifted particle advances by $sP/2$ over a relative period $s$.
\end{checkedthm}
\begin{proof}
\lead{Bounds uniform in the shift}
For small enough $\e$ we have $A_b>2\cdot10^{24}$.
Indeed the value at $o$ is $\exp(2) A_b$ by~\eqref{cap}, and the smooth
cap height tends to infinity. At $(\pi/2,\pi/2)$ the smooth factor equals
one, and by convergence the approximants eventually have value at most
two. Thus accessibility gives $E>-2$ and $0<b\le10^{-12}$. The smallness
is uniform throughout the required negative interval.

On $3/4\le S\le1$ let $d=1+Z\cdot\nabla_Z F$.
We shall use the following bounds.
\begin{align*}
 \tfrac12\le H\le2,\qquad
 \frac{(S-1)^2}{10}&\le d\le2(S-1)^2,\\
 \left\|\nabla_Z F+\frac{4Z}{(1+S)^2}\right\|_\infty
 &\le\frac1{100},\qquad
 \left|\Delta_ZF-\frac{8(S-1)}{(1+S)^3}\right|
 \le\frac{|S-1|}{100}.
\end{align*}
For the radial member substitute~\eqref{cap}, which gives
$d=(1-S)^2/(1+S)^2$. For the analytic members the error and its
derivatives vanish to the specified orders at the circle.
In the fixed collar the bounds for the log factor in \inpart{A} make the
first-derivative error at most $|S-1|^2/100$ in each original
coordinate, and the Laplacian error at most $|S-1|/100$.
Scaling multiplies these errors by $\rho$ and $\rho^2$, respectively,
both at most one. Taking the dot product gives the displayed bounds
for $d$. The log factor differs by at most $1/100$ from
$C+2/(1+S)$, which gives the bounds for $H$ by exponentiation.

\lead{Equations of the shot}
Write $e_\theta=(\cos\theta,\sin\theta)$ and put
$m=Z\cdot e_\theta/v$, $\sigma=Z_1\sin\theta-Z_2\cos\theta$.
For either sign of $\delta$ with $|\delta|\le b^2$ and $b\le1/100$,
the collar bounds give $1/2\le v,\omega\le2$. The geodesic equations
in the scaled variables are
\begin{align*}
 \dot Z&=v e_\theta, &
 \dot\theta&=v\omega\,\nabla_Z F\cdot e_\theta^\perp,\\
 \dot S&=2v^2m, &
 \dot m&=1+Z\cdot\nabla_Z G=\frac{Hd+\delta}{H+\delta}.
\end{align*}
Indeed $\nabla_ZG=\omega\nabla_ZF$. Differentiating $m$, the term from
$v^{-1}$ supplies the component of $\nabla_ZG$ parallel to $e_\theta$
and the angle derivative supplies its perpendicular component.
In particular $|\dot m|\le4((1-S)^2+b^2)$. For $\delta=-b^2$ the
numerator is negative when $|1-S|\le b/4$ and positive when
$1-S\ge8b$.

\lead{A half turn}
Start at $Z=(\sqrt{1-u},0)$, $\theta=\pi/2$,
$u\in[b/8,10b]$. Then $m(0)=0$ and $\sigma(0)>0$.
While $b/16\le1-S\le11b$, the equations give
\[
 |\dot m|\le500b^2,\quad |m(\tau)|\le500b^2\tau,\quad
 |S(\tau)-S(0)|\le4000b^2\tau^2 .
\]
For $0\le\tau\le128$ the last bound is strictly below $b/16$.
At a first exit from this band the same inequality would still hold,
an impossibility. Also $|m|\le1/4$. The identity
$\sigma^2+(vm)^2=S$ keeps $|\sigma|>1/2$, and the positive initial
sign persists. The gradient bound now gives
$1/8\le\nabla_ZF\cdot e_\theta^\perp\le5$ since its radial
approximation contributes $4\sigma/(1+S)^2$. Hence
$1/32\le\dot\theta\le20$.

Each shot reaches $3\pi/2$ exactly once in $[0,128]$.
The graph of these hits is compact by joint continuity on the
compact parameter rectangle. The projections of the subsets where
$m\le0$ and $m\ge0$ are closed and cover the parameter interval.
For $u=b/8$ the entire shot has $|1-S|<b/4$, while at $u=10b$ it
has $1-S>8b$. The signs of $\dot m$ place the two endpoints in the
respective projections. Connectedness and uniqueness of the hit give
a shot with $m=0$ at the hit. At that heading $m=-Z_2/v$, so this
point lies on the horizontal axis.

Reflection with time reversal acts on the lift as
$(x,y,\theta)\mapsto(x,-y,3\pi-\theta)$. The evenness of $G$ in
$y$ makes this a reversing symmetry and the hit is fixed by it.
Uniqueness therefore gives the second half of a closed orbit in the
same band, with final heading $5\pi/2$. Doubling the hitting time
and using $\dot\theta\le20$ gives the bounds for $T$.

\lead{Curvature and the return derivative}
Write $k=\ell^2 K_{g_E}$ along this orbit. Differentiating the shifted
log factor yields
\[
 (H+\delta)k=\omega(-\Delta_Z F)
          +2\omega(\omega-1)|\nabla_Z F|^2 .
\]
On the band, $b/32\le-\Delta_Z F\le100b$,
$|\nabla_Z F|^2\le50$, $0\le\omega-1\le4b^2$ and
$1/4\le H+\delta\le3$. Substitution gives
$b/200\le k\le1000b$.
Also $4000bT^2<1$.

Let $C,U$ solve $y''+ky=0$ with respective data $(1,0)$ and $(0,1)$.
As long as $|C-1|\le1/2$, integration gives
$|C'|\le2000bT$ and $|C-1|\le2000bT^2<1/2$.
The same first-exit proof, using $|U|\le2T$ while
$|U'-1|\le1/2$, gives $|U'-1|\le2000bT^2$.
Consequently $C\ge1/2$ and $U\ge0$, so $C''\le-b/400$
and $U''\le0$. In particular
\[
 1-2000bT^2\le C(T)\le1-bT^2/800,\qquad
 1-2000bT^2\le U'(T)\le1 .
\]
The Wronskian is one. Adding the two diagonal estimates gives the asserted trace bounds.

To identify this matrix with the transverse differential we use the Jacobi frame.
In unscaled geodesic time the normal displacement and its derivative
for a variation $(\xi,\eta)$ of position and angle are
\[
 J=e^G e_\theta^\perp\cdot\xi,\qquad
 R=\eta+G_x\xi_y-G_y\xi_x .
\]
The variational equations of Part~A give $J'=R$, $R'=-K_{g_E}J$.
At each end of the lifted return this frame is the same. Time scaling
replaces $(J,R)$ by $(J,\ell R)$, a fixed conjugacy.
The trace and determinant computed above are therefore those of
the derivative of the return map.

\lead{The clocks}
If $\Phi$ is geodesic time and $\Psi$ a mechanical flow, then
$\Psi_s p=\Phi_{\alpha(p,s)}p$, where
$\partial_s\alpha=2\sqrt c\,(A+E)(\Psi_s p)$. Its positive lower
bound gives a mechanical time for the prescribed geodesic period.
To differentiate in $p$, apply a fixed linear functional taking the
value one on the geodesic vector at the terminal point to both sides.
The implicit time derivative in this scalar equation is one there.
The elapsed time is continuous by its integral formula, so the local
implicit solution gives its variation. The chain rule adds only a
multiple of the terminal flow vector to the geodesic variation.
Both $J$ and $R$ annihilate that vector. Folding gives a periodic
interval path, and adding the square center motion gives precisely
the stated drift.
\end{proof}

The eigenvalues of $L$ are a complex conjugate pair of modulus one.
For trace $r\in(1,2)$ the roots of $z^2-rz+1$ avoid roots of unity of
orders through six. Indeed the primitive orders $1,2,3,4,6$ require traces
$2,-2,-1,0,1$, respectively, while order five requires $r^2+r-1=0$.
For analytic members we can write the return as an
analytic area-preserving germ in suitable coordinates. In \inpart{IIb}
the six exclusions give polynomial confinement of order four and a
correlation obstruction on the reduced torus. Neither estimate
provides a fixed positive-area set trapped for all time.

\Needspace{6.5\baselineskip}
\subsection{A positive-energy passage through the old circle}\label{loc:II.2.5}

\statement{scattering}{}{Proposition S6 - Scattering angles (proved)}
\begin{checked}[Range of scattering angles]\label{scattering}
For the same models let $0<E\le A_b/10^4$ and $b=\sqrt{E/A_b}$.
Every $x\in(0,1/(512\sqrt b)]$ occurs in a passage with headings
$\pi/2-x$ and $\pi/2+x$ at $S=1$. The intermediate path has $S<1$
and its turn has $S=1-u$, $0<u\le b/4$. The half duration $T$ in
the scaled time of Theorem~\ref{negativeEll} satisfies
\[
 \frac{x}{20}\le T\le32x,\qquad
 \frac{b^2T^2}{12}\le u\le64b^2T^2 .
\]
A passage at $u=b/4$ has
$1/(16\sqrt b)\le T\le2/\sqrt b$ and
$1/(512\sqrt b)\le x\le40/\sqrt b$.
\end{checked}
\begin{proof}
Start the same tangent shots, now with $0\le u\le b/4$ and
$\delta=b^2$. While $3/4\le S\le1$, $\dot m\ge b^2/3$, giving
$m\ge b^2\tau/3$ and $S\ge1-u+b^2\tau^2/12$. This prevents exit
through the inner edge. Up to the first hit of $S=1$ it also gives
$1-S\le b$, whence $|\dot m|\le8b^2$. Thus
$|m|\le8b^2\tau$ and $S\le1-u+64b^2\tau^2$.
The lower bound forces a hit by $2/\sqrt b$, and strict radial increase
gives uniqueness among hits with the whole preceding segment inside.
At $u=0$ the time is zero.

The graph of this time is compact. It is defined in a compact rectangle
by $S(T)=1$ and the closed conditions $S(rT)\le1$ for every
$r\in[0,1]$. Projection onto the $u$-interval is a continuous
bijection from a compact space to a Hausdorff space, so its inverse
is continuous. The heading gain is therefore continuous in $u$.
The bound $|m|\le16b^{3/2}<1/4$ up to the hit gives the same positive
spin and angle estimates as before, hence $T/32\le x\le20T$.
At the hit the radial inequalities give the asserted bounds on $u$.
Taking $u=b/4$ gives the stated interval for $T$ and $x$, so the
intermediate value theorem supplies every prescribed gain.
Reflection in $y=0$ with time reversal sends $\theta$ to $\pi-\theta$
and supplies the incoming half. The endpoint radial momenta are
opposite, with outgoing value in $[b^2T/3,8b^2T]$. Their squared
angular momenta agree by symmetry even in a nonradial analytic member.
\end{proof}

\subsection{An elliptic channel at high energy}\label{loc:II.2.6}

\statement{channel}{}{Proposition S7 - The straight closed geodesic (proved)}
\begin{checked}[The straight channel]\label{channel}
For each of the smooth and sufficiently late analytic interactions
there is $C_0>0$ such that $E>4C_0(2\pi)^2$ gives a lifted return
with displacement $(2\pi,-2\pi)$ and fixed heading $-\pi/4$.
In the mechanical clock $c=1$ its time $T$ satisfies
$0<T\le2\pi/\sqrt E$. In either physical clock the reduced derivative
$L$ has determinant one, $1<\operatorname{tr} L<2$ and
$2-\operatorname{tr}L\le4C_0T^2$.
\end{checked}
\begin{proof}
Use coordinates $z=(x+y)/2$, $w=(x-y)/2$ on the lifted plane.
For $c=1$ their accelerations are $-U_z$ and $-U_w$.
At $z=\pi/2$, periodicity and reflection give
$U_z=U_{zw}=0$. The one-sided derivative of $U_z$ there is
nonnegative since $U_z(z,w)<0$ for $0<z<\pi/2$, using periodicity
in $w$. Thus $h(w)=U_{zz}(\pi/2,w)\ge0$.
The diagonal identity $V(z,z)=0$ gives $U(z,0)=2W(z)$ and
$h(0)=2/3$. Continuity and periodicity give a positive upper bound
$C_0$ for $h$.

Start on the line $z=\pi/2$, $w=0$ with the stated heading. Uniqueness
keeps the orbit on this line, and energy gives
$\dot w=\sqrt{2(E-U(\pi/2,w))}\ge\sqrt E$. The first crossing
of $w=2\pi$ gives the asserted time and displacement.
For an infinitesimal variation $a=\delta z$ the mixed derivative
vanishes on the line, so
\[
          \ddot a+h(w(t))a=0 .
\]
These are the actual transverse coordinates. Along the line the
variation of $\dot z=\exp(G)(\cos\theta+\sin\theta)$ equals
$\dot w\,\delta\theta$. A displacement $(a,a)$ in $(x,y)$ and
an angle variation $d/\dot w(0)$ initialize the data $(a,d)$.
The same frame works at the terminal point by periodicity.

Since $4C_0T^2<1$, integration of the scalar equation gives
\[
 \sup|a|\le |a(0)|+T|\dot a(0)|+C_0T^2\sup|a|
           \le |a(0)|+T|\dot a(0)|+\tfrac14\sup|a|,
\]
where the supremum is over $[0,T]$. Thus
$\sup|a|\le2(|a(0)|+T|\dot a(0)|)$. For data $(1,0)$ the value
of $a$ stays at least $1-2C_0T^2>0$. Its derivative decreases
strictly at the start and remains nonpositive, giving $a(T)<1$.
For data $(0,1)$ the derivative stays at least $1-2C_0T^2>0$,
so the solution is nonnegative and its derivative is at most one.
Adding the two diagonal bounds gives the stated trace estimate.
The determinant is one by the Wronskian identity.

Changing from $c=1$ to $c=k^2$ multiplies the vector field by $k$.
The maps at times $T$ and $T/k$ therefore agree, including their
derivatives. The displacement vanishes after interval folding. The
lifted square relative displacement is $(0,2\pi)$, with periodic
relative momentum. Reconstructing the particles adds their center
motion. This is a reduced return for every total momentum.
\end{proof}

\subsection{The exterior shooting interval for Part~IIb}\label{loc:II.2.7}

The positive passages of Proposition~\ref{scattering} have a specified
angle change inside the disk. To close a geodesic, the exterior path
must also meet a symmetry section. For this purpose launch the rays
\[
       p(q)=(\pi/2+q,\pi/2+q,-\pi/4)
\]
normal to the diagonal. Measure $S$ from $o=(\pi,0)$ as in
Theorem~\ref{negativeEll}.

\statement{bracket}{}{Proposition S8 - Initial conditions on a diagonal (proved)}
\begin{checked}[A fixed interval of initial conditions]\label{bracket}
There are a compact interval $[q_-,q_+]$ of positive length, a time
$r_0>0$ and positive constants $B,C_1$ with the following property.
For the smooth model and all sufficiently late analytic approximants
at every sufficiently small positive $E$, the rays at time $r_0$
point inward in the collar $1<S<1+\min(1/100,a/16)$ with
$|\theta|<C_1$. Each has a transverse first radial turn after $r_0$.
Its heading $\phi(E,q)$ is continuous in the two variables and at
the endpoints has absolute value below $B$. For $b=\sqrt{E/A_b}$,
the two endpoint turning radii satisfy
\[
 S_{\min}(q_-)<1-b/4,\qquad S_{\min}(q_+)>1 .
\]
The maximum $\mathcal P(E)=\max_{[q_-,q_+]}|\phi(E,q)|$
is continuous for positive $E$ in this range and satisfies
$\mathcal P(E)+C_1\ge1/(512\sqrt b)$.
\end{checked}
\begin{proof}
\lead{The starting ray and the rim}
Use the smooth unshifted geodesic flow, with its original time.
In the radial collar write
\[
 L=\sqrt A\,(y\cos\theta-(x-\pi)\sin\theta),\qquad
 N=\sqrt A\,((x-\pi)\cos\theta+y\sin\theta).
\]
Here $L$ is clockwise angular momentum, $N=\ell m$ and
$L^2+N^2=F_0(aS)$ in the notation of~\eqref{profile}.
Use $s_*=1+\min(1/2,a/16)/64$ and let $W_*^2=F_0(as_*)$,
$W_*>0$. Strict growth of $F_0$ gives $W_*>\ell$.
The ray $p(0)$ travels on the straight line of
Proposition~\ref{channel} towards $o$ and hits $S=s_*$ at a finite
time $t_0$ with $L=0$, $N<0$. Until then the path is outside all
closed disks, by the explicit line and the center lattice.

\lead{Continuation}
Set $g=(\ell+W_*)/2$, $n_*=\sqrt{W_*^2-g^2}$,
$h_*=(1-s_*)^2/(1+s_*)^2$, $D=1+g/n_*$ and $K_*=2D/h_*$.
Consider pairs $(q,t)$ with $0\le q\le\pi$ that hit $S=s_*$
at $0\le t\le t_0+K_*L$ with $0\le L\le g$, $N\le0$ and
nonpositive curvature along the whole preceding ray.
These closed conditions define a compact set since
$t\le t_0+K_*g$. Every such hit has $N\le-n_*<0$. In fact the
curvature is strictly negative on each preceding segment including
its endpoints. An interior contact with a boundary circle would be
tangent, by the minimum of the distance to the corresponding center.
Uniqueness would force the entire ray onto the circle, contradicting
the initial point on the diagonal. Strict negativity persists locally
by compactness of the time interval.

Vary $q$ at fixed time. The initially normal variation has no
longitudinal part and has $J(0)>0$, $R(0)=0$ by exchange symmetry
on the diagonal. The Jacobi equation on the exterior keeps $J>0$,
$R\ge0$. At the rim direct differentiation gives
\[
 \partial_q L=h_*J-NR\ge h_*J,\qquad
 \left.\frac{\mathrm d}{\mathrm dx}S(x,t+u(x-q))\right|_{x=q}
       =\frac{2(Nu+LJ)}{aA} .
\]
Here $S(x,t')$ denotes the radius variable reached by label $x$ at
time $t'$. The first identity also holds for the moving hit since
$L$ is locally constant along each ray in this collar.

For $u=-DJ$ and $u=DJ$ the latter derivatives have opposite strict
signs. Hence for $x>q$ sufficiently close there is a unique nearby
crossing between those two time bounds, since $S$ decreases in time
there. The crossing graph is connected by continuity. The increase
in $K_*L$ is strictly greater than $DJ(x-q)$ for $x$ sufficiently
close, so this extension respects the time bound, even if it was
initially an equality. As long as $L<g$ continuation to the right
is possible. The endpoint $q=\pi$ cannot occur since that ray is the
translate of $p(0)$ by $(\pi,\pi)$ and its line misses this rim.
Maximize $q$ on the compact connected component of $(0,t_0)$.
The extension argument forces $L=g$ there. Connectedness gives an
intermediate shot with $L=\ell$. This proves the assertions on existence and
on the derivative at the hit.

\lead{A common time}
Fix the time $r_0$ of that last shot with $L=\ell$.
At this fixed time the derivative $\partial_q L$ is positive.
A small closed interval about the label thus has positive endpoint
momenta straddling $\ell$ and lies in the open incoming collar with
bounded heading and strictly negative curvature up to $r_0$.
Its two endpoints turn in finite time. Indeed while inbound,
$\dot m-\dot S=d-2v^2m$ in scaled time is nonnegative and could vanish
only at $m=0$, $S=1$. At either endpoint the conserved value of $L^2$
excludes that state. Compactness of the closed inbound region at the
given $L$ yields a positive lower bound. Indefinite inward motion would
make $m-S$ positive, a contradiction. At a turn $F_0(aS)=L^2$
and $\dot m=d>0$, so the endpoint turns are transverse and on
opposite sides of $S=1$. This gives the bracket required at zero.

\lead{Passage to shifted metrics}
The finite entrance segment varies continuously with the vector field
and initial condition. The inward inequalities are strict on a compact
set, so persist for all sufficiently late approximants and small shifts.
The bound $d\ge0$ on the entire enlarged disk follows from the radial
profile and the analytic error bounds in \inpart{A}. For $E>0$ the expression
$(Hd+\delta)/(H+\delta)$ has a positive minimum on that disk for each
fixed shift. Inbound motion cannot leave the disk before $m=0$, hence
every shot reaches that value in finite time and crosses transversally.
For either endpoint at zero the strictly negative values up to a time
just before the turn and a positive value just after it persist under
perturbation. These inequalities trap the first turning time between
arbitrarily close bounds. The endpoint radii therefore remain on the
stated sides of $1-b/4$ and $1$, with uniformly bounded headings.
The same reasoning at any positive shift gives joint continuity.
Maximization on a fixed compact interval gives continuity of
$\mathcal P$ without requiring a continuous maximizing label.

For an intermediate turn with $S=1-b/4$, let $T$ be the scaled time
from the chosen entrance to that turn. On the way in, $S$ lies between
$1-b/4$ and $1.01$. The estimates of Theorem~\ref{negativeEll} on the
slightly enlarged collar give $\dot m\le v^2/100$. Thus
$S/100-m^2$ is nonincreasing by differentiation, which bounds
$|m|\le1/4$ using $m(T)=0$. The heading derivative has constant sign
and magnitude at least $1/32$, by the spin identity and the two
possible orientations. From the last crossing $S=1$ to the turn,
$|\dot m|\le8b^2$. Integrating back from $m(T)=0$ bounds the change of
$S$ by $64b^2T^2$, so $T\ge1/(16\sqrt b)$. Subtracting the bounded
entrance heading proves the claimed lower bound.
\end{proof}

\lead{Closing the shot}
At $|\phi|=\pi/2+j\pi$ the conditions $m=0$ and $\cos\phi=0$
imply $y=0$. Reflection with time reversal at the turn and interchange
with time reversal at launch have the respective lifted actions
\[
 (x,y,\theta)\mapsto(x,-y,2\phi-\theta),\qquad
 (x,y,\theta)\mapsto(y,x,-\pi/2-\theta).
\]
Their composition advances the orbit by twice the launch-to-turn
duration. Its fourth power fixes position and adds $8\phi+2\pi$ to
the heading, namely $(4j+3)2\pi$ or $-(4j+1)2\pi$.

\inpart{IIb} continues this construction through the winding counts,
window widths, nonlinear returns and statistical estimates.

\section{The twist coefficient below zero}\label{loc:II.3}

In Sections~\ref{loc:II.3}--\ref{loc:II.8} we discuss what is needed to deduce trapping from ellipticity. Theorem~\ref{negativeEll} and Proposition~\ref{channel} leave two questions. Does the return have a nonzero twist coefficient, and can we apply an invariant curve theorem to it? The following treatment of these questions goes beyond the formal results of Section~\ref{loc:II.2}.

The angular momentum argument uses exact radial symmetry. For analytic
approximants we use a return map that is close to the identity and whose
leading Hamiltonian is a cubic oscillator. A second such oscillator will
appear in the proof for positive energies.

\subsection{A twist criterion near the identity}\label{loc:II.3.1}

We use Moser's invariant curve theorem in its local elliptic form
\cite{JZ,Moser,MoserBook}. For a smooth area-preserving local diffeomorphism
with an elliptic fixed point, let $\mu,\bar\mu$ be the multipliers. If
$\mu^j\ne1$ for $1\le j\le4$ and the first Birkhoff twist coefficient is
nonzero, there are invariant Jordan curves surrounding the point
arbitrarily close to it. Here the twist is the linear coefficient in the
rotation angle as a function of action in the cubic normal form. Its
nonvanishing is independent of the normalization of action.

\statement{osc}{\noproof}{Lemma 4 - Cubic twist criterion (not proved)}
\begin{lemma}\label{osc}
Let $T_h$ be smooth area-preserving local diffeomorphisms of a plane,
for small $h>0$, with
\[
 T_h=\Id+h X_K+O(h^2),\qquad X_K=(K_p,-K_q),
\]
in $C^3$ near an equilibrium of $K$. Suppose that, after translation,
an optional change of overall sign of $K$, and a linear symplectic
change of variables, its terms of degrees two through four are
\begin{equation}\label{oscform}
 \omega I+gq^3,\qquad I=(q^2+p^2)/2,\quad \omega>0,\quad g\ne0 .
\end{equation}
For all small $h>0$ the map has a nearby elliptic fixed point satisfying
the stated nonresonance and twist conditions.
\end{lemma}
\scope{The normal form and its use in the twist argument have not been formalized. The approximate integrals in \inpart{IIb} require no assertion of nonzero twist.}
\begin{proof}
The zero of $X_K$ is simple. The displacement $(T_h-\Id)/h$ tends to
$X_K$ in $C^1$, so it has a nearby zero converging to the equilibrium,
by stability of a simple zero. Translate that fixed point to zero.

We first represent the third jet of the translated map by the time-$h$
jet of an autonomous polynomial Hamiltonian $K_h$ of degrees two through
four. To see the required local parametrization, write $(q',p')$ for the
image of $(q,p)$ under a symplectic map fixing zero near the identity.
Use $(q,p')$ as variables. The form $p\dd q+q'\dd p'$ is closed and hence
has a primitive $qp'+S(q,p')$. The relations
\[
 p=p'+S_q,\qquad q'=q+S_{p'}
\]
determine the third jet bijectively and smoothly from the terms of
degrees two through four in $S$. Conversely these terms can be arbitrary
near zero by the implicit function theorem. In these coordinates the
map from polynomials of degrees two through four to the third jets of
their time-one Hamiltonian maps has derivative the identity at the
zero polynomial, by Hamilton's equations. The inverse function theorem
in this finite-dimensional space gives the representation, dividing the
resulting polynomial by $h$. The first-order expansion of $T_h$ gives
coefficientwise convergence of $K_h$ to the corresponding Taylor terms
of $K$ at the limiting equilibrium. In particular this argument needs no
embedding of the full map in an autonomous flow.

After the same choice of sign, the quadratic part remains definite.
The coefficient of $I^2$ in Hamiltonian normal form depends continuously
on the polynomial coefficients here. Indeed the positive quadratic
part can be reduced continuously to $\omega_h I$ by a linear symplectic
change. At degrees three and four the homological equations eliminate
the nonconstant angular Fourier modes by division by $i k\omega_h$ for
nonzero mode $k$, up to the sign convention for angle. The only remaining
term at these degrees is a multiple of $I^2$.

For~\eqref{oscform} we compute that multiple from the enclosed area.
For small positive energy $e$ put $t=e/\omega$, and use
$q=\sqrt{2I}\cos\theta$. Solving the energy equation gives
\[
 I=t-c(\theta)t^{3/2}+\tfrac32 c(\theta)^2 t^2+O(t^{5/2}),
 \qquad c(\theta)=2^{3/2}g\cos^3\theta/\omega .
\]
The action is the angular mean of $I$, equal to the area divided by
$2\pi$. Since the mean of $\cos^6\theta$ is $5/16$, inversion gives
the energy as a function of action $J$,
\[
 e=\omega J-\frac{15g^2}{4\omega}J^2+O(J^{5/2}).
\]
Canonical normalization preserves this area, so the coefficient just
computed is the normal-form coefficient. It is nonzero and remains so for
$K_h$, allowing for the possible sign. The linearized time-$h$ multipliers
are $\exp(\pm i h\omega_h)$ with $\omega_h\to\omega>0$, so orders one
through four are avoided. In normal coordinates the angle derivative in
action is, up to sign, twice $h$ times the quadratic action coefficient.
It is determined by the third jet of the map and is therefore nonzero
for $T_h$.
\end{proof}

\lead{Using the invariant curves}
For a smooth local return on a transverse section, each sufficiently
small invariant Jordan curve bounds an invariant closed disk. Local
invertibility on a neighborhood containing that disk and the fixed
point in the interior give equality of its image with the disk.
This passage from curves to disks is outside the formal proof.

\formalnote{The next implication has been formalized. Under the local
flow-box and return-time hypotheses, arbitrarily small compact invariant
neighborhoods in the section imply nonergodicity of the physical flow.}
To see the precise transfer, let $\sigma$ be a continuous local section,
$R$ the return, and $\tau$ its positive return time, continuous at the
marked point. Choose $0<\delta<T$ bounding $\tau$ from below and above
on a neighborhood of that point. Take a compact neighborhood $D$
inside this one with $R(D)=D$. Sweep $\sigma(D)$ through the common
time interval $[0,T]$. Under a time increment $|s|\le\delta$, a
representative going past $T$ may be replaced by its next return,
subtracting $\tau$. For one going below zero, take a preimage under
$R$ and add its return time. In either case the new time lies in $[0,T]$.
This proves invariance at all times by finite subdivision. The compact
sweep contains a neighborhood by the local flow box. A single orbit
has volume zero by the smooth parametrization. Given an open set of
arbitrarily small volume containing that orbit, compactness of $[0,T]$
and continuity allow the initial neighborhood to be chosen so the
whole sweep lies in the open set. Proposition~\ref{small} applies.
The chosen return need not be the first hit.

\subsection{A local calculation using only the circle jet}\label{loc:II.3.2}

Set
\[
 \beta_*=\sqrt{F_0(a)},\qquad
 \kappa=\frac{A_0(a)}{4a^2},\qquad c_3=\frac{(2\rho)^3\kappa}{3}.
\]
By~\eqref{profile}, $F_0(y)=\beta_*^2+\kappa(y-a)^3/3+O((y-a)^4)$.
Thus each fixed sufficiently late $\widehat A=A_n$ has, uniformly in
polar angle,
\begin{equation}\label{cubic}
 r^2\widehat A(r,\alpha)
 =\beta_*^2+c_3(r-\rho)^3+(r-\rho)^4 L(r,\alpha)
\end{equation}
with a smooth $L$. Work on the positive angular branch of the geodesic
shell of $(\widehat A+E)|dX|^2$. The angle $\alpha$ increases and serves
as time. The corresponding Hamiltonian in the radial pair $(r,p_r)$ is
\[
 \mathcal H=-p_\alpha
 =-\sqrt{r^2(\widehat A+E)-r^2p_r^2}.
\]
Indeed implicit differentiation of $G_E=1/2$ for $p_\alpha$ divides
Hamilton's equations by $\dot\alpha=\partial_{p_\alpha}G_E>0$.

Put $E=-h^4$, $r=\rho+h^2 Q$, $p_r=h^3 P_0$. On bounded sets in the
new variables the canonical area scales by $h^5$ and
\begin{align*}
 \mathcal H&=-\sqrt{\beta_*^2-\rho^2 h^4}
                 +h^6 K(Q,P_0)+O(h^8),\\
 K(Q,P_0)&=\frac{\rho^2 P_0^2+2\rho Q-c_3Q^3}{2\beta_*}.
\end{align*}
The remainder has the stated bound in every fixed derivative order by
the smooth factorization~\eqref{cubic}. The vector field in angle time
is therefore $h X_K+O(h^3)$. Solutions starting in a fixed bounded
neighborhood stay in a slightly larger one for one turn when $h$ is
small. Integrating the equations and their variations gives the return
$\Id+2\pi h X_K+O(h^2)$ in $C^3$. It preserves area.

The equilibrium $Q=-\sqrt{2\rho/(3c_3)}$, $P_0=0$ has positive definite
quadratic part, and translation leaves the nonzero pure cubic unchanged.
A reciprocal scaling of the two variables brings the Hamiltonian to
the form~\eqref{oscform} through degree four. Lemma~\ref{osc}, with
step $2\pi h$, yields invariant curves by Moser's theorem. For each
fixed approximant this already gives nonergodicity for all negative
energies sufficiently near zero. We next make the threshold uniform.

\subsection{Covering the full negative range}\label{loc:II.3.3}

Let $A_b=A_0(a)$ be the value on the boundary and $b$ the disk center.
In coordinates $Z=(X-b)/\rho$ the metric with factor $A_n+E$ becomes
\[
  a A_b\left(\mathcal A_n(Z)+\frac{E}{A_b}\right)|\mathrm d Z|^2,
  \qquad \mathcal A_n(Z)=\frac{A_n(b+\rho Z)}{A_b}.
\]
The constant prefactor changes only the unit of geodesic time.
On $|Z|\le1$ the corresponding normalized smooth factor is always
\[
                \mathcal A(Z)=\exp\left(\frac{4}{1+|Z|^2}-2\right).
\]
For each fixed original scale and all sufficiently large $n$,
$\|\mathcal A_n-\mathcal A\|_{C^9(|Z|\le1)}\le1$ by convergence.
The third-order matching persists in these coordinates.

Repeat the calculation in Section~\ref{loc:II.3.2} with $E/A_b=-h^4$.
Now the radius and $\beta_*$ in that calculation are both one,
$c_3=2/3$, and the limiting oscillator is
\[
             K=(P_0^2+2Q-\tfrac23Q^3)/2
\]
with elliptic equilibrium $(-1,0)$. Work on $|Q+1|,|P_0|\le1/4$ and
use the larger box with bound $1/2$ for the flow estimates. Throughout
this box $1+h^2 Q$ lies in $[1/2,1)$ for small $h$. Thus the calculation
uses only the interior of the disk, regardless of the exterior collar
width. Taylor's integral remainder in~\eqref{cubic} now bounds the
normalized remainder factor and its derivatives through order four
by absolute constants on the annulus $1/2\le |Z|\le1$. The argument
of the square root stays uniformly positive in the scaled box.
Consequently the scaled vector field is $hX_K+O(h^3)$ uniformly in
$C^3$. Solutions from the smaller box stay in the larger one for a
turn, and the return is $\Id+2\pi hX_K+O(h^2)$ with a uniform $C^3$
error bound by the variational equations.

There is therefore an absolute $h_0>0$ for the conclusion of
Lemma~\ref{osc}. Indeed any sequence of failures with $h\downarrow0$
would have the same limiting displacement field in $C^3$ and hence
the same nonzero limiting Hamiltonian twist in its proof. The sizes of
the invariant curves need no uniform lower bound. Taking $\eta=h_0^4$
proves the negative-energy assertion of Corollary~\ref{other}.

For the examples of~\inpart{A} we have $\min A\le A(\pi/2,\pi/2)=1$.
Moreover $A_b\sim2/a$ as $a\downarrow0$. In fact, for
$s=r^2/a$ and $s_1=1+a/4$ the construction in~\plink{loc:A.3.2}{Section~3.2 of Part~A}
gives
\[
 \ph(s_1)=-\tfrac12\log(a s_1)+\tfrac12\log2+a s_1/12,\qquad
 |\ph_s|\le 1/(2s)\quad(1\le s\le s_1),\qquad \ph=\tfrac12\log A .
\]
Thus $\ph(1)=\tfrac12\log(2/a)+O(a)$. Take $a$ small enough that
$\min A/A_b<\eta$. For this fixed $a$, $\min A_n\to\min A$, so the
same strict bound holds for every sufficiently late $n$. This completes the argument for
part~3 of Theorem~\ref{main} on the negative range.

\section{An exterior excursion with nonzero twist}\label{loc:II.4}

Here the flat torus is arbitrary. In Proposition~\ref{bracket} we used the symmetry about the diagonal to choose the starting points. The argument below uses a different section.

We return to smooth $A$ and positive energies. Fix
\[
 \rho<R<\sqrt{a(1+a/8)},\qquad
 w_E(r)=r\sqrt{A_0(r^2)+E}.
\]
Take $R$ close enough to $\rho$ to have disjoint embedded collars.
Use two lattice translates of the same disk. On $r=R$ at either lift the
section coordinates for incoming and outgoing geodesics are
$(\alpha,\beta)$ given by the polar angle and $p_\alpha$. The canonical
one-form there is $\beta\dd\alpha$, so flow between transverse hits
preserves $\dd\alpha\wedge\dd\beta$. The argument in this section works
on any flat two-torus with finitely many disjoint disks of the form
\eqref{cap} and nonpositive curvature outside them at $E=0$.

\statement{excursion}{\noproof}{Lemma 5 - Exterior excursion (not proved)}
\begin{lemma}\label{excursion}
There is a unit geodesic segment of $g_0$ leaving the first circle $r=R$
with $\beta=\beta_*$ and arriving at the second on the incoming branch
with the same angular momentum. It stays in the open exterior of the
closed disks. The smooth local map to
the selected hit, continued for nearby $E$, has the form
\[
 G^{\rm out}_E(\alpha,\beta)=(\alpha_1,\beta_1),\qquad
 B:=\left.\partial_\alpha\beta_1\right|_{\rm reference}<0 .
\]
On a smooth graph $\alpha=\alpha_E(\beta)$ through the reference point
we have $\beta_1=\beta$ and $\alpha_1=d_E(\beta)$ in suitable
angle lifts.
\end{lemma}
\scope{The argument here has not been formalized. In Proposition~\ref{bracket} we started on a diagonal and differentiated with respect to the starting point. Here we prescribe two momenta.}

\begin{proof}\mbox{}
\lead{The doubled exterior}
Remove the open disks from the torus and double along the
boundary. In outward distance $v$ a collar has the form
$\mathrm d v^2+w_0(r(v))^2\dd\alpha^2$. Since the warping function has derivative
zero at the boundary, even reflection gives a $C^2$ metric. Its curvature
is nonpositive, including on the seams.

We recall the needed Hadamard geometry at this regularity. On the complete
simply connected cover, the exponential map at each point is a $C^1$
diffeomorphism. Indeed the geodesic flow is $C^1$ and perpendicular
Jacobi fields with scalar data $(0,1)$ grow at least as fast as time
by the continuous-coefficient Jacobi equation. The exponential is thus
a local diffeomorphism with inverse differential of norm at most one.
Local inverse lifts of paths of finite length extend by completeness
of the tangent plane, giving the covering property by lifting radial
paths in small coordinate balls. Simple connectivity gives the assertion.
In particular geodesic lines separate the plane into convex sides,
since two distinct lines meet at most once.

For a point off a complete line the perpendicular foot exists uniquely.
Distance along the line is proper, and half the squared distance to the
point has Hessian at least the metric. In fact the radial eigenvalue is
one and the transverse one is $sJ'(s)/J(s)\ge1$ for distance $s$, by
convexity of the preceding Jacobi field. In particular distance to a
point is convex off that point. In normal coordinates based on a line,
the transverse variation has scalar data $(1,0)$ and stays at least one
on either outward ray. The normal coordinates are therefore $C^1$ with
$C^1$ inverse, and projection to the line does not increase distances.

\lead{Bounded projection between the two seams}
A lift of the open exterior is a convex chamber bounded by disjoint
complete seam lines. Indeed no segment between points in the chamber can
cross a seam and return through it. Since the chamber is convex, its
projection to the torus lifts through the plane. Take seam lines
$\ell_1,\ell_2$ in its boundary above the two chosen lattice translates. Such lines exist by lifting a path joining those
circles in the planar exterior, with interior away from all disks.
Each seam develops into just one circle. Use real lifted polar angles
along the seams and their collars. Set
\[
 w=w_0(R),\qquad h_R=\left(\frac{a-R^2}{a+R^2}\right)^2 .
\]
The derivative of the warping function in outward distance at $R$
is $h_R>0$ by~\eqref{profile}.

The perpendicular projection of $\ell_2$ onto $\ell_1$ has bounded
range. In fact join any two distinct points of $\ell_2$ to their feet
on $\ell_1$. The feet are distinct, since otherwise the unique normal
line through the common foot would coincide with $\ell_2$ and the
seams would meet. The normal
segments are disjoint by uniqueness of the foot and they bound, with
the two seam segments, a simple geodesic quadrilateral in the closed
chamber. By Gauss--Bonnet its integral of $-K$ is at most $2\pi$.
It contains the strip of collar through $r=R$ over the intervening
segment of $\ell_1$, since the normals are radial and $\ell_2$ misses
this collar. With $W_c(v)=w_0(r(v))$ the curvature is
$-W_c''/W_c$ and the area element is $W_c\dd v\dd\alpha$.
Thus the strip contributes $h_R|\Delta\alpha|$, where $\Delta\alpha$
is the angle difference of the feet. This proves boundedness. The
second circle $r=R$ also has bounded projection onto $\ell_1$ by the
distance bound for projection, since the width of the collar is fixed.

\lead{Shooting from both ends}
Fix a point of angle $\gamma$ on the second circle $r=R$ and let $d$
be distance to this point. On the first circle let $V=-\grad d$ and
$N$ be the outward radial unit vector. Start at the angle of the
target's foot on $\ell_1$. There $V=N$ since the normal ray passes
through the first collar before reaching the target. For
$\beta=-d_\alpha$ and while $V$ points outward,
\[
 d_{\alpha\alpha}=
 \nabla^2d(\partial_\alpha,\partial_\alpha)+w h_R\langle V,N\rangle
 \ \ge\ w h_R\sqrt{1-(\beta/w)^2}.
\]
Hence $(\arcsin(\beta/w))_\alpha\le-h_R$. Decreasing $\alpha$ reaches
$\beta_*\in(0,w)$ before tangency, within angle $\pi/(2h_R)$.
The resulting $\alpha=f(\gamma)$ is bounded by the projection estimate
and continuous by the strict crossing and continuous dependence of the
foot. Conversely, for a given $\alpha$ shoot from the second circle,
increasing its angle from the corresponding foot until the outgoing
momentum is $-\beta_*$. This gives a continuous $\gamma=k(\alpha)$
and incoming momentum $\beta_*$ after reversal. The bounded continuous
map $f\circ k$ of $\R$ has a fixed point by the intermediate value
theorem. The unique segment between the resulting points now has both
required momenta and lies in the open chamber.

\lead{Differentiating the exterior map}
The final hit is transverse, so the selected continuation is smooth by
the implicit function theorem. At $E=0$ vary the initial angle at fixed
$\beta$. Within the initial collar this variation is the rotational
Killing field. With normal obtained by positive quarter-turn of the
velocity, its normal Jacobi scalar $J$ and derivative start at
\[
 J(0)=M_{\rm start}>0,\qquad J'(0)=h_R,\qquad
 M=\langle r\partial_r,\dot q\rangle_{g_0}.
\]
Indeed $\partial_\alpha$ is the quarter-turn of $r\partial_r$ and
its covariant derivative along the velocity is $h_R$ times that normal
at $R$. Both $J,J'$ stay positive by nonpositive curvature. At the final
time $T$, differentiation of angular momentum against the terminal
rotational Killing field gives
\[
 \partial_\alpha\beta_1=M_{\rm end}J'(T)-h_R J(T)<0 ,
\]
since $M_{\rm end}<0$. This is the Killing-field Wronskian, obtained
by differentiating $\langle\partial_\alpha,\dot q\rangle$ and using
skew symmetry of the Killing derivative. The varying hit time adds
nothing since angular momentum is constant in the terminal collar.

Thus $\beta_1=\beta$ determines a unique nearby smooth graph by the
implicit function theorem. Restricting the terminal angle to this
graph gives $d_E$ after a choice of continuous lifts.
\end{proof}

\section{The rotation accumulated inside the section}\label{loc:II.5}

For $E>0$, $F_E$ is strictly increasing by~\eqref{profile}. For incoming
$\beta$ near $\beta_*$, let $y_0$ be the unique turn defined by
$F_E(y_0)=\beta^2$. The full inner passage from $R$ to the turn and back
preserves $\beta$ and adds to the angle
\begin{equation}\label{angle}
 \Theta_E(\beta)=\beta\int_{y_0}^{R^2}
       \frac{\dd y}{y\sqrt{F_E(y)-F_E(y_0)}} .
\end{equation}
Indeed on the outgoing half, $\dd\alpha/\dd r=\beta/(r^2p_r)$.
Equation~\eqref{shell} and $y=r^2$ give~\eqref{angle} after doubling.
Identify the outgoing section at the translated center with the original
section on the torus. By Lemma~\ref{excursion} the fixed point equation
for the composite map becomes
\begin{equation}\label{phase}
 \Psi_E(\beta):=\Theta_E(\beta)+d_E(\beta)-\alpha_E(\beta)=2\pi j,\qquad j\in\Z .
\end{equation}

\statement{max}{\someproof}{Lemma 6 - Maximum of the phase (partly proved)}
\begin{lemma}\label{max}
For all sufficiently small $E>0$, $\Psi_E$ has a smooth branch of local
maxima at $\beta_c(E)\to\beta_*$. With $m(E)=\Psi_E(\beta_c(E))$ and
$b(E)=-\tfrac12\Psi_E''(\beta_c(E))$ there are constants $C_*,L_*>0$
such that
\begin{equation}\label{asym}
 m(E)\sim C_*E^{-1/4},\qquad
 m'(E)\sim-\tfrac14 C_*E^{-5/4},\qquad b(E)\sim L_*E^{-13/4}.
\end{equation}
On $|\beta-\beta_c(E)|\le c E^{3/2}$ for some fixed $c>0$,
$\partial_\beta^k\Psi_E=O(E^{-1/4-3k/2})$ for each fixed $k\ge0$.
\end{lemma}
\scope{The formal proof gives the limiting equation and the nondegeneracy of its maximum. The differentiated estimates for this exterior phase require the further argument below.}

\begin{proof}\mbox{}
\lead{The scaling limit}
Use $\lambda=\sqrt{E/\kappa}$ and set
\[
 y_0=a+\lambda z,\qquad
 \beta_\lambda(z)=\sqrt{F_E(a+\lambda z)},\qquad
 L_0(y)=\frac{A_0(y)}{\kappa(y+a)^2}.
\]
Thus $L_0(a)=1$ and~\eqref{profile} integrates to
\[
 F_E(a+\lambda x)=F_E(a)+\kappa\lambda^3 P_\lambda(x),\qquad
 P_\lambda(x)=x+\int_0^x t^2 L_0(a+\lambda t)\dd t .
\]
On every compact $z$-interval, with convergence in each fixed $C^k$ norm,
\begin{align}
 S_\lambda(z):=\sqrt\lambda\,\Psi_E(\beta_\lambda(z))
 &\longrightarrow S_0(z)=\frac{\beta_*}{a\sqrt\kappa}\,G(P(z)),
 \qquad P(z)=z+z^3/3,\label{limit}\\
 G(P(z))&=\int_0^\infty
        \frac{\dd t}{\sqrt{t(1+z^2+zt+t^2/3)}} .\nonumber
\end{align}
We also have $\partial_\lambda S_\lambda(z)=O(\lambda^{-1/2})$
there. We give details since it is the derivative in energy that fixes
the eventual window widths.

Substituting $y=a+\lambda(z+t)$ into~\eqref{angle} gives a prefactor
$\beta_\lambda(z)/\sqrt\kappa$ for the scaled integral, an upper limit
$T_\lambda=(R^2-a)/\lambda-z$, and integrand
\[
 \frac{1}{(a+\lambda(z+t))\sqrt{D_\lambda(z,t)}},\qquad
 D_\lambda(z,t)=t+\int_0^t(z+v)^2 L_0(a+\lambda(z+v))\dd v .
\]
The arguments of $L_0$ stay in $[a/2,R^2]$. Thus $D_\lambda$ is
comparable with $t(1+t^2)$, using positive definiteness of
$z^2+zt+t^2/3$. Its fixed $z$ derivatives are bounded by a constant
times $t(1+t^2)$ by differentiating the integrand. This gives the
integrable majorant $C[t(1+t^2)]^{-1/2}$ for each fixed $z$ derivative
of the full integrand. At $t\ge1$ the same bound holds with additional
fixed $t$ derivatives, since differentiating $D_\lambda$ in $t$
only evaluates the integrand or its derivatives at the endpoint.
Consequently all boundary terms for $z$ derivatives tend to zero.
Dominated convergence gives~\eqref{limit}, uniformly by compactness
and the same bounds one derivative higher.

Differentiating once in $\lambda$ introduces at most an extra factor
$C(1+t)$ in the bound for the integrand. The integral of the derivative
is $O(\lambda^{-1/2})$, and the moving endpoint contributes $O(T_\lambda^{-3/2}\lambda^{-2})$ of the same
order. The prefactor is smooth down to $\lambda=0$ on compact sets.
The smooth exterior contribution $\sqrt\lambda(d_E-\alpha_E)(\beta_\lambda)$
vanishes in the limit and its $\lambda$ derivative satisfies the same
estimate.

\lead{Comparison of normalizations}
In the notation of Part~IIb the limiting profile $f$ satisfies
$f(2z)=G(P(z))/\sqrt2$. Indeed set $t=2s$ in
$\int_0^\infty [2\sqrt{t+((2z+t)^3-(2z)^3)/12}]^{-1}\dd t$.
This identifies the limiting integral. The finite-energy maps and
the convention for a completed turn differ.

\lead{Nondegeneracy of the limiting maximum}
Let $W_0(v)=1/(1+x^2)$ where $P(x)=v$. Substitution gives
\[
 G(h)=\int_0^\infty W_0(h+t)t^{-1/2}\dd t,\qquad
 (4+9v^2)W_0''+27vW_0'+8W_0=0 .
\]
The differential identity follows by using
$\partial_v=(1+x^2)^{-1}\partial_x$. Integrate it at $v=h+t$
against $t^{-1/2}$. The integrals of $t^{1/2}W_0''$, $t^{3/2}W_0''$
and $t^{1/2}W_0'$ are respectively $-G'/2$, $3G/4$ and $-G/2$ by
integration by parts, with derivatives evaluated at $h+t$.
All boundary terms vanish since
$W_0^{(i)}(v)=O(v^{-2/3-i})$ at $+\infty$. This gives
\begin{equation}\label{ode}
 (4+9h^2)G''+18hG'+\tfrac54G=0 .
\end{equation}
The integral in~\eqref{limit} is positive and is $O(|z|^{-1/2})$ at
both ends by scaling $t=|z|s$ and the same positive definiteness.
A maximum therefore exists, and~\eqref{ode} makes every critical point
a strict quadratic maximum. There can be only one. Since $P'>0$,
the same holds for $S_0$.

\lead{Returning to the physical variables}
Let $z_c(\lambda)$ be the critical point of $S_\lambda$ near the unique
maximum of $S_0$. It exists, is locally unique and converges to that
maximum by $C^2$ convergence. It is smooth for $\lambda>0$ by the
implicit function theorem. Put $\beta_c=\beta_\lambda(z_c)$. Then
$m=\lambda^{-1/2}S_\lambda(z_c)$ and
\[
 \frac{\mathrm d m}{\mathrm d\lambda}
  =-\tfrac12\lambda^{-3/2}S_\lambda(z_c)
      +\lambda^{-1/2}\partial_\lambda S_\lambda(z_c).
\]
The second term is $O(\lambda^{-1})$. Since $E=\kappa\lambda^2$,
we obtain the first two asymptotics in~\eqref{asym}. Also
\[
 \partial_z\beta_\lambda
    =\frac{\kappa\lambda^3 P_\lambda'(z)}{2\beta_\lambda(z)},\qquad
 b=-\frac{\lambda^{-1/2} S_\lambda''(z_c)}
                  {2(\partial_z\beta_\lambda(z_c))^2}.
\]
The ratio $\lambda^{-3}\partial_z\beta_\lambda$ tends smoothly in $z$
to a strictly positive function on a fixed neighborhood. This proves
the last asymptotic and gives a $\beta$-interval of radius at least
$c E^{3/2}$ there. Each differentiation in $\beta$ introduces at most a
factor $C\lambda^{-3}$, proving the remaining bounds.
\end{proof}

\section{A quadratic return and the positive windows}\label{loc:II.6}

In \inpart{IIb} we obtain the powers $j^{-4}$, $j^{-5}$ and $j^{-18}$ for the centers, gaps and lengths from a different choice of return. The quadratic map below, its nonzero twist and the resulting claim of nonergodicity have not been formalized.

Define $E_j$ for every sufficiently large integer $j$ by
$m(E_j)=2\pi j$. Lemma~\ref{max} gives existence and uniqueness on a
fixed right neighborhood of zero and
\[
 E_j\sim\left(\frac{C_*}{2\pi j}\right)^4,\qquad
 E_j-E_{j+1}\asymp j^{-5}.
\]
The spacing follows by the mean value theorem using $m'$ and
$E_{j+1}/E_j\to1$. For $u$ in any fixed compact positive interval take
$E=E_j-uE_j^{9/2}$. The same theorem and~\eqref{asym} give uniformly
\begin{equation}\label{lambda}
 b(E)(m(E)-2\pi j)\longrightarrow
       \Lambda=\tfrac14 L_* C_*\,u .
\end{equation}
The exponent $9/2$ balances the growth of $b$ with that of $|m'|$.

\subsection{The limiting map}\label{loc:II.6.1}

Change outgoing coordinates to $(\beta,y)$ and incoming ones to
$(\beta_1,g)$ by
\[
 y=\alpha-\alpha_E(\beta),\qquad
 g=\alpha_1-d_E(\beta_1) .
\]
The exterior map still has determinant one. On $y=0$ we have
$\beta_1=\beta$ and $g=0$, so $g_y=1$ there. The inner passage leaves
$\beta_1$ fixed and gives the new outgoing coordinate
\[
 y'=g+\Psi_E(\beta_1)-2\pi j
\]
on the branch under consideration. Set
\[
 X=b(E)(\beta-\beta_c),\qquad Y=b(E)y.
\]
We claim that the resulting return maps converge, uniformly for the
specified $u$ and on bounded subsets in every fixed $C^k$ norm, to
\begin{equation}\label{quad}
 X'=X+B Y,\qquad Y'=Y+\Lambda-(X')^2 .
\end{equation}
Indeed smoothness of the exterior map gives
$b(\beta_1-\beta_c)\to X+B Y$ and $b g\to Y$, since
$\beta_c\to\beta_*$. At the critical point the function
\[
 x\longmapsto b\bigl(\Psi_E(\beta_c+x/b)-m(E)\bigr)
\]
has constant and linear terms zero and quadratic term $-x^2$.
The derivatives of order $k\ge3$ are
$O(b^{1-k}\lambda^{-1/2-3k})=O(\lambda^{7(k-2)/2})$ on bounded sets,
by Lemma~\ref{max}. Its domain contains those sets for small $E$ since
$b^{-1}=o(E^{3/2})$. This proves the claimed convergence by Taylor's
theorem and~\eqref{lambda}, and ensures the selected angular branch
stays in the original outgoing chart. The rescaled maps preserve ordinary
area because the linear rescaling multiplies area by a constant.

\subsection{Ellipticity and twist}\label{loc:II.6.2}

For every sufficiently small fixed $\Lambda>0$ the point
$(-\sqrt\Lambda,0)$ of~\eqref{quad} meets the hypotheses of Moser's
theorem. To verify this, put
\[
 h=\sqrt{2\sqrt\Lambda},\qquad
 X=-\sqrt\Lambda+h^2 Q,\qquad Y=h^3 P_0.
\]
The map becomes
\[
 Q'=Q+hB P_0,\qquad P_0'=P_0+h(Q'-(Q')^2).
\]
Its displacement divided by $h$ tends to the Hamiltonian field of
$K=B P_0^2/2-Q^2/2+Q^3/3$. With $\omega=\sqrt{-B}>0$,
$Q=\sqrt\omega\,q$ and $P_0=p/\sqrt\omega$, the polynomial $-K$ is
$\omega I-\omega^{3/2}q^3/3$. Lemma~\ref{osc} applies, with the origin
already fixed.

Choose $0<u_1<u_2$ so that the closed interval of $\Lambda$ values
in~\eqref{lambda} lies in this small positive range. The fixed points
are simple zeros of the displacement. Ellipticity, exclusion of the
first four resonances and nonzero twist persist under sufficiently small
$C^3$ changes. For the twist this follows from cubic normalization of
the map, whose nonresonant homological equations divide only by nonzero
differences of powers of the multipliers through these orders.
By compactness and the uniform convergence to~\eqref{quad}, all these
properties hold for every $u\in[u_1,u_2]$ once $j$ is sufficiently large.
Each resulting fixed point gives invariant curves, hence arbitrarily
small positive-volume invariant sets by Section~\ref{loc:II.3}. The intervals
in~\eqref{windows} have lengths asymptotic to a positive constant times
$j^{-18}$, much smaller than the spacing just proved. Discarding finitely
many indices gives the positive disjoint intervals of part~2.

\subsection{Which windows survive analytic approximation?}\label{loc:II.6.3}

At any energy in one of these closed intervals, keep the section
coordinates $(\alpha,p_\alpha)$ and solve for outgoing radial momentum.
By transversality and smooth dependence of the flow, our selected finite
return persists under small changes of energy and $C^\infty$ perturbations
of the factor. The section area is unchanged even with angular dependence.
The map varies continuously in $C^3$, so the elliptic point and its twist
persist in a product neighborhood of the energy and the factor.

A finite subcover of any finite union of these intervals gives a
single neighborhood of $A$ sufficient throughout the union. Since
$A_n\to A$ in $C^\infty$ with the symmetries of Section~\ref{loc:II.2}, this gives the
argument for the finite-selection assertion of Theorem~\ref{main}. The selected
return times can grow without bound as $E$ tends to zero, so a separate
argument is needed for infinitely many windows at a fixed $n$.

\section{Infinitely many windows for a fixed analytic interaction}\label{loc:II.7}\label{averaging}

\formalnote{For each sufficiently late fixed analytic member,
\inpart{IIb} gives infinitely many intervals on each of which
the two kinds of return coexist. The finite averaging, the $C^3$ estimates
for this conjugacy and the proposed invariant curves in this section
have not been formalized.}

We now let the locations of the windows depend on the analytic interaction.
The key is to remove angular dependence to a high finite order before
estimating the long passage. Put $E=h^4>0$ in this section. We shall
recover, in suitable section coordinates, a smooth exterior map followed
by an angular shear with an error $o(h^{13})$ in $C^3$. The power $13$
comes from $b(E)\asymp h^{-13}$.

\subsection{Finite averaging in angle time}\label{loc:II.7.1}

Work with $\widehat A=A_n$ and the angle-time Hamiltonian of Section~\ref{loc:II.3}.
Give $x=r-\rho$, $p=p_r$, $E$ weights $2,3,4$ respectively. For any
fixed large integer $N$, a periodic canonical change of $(x,p)$,
depending smoothly on $\alpha,E$, puts the Hamiltonian in the form
\begin{align}
 H(x,p,\alpha,E)&=H_0(x,p,E)+R(x,p,\alpha,E),\qquad R=O_w(N),\label{avg}\\
 H_0&=-\sqrt{\beta_*^2+\rho^2 E}
  +\frac{\rho^2p^2-2\rho Ex-c_3x^3}{2\beta_*}+O_w(8).\nonumber
\end{align}
Here $O_w(m)$ means that Taylor terms of weight below $m$ vanish and
we reuse $x,p$ for the new variables. In the box
$|x|\le C s,\ |p|\le C s^{3/2},\ |E|\le C s^2$, such a function has
derivatives of total order $k$ bounded by $C_k s^{m/2-2k}$, by Taylor's
formula. Angular differentiation leaves the exponent of $s$ unchanged.

Indeed~\eqref{cubic} gives the displayed initial terms. At each weight
$d=8,\ldots,N-1$ use a generating function $x_{\rm old}p_{\rm new}+S_d$
whose $\alpha$ derivative cancels the oscillatory part of weight $d$.
Take the zero-mean periodic primitive. The added term in the transformed
Hamiltonian is $\partial_\alpha S_d$ in mixed coordinates.
Substitution into terms involving $x,p$, of lowest weight six, affects
only weights at least $d+1$ since differentiation in $x$ lowers
the weight by two and differentiation in $p$ by three. This proves~\eqref{avg} by induction, taking
$H_0$ to be the angular mean of the final Hamiltonian. For the smooth
radial model these changes are the identity and $R=0$. For fixed $N$
the changes and Hamiltonians converge in every fixed derivative order
to their radial counterparts as $n\to\infty$ on a common small collar.

On $x=\mathrm{constant}$ use $(\alpha,\beta)$ with $\beta=-H$.
These coordinates preserve section area because the original action
form becomes $p\dd x-H\dd\alpha$ up to an exact differential.
In the rest of the proof each estimate involving $N$ requires only a
fixed finite number of derivatives. The constants may depend on $N$.
The losses in exponents will be independent of $N$, so one first fixes
$N$ sufficiently large and then chooses the collar and $n$.

\subsection{Autonomous passage}\label{loc:II.7.2}

Let $p_0(x,E)$ minimize $H_0$ locally in $p$ and set
$V(x,E)=-H_0(x,p_0(x,E),E)$, $\beta^0(E)=V(0,E)$. The implicit
function theorem and~\eqref{avg} give $p_0=O_w(5)$ and
\[
 V_x(x,E)=x^2 A_1(x)+E A_2(x,E),\qquad
 A_1(0)=\frac{3c_3}{2\beta_*},\qquad A_2(0,0)=\frac{\rho}{\beta_*}.
\]
This follows by splitting off $V_x(x,0)$ and using smooth division.
Both coefficients are positive on a small collar. Write
$H_0=-V+u^2$ by setting $u=(p-p_0)$ times the positive smooth square
root of the quadratic Taylor remainder factor. Denote the smooth inverse
by $p=P_0(x,u,E)$. For $x=\delta>0$ fixed and small, the autonomous
angle from there to the turn $x_0$ and back is
\begin{equation}\label{generalint}
 \Theta(\beta,E)=\int_{x_0}^{\delta}
 \frac{W(x,V(x,E)-\beta,E)}{\sqrt{V(x,E)-\beta}}\dd x,\qquad
 V(x_0,E)=\beta ,
\end{equation}
where $W(x,u^2,E)$ is the mean of $\partial_u P_0$ at $u$ and $-u$.
Indeed $\mathrm d\alpha/\mathrm d x=1/H_{0,p}$ on either branch.
The mean is smooth in $u^2\ge0$ by evenness and Taylor expansion,
and positive near zero.

Lemma~\ref{max} holds for~\eqref{generalint} plus any correction
$C^4$ in $(\beta,E)$ near $(\beta_*,0)$ and smooth for $E>0$,
with derivative estimates through order three. Set $a_1=A_1(0)$,
$\lambda=\sqrt{E A_2(0,0)/a_1}$, $x_0=\lambda z$ and
$\beta=V(\lambda z,E)$. After $x=\lambda(z+t)$, the difference
$(V(x,E)-\beta)/(a_1\lambda^3)$ is
\[
 \int_0^t\left[
 (z+v)^2\,\frac{A_1(\lambda(z+v))}{a_1}
 +\frac{A_2(\lambda(z+v),E)}{A_2(0,0)}
 \right]\dd v .
\]
This satisfies exactly the bounds on $D_\lambda$ in Section~\ref{loc:II.5}.
The smooth multiplier $W$ and its fixed $z$ derivatives are bounded
on the integration range, with one $\lambda$ derivative costing at
most $C(1+t)$. Thus the scaled limit is
$W(0,0,0)G(P(z))/\sqrt{a_1}$ with the same derivative estimates.
Also $\lambda^{-3}\partial_z\beta$ tends to $a_1(1+z^2)$.
The proof of~\eqref{asym} applies unchanged. In particular
$|\beta_c-\beta^0(E)|=O(h^6)$.

\subsection{The tails of the passage}\label{loc:II.7.3}

Put $\sigma=h^{3/2}$. On $\sigma\le x\le\delta$ we remove the large
autonomous rotations. Consider first the larger domain
\begin{equation}\label{wed}
 0<x\le\delta,\qquad |E|\le c x^2,\qquad
 |\beta-\beta^0(E)|\le c x^3
\end{equation}
for small fixed $c>0$. There $V-\beta\asymp x^3$ by integration of
$V_x$. Each of $H_0$ and $H$ has two branches solving the equation
of value $-\beta$ with $p$ of size $x^{3/2}$ and
$\pm H_p\asymp x^{3/2}$ on the respective branches. This holds
throughout the interpolation $H_0+\tau R$ for $0\le\tau\le1$,
by~\eqref{avg} and the preceding square-root representation.

With $x$ as time the Hamiltonian for $(\alpha,\beta)$ is $G_\pm=-p_\pm$
on the respective branches, by the action form. Write $G_\pm^0$ for the
autonomous version. Put
\[
 J_\pm(x,\beta,E)=\int_\delta^x\partial_\beta G_\pm^0(s,\beta,E)\dd s,
 \qquad v=\alpha-J_\pm .
\]
The shifted equations are Hamiltonian in $(v,\beta)$ with Hamiltonian
\[
 D_\pm(x,v,\beta,E)=(G_\pm-G_\pm^0)(x,v+J_\pm,\beta,E).
\]
Indeed differentiating $v$ gives precisely the chain rule term
$\partial_\beta J_\pm\,\partial_\alpha G_\pm$ in addition to
$\partial_\beta(G_\pm-G_\pm^0)$.

Multiply $D_\pm$ by a smooth cutoff of
$(E/x^2,(\beta-\beta^0(E))/x^3)$ supported strictly inside the bounds
in~\eqref{wed} and equal to one on the half-sized bounds. Extend by
zero elsewhere and at $x=0$. For each fixed $k$ the resulting
Hamiltonians obey, for sufficiently large $N$,
\begin{equation}\label{tail}
 \|D_\pm\|_{C^k}\le C_{k,N} x^{N/2-C_k}
\end{equation}
pointwise in $x$, including derivatives in $x,E$. Indeed successive
implicit differentiations of the roots divide only by a derivative
of size comparable with $x^{3/2}$, so all fixed derivatives cost
at most fixed powers of $x^{-1}$. The integrals for $J_\pm$ have
the same property because~\eqref{wed} holds for $s\ge x$ up to $\delta$.
Differentiation of the roots in $\tau$ gives $-R/(H_0+\tau R)_p$.
Integrating in $\tau$ thus supplies the factor $x^{N/2}$ up to fixed
power losses. Composition with the shift and cutoff has only the same
kind of losses. This proves~\eqref{tail}, with $C_k$ independent of $N$.

Let $F_\pm(s)$ be the resulting maps from $0$ to $s\le\delta$ in
$(v,\beta)$, with $E$ a parameter. They preserve area and are $C^4$
including at $E=0$ by~\eqref{tail} and the variational equations.
For fixed $E>0$ they are smooth since the cutoff vanishes near $x=0$.
Moreover $F_\pm(\sigma)-\Id$ is $O(h^{3N/4-C})$ in $C^4$, and
$F_\pm(\delta)$ tend to the identity in $C^4$ as $n\to\infty$ by
uniform smallness near zero and convergence away from zero.
For initial data $|\beta-\beta^0(E)|\le C_0h^6$ the cutoff stays
one on $[\sigma,\delta]$. Indeed the drift to $x$ is bounded by
$C x^{N/2-C'}$ by~\eqref{tail}, and $h^6=o(\sigma^3)$,
$h^4=o(\sigma^2)$. Shrink $\delta$ if necessary.

Use labels $(v,\beta)$ at $x=0$ for the shifted data at $\sigma$
via $F_\pm(\sigma)$. These labels are defined by the extended equations,
without any requirement that the physical orbit reach $x=0$.
The effective exterior map in the labels is
\[
 \mathcal G_E=F_-(\delta)^{-1}\circ G^{\rm out}_{E,n}\circ F_+(\delta),
\]
where $G^{\rm out}_{E,n}$ is the selected exterior hit between the
transformed sections $x=\delta$. At $\delta$ the shifts vanish.
By transversality this map exists on a fixed neighborhood and
$\mathcal G_E$ tends in $C^4$ to the radial exterior map of
Lemma~\ref{excursion} with $R=\rho+\delta$. We need the physical
interpretation only for input and output labels both in the preceding
$O(h^6)$ range.

\subsection{The central passage in momentum time}\label{loc:II.7.4}

We compare the actual hit from $x=\sigma$ back to $x=\sigma$ with
its autonomous version for $|\beta-\beta^0(E)|\le C_0h^6$, with $C_0$
any fixed large constant. All angles may be lifted. We claim the
difference in $(\alpha,\beta)$ is $O(h^{3N/4-C})$ in $C^3$, with a
finite loss $C$ independent of $N$. A direct estimate in angle time
would have to control a growing time interval.

Choose $M$ so that the two endpoint roots at $x=\sigma$ are strictly
inside $|p|<M\sigma^{3/2}$ with a fixed relative margin. On
$|p|\le M\sigma^{3/2}$, $|x|\le M'\sigma$ with $M'$ sufficiently large,
\[
 -H_x=\frac{2\rho E+3c_3 x^2}{2\beta_*}+O(\sigma^3)\ge c' h^4 ,
\]
since $\sigma^3=h^{9/2}$. The same holds throughout the interpolation
in $\tau$. For $|\beta-\beta^0(E)|\le 2C_0h^6$ the equation $H=-\beta$
has a unique root $x$ in this box. The cubic at $x=\pm M'\sigma$
dominates the $p^2$ term when $M'$ is large, and $h^6=o(\sigma^3)$.
Thus we may use the increasing $p$ as time throughout. With $x$
eliminated, the equations are
\begin{equation}\label{pclock}
 \frac{\mathrm d\alpha}{\mathrm dp}=\frac1{-H_x},\qquad
 \frac{\mathrm d\beta}{\mathrm dp}=\frac{-H_\alpha}{-H_x}.
\end{equation}
The autonomous right side has form $(f(p,\beta),0)$. Its fixed
derivatives grow at most polynomially in $h^{-1}$ by implicit
differentiation. The difference of the right sides, through any needed
fixed derivative order $k$, is $O(h^{3N/4-C_k})$. Indeed the same
interpolation argument as for~\eqref{tail} now uses
$R=O(\sigma^{N/2})$ and denominators bounded below by $c'h^4$.

To see why the comparison loses only a fixed power of $h$, first
subtract the autonomous shear by replacing $\alpha$ with
$\alpha-\int_0^p f(s,\beta)\dd s$. This and its inverse have polynomial
derivative bounds. The transformed vector field, including its first
four derivatives, is then $O(h^{3N/4-C})$ by the chain rule.
The time interval is bounded, so integration and the variational
equations give the same estimate for deviation from the identity,
including dependence on both time endpoints through order three.
In particular $\beta$ stays in the enlarged range. Undoing the shear
multiplies the bound by at most another fixed power of $h^{-1}$.

The incoming endpoint $p_-(\sigma,\alpha,\beta,E)$ differs from its
autonomous value by the same type of bound through order four, by the
root estimates on~\eqref{wed}. For the outgoing endpoint solve
\[
 p-p_+(\sigma,\alpha(p),\beta(p),E)=0.
\]
The left side differs in $C^3$ by $O(h^{3N/4-C})$ from $p$ minus
the autonomous outgoing root at the initial $\beta$. Indeed the
autonomous root is angle independent, and the flow and root comparisons
apply with polynomial derivative bounds. Hence the derivative in $p$
tends uniformly to one. The root exists by the relative endpoint
margin, and three implicit differentiations give the same type of
estimate for the hit and its data. This proves the claim. All exponent
losses here arise from finitely many differentiations of smooth bounded
functions, divisions by quantities with fixed power lower bounds, or
compositions of maps with polynomial derivative bounds.

\subsection{Completion in the shifted coordinates}\label{loc:II.7.5}

In the labels at zero the inner map is obtained by applying $F_-(\sigma)$,
adding $J_-(\sigma)$ to the angle, performing the central hit, subtracting
$J_+(\sigma)$, and applying $F_+(\sigma)^{-1}$. The autonomous angular
contributions sum exactly to~\eqref{generalint}. All shifts have
polynomial derivative bounds on the range considered, so the preceding
estimates give the actual inner map as
\[
 (v,\beta)\longmapsto(v+\Theta(\beta,E),\beta)+O(h^{3N/4-C})
 \quad\text{in }C^3 .
\]
Choose $N$ large enough that the final exponent exceeds $13$ as well
as all preceding requirements.

For sufficiently large fixed $n$, the map $\mathcal G_E$ has
$\partial_v\beta_1<0$ near the reference point and $\beta_1=\beta$
defines a graph $v=a_E(\beta)$, by the implicit function theorem and
$C^4$ convergence. Write $v_1=d_E(\beta)$ on this graph. In Section~\ref{loc:II.6}
use $y=v-a_E(\beta)$, $g=v_1-d_E(\beta_1)$ and
$\Psi_E=\Theta+d_E-a_E$. Area preservation still gives $g_y=1$
on the graph. The bounds of Section~\ref{loc:II.7.2} apply to this phase, and the
scaled neighborhoods have both $\beta,\beta_1$ within $C_0h^6$ of
$\beta^0(E)$ for a suitable $C_0$, since their scale is $b^{-1}=O(h^{13})$.
Using the actual outgoing momentum in the subtraction
of $a_E$ changes the error by at most $O(h^{3N/4-C})$ in $C^3$, by the
$C^4$ bound. This error vanishes after rescaling, which costs at most
a factor $O(h^{-13})$. Thus the limit is again~\eqref{quad} with
$B=\partial_v\beta_1<0$ evaluated on the graph at $E=0,\beta=\beta_*$.
For fixed $E>0$ the actual maps are smooth and preserve area.
In particular $F_+(\delta)$ conjugates the return in these labels to
the physical return on the outgoing section $x=\delta$. Section~\ref{loc:II.6.2}
now gives the intervals for this single analytic interaction.
This completes the argument for part~3 of Theorem~\ref{main}.

\section{Sufficiently high energies}\label{loc:II.8}

As $E\to+\infty$, the metric after a constant
rescaling tends smoothly to a flat metric. We use Moser's invariant curve theorem
on an annulus~\cite{Moser} to produce invariant sets suited to the finite
quotients. No hypothesis on caps is needed in this section.

\statement{high}{\noproof}{Proposition 7 - High energy on flat tori (not proved)}
\begin{proposition}\label{high}
Let $A$ be any smooth function on a flat two-torus. Given an integer
$N\ge1$, the unit geodesic flow of $(A+E)|\mathrm dX|^2$ has at least
$N$ pairwise disjoint compact invariant sets of positive volume for
every sufficiently large $E$.
\end{proposition}
\scope{We have no formal proof of this assertion on a general flat torus. Proposition~\ref{channel} gives an elliptic orbit in the particular examples of Part~A.}

\begin{proof}
Divide the metric by $E$ and take period-one coordinates $(x,y)$ using
a lattice basis. Let the inverse of the constant flat metric matrix
in these coordinates be
\[
        \begin{pmatrix}a_0&b_0\\b_0&c_0\end{pmatrix},
        \qquad d_0=a_0c_0-b_0^2>0 .
\]
In canonical momenta $(p_x,p)$ the unit-speed shell equation is
\[
        a_0 p_x^2+2b_0 p_xp+c_0p^2=1+A(x,y)/E .
\]
Take the branch $\dot x>0$. As in Section~\ref{loc:II.3.2}, using $x$ as time
gives the Hamiltonian on the cylinder $(y,p)$,
\[
 K_E(x,y,p)=-p_x=
 \frac{b_0p-\sqrt{a_0(1+A(x,y)/E)-d_0p^2}}{a_0}.
\]
Fix a closed interval of momenta of positive length strictly inside
$|p|<\sqrt{a_0/d_0}$ and a slightly larger such interval. On the larger
one $\dot x$ is uniformly positive for the rescaled metric and
$\mathrm dp/\mathrm dx=O(E^{-1})$. Thus from the smaller interval
the map from $x=0$ to $x=1$ is a first return and converges in every
fixed $C^k$ norm to
\[
 (y,p)\longmapsto(y+\Omega(p),p),\qquad
 \Omega(p)=\frac{b_0}{a_0}+\frac{d_0p}{a_0\sqrt{a_0-d_0p^2}},
 \qquad \Omega'(p)=\frac{d_0}{(a_0-d_0p^2)^{3/2}}>0 .
\]
The return maps are exact symplectic since they are Hamiltonian
time-one maps. In particular every smooth essential simple closed
curve in the annulus meets its image. If the two were disjoint, the
difference of their integrals of $p\dd y$ up to sign would be the
positive area between them, contradicting exactness. Disjointness for
a continuous graph would persist under smooth approximation.

Choose $2N$ distinct Diophantine rotation numbers in the interior
of the range of $\Omega$ on the smaller interval. For instance one
can take quadratic irrationals, each satisfying
$|\omega-k/l|\ge c_\omega/l^2$ for all integers $k,l$ with $l>0$.
Moser's twist theorem gives invariant essential curves near the
corresponding horizontal circles for all sufficiently large $E$.
Indeed the substitution $p\mapsto\Omega(p)$ gives
the standard unit twist in the limit, preserves the intersection
property and retains convergence in every fixed smooth norm. Only finitely many
rotation numbers are used, so take disjoint neighborhoods of the
circles and a common threshold. In their order on the cylinder pair
the first two curves, the next two, and so on. The closed annuli
between paired curves have positive area and are invariant since the
return map is an embedding preserving their boundary components.

Sweep each annulus to its next return. These compact invariant sets
have positive volume by transversality. They are disjoint because $x$
increases strictly during every passage and the chosen hit is the
first return. Restoring the constant metric factor preserves these
properties.
\end{proof}

\Needspace{6\baselineskip}
Take $N=9$. For each of the two mechanical clocks, after the time
change and any required lifting and product with the center torus,
at least one of the nine invariant sets has probability in $(0,1/9]$.
Its union under the at most eight identifications
of Section~\ref{loc:II.2.2} has probability less than one. This completes the argument
for part~4 of Theorem~\ref{main} for each fixed smooth or analytic interaction.

\lead{Proof of Corollary~\ref{other}}
Choose the disk with matching jets and take
$R$ close enough to its boundary for all collars in Section~\ref{loc:II.4} to be
disjoint. The proofs of Sections~\ref{loc:II.3}--\ref{loc:II.7} use only this disk for the inner
passage and the nonpositively curved exterior for the excursion.
Section~\ref{loc:II.2.3} gives the lower energies for $A$ directly,
and Section~\ref{loc:II.3.3} gives the normalized range for the approximants.
Proposition~\ref{high} handles the upper limit. No quotient is needed
for the geodesic statement.\hfill\qedsymbol

\lead{Scope of the conclusion}
The invariant curves in Sections~\ref{loc:II.3}--\ref{loc:II.8} would give all-time trapping.
The formal proofs for the original gases give that conclusion on
the smooth negative shells. On the other shells, \inpart{IIb} develops
the consequences of the return estimates and gives precise
sufficient conditions for the remaining implication.

\paperpart{IIb}{Return maps and slow correlations}
Suppose that a trajectory makes many turns near the boundary of a cap. We can vary its starting point so that it leaves on a path determined by the symmetries of the square. For many choices of the number of turns there are two such starting points. We use both to estimate the length of the energy intervals and to study the motion near the resulting periodic orbits.

\section{Shooting at positive energy}\label{loc:IIb.1}
We use the same interactions as in \inpart{II}. Thus
$-3/5\le t\le27/64$, the depth bound $M$ is arbitrary and the scale
is sufficiently small. We write $\e_0$ for the scale denoted by $\e$
in \inpart{II}. We have one smooth log factor $F$ and a sequence
$F_n$ of analytic approximants. Write $F$ also for a fixed member when there
is no risk of confusion. Set
\[
 A=\exp(2F),\qquad \G=\tfrac12\log(A+E),\qquad E>-\min A.
\]
Only the energy varies. On the interval $E$ is the energy and on the
square it is the excess over the kinetic energy of the center. A periodic
orbit on the reduced torus can acquire a center translation in the square.
Throughout, $\asymp$ denotes upper and lower bounds by fixed positive
multiples in the stated limit.

\lead{The shooting interval}
Use the diagonal family
\[
 (x,y,\theta)=(\pi/2+q,\pi/2+q,-\pi/4)
\]
in the lifted geodesic flow of $\G$. Take the entrance time $r_0$ and the
interval $[q_-,q_+]$ from \plink{bracket}{Proposition~S8 of Part~II}.
Choose $E_0>0$ so that the proposition holds on $(0,E_0]$ for the smooth
model and all sufficiently late analytic approximants. This is the
low-energy bracket used in \plink{r:centers}{Theorem~3}.
At the first radial turn after entrance write $\phi(E,q)$ for the
\emph{lifted heading} and $\Pe(E)=\max_q|\phi(E,q)|$. The endpoint
headings stay bounded. Near the growing maximum the heading is negative.
For $j\in\N$ put $L_j=\pi/2+j\pi$. A shot with $\phi=-L_j$ meets the
horizontal axis normally. Reflection there and exchange at the diagonal,
both with time reversal, complete the shot in eight equal time segments.
The identities take place on the cover, recording the change of heading
before reduction modulo $2\pi$.

\lead{Scale}
Write $o=(\pi,0)$, $\rho=\e_0/2$, $S=|x-o|^2/\rho^2$ for the position
vector $x$, and $\ab$ for the value of $A$ at $S=1$. The variables
\[
 w=\sqrt{E/\ab},\qquad z=\frac{S_{\min}-1}{w},\qquad E>0,
\]
separate the location of a turn from the size of its winding. The
positive windows below use this specific definition of $j$.

We now let $E\downarrow0$. The limiting angle determines the leading
term of the energy at which a given number of turns is possible.
To estimate the gap between successive energies we also need the
derivative of the angle with respect to energy, which we study in
Section~\ref{loc:IIb.3}.

\Needspace{10\baselineskip}
\section{The limiting turn and its two branches}\label{loc:IIb.2}
\statement{r:profile}{}{Theorem 1 - Angular profile (proved)}
\begin{theorem}[Angular profile]\label{r:profile}
For shots in the indicated family with scaled turns tending to a finite
$z$, the normalized angle $\sqrt w\,|\phi|$ tends to
\[
 f(z)=\int_0^\infty\frac{\dd t}{2\sqrt{P_z(t)}},
 \qquad P_z(t)=t+\frac{(z+t)^3-z^3}{12}.
\]
The function $f$ has one maximum $\Lstar=f(z_*)$, where $z_*<-1/4$ and
$f''(z_*)=-5\Lstar/[4(z_*^2+16)]$. As $E\downarrow0$,
$\sqrt w\,\Pe(E)\to\Lstar$ and maximizing turns concentrate at $z_*$.
These conclusions apply to the smooth model, sufficiently late fixed
analytic models, and the joint limit $n\to\infty$, $E\downarrow0$.
\end{theorem}
\begin{proof}
Put $N=e^{\G}(x-o)\cdot(\cos\theta,\sin\theta)$ and let
$H=1+(x-o)\cdot\nabla\G$. In geodesic time $\dot N=H$ and
$\dot S=2N/[\rho^2(A+E)]$. Along the incoming leg, $N<0$ up to the
turn. With $u=S_{\min}$, invert $S$ on this leg. The function
$Y=N^2/(\rho^2\ab)$ vanishes at $u$ and satisfies
\[
 \frac{\dd Y}{\dd S}
 =w^2+\frac{A}{\ab}\bigl(1+(x-o)\cdot\nabla F\bigr).
\]
The second term is $(1/4+o(1))(S-1)^2$ by the matched boundary
derivatives and the uniform remainder estimate for this sequence. In
particular, given $\delta>0$ the two comparison primitives in a small
collar are
\[
 w^2(S-u)+(1/4\pm\delta)\frac{(S-1)^3-(u-1)^3}{3}.
\]
They bound $Y$ by monotonicity of the differences. With $S=u+wt$,
division by $w^3$ gives the two bounds tending to $P_z(t)$.
This use of the radial momentum retains the angular dependence in $A$.

The density for incoming elapsed time in units of $\rho\sqrt{\ab}$
per unit decrease of $S$ is $(A+E)/(2\ab\sqrt Y)$.
After multiplication by $w\sqrt w$ the density tends to
$1/(2\sqrt{P_z(t)})$. The inequality
$((z+t)^3-z^3)/3=t((z+t/2)^2+t^2/12)$ gives an integrable
majorant of order $t^{-1/2}$ at zero and $t^{-3/2}$ at infinity using
the lower primitive. The part away from the collar is controlled by the
entrance bounds. This proves the time limit. To transfer it to heading,
split off a fixed thin collar around $S=1$. Outside it the normalized
duration and rotation go to zero. On the slow leg the velocity becomes
tangent as the collar shrinks, and the angular speed in these time units
approaches one in magnitude, by the boundary jet. The initial heading
contributes $O(\sqrt w)$. The same comparison,
using a fixed positive lower coefficient in place of $1/4-\delta$,
gives vanishing normalized angle for escaping scaled minima. Indeed the
majorant is independent of $z$ and the integrand tends to zero pointwise
as $|z|\to\infty$. The turn interpolation between the two entrance labels
realizes each fixed scaled minimum needed here for small enough $E$.

To find the maximum, differentiate under the integral twice. The
majorants follow from the same cubic bounds on compact $z$-sets. The
identity used to integrate the derivatives is
\begin{align*}
 \bigl[24(z^2+4)(z^2+16)\partial_{zz}
       +96z(z^2+10)\partial_z+30(z^2+4)\bigr]\frac1{2\sqrt{P_z(t)}}
  &=\partial_t\frac{-Q_z(t)}{2P_z(t)^{3/2}},\\[-.3em]
 Q_z(t)&=3(3z^4+8z^2+176)t^2\\
 &\quad +12z^3t^3+5(z^2+4)t^4 .
\end{align*}
Both boundary values of the primitive vanish. Consequently
\[
  \bigl[24(z^2+4)(z^2+16) f'(z)\bigr]'=-30(z^2+4)f(z)<0.
\]
Since $f>0$ and $f$ tends to zero at both ends, it attains its maximum.
The strict decrease gives uniqueness, strict monotonicity on the two
sides and the displayed second derivative. At $z=-1/4$ the positive
contribution to $f'$ on $(0,1/2)$ is at most $\sqrt{1/2}/16$.
The contribution on $(1,4)$ is at most $-6/128$, by bounding the
derivative integrand there by $(1/2-t)/128$. It is nonpositive on the
rest. Hence $f'(-1/4)<0$. Finally a shot approaching $z_*$ provides the
lower bound on the maximum. All maximizing sequences have bounded
scaled minima by the escape estimate. Every subsequential limit must
maximize $f$, proving both assertions about the maximum.
\end{proof}

\statement{r:count}{}{Theorem 2 - Counting primitive periodic orbits (proved)}
\begin{theorem}[Counting selected primitive cycles]\label{r:count}
The number $N(E)$ of distinct $j$ for which $L_j$ belongs to the image
of $|\phi|$ on the shooting interval satisfies
$\sqrt w\,N(E)\to\Lstar/\pi$. A subset of these indices of relative
size tending to one admits two separated primitive cycles per index.
One can choose a single integer $m(E)$ for the smooth and all sufficiently
late analytic examples with at least $m(E)$ pairwise disjoint primitive
reduced cycles on every integral square cover, where
\[
              m(E)(E/\ab)^{1/4}\ \longrightarrow\ 2\Lstar/\pi.
\]
\end{theorem}
\begin{proof}
If $B$ bounds the endpoint angles, continuity places all the realized
levels between the minimum and the maximum, with no gaps. The minimum
is in $[0,B]$, so $|N(E)-\Pe(E)/\pi|\le 1+B/\pi$. For
$0<L<\Lstar$, $f(z)=L$ has exactly two roots. Bracket each root by
two nearby scaled minima with opposite strict inequalities against
$L$. On an arc of labels crossing each bracket, take the last hit of
the first endpoint before the first hit of the second. Its image in
the minimum coordinate stays in the bracket. Continuity and the
profile limit give a shot in each bracket for every sufficiently
nearby normalized lattice level $\sqrt w L_j$. This argument allows the
minimum coordinate to turn back as a function of $q$.

On compact subintervals of $(0,\Lstar)$ finitely many such neighborhoods
suffice. The approach has a fixed clearance from the thin turning
region. Thus the minimum in each reflected passage is detected along
the full periodic trajectory. The two shots give different minima.
To exclude an earlier return, we use the fact that the reflected
orbit visits the marked turn position just once and that the radial
coordinate is strictly monotone on each incoming and outgoing leg. The period is eight times the
time to the first turn. A shorter period on a cover would give a
position period on the lift, since the total position displacement
after eight segments vanishes. It would repeat the marked visit.
Different indices give different lifted
heading increments over this primitive period. Coincident orbits would
have the same increment and the same minimum, which excludes all
overlaps, also after projection to the integral covers.

Let the compact subintervals increase to $(0,\Lstar)$. The lattice
count then gives the full leading coefficient for the paired indices.
For uniformity take the minimum of the available doubled counts over
the smooth example and a fixed late analytic tail. Joint convergence
controls all sufficiently large $n$ simultaneously for each tolerance.
There are only finitely many remaining indices in this tail, and
fixed-model convergence controls those. This proves the asserted common
lower bound.
\end{proof}

\Needspace{16\baselineskip}
\section{Center locations and their separation}\label{loc:IIb.3}
We give the quantitative argument because the asymptotic formula for
individual centers alone gives no control over adjacent gaps.

\statement{r:centers}{}{Theorem 3 - Location and spacing of the centers (proved)}
\begin{theorem}[Selected centers]\label{r:centers}
There is a common $J$ such that for every $j\ge J$ the equation
$\Pe(D_j)=L_j$ has a unique solution in the chosen low-energy bracket.
At each such energy a maximizing shot gives a nonidentity shear. For
the smooth model and every sufficiently late analytic model,
\[
 C=\ab(\Lstar/\pi)^4,\qquad j^4D_j\longrightarrow C,\qquad
                  D_j-D_{j+1}\asymp j^{-5}.
\]
The gap bounds are uniform. With superscripts $0$ for the smooth model
and $n$ for the analytic models, one also has
\[
 \sup_{j\ge J}j^4|D_j^n-D_j^0|\longrightarrow0,\qquad
                j^4D_j^n\longrightarrow C\quad(n,j\to\infty).
\]
\end{theorem}
\begin{proof}
\emph{The two variations.}
Let the transverse Jacobi matrix of the segment ending at the turn
at time $T$ be
\[
 U(T)=\begin{pmatrix}a&b\\ c&d\end{pmatrix},\qquad
 U(0)=I,\qquad ad-bc=1 .
\]
Thus $a,b$ are the displacements and $c,d$ their covariant derivatives.
Write $J_0>0$ for the incoming transverse length per unit change of
$q$. In this frame the launch variation is $(J_0,0)$ by diagonal
symmetry. The energy variation starts at zero. Appending $\dot E=0$
to the equations and differentiating the flow produces an inhomogeneous
Jacobi system. Its Wronskian with the first column has derivative
$-a(t)e^{-2\G(x(t))}\dot\theta(t)$, by differentiation of
$\G=\frac12\log(A+E)$ in the angular equation.

The endpoint must vary too. Let $J,R$ denote the transverse coordinate
and its derivative for either variation. At an incoming turn define
$\sigma=e^{-\G}\nabla\G\cdot(\cos\theta,\sin\theta)$.
Differentiating $(x-o)\cdot(\cos\theta,\sin\theta)=0$ gives
\[
        R=H\,\delta\phi+\sigma J .
\]
Adding a flow vector times the derivative of the hitting time leaves
$J,R$ unchanged. In a stationary shot $\partial_q\phi=0$, so $c=\sigma a$.
Taking the Wronskian eliminates the same obliquity term from the energy
variation. This gives
\begin{equation}\label{r:drive}
 a(T)H(T)\,\partial_E\phi(E,q)
      =-\int_0^T a(t)e^{-2\G(x(t))}\dot\theta(t)\dd t .
\end{equation}

\emph{Bounds on the incoming segment.}
At the selected maximum, and in the shrinking region of near-maximal
shots used below, the comparison estimates are
\begin{equation}\label{r:jac}
 a(T)\asymp w^{-2},\qquad b(T)\asymp w^{-2},\qquad
 H(T)\asymp w^2,\qquad J_0\asymp1 .
\end{equation}
The estimate for $H(T)$ follows from $S_{\min}-1=O(w)$ and the positive
term $w^2$. The approach to the collar has bounded length and stays
in the exterior with controlled Jacobi data. For the sign comparison
put $u=S-1$. The barrier used for the second
column, with the small coefficient $\eta_0$ of the collar estimate, is
\[
 Q=\frac{u^2}{(2+u)^2}-\eta_0 u|u|+\frac{w^2}{10}-1000w^2u .
\]
In the comparison region $0<Q<H$ and $\dot Q+KN\ge0$, with $K$
the Gaussian curvature. For a Jacobi column $(J,D)$,
\[
        (QJ-ND)'=(\dot Q+KN)J+(Q-H)D .
\]
The comparison quantity starts positive. Up to its first zero $J$
cannot take a negative minimum since at such a minimum $D\le0$ and
$QJ-ND<0$. At a first zero with $J>0$ one has $N<0$ and
$D=QJ/N<0$. If $J=0$ there instead, the left derivative is
nonpositive and uniqueness excludes $D=0$. Thus $D<0$ in either
case, including a possible endpoint zero. The displayed derivative is
strictly positive, contradicting first contact from above.

For the sizes, the smooth radial computation transports the entry
flux $HJ-ND$ to the turn where it is $H(T)J(T)$. The two entry
fluxes have uniform positive lower and finite upper bounds by the
exterior shooting estimates. For the analytic sequence one uses
comparison fluxes instead. On the outer part of the collar replace
$H$ by
\[
  \frac{(S-1)^2}{(S+1)^2}+a_0(S-1)^3+b_0w^2
\]
with upper and lower choices of $a_0,b_0$. Multiplying the resulting
flux by $\exp(c_0 S)$, with the corresponding sign of $c_0$, controls
the derivative errors by monotonicity. On the inner part
$|S-1|=O(w)$ the drift error relative to the choice $(0,1)$ is at
most $\eta w^2$ for arbitrarily small fixed $\eta$ on a sufficiently
late tail. The integrated comparison absorbs this error, using the
bound on the scaled duration. Applying this estimate to each
column bounds both $w^2a(T)$ and $w^2b(T)$
above and away from zero. In \eqref{r:drive} the first column is
comparable with its final value on a terminal subinterval of length
comparable to $w^{-1/2}$. The clockwise source
$-e^{-2\G}\dot\theta$ is positive and bounded below there. On the
remaining incoming leg the relative upper estimate bounds the total
by a constant times $a(T)/\sqrt w$, while the bounded approach
contributes a smaller error. The lower and upper comparisons give
\[
        \kappa w^{-5/2}\le\partial_E\phi(E,q)
                              \le\Lambda w^{-5/2}
\]
at a maximizing shot, for constants $\kappa,\Lambda>0$.

\emph{Comparing maxima.}
For $g(E)=(\ab/E)^{1/4}$, $4\ab g'=-w^{-5/2}$.
The branch $-\phi(\cdot,q)$ for a maximizing $q$ at $E$ touches
$\Pe$ from below at $E$. Subtract $4\ab k g$ from both functions.
For $k=\kappa/2$ the touching branch has strictly negative derivative
at contact. Each point has strictly larger values of the difference
to its immediate left. For $k=2\Lambda$ the corresponding larger
values lie to the right. Applying the maximum principle on closed
subintervals to these two continuous differences proves that for
$0<x<y$ sufficiently small,
\begin{equation}\label{r:height}
 4\ab(\kappa/2)(g(x)-g(y))
 <\Pe(x)-\Pe(y)<4\ab(2\Lambda)(g(x)-g(y)).
\end{equation}
This step uses no differentiable selection of the maximizing label.

The maximum tends to infinity as $E\downarrow0$. On the rest of the
bracket, away from zero, continuity on a compact interval gives a
bound. Hence each sufficiently high level is attained once, in the
interval of strict decrease. The profile limit at $D_j$ gives the
coefficient $C$. Substitution of $x=D_{j+1}$, $y=D_j$ in
\eqref{r:height} puts the difference of the two $g$-values between fixed
positive constants, since $L_{j+1}-L_j=\pi$. Both values are comparable
to $j$. Applying the mean value theorem to $\ab g^{-4}$ proves the gap
estimate. The same proof works in the joint limit. For any tolerance
the joint estimate controls the high indices, and continuity of each
fixed crossing under approximation handles the remaining finite set.
This proves weighted uniform convergence.

Finally the vertical turn is on the symmetry axis, where $\sigma=0$.
Stationarity gives $c=0$. The reflected two-segment matrix, up to the
choice of signs of the transverse frame, has diagonal entries $ad+bc$
and off-diagonal entries $2bd$ and $2ac$. It is a nonidentity shear
since $b>0$ and $ad=1$. The fourth power retains nonzero shear.
\end{proof}

\Needspace{8\baselineskip}
\section{Energy intervals with two periodic orbits}\label{loc:IIb.4}
\statement{r:strip}{}{Theorem 4 - Intervals with two periodic orbits (proved)}
\begin{theorem}[Prescribed strips]\label{r:strip}
Fix an integer $k\ge0$ and $0<\varepsilon\le1$. There are
$0<u<v$, $\gamma>0$ and $K_0$ such that for the smooth model and
all sufficiently late analytic models, every $j\ge K_0$ gives
\[
 I_j=[D_j-vD_j^{9/2},\,D_j-uD_j^{9/2}]
                    \ \subset\ (D_{j+1},D_j).
\]
At each $E\in I_j$ there are reduced periodic returns, in both mechanical
clocks, with determinant one and traces respectively in
\[
           (2-\varepsilon,2-\gamma),\qquad(2+\gamma,2+\varepsilon).
\]
No characteristic root has order at most $k+2$. Each model uses its
own centers.
\end{theorem}
\begin{proof}
\emph{Trace as a function of the slope.}
With the notation of the preceding proof put $\beta=c/a$ and $x=bc$.
The two-segment matrix has trace $2+4x$ and determinant one. Doubling
twice gives the full trace
\[
 \mathcal T(x)=((2+4x)^2-2)^2-2
       =2+64x(x+1)(2x+1)^2 .
\]
Near zero $\mathcal T(x)-2$ has the sign of $x$. A sufficiently small
punctured neighborhood of 2 avoids all the finitely many traces
$\zeta+\zeta^{-1}$ for roots of unity of the specified orders. Since
$x=ab\beta$ and $ab\asymp w^{-4}$, it suffices to find two level
crossings with opposite signs of $\beta$ and
\begin{equation}\label{r:beta}
                 \eta w^4<|\beta|<\rho_1 w^4
\end{equation}
for a sufficiently small $\rho_1>0$ and some $0<\eta<\rho_1$.
This also gives the uniform positive trace gap.

\emph{Curvature of the shooting curve.}
Set $h=\beta-\sigma$. At the maximum $h=0$. At a vertical shot
$h=\beta$. The moving endpoint equation gives
$\partial_q\phi=(J_0a/H)h$. Differentiating the Jacobi equation along
the launch family and using its Wronskian gives
\[
 \partial_q\beta=
 -\frac{J_0}{a(T)^2}\int_0^T a(s)^3\nabla_\perp K(s)\dd s
 -(K(T)+\beta^2)\partial_qT .
\]
Here $\nabla_\perp$ denotes differentiation in the positive unit
normal of the Jacobi frame. The first term comes from variation of
curvature, the second from moving the terminal time. In the near-maximum
region $\Pe+\phi<1$ and $|h|\le w^4$, the first term lies between
positive multiples of $a(T)/\sqrt w$. To see the scale, the normal
derivative has strict negative sign on the incoming collar, and on
the final segment $a(s)$ is comparable to $a(T)$ for a time of order
$1/\sqrt w$. The bounded approach is absorbed using the uniform lower
bound on $a(T)$.
The time and obliquity corrections together are $O(w^{-2})$.
In particular the derivative of the
obliquity term is included even though the term vanishes at the
vertical level. Combining with \eqref{r:jac} yields
\[
 h'>0,\qquad \phi'=A_1 h,\qquad
        2l w^{-3/2} h'\le A_1\le 2H_1w^{-3/2} h'
\]
for fixed $l,H_1>0$, with primes now denoting label derivatives.

Compare $\phi-lw^{-3/2}h^2$ and $\phi-H_1w^{-3/2}h^2$
on either side of $h=0$. Their derivative signs give
\[
 l w^{-3/2} h^2\le\phi+\Pe\le H_1w^{-3/2}h^2 .
\]
Follow each side up to the first level crossing or the boundary
$|h|=\rho_1 w^4$. The shooting interval endpoints have bounded
angle, so a high level cannot end there while still below $-L_j$.
Thus whenever
\[
     H_1\eta^2w^{13/2}<\Pe(E)-L_j<l\rho_1^2w^{13/2}<1 ,
\]
both crossings occur before the outer boundary and after
$|h|=\eta w^4$. This proves \eqref{r:beta}.

\emph{Choosing the offsets.}
For $E<D=D_j\le2E$, \eqref{r:height} bounds $\Pe(E)-L_j$
above and below by constants times $(D-E)w^{-5/2}$.
For $uD^{9/2}\le D-E\le vD^{9/2}$ the resulting bounds are
constant multiples of $u w^{13/2}$ and $v w^{13/2}$ respectively.
Choose $v$ small enough for the upper inequality, then $u\in(0,v)$,
then $\eta$ small enough for the lower inequality. All constants
work on a common analytic tail by the joint estimates. The center
gaps are of order $j^{-5}$ and the offsets of order $j^{-18}$, so
the strict inclusion follows upon increasing $K_0$. The changes of
clock add a flow-direction term to the derivative. The transverse
quotient removes it and preserves the trace calculation.
\end{proof}

\lead{Choosing the intervals before or after approximation}
We can first fix the analytic member and then any sufficiently
large $j$ before choosing
$k,\varepsilon$. A whole interval $(x,D_j)$ works, now with $\gamma=0$.
Near an analytic maximizing shot the stationary level has
finite order because the phase is analytic and nonconstant on the
shooting interval. The local level analysis gives simple
crossings on either side just below the center, with traces approaching
two. The neighborhood can shrink with the choices. Alternatively we can keep the energies of a chosen
smooth strip. The strict crossing and trace inequalities persist on
a neighborhood of each point of that strip under analytic approximation.
A finite subcover gives one threshold for that strip. This threshold
can depend on $j$.

\statement{r:mass}{}{Corollary 5 - Length in the energy parameter (proved)}
\begin{corollary}[Length in the energy parameter]\label{r:mass}
Put $U_m=\bigcup_{j\ge m}I_j$. For the strips in
Theorem~\ref{r:strip},
\[
 m^{17}|U_m|\longrightarrow\frac{(v-u)C^{9/2}}{17},\qquad
 \frac{|U_{K_0}\cap(0,x]|}{x^{17/4}}
                   \longrightarrow\frac{(v-u)C^{1/4}}{17}
                   \quad(x\downarrow0).
\]
\end{corollary}
\begin{proof}
The ordered strips are disjoint and measurable. Their lengths
$(v-u)D_j^{9/2}$ are asymptotic to $(v-u)C^{9/2}j^{-18}$.
Compare the successive differences of $|U_m|$ and $m^{-17}$.
Their ratio tends to $(v-u)C^{9/2}/17$ since
$m^{-17}-(m+1)^{-17}\sim 17m^{-18}$. Both sequences tend to
zero. Telescoping the upper and lower comparisons proves the first limit. For $D_{m+1}\le x\le D_m$ the cutoff
measure is between the two successive tail masses. Since
$x\sim Cm^{-4}$, division gives the second limit. Neither computation
measures a set of initial conditions on a fixed shell.
\end{proof}

\Needspace{8\baselineskip}
\section{The local return and confinement for finite times}\label{loc:IIb.5}

From now on use a sufficiently late \emph{analytic} example unless
otherwise specified. A derivative with trace in $(-2,2)$ describes
the linearized dynamics. To obtain an estimate on actual trajectories
we first construct a return defined on a neighborhood.

\statement{r:section}{}{Proposition 6 - A section for the two flows (proved)}
\begin{proposition}[A section in both clocks]\label{r:section}
The analytic returns of Theorem~\ref{r:strip} and the analytic negative
returns in \inpart{II} admit a transverse analytic return germ $R$ fixing
zero, with positive analytic return time and a positive invariant
area density $\omega$ normalized by $\omega(0)=1$. Its derivative
represents the two transverse mechanical derivatives in one frame.
There are local analytic area coordinates tangent to the identity.
\end{proposition}
\begin{proof}
At a point $p$ of the periodic orbit let $\mathcal F_p$ be the linear
map taking a variation to its coordinates in the frame of
\plink{sec:marked}{Section~3.3 of Part~A}, with $\ph=\G$. The first
coordinate is along the flow. On the cover take the affine section
$\sigma_p(z)=p+\mathcal F_p^{-1}(0,z_1,z_2)$.
Near the end of one lifted period solve
\[
           \Phi_{\tau(z)}\sigma_p(z)=\sigma_p(Rz)+d
\]
for time and the two outgoing section coordinates. Here $d$ records
the angular turn, or the spatial lattice displacement for a circulating
orbit. The derivative in the three unknowns is invertible by
transversality. Analytic flow dependence and the implicit function
theorem give the germ with $\tau(0)>0$. Differentiation adds a flow
vector times $\dd\tau$. Taking transverse coordinates removes this
term, as well as the corresponding terms for both mechanical clocks.

Contract the invariant volume with the vector field and evaluate on
the ordered section basis. The resulting density is $\omega$.
Invariance of the volume and cancellation of flow-direction terms
give
$\omega(Rz)\det DR(z)=\omega(z)$.
At the origin the frame gives density one. Shrink the domain to make
the density positive and the return injective with analytic inverse.
The change $(x,y)\mapsto(x,\int_0^y\omega(x,s)\dd s)$ has Jacobian
$\omega$ and derivative $I$ at zero. We can evaluate the integral as
a difference of primitives of the flux in the angular coordinate.
Conjugation therefore gives a local return preserving ordinary area.
\end{proof}

\statement{r:effective}{}{Theorem 7 - Approximate first integral (proved)}
\begin{theorem}[An approximate first integral]\label{r:effective}
Assume the return of Proposition~\ref{r:section} has trace in $(-2,2)$
and no characteristic root of order through $k+2$. There are a real-linear
isomorphism $W:\R^2\to\C$ and a function $H$ analytic at zero with
\[
 H(z)=|Wz|^2+o(\|z\|^2),\qquad H(Rz)-H(z)=o(\|z\|^{k+2}).
\]
There exists $L>0$ such that for every sufficiently small $r>0$,
\begin{equation}\label{r:conf}
       \|z\|\le r,\quad nr^k\le1
            \quad\Longrightarrow\quad \|R^nz\|\le Lr .
\end{equation}
This holds for the elliptic return throughout each analytic strip of
Theorem~\ref{r:strip}. At every accessible negative shift one can take
$k=4$.
\end{theorem}
\begin{proof}
The determinant is one. In the coordinate $\xi=Wz$ the linear map is
multiplication by $\lambda$ with $|\lambda|=1$. Begin with
$H_2=|\xi|^2$. Its one-step difference vanishes through degree two.
Suppose degrees below $d\le k+2$ have been removed. Expand the degree
$d$ part as a sum of $\xi^p\bar\xi^q$, $p+q=d$. Adding a homogeneous
term of degree $d$ to $H$ changes that coefficient of the difference
by its own coefficient times $\lambda^{p-q}-1$. This factor is nonzero
for $p\ne q$. Solve by division, taking the real part of the resulting
correction. The only possible remainder is a real multiple of
$|\xi|^d$ in even degree.

A nonzero radial remainder would make the difference strictly of one
sign throughout a sufficiently small punctured neighborhood. Replacing
$R$ by its local inverse if needed, take the decreasing direction.
On a small ball, $H$ lies between two positive multiples of $\|z\|^2$.
A small positive closed sublevel inside this ball is compact and its
image stays in the chart. Strict decrease and compactness place the
entire image below the chosen level. The missing open layer has
positive weighted area, contradicting preservation. Induction now gives $H$.

Choose $a,b>0$ with $a\|z\|^2\le H(z)\le b\|z\|^2$ and $L\ge1$
with $aL^2>b+1$. For small enough $r$ the difference is bounded by
$r^{k+2}$ on $\|z\|\le Lr$. By continuity its image stays in the
chart where the quadratic bounds hold. Up to the first possible exit,
$H(R^nz)\le br^2+nr^{k+2}\le(b+1)r^2$, which rules out that exit.
On a negative analytic shell the trace is strictly between 1 and 2.
The eigenangle is in $(0,\pi/3)$, so no order through six occurs.
\end{proof}

\lead{Returning in physical time}
For each system we sum the successive return times along the iterates
of $R$. Each return time is bounded above and away from zero. The
elapsed time in the equal-mass square is half that in the interval.
At the $n$th return the lift is
$\sigma_p(R^nz)$ plus the accumulated angular deck vector. Folding
recovers the reflecting state. Reconstruction in the square adds
the center displacement $tP/2$ to each particle. The positive time
bounds and smooth dependence over one bounded flight show that
intermediate states on the reduced torus stay within $O(r)$ of the
periodic orbit up to time $c/r^k$. The comparison phase along that
orbit may vary.

\statement{r:stays}{}{Corollary 8 - Volume remaining near the orbit (proved)}
\begin{corollary}[Volume surviving for a finite time]\label{r:stays}
For the elliptic return above and each positive mechanical speed
coefficient, an open set of reduced initial states of flat volume at
least $m r^2$ stays within $L' r$ of the periodic orbit for
$0\le t\le c/r^k$. Here $m,L',c>0$ are fixed for the chosen data.
If $k>0$, any neighborhood containing a tube of fixed positive radius
has survivor volume at least $c' T^{-2/k}$ for all sufficiently large $T$.
\end{corollary}
\begin{proof}
Thicken the section ball by flowing for a short fixed time in both
directions. Transversality gives a local diffeomorphism with Jacobian
bounded below. Restrict its lift to one injective projection chart.
The product of time length and section area gives the asserted open
set and lower bound. Short extra flights only change the constants.
For a fixed tube take $r=(c/T)^{1/k}$ and increase $T$ until $L'r$
fits inside it.
\end{proof}

\Needspace{8\baselineskip}
\section{Escape on the hyperbolic branch}\label{loc:IIb.6}
Let $B_s$ denote the closed section ball about zero in the fixed
coordinate norm. Put
\[
  A_n(s)=\{z:\ R^i z\in B_s\ \text{for }0\le i\le n\},\qquad
  a_n(s)=|A_n(s)|,
\]
where $|\cdot|$ is coordinate area.

\statement{r:escape}{}{Theorem 9 - Two-sided escape (proved)}
\begin{theorem}[Two-sided local escape]\label{r:escape}
For a return in Proposition~\ref{r:section} with $t=\tr DR(0)>2$ put
$\lambda=(t+\sqrt{t^2-4})/2$. For any $1<M<\lambda<L$ there are
$c,r>0$ such that for every $0<s\le r$ and every $n\ge0$,
\[
       cL^{-n}\le\frac{a_n(s)}{|B_s|}\le16M\,M^{-n}.
\]
Almost every state in a sufficiently small ball eventually exits it.
\end{theorem}
\begin{proof}
Cayley--Hamilton and differentiability give the two-step relation
$R^2z-tRz+z=o(\|z\|)$.
Since $t>M+1/M$, on a small ball the relation implies
$(M+1/M)\|Rz\|\le\|R^2z\|+\|z\|$.
The error can be absorbed in $\|Rz\|$ since $DR(0)$ is invertible.
For $z\in A_{2m}(s)$ compare the norms of its iterates with
$s(M^{-i}+M^{i-2m})$. This comparison sequence satisfies the equality
and bounds both endpoints. A positive interior maximum of the
difference would contradict $M+1/M>2$. Thus
$R^m A_{2m}(s)\subset B_{2s M^{-m}}$. With $1/2\le\omega\le2$,
preservation of weighted area gives the upper bound $16 M^{-2m}$
for the even-time fraction.

For the converse use the function
\[
       G(z)=\|Rz-\lambda^{-1}z\|+(L-\lambda)\|z\| .
\]
It is comparable to $\|z\|$ locally. Substituting
$t=\lambda+\lambda^{-1}$ in the same recurrence gives
$G(Rz)\le L G(z)$ after shrinking the ball. The spare term
$(L-\lambda)(L-\lambda^{-1})\|z\|$ absorbs the error.
The inverse satisfies the same recurrence to first order. Consequently
a ball of radius $c_0s L^{-m}$ consists of midpoints staying in $B_s$
for $m$ steps in both directions. Its weighted area yields a lower
fraction $c_0^2 L^{-2m}/4$. Monotonicity in $n$ gives both inequalities
for odd times after adjusting $c$. Finally use continuity from above.
\end{proof}

\Needspace{8\baselineskip}
\section{Long visits and correlations}\label{loc:IIb.7}
In this and the next section the reduced measure $\mu$ is the finite flat
volume of the position and heading torus. It is invariant
for the mechanical flow $\Psi_t$ at each positive speed coefficient.
For a centered real test $u$ and sampling interval $s>0$ put
\[
 C_u(t)=\int u(x)u(\Psi_t x)\dd\mu(x),\qquad
 S_n=\sum_{i=0}^{n-1}u\circ\Psi_{is},\qquad V_n=\int S_n^2\dd\mu .
\]

\statement{r:stats}{}{Theorem 10 - Lower bounds from long visits (proved)}
\begin{theorem}[A finite-order statistical obstruction]\label{r:stats}
Under Theorem~\ref{r:effective} with $k>2$ there is a continuous
centered $u$, analytic on lifting, that works for all positive speed
coefficients. The function $C_u$ fails to be absolutely integrable on
$[0,\infty)$. For every $s>0$ there exist $b,B,c>0$ such that, for
all large $n$,
\begin{align*}
 V_n&\ge c n^{2-2/k},\\
 \#\{1\le i<n:C_u(is)\ge b i^{-2/k}\}&\ge Bn^{1-2/k}.
\end{align*}
The sampled correlation partial sums are unbounded above.
\end{theorem}
\begin{proof}
The projected periodic orbit is compact and null, being a smooth curve
in dimension three. Choose a nonnegative trigonometric function $q$
with $q<1$ on this orbit and $q>1$ on some open set. For instance,
choose a sum of translated cosine peaks with its unique maximum at a
point outside the orbit, add a constant for positivity and rescale
using the strict gap. The normalized mean $m_d$ of $q^d$ exceeds two
for large $d$. Then $u=m_d-q^d$ is centered and at least one on a
tube of the orbit. Parametrization does not affect this choice.

By Corollary~\ref{r:stays}, $S_n\ge n$ on a set of volume bounded
below by a positive multiple of $(ns)^{-2/k}$. This proves the
variance bound. In continuous time the same argument gives a lower
bound of order $T^{2-2/k}$ on the second moment of
$\int_0^T u\circ\Psi_t\dd t$. If $C_u$ were absolutely integrable,
Fubini and stationarity would give the upper bound
$2T\int_0^\infty|C_u(t)|\dd t$, a contradiction.

For sampling, write $S_{n+1}=u+S_n\circ\Psi_s$. Stationarity gives
$V_{n+1}-V_n=2\sum_{i=0}^n C_u(is)-C_u(0)$. Summing yields
\[
       V_n=n C_u(0)+2\sum_{i=1}^{n-1}(n-i) C_u(is).
\]
The weighted sum is a sum of partial sums. An upper bound on all
partial sums would give $V_n=O(n)$. More quantitatively put
$\delta=2/k<1$. The terms below the threshold $b i^{-\delta}$
contribute at most $2b n^{2-\delta}/[(1-\delta)(2-\delta)]$
by integral comparison. Choose $2b<c(1-\delta)(2-\delta)$.
Each remaining term contributes at most $2n C_u(0)$ by
Cauchy--Schwarz. The linear diagonal term is negligible, so at least
$B n^{1-\delta}$ positive lags remain for large $n$.
\end{proof}

\Needspace{16\baselineskip}
\section{The fourth harmonic at high energies}\label{loc:IIb.8}
For a gas on the repeating straight channel the test can be made
independent of the orbit selection and the order of the estimate.
We use the equal-mass channel first, then transfer the test to the
arbitrary-mass square.

\statement{r:order}{}{Theorem 11 - Confinement to every finite order (proved)}
\begin{theorem}[All orders for one return]\label{r:order}
For each sufficiently late fixed analytic example there is a $B_0>0$
such that $E>B_0(k+3)^2$ suffices for \eqref{r:conf} at order $k$
on the circulating channel. There also exist $B>0$ and a countable
set $D\subset\R$ such that at every $E>B$ outside $D$ a single
elliptic return works for all finite orders. For these $E$ the reduced torus admits one common function
\[
                         u=-2\cos(4\theta)
\]
with zero mean and autocorrelation that is not absolutely integrable.
For every positive mechanical speed coefficient, every $s>0$ and
every $\alpha>0$,
\begin{equation}\label{r:power}
 \lim_{n\to\infty} n^{\alpha-2}V_n=+\infty,\qquad
 \limsup_{n\to\infty} n^\alpha C_u(ns)=+\infty .
\end{equation}
\end{theorem}
\begin{proof}
The channel of Part~II has lifted state
$(\pi/2+x,\pi/2-x,-\pi/4)$. During a circuit it advances by
$(2\pi,-2\pi)$ in position. Its longitudinal speed is positive.
Subtract the displacement when taking the section. The argument
of Proposition~\ref{r:section} then produces a local analytic return
preserving weighted area. In the reference mechanical parametrization
the period is at most $2\pi/\sqrt E$, the determinant equals one and
the trace $t(E)$ satisfies, for high $E$,
\[
                 1<t(E)<2,\qquad 0<2-t(E)\le C_0/E .
\]
If a nontrivial root of unity has order at most $k+2$, its trace
lies below 2 by at least a constant times $(k+3)^{-2}$. The strict
trace bound therefore excludes these roots above the quadratic
threshold. Apply Theorem~\ref{r:effective} in the translated section.

For a fixed member, analytic dependence of the flow with the energy
retained as an extra coordinate gives analytic dependence of the
crossing equation. Its time derivative is nonzero and the positive
longitudinal coordinate has a unique crossing of the prescribed
displacement. The local analytic solutions for the period agree.
The transverse derivative at this period gives an analytic function
$t(E)$ on the positive half-line. It tends to 2 from below at infinity,
so it is nonconstant. By the real analytic identity theorem every
level set on the high-energy half-line is discrete and hence countable.
Take the union for the countably many root-of-unity traces. Off this
set the same return has the hypotheses of Theorem~\ref{r:effective}
at every order.

Translation in $\theta$ by $\pi/4$ negates $u$, proving centering.
The value on the channel is 2. Thus $u$ works in the tube argument
at every order, including for continuous time. For a prescribed
$\alpha>0$ choose $k>2$ so that $2/k<\alpha$. The variance lower
bound gives $n^{\alpha-2}V_n\ge c n^{\alpha-2/k}$. There are
arbitrarily large positive lags $i$ with $C_u(is)\ge b i^{-2/k}$.
These prove both limits as stated.
\end{proof}

\statement{r:physical}{}{Theorem 12 - Physical correlations (proved)}
\begin{theorem}[The obstruction on physical probability spaces]\label{r:physical}
With $B,D$ chosen before masses or momentum, at each $E>B$ outside
$D$ the two physical models have centered measurable tests $f$ for
which, for all $s>0$ and all $\alpha>0$,
\[
 \limsup_{n\to\infty}n^\alpha
       \int f(z)f(\Phi^{\rm phys}_{ns}z)\dd\nu(z)=+\infty .
\]
Here $\nu$ is the normalized physical shell law. The interval has
two unit masses and the analytic test
\[
              f=-2+\frac{16p_1^2p_2^2}{(p_1^2+p_2^2)^2}.
\]
The square permits all $m_1,m_2>0$ and all total momenta $P$,
at energy $|P|^2/[2(m_1+m_2)]+E$. The test there is the fourth
harmonic evaluated at the recovered relative heading.
\end{theorem}
\begin{proof}
On the reflecting shell the displayed expression equals
$-2\cos(4\theta)$ by the double-angle formula. Its denominator is
positive by accessibility and it is invariant under reversal of
either momentum. Thus it descends through the folding map. For the
square, subtract the mass fraction of the total momentum from the
first momentum, undo the relative scaling and recover the direction
in the conformal coordinates. We then reduce this relative coordinate
to the basic torus. Its pullback is independent of the center phase.
The mass-weighted quotient construction of \inpart{I} gives the actual
two-body trajectories also on the shifted shell.

In each case normalize the flat measure on the common cover.
The physical and reduced tests have the same pullback at time zero.
For a fixed clock ratio $a>0$ the pullbacks also agree at physical time
$t$ and reduced time $a\cdot t$. Changing variables, we obtain the
physical correlation by dividing the reduced correlation at $a\cdot t$
by the total flat mass. Apply \eqref{r:power} with sampling period
$a\cdot s$. This argument uses only preservation of measure. In particular, the resulting obstruction to power-law decay
is compatible with correlations tending to zero.
\end{proof}

\Needspace{10\baselineskip}
\section{When does confinement persist for all time?}\label{loc:IIb.9}
Consider a return from Proposition~\ref{r:section} or the circulating
section of Theorem~\ref{r:order}. Use the survivor areas $a_n(s)$ of
Section~\ref{loc:IIb.6}. The distinction between a fixed radius and a radius allowed
to shrink with $n$ determines the conclusion.

\statement{r:area}{}{Theorem 13 - Persistent area implies nonergodicity (proved)}
\begin{theorem}[Persistent area and the high-energy alternative]\label{r:area}
Suppose for every sufficiently small $s>0$ one has
\begin{equation}\label{r:persist}
               \inf_{n\ge0}a_n(s)>0 .
\end{equation}
Then the two original physical flows at this shift are nonergodic,
including the unit-mass square at every total momentum.
At each high energy with the all-orders conclusion of
Theorem~\ref{r:order}, either this physical nonergodicity holds or
there is an elliptic channel section on which, for every sufficiently
small fixed $s>0$,
\[
     a_n(s)\longrightarrow0,\qquad
     n^\alpha a_n(s)\longrightarrow+\infty\quad\text{for every }\alpha>0 .
\]
\end{theorem}
\begin{proof}
Monotonicity in $s$ extends the premise to all radii. For $s$ small
enough to use the injective chart, put $K_n=R^n A_{2n}(s)$.
Each $K_n$ is compact. Discarding the first and last steps of a
segment shows $K_{n+1}\subset K_n$. Weighted area is preserved,
and the density is bounded above and below on $B_s$, so
\eqref{r:persist} implies positive area of $K=\bigcap_n K_n$.
The same shifted segment argument gives $RK\subset K$.
For any point of $K$, the predecessors in the arbitrarily long
segments belong to every shorter midpoint set. Compactness and
local invertibility give a predecessor in $K$, so $RK=K$.

Sweep $K$ under the flow up to its return times. A short transverse
tube has positive volume, and the complete sweep is invariant because
the return maps $K$ onto itself. For the circulating case the lattice
displacement disappears under projection. As $s$ shrinks, continuity
of the return time and of the flow places the sweep in arbitrarily
small neighborhoods of the closed reduced orbit. That orbit has zero
volume. Thus there are invariant sets of arbitrarily small positive
volume. The finite symmetrization and mechanical transfer of Part~II
give the conclusion on both physical shells.

If \eqref{r:persist} fails, then at some radius and all smaller radii
the decreasing sequence $a_n(s)$ tends to zero. At an all-orders
energy, choose $k>2/\alpha$. For large $n$, \eqref{r:conf} with
$r=n^{-1/k}$ places the entire ball $B_r$ in $A_n(s)$, since $Lr<s$.
Its area is a positive constant times $n^{-2/k}$. This proves the
second limit.
\end{proof}

\Needspace{19\baselineskip}
\lead{Another sufficient condition}
Forward Lyapunov stability of the return in the canonical chart
also suffices. Here is one way of establishing this stability.
Suppose on a common neighborhood
there are constants $a,b>0$ and functions $H_j$ such that at each
point $z$, eventually in $j$,
\[
 a\|z\|^2\le H_j(z)\le b\|z\|^2,\qquad
       H_j(Rz)-H_j(z)\longrightarrow0 .
\]
Along any fixed finite segment in that neighborhood the differences
telescope. Passing to the limit bounds the square of the final norm
by $b/a$ times the initial square. Choose a smaller ball whose image
lies in the common neighborhood. A first exit from that ball for
sufficiently small starting data would contradict this bound.
Convergence of the functions $H_j$ themselves is unnecessary.

\formalnote{For the negative analytic shifts, the positive strips and
the high-energy channel, the formal proof gives neither a persistent
area bound nor a common neighborhood for the approximate integrals.
The radii in Theorem~\ref{r:effective} depend on the order. On the smooth
positive strips one would also need a version of the return argument
with finite differentiability. For the smooth negative shifts the
invariant region is constructed directly in \inpart{II}.}

\paperpart{III}{Equilibration on a growing ring}
What can we infer about the distribution of a large number of particles from the microcanonical measure if the motion is not ergodic? We consider a gas for which this measure gives the right prediction for a class of initial states far from equilibrium. The time for which we can justify the prediction depends on how the gas is prepared.

\section{The gas on a ring}\label{loc:III.1}
One explanation of the approach to equilibrium, attributed by Simon to Wightman \cite[p.~428 and reference~20]{simon}, is that one ergodic component occupies a fraction of phase space tending to one as the volume increases at fixed particle density. In Problem~2B Simon also asked for another explanation if this one fails.

In the following example every ergodic component has measure zero, independently of the size of the ring. Nevertheless we can prescribe a nonuniform distribution of the particles at time zero and estimate when their empirical distribution will be close to that of a typical point of the energy surface. We give upper and lower bounds on the probabilities of the sets of initial conditions we use. These probabilities are exponentially small.

\lead{The scaling}
Take $N\ge2$ and fix a number density $\rho>0$. Put $L=N/(2\pi\rho)$ and take $N$ unit masses with positions $q_i$ on a ring of circumference $2\pi L$ and velocities $v_i\in\R$. Use a fixed $0<\kappa\le 1/100$ and the Hamiltonian
\begin{equation}\label{eq:H}
 H_N=\sum_{i=1}^N \frac{v_i^2}{2}
        +\frac{\kappa}{N}\sum_{i<j} W((q_i-q_j)/L),
 \qquad W(x)=\cos(2x)-\cos x .
\end{equation}
All pairs interact. In coordinates $x_i=q_i/L$ of period $2\pi$ and time $s=t/L$, Hamilton's equations read
\begin{equation}\label{eq:particles}
    x_i'=v_i,\qquad v_i'=\frac{1}{N}\sum_{j=1}^N K(x_i-x_j),
    \qquad K(x)=-\kappa W'(x)=\kappa\sin x\,(4\cos x-1).
\end{equation}
Thus a positive shorter displacement gives a repulsive force up to $\arccos(1/4)$ and an attractive force from there to $\pi$. The physical crossover distance grows with $L$. This choice permits a quantitative treatment of phase mixing in a large system. Our estimates therefore give no answer for an interaction of fixed microscopic range.

\lead{What is measured}
We compare spatial and velocity distributions at box scale. A measurement can depend jointly on position and velocity. Tests resolving a fixed microscopic position interval as $L$ grows have increasing Lipschitz cost in the normalized coordinates. The estimates concern macroscopic observations.

In the usual Hamiltonian mean-field model the interaction has a single cosine term \cite{hmf}. For a model involving the first two harmonics see Teles et al.~\cite{teles}. Here we give the two terms opposite signs. This gives the change in sign of the force and allows us to estimate both terms separately.

\subsection{Observable, ensemble and time scale}\label{loc:III.1.1}
Let $\unif$ be uniform probability on $\T=\R/(2\pi\Z)$. Use the Gaussian density $M(v)=(2\pi)^{-1/2}\exp(-v^2/2)$ and define
\[
  \eq=\unif\otimes M(v)\dd v,\qquad
  \mu_N(s)=\frac{1}{N}\sum_i\delta_{(x_i(s),v_i(s))}.
\]
We use the first Wasserstein distance $\wone$ for circular distance plus absolute velocity difference. Equivalently it tests all functions of Lipschitz constant at most one. Let $\sigma_N$ be normalized Liouville volume disintegrated on the shell
\[
           \Sigma_N=\left\{\sum_i v_i=0,\quad H_N=N/2\right\}.
\]
As $N$ grows we keep $\kappa$ fixed in \eqref{eq:particles}.

Write $Z_j(f)=\int e^{ijx}\dd f$, $Z_j(s)=Z_j(\mu_N(s))$ and
$D_N(s)=\wone(\mu_N(s),\eq)$. Let $J_N=\sum_i x_i\bmod 2\pi$. For every $\gamma\in\T$, let $\sigma_N^\gamma$ be the law obtained by rotating a shell sample through $[\gamma-J_N]/N$, with brackets denoting the representative in $[-\pi,\pi)$. Below, $\nu_N$ denotes either $\sigma_N$ or any $\sigma_N^\gamma$.

\statement{thm:equi}{}{Theorem 1 - Equilibrium and a fixed initial density (proved)}
\begin{theorem}[Equilibrium and a fixed preparation]\label{thm:equi}
Fix $0<\epsilon\le1/2$. There exists a single law $f_0$, valid for every large $N$, with smooth positive density relative to $\dd\unif\dd v$, finite first moment, mean velocity zero and $\int\cos x\dd f_0\ge\epsilon/3$.
\begin{enumerate}
\item For $N\ge2$ the shell law is invariant and nonergodic. Every ergodic probability supported on $\Sigma_N$ is concentrated on a shell-null set. For every $d>0$, $\nu_N\{D_N(0)\ge d\}\to0$ uniformly in the choice of law.
\item For all sufficiently large $N$ the relatively open set
\[
 \mathcal A_N=\{X\in\Sigma_N:\wone(\mu_N(0),f_0)<N^{-1/8}\}
\]
satisfies $e^{-5N}\le\nu_N(\mathcal A_N)\le128e^{-N\epsilon^2/128}$ for all the laws simultaneously.
\item Throughout this set and for every $s\ge0$,
\begin{equation}\label{eq:bound}
  \frac{12\epsilon}{25(1+s)}-N^{-1/8}e^s
  \le D_N(s)\le N^{-1/8}e^s+\frac{137\epsilon}{1+s}.
\end{equation}
In particular, convergence to $\eq$ is uniform over this preparation and physical times in $L[a_N,c_0\log N]$ whenever $a_N\to\infty$, $0<c_0<1/8$ and $a_N\le c_0\log N$ eventually.
\item On the same set, $|Z_1(s)|\le N^{-1/8}e^s+\epsilon e^{-s}$ for every $s\ge0$.
\end{enumerate}
\end{theorem}
\lead{Relation to Landau damping}
Caglioti and Maffei~\cite{cm} prescribed the asymptotic motion in their study of the Vlasov--Poisson equation on a circle. We follow the scattering approach of Benedetto, Caglioti and Rossi~\cite{bcr} for the Vlasov--HMF equation. For the forward problem Faou and Rousset~\cite[Section~\ref{loc:III.5}]{fr} consider finite sums of cosine potentials. We compare the continuum and particle motions by the stability argument of Dobrushin~\cite{dob}. Below we prove the estimates with the constants needed for this particular gas.

\section{The equilibrium prediction}\label{loc:III.2}\label{sec:micro}
For a probability $f$ with finite second velocity moment, put
\[
 D(f)=|Z_2(f)|^2-|Z_1(f)|^2,\qquad
 \mathcal E(f)=\tfrac12\int v^2\dd f+\tfrac\kappa2D(f).
\]
Since $W(0)=0$, one has $H_N/N=\mathcal E(\mu_N)$ exactly, including the diagonal terms. Hence on $\Sigma_N$ the velocity sphere in the zero-sum subspace has squared radius $N(1-\kappa D)$, with $D=D(\mu_N)$ a function of positions alone. This is at least $N(1-\kappa)>0$, so the two constraints are independent everywhere.

\lead{Disintegration}
Start with independent uniform angles $x_i$ and independent standard normal variables $g_i$ independent of them. Write
\[
  \overline g=N^{-1}\sum_i g_i,\qquad S^2=N^{-1}\sum_i(g_i-\overline g)^2,\qquad
  v_i=\frac{\sqrt{1-\kappa D}}{S}(g_i-\overline g).
\]
The conditional velocity distribution is uniform on the sphere by rotational invariance in the zero-sum subspace. Call this reference law on the shell $\tau_N$. In dimension $N-1$ radial volume is proportional to $r^{N-2}\dd r$, and differentiation of energy contributes $r\dd r$. Thus
\begin{equation}\label{eq:density}
        \frac{\dd\sigma_N}{\dd\tau_N}
       =\frac{B_N}{\mathbb E_{\tau_N}B_N},\qquad
        B_N=(1-\kappa D)^{(N-3)/2}.
\end{equation}
Constant Jacobians from $L$ and the momentum constraint cancel.

\lead{Why the shell law is invariant}
We sample the direction by normalizing a uniform point of the unit ball of the zero-sum subspace. Centering Gaussian coordinates gives the same direction. Indeed the Gaussian density factors in the mean and orthogonal coordinates. In the latter coordinates each superlevel set of the density is a centered ball, and radial rescaling preserves direction. Thus the normalized direction has the ball's directional law.

We first consider volume on the zero-momentum space. A force step translates the velocities in that subspace because the accelerations sum to zero. A free step translates the angles. Fubini gives volume preservation for their composition. Iterating with step $s/m$ converges to the flow, by summing the local $O((s/m)^2)$ errors with the Lipschitz stability factor. Bounded acceleration controls the velocities on bounded time intervals. Passing to the limit first on bounded regions and then using the inverse flow proves invariance of this volume.

By energy conservation the band $N/2\le H_N<N/2+\eta$ is invariant. For a continuous test, integrate over this band and divide by $\eta$. Radial differentiation as $\eta\downarrow0$ gives a fixed positive multiple of its shell integral, just as in \eqref{eq:density}. The radii stay uniformly positive, and the band for $\eta\le1$ lies in a fixed compact set. Dominated convergence therefore applies also to the test composed with the flow. Comparing the limits proves invariance.

\lead{A quantitative change of measure}
For $N\ge3$ put $S_N=N\max(|Z_1|^2,|Z_2|^2)$. Under the product angle law each real projection of either phasor has zero mean and values in $[-1,1]$. As in Hoeffding's inequality~\cite{hoeffding}, its exponential moment at $u$ is at most $\cosh u\le e^{u^2/2}$ by the chord bound. Independence and exponential Markov give
\[
 \tau_N\{S_N\ge b\}\le8e^{-b/4}\qquad (b\ge0)
\]
by testing both signs of both components of each mode at threshold $\sqrt{b/(2N)}$. Since $N|D|\le S_N$ and $|\kappa D|\le1/100$, the logarithm in \eqref{eq:density} gives $|\log B_N|\le S_N/100$. On $S_N<16$ this gives $B_N\ge e^{-16/100}$, so $\mathbb E_{\tau_N}B_N\ge1/4$. The weighted mass of $b\le S_N<b+16$ is at most
$8e^{(b+16)/100-b/4}\le16 e^{-b/8}$. Sum over strips of width 16 and normalize to get
\begin{equation}\label{eq:tail}
 \sigma_N\{S_N\ge b\}\le128e^{-b/8}.
\end{equation}
The same result holds under $\sigma_N^\gamma$, since rotations preserve mode moduli. Also $S_N\le N$, so the normalized density is at least $e^{-N}$. Splitting an event $A$ at $S_N=b$ gives
\begin{equation}\label{eq:transfer}
 e^{-N}\tau_N(A)\le\sigma_N(A)
 \le4 e^{b/100}\tau_N(A)+128e^{-b/8}.
\end{equation}

\lead{Concentration}
For independent $(x_i,g_i)$, first truncate $g_i$ to a bounded interval and round both coordinates on a finite mesh. The law of large numbers for the finitely many cells gives vanishing transport cost on that grid, bounded by its diameter times total variation. The truncation cost is controlled by the Gaussian first-moment tail, and the rounding cost tends to zero with the mesh. This proves convergence of the unprojected empirical law to $\eq$ in $\wone$ in probability. Also $D\to0$, $\overline g\to0$ and $S\to1$. By Cauchy--Schwarz the mean absolute velocity change is at most $|\overline g|+|S-\sqrt{1-\kappa D}|$. This proves concentration under $\tau_N$. In \eqref{eq:transfer} take $N\to\infty$ at fixed $b$, then $b\to\infty$. The cost of the angle adjustment is at most $\pi/N$, uniformly in $\gamma$.

\lead{The obstruction to ergodicity}
The angle $J_N$ is constant by \eqref{eq:particles} at zero momentum. Translating every position by $h$ preserves the shell law and shifts $J_N$ by $Nh$. Thus $J_N$ is uniform. Under any ergodic law on the level, every Borel event in this constant of motion has probability zero or one, so its distribution is a point mass. Its supporting fiber has zero shell probability. This proves part 1.

\lead{Every angle, including exceptional values}
Write $C_\gamma X=R_{[\gamma-J_N(X)]/N}X$, where $R_h$ adds $h$ to all angles. Averaging $C_\gamma X$ over independent uniform $\gamma$ rotates $X$ by a uniform angle in $[-\pi/N,\pi/N)$ independent of $X$. This preserves the shell law. The image lies in $J_N=\gamma$, and on the shell $C_\gamma$ commutes with the dynamics. This yields invariant conditional laws. The identity
$R_h C_\gamma=C_{\gamma+Nh}R_h$ gives rotation covariance and in particular invariance under $Nh=0\bmod 2\pi$.

\section{Preparing a spatially nonuniform state}\label{loc:III.3}
We construct a family of probability measures $f_s$ transported by the force they produce. Use continuous labels $a=(z,w)\in\T\times\R$ distributed according to
\[
           \dd m(a)=(1+\epsilon\cos z)\dd\unif(z) M(w)\dd w .
\]
These are the desired asymptotic free coordinates. Seek positions $X_s(a)=z+sw+d_s(a)$, with the correction real and periodic in $z$. In the Banach space of continuous corrections of finite norm $\|d\|_*=\sup_{s\ge0,a}e^s|d_s(a)|$, set
\begin{align}
  F_d(s,x)&=\int K(x-X_s(b))\dd m(b),\nonumber\\
  (\mathcal T d)_s(a)&=\int_s^\infty (u-s) F_d(u,X_u(a))\dd u .
                 \label{eq:fixed}
\end{align}
Here the subscript $0$ in $F_0$ indicates the zero correction. Direct integration of the two Fourier modes gives
\[
                F_0(s,x)=-\tfrac12\kappa\epsilon e^{-s^2/2}\sin x .
\]
Since $\|K'\|_\infty\le 5\kappa$, the difference of the integrands in \eqref{eq:fixed} before multiplication by $u-s$ is at most $10\kappa e^{-u}\|d-\tilde d\|_*$. Using $\int_s^\infty(u-s)e^{-u}\dd u=e^{-s}$ proves
\[
    \|\mathcal T0\|_*\le\tfrac12 e^{1/2}\kappa\epsilon,\qquad
    \|\mathcal T d-\mathcal T\tilde d\|_*
                      \le10\kappa\|d-\tilde d\|_* .
\]
Continuity follows by dominated convergence. The unique fixed point satisfies $\|d\|_*\le\kappa\epsilon$ since $\kappa\le1/100$.

\lead{Characteristics}
Set $F=F_d$ at this fixed point. We have
\[
   \|F(s,\cdot)\|_\infty\le
           \big(\tfrac12 e^{1/2}+5\kappa\big)\kappa\epsilon e^{-s}
               \le\kappa\epsilon e^{-s}.
\]
Differentiating \eqref{eq:fixed} in time gives
\begin{equation}\label{eq:as}
     X_s'=V_s=w-\int_s^\infty F(u,X_u)\dd u,\qquad V_s'=F(s,X_s),
 \qquad |V_s-w|\le\kappa\epsilon e^{-s}.
\end{equation}
Define $f_s=(X_s,V_s)_*m$. Then $F(s,x)=\int K(x-y)\dd f_s(y,v)$ and $f_s$ solves the Vlasov transport equation in the weak sense by the chain rule. Integration against the label law also gives bounded velocity moments of all fixed orders. At $s=0$ we have
\[
      \int\cos x\dd f_0\ge\int\cos z\dd m-\|d\|_*
                    \ge(1/2-\kappa)\epsilon .
\]
The initial field therefore has a nonzero first Fourier harmonic.

\Needspace{6.5\baselineskip}
\subsection{Smoothness and the initial density}\label{loc:III.3.1}
\lead{A second contraction with the field fixed}
We use the bounded function $e^sd_s$ and apply the operator
$Rg(s)=\int_0^\infty e^{-u}g(s+u)\dd u$ twice to the weighted force. This gives exactly \eqref{eq:fixed} after removal of the weight. To differentiate in the free labels, freeze $F$ at the solution. The two harmonics, their free Gaussian decay and the already established displacement bound give $\|\partial_x^jF(s,\cdot)\|_\infty\le C_j e^{-s}$. In particular
$\|\partial_x F(s,\cdot)\|_\infty\le(3/200)e^{-s}$.
Indeed the first and second mode errors are bounded by $\kappa\epsilon e^{-s}$ and $2\kappa\epsilon e^{-s}$. Differentiating the two harmonics of $K$ gives factors $\kappa$ and $4\kappa$, respectively.

For a real lift $p=(z,w)$ set $u_p(r)=e^r d_{2r}(p)$. On bounded continuous functions of $r\ge0$ put
\[
 H(p,u)(r)=e^r F(2r,z+2rw+e^{-r}u(r)).
\]
Every derivative of order $j$ is bounded locally in operator norm by a constant times $(1+2r)^j e^{-r}$. Taylor remainders satisfy the corresponding bound with $j+1$, proving smoothness in the sup norm. Since $(1+2r)e^{-r}\le2$,
\[
 \|H(p,u)-H(p',u')\|_\infty\le
 \tfrac3{200}\big(2\|p-p'\|_\infty+\|u-u'\|_\infty\big).
\]
With $s=2r$, the equation becomes $u_p=(2R)^2 H(p,u_p)$. The right side contracts in $u$ by at most $12/200$, so the derivative of the fixed point equation in $u$ is invertible by the geometric series. The implicit function theorem gives smooth dependence on $p$. Evaluating $u_p$ and $-2R H(p,u_p)$ at $0$ gives the position and velocity corrections $U(p)$. The displayed inequality, first applied to $u_p-u_{p'}$ and then to the velocity correction, gives $\operatorname{Lip}_\infty(U)\le1/2$.

\lead{Change of variables}
The map $p\mapsto p+U(p)$ is a smooth bijection on the cover. Solve $p=y-U(p)$ by contraction, and differentiate using $\|DU\|_\infty\le1/2$. The correction $U$ is $2\pi$-periodic in the angular coordinate, so this map descends to a diffeomorphism of the cylinder. The inverse derivative has norm at most two, hence absolute determinant at most four. By change of variables, $f_0$ has smooth positive density. Since $|w-v|\le\kappa\epsilon$,
\begin{equation}\label{eq:likelihood}
 \frac{\dd f_0}{\dd\unif\dd v}(x,v)
 \le 8e^{\kappa\epsilon |v|}M(v).
\end{equation}
No exact Jacobian identity is needed.

\subsection{Decay and a test of the surviving signal}\label{loc:III.3.2}
Write $g_s$ for the free law of $(z+sw,w)$. The coupling by labels costs at most $2\kappa\epsilon e^{-s}$ between $g_s$ and $f_s$. The free law differs from $\eq$ by the signed density $\epsilon\cos(x-sv)M(v)$ against $\dd\unif\dd v$. For a 1-Lipschitz test $\phi$ define
\[
 c(v)=\int_\T \phi(x,v)\cos(x-sv)\dd\unif(x).
\]
Subtracting $\phi(0,v)$ gives $|c|\le\pi$. For $s\ge1$ put $a=\pi/s$. The angle phase changes sign on translating $v$ by $a$, so $|c(v)+c(v+a)|\le a$. Translating the Gaussian integral costs at most $4\int|M(v-a)-M(v)|\dd v$. The latter integral without the factor four is at most $a\int |M'|\le a$. Thus in particular $|\int c M|\le17a\le136/(1+s)$. For $s<1$ the absolute bound suffices. Together with the free first harmonic and $e^{-s^2/2}\le(9/5)e^{-s}$ it gives
\begin{equation}\label{eq:weak}
 \left|\int\phi\dd f_s-\int\phi\dd\eq\right|\le\frac{137\epsilon}{1+s},
 \qquad |Z_1(f_s)|\le\epsilon e^{-s}.
\end{equation}
For $\phi_s(x,v)=\cos(x-sv)/(1+s)$ the equilibrium expectation vanishes, and the free expectation equals $\epsilon/(2(1+s))$. Since $\phi_s$ is 1-Lipschitz, we obtain
\begin{equation}\label{eq:sharp}
 \int\phi_s\dd f_s\ge\frac{\epsilon}{2(1+s)}-2\kappa\epsilon e^{-s}
 \ge\frac{12\epsilon}{25(1+s)}.
\end{equation}
Resolving the original modulation requires increasing velocity resolution.

\section{Finite systems on the exact energy shell}\label{loc:III.4}

\subsection{Comparison in both time directions}\label{loc:III.4.1}
A coupling of the empirical law with a law $f$ assigns to each label $i$ a conditional distribution $P_i$, with $N^{-1}\sum_iP_i=f$. Its cost is the mean of the expected distances from the respective particles. The infimum is the same as for the empirical law, since one can split the mass of any repeated atom among its labels. When $f=f_s$, pull back the density of $P_i$ relative to $f_s$ along the characteristic map to the space of free labels. This is possible since $P_i\le N f_s$. The lifted measures average to $m$ and give the same transport cost at time $s$.

The identification with the supremum over Lipschitz tests is the Kantorovich--Rubinstein formula~\cite[Chapter~1]{villani}. Here is the argument when the first measure is empirical. Every coupling bounds the discrepancy on anchored 1-Lipschitz tests. Conversely, let the sample points be $x_i$ and take a finite target with masses $p_j$ at $y_j$. By finite-dimensional linear programming duality the minimum cost equals $N^{-1}\sum_i a_i+\sum_j p_j b_j$ for some $a_i,b_j$ satisfying $a_i+b_j\le d(x_i,y_j)$. The function $\phi(y)=\min_i(d(x_i,y)-a_i)$ is 1-Lipschitz, satisfies $\phi(y_j)\ge b_j$ and $\phi(x_i)\le-a_i$, so the minimum cost is at most the difference of the two test integrals. Subtracting $\phi(0,0)$ changes no discrepancy. Approximate a general first-moment target by finite grids as in Section~\ref{sec:micro}. Redistributing each grid atom over its original cell increases the cost by at most the grid error. That error also controls the change of every test integral. Passing to the limit proves the desired converse.

Evolve the lifted coupling using the two systems. Write $A(s),B(s)$ for the expected circular position difference and absolute velocity difference. In either time direction their increments over an interval are bounded by the integrals over that interval of $B$ and $10\kappa A$, respectively. Indeed, for the acceleration error take a second independent copy of the coupling. Since $K$ is $5\kappa$-Lipschitz, the expected acceleration error is at most $5\kappa$ times the sum of the two expected position differences, each equal to $A$. For $A+B$ the growth coefficient is at most one. For $A+3B$ it is at most $1/3$, since $30\kappa\le1/3$. Grönwall and the infimum over couplings give, with $E_s=\wone(\mu_N(s), f_s)$,
\begin{equation}\label{eq:dob}
 E_s\le e^s E_0,\qquad E_0\le3e^{s/3} E_s \qquad(s\ge0).
\end{equation}
In the forward estimate use \eqref{eq:weak} and \eqref{eq:sharp}, testing the mode with an optimal constant phase. This gives parts 3 and 4 of Theorem~\ref{thm:equi}. Uniformity follows since $N^{-1/8}e^s\le N^{c_0-1/8}$ and $(1+s)^{-1}\le(1+a_N)^{-1}$ on the specified interval.

\subsection{Probability by prescribing a terminal sample}\label{loc:III.4.2}
\lead{Upper bound}
Continuity of transport cost in the empirical coordinates gives relative openness. For $N^{-1/8}\le\epsilon/12$ every member of $\mathcal A_N$ has $\Re Z_1(0)\ge\epsilon/4$ by testing with $\cos x$. Apply \eqref{eq:tail} with $b=N\epsilon^2/16$.

\lead{Lower bound at a later time}
Set $H=(\log N)/4$. We will show, simultaneously for all the laws and every $T\ge H$,
\begin{equation}\label{eq:termlower}
 \nu_N\{\wone(\mu_N(0),g_T)<N^{-1/4}\}\ge e^{-5N}.
\end{equation}
Here $g_T$ is the free probability with density $1+\epsilon\cos(x-Tv)$ relative to $\eq$. Its density ratio is at most two, and its velocity marginal is exactly Gaussian. We detail how to realize the precision in \eqref{eq:termlower} without a factor $\log N$ in the exponent.

Let $r=N^{1/80}$. Divide $|v|\le r^3$ into cells in $(x,v)$ with each coordinate width at most $r^{-24}$, using at most $27r^{51}$ cells. For each cell $C$ reserve $\lfloor Ng_T(C)\rfloor$ slots requiring a point of $C$. Assign the unused slots to $|v|\le2$. The total missing fraction is at most $27r^{51}/N+g_T\{|v|>r^3\}$. Permit every permutation of the slots.

Under independent draws from $\eq$, let $C_j$ be the set required for slot $j$ and $p_j=\eq(C_j)>0$. The sum $\sum_j\one_{C_j}(x)/p_j$ is at most $4N$ everywhere. The ordinary cells are disjoint, $g_T(C)\le2\eq(C)$, and $\eq\{|v|\le2\}\ge1/2$. Integrate
\[
  \sum_{\sigma\in\mathcal S_N}\prod_{i=1}^N
       \frac{\one_{C_{\sigma(i)}}(x_i,g_i)}{p_{\sigma(i)}} .
\]
Its integral is $N!$. It vanishes off the permitted event and is bounded pointwise by $(4N)^N$ by summing also over noninjective assignments. Hence the event has probability at least $N!/(4N)^N\ge e^{-4N}$.

\lead{Cost after projection}
For each accepted sample the errors on anchored 1-Lipschitz tests, $v$, $v^2$, and the first two modes with arbitrary phase are at most $d=1000r^{-21}$ for all sufficiently large $r$. Indeed, variation of $v^2$ inside a cell is at most $2r^{-21}$, and the other tests vary by at most $2r^{-24}$. The lost fractional cell masses cost $O(r^{51+6}/N)$ even for the quadratic test. On the tail, the integral of $1+v^2$ is $O(r^{-24})$ by the Gaussian tenth moment. The test values on the unused slots are bounded. These bounds are independent of $T$.

The target first mode is at most $e^{-T^2/2}$ and its second is zero. Thus both sampled modes have modulus at most $2d$ for large $N$. The empirical mean and the discrepancy in the second velocity moment are at most $d$. It follows that $|S^2-1|\le2d$ and $|\kappa D|\le d$. Factoring differences of squares bounds the cost of projecting to the level by $20d$. Including the angle adjustment gives
\[
 21d+\pi/N<r^{-20}=N^{-1/4}.
\]
By \eqref{eq:transfer}, before adjusting the angle the shell probability is at least $e^{-N}$ times the probability under $\tau_N$. This proves \eqref{eq:termlower}.

\lead{Return to the initial time}
Apply invariance to \eqref{eq:termlower} with $T=H$. On its pullback by the actual flow, $E_H\le N^{-1/4}+2\kappa\epsilon e^{-H}$. Consequently
\[
 E_0\le 3(1+2\kappa\epsilon)N^{-1/6}<N^{-1/8}
\]
eventually. This gives the lower probability in part 2. Finally the positive probability provides exact zero-momentum states in arbitrarily small balls around $f_0$. Testing with $v$ gives $|\int v\dd f_0|\le N^{-1/8}$ for every such $N$. This proves that the mean vanishes and completes Theorem~\ref{thm:equi}. \hfill\qedsymbol

\section{Relaxation through a power of the particle number}\label{loc:III.5}\label{sec:power}
Longer windows require a different choice of initial states. For an open set $U_N$ in the labeled state space write $\mathcal B_N=U_N\cap\Sigma_N$. The common conclusions at a horizon $T$ are permutation invariance of $U_N$ and the estimates
\begin{align}
 e^{-C_\epsilon NT}\le\nu_N(\mathcal B_N)&\le e^{-NT/2},
 & C_\epsilon&=200+10|\log\epsilon|,\label{eq:prob}\\
 \Re Z_1(0)&>\epsilon/3,
 & |Z_1(s)|+|Z_2(s)|&\le16e^{-s}\quad(0\le s\le T).\label{eq:modes}
\end{align}
The dynamical inequalities apply on all of $U_N$. The probability inequalities apply on its intersection with the level, using one set for all $\nu_N$.

\statement{thm:power}{}{Theorem 2 - Cube-root window (proved)}
\begin{theorem}[Cube-root window]\label{thm:power}
For all sufficiently large $N$ there exists such a preparation at $T=N^{1/3}/8$. It satisfies \eqref{eq:prob}--\eqref{eq:modes} and throughout $U_N$,
\begin{equation}\label{eq:power}
 D_N(s)\le1300\left((1+s)^{-1}+N^{-1/12}\right)\qquad(0\le s\le T).
\end{equation}
In physical time the upper endpoint is $LN^{1/3}/8$.
\end{theorem}

\lead{Example}
For $t\in L[N^{1/12},N^{1/3}/8]$ the theorem gives $D_N(t/L)\le2600N^{-1/12}$. For each law the probability bounds become
\[
 e^{-C_\epsilon N^{4/3}/8}\le\nu_N(\mathcal B_N)\le e^{-N^{4/3}/16}.
\]
Here we choose the initial states afresh. We do not know whether the longer time interval works for every member of $\mathcal A_N$.

\lead{Longer time intervals}
To increase the upper time limit we can allow a larger error. For small exponents the best estimate below comes from placing the velocities directly on a lattice. For larger exponents we add a sequence of symmetric velocity increments. In either case the second term in the error bound is independent of $s$ and can eventually exceed the first.
\Needspace{6\baselineskip}
\setlength{\abovedisplayskip}{6pt}
\setlength{\belowdisplayskip}{6pt}
\statement{thm:long}{}{Theorem 3 - Sublinear powers (proved)}
\begin{theorem}[All sublinear powers and one longer family]\label{thm:long}
For fixed $0<\alpha<1$ and all sufficiently large $N$, there are open sets as in \eqref{eq:prob}--\eqref{eq:modes} with $T=N^\alpha/8$. Throughout the window and on $U_N$,
\begin{align}
 \frac{\epsilon^2}{512(1+s)}&\le D_N(s)\le
 16000\left((1+s)^{-1}+N^{-\beta_*}\right),\label{eq:twosided}\\
 \beta_*&=\max\left(\frac12-\frac{5\alpha}{4},\frac{1-\alpha}{5}\right).\nonumber
\end{align}
For $0<\alpha\le2/9$ the upper bound can be replaced by $32000/(1+s)$.

Another family, independent of $\alpha$, satisfies \eqref{eq:prob}--\eqref{eq:modes} and
\begin{equation}\label{eq:near}
 q=1024\log N,\quad T=\frac{N}{256q^5},\qquad
 \frac{\epsilon^2}{512(1+s)}\le D_N(s)\le\frac{5804}{q}+\frac{138}{1+s}.
\end{equation}
This horizon eventually exceeds $CN^\alpha$ for every fixed $C>0$ and every fixed $\alpha<1$.
\end{theorem}

\lead{Why we prescribe the final state}
We first choose free particles for which the two Fourier coefficients satisfy an exponential bound and vanish at the final time. If the total momentum is zero and the sum of the squared velocities is $N$, the final state lies on the required energy surface. We can therefore solve the interacting equations backward from this state. Small perturbations and rotations of all the particles by the same small angle give the open sets. Sections~\ref{sec:mesh}--\ref{sec:patch} prove the constructions. Section~\ref{sec:ring-bound} supplies the lower bounds and the converse.

\section{Free data and the velocity lattice}\label{loc:III.6}\label{sec:mesh}
\subsection{Direct Gaussian quadrature}\label{loc:III.6.1}
Use the scales
\[
 T=R^2/8,\qquad h=(qR^2)^{-1},\qquad
 10^5\le q\le R^2,\quad q^2R^5\le N,\quad \log N\le T
\]
with $R$ sufficiently large. Write $v_j=jh$ and use the unnormalized weights $w_j=hM(v_j)$ on $|v_j|\le R$. Put $Q(s)=\sum_j w_j\cos(sv_j)$. By Poisson summation for the Gaussian,
\[
 h\sum_{j\in\Z}M(jh)\cos(sjh)
   =\sum_{k\in\Z}\exp(-(s-2\pi k/h)^2/2).
\]
For $s\in[0,T]$ one has $sh\le1/(8q)$, so each nonzero alias is bounded by $e^{-k^2/(2h^2)}$. Their total is at most $2e^{-2T}$ for large $R$. For discarded terms bound $e^{-v^2/2}$ by $e^{-R^2/4} e^{-v^2/4}$, and sum the remaining Gaussian by integral comparison. It follows that
\begin{equation}\label{eq:q}
 |Q(s)-e^{-s^2/2}|\le 6e^{-2T},\qquad
 |Q(s)|\le\tfrac52e^{-s},\qquad |Q(0)-1|\le (qR)^{-1}.
\end{equation}
For the second moment compare each $v_j$ with the points in its interval of length $h$. The variation in the square is at most $3Rh=3/(qR)$, and the density ratio is bounded by $e^{3/(2qR)}$. Integrating over disjoint intervals gives $\sum_j w_jv_j^2\le1+10/(qR)$.

\lead{Joint tests}
For $F(0,0)=0$ and $\operatorname{Lip}(F)\le1$ let $P_s(v)$ be the expectation of $F(x+sv,v)$ when $x$ has density $1+\epsilon\cos x$ relative to $\unif$, averaged also over replacing $v$ by $-v$. This even function is bounded by $4+|v|$ and has Lipschitz constant at most $1+s$. Symmetry of the Gaussian removes the extra sign in its integral. For $m_F=\int F\dd\eq$, the sign cancellation used in \eqref{eq:weak} gives
\[
 \left|\int P_s(v)M(v)\dd v-m_F\right|\le136/(1+s).
\]
On each lattice interval the function varies by at most $(1+s)h$. The density comparison above costs at most $O((qR)^{-1})(4+R)$ in total, and the tails have exponentially small first moment. More explicitly, $e^{3/(2qR)}-1\le 4/(qR)$ and $(1+s)h\le1/q$ here. We obtain
\begin{equation}\label{eq:mesh}
 \left|\sum_j w_j P_s(v_j)-m_F\right|\le100/q+136/(1+s).
\end{equation}

\subsection{Dyadic extension with a shorter velocity cutoff}\label{loc:III.6.2}
Here the construction requires
\begin{equation}\label{eq:design}
 10^5\le q\le R,\qquad 1024\log N\le q,\qquad 32q^5R^2\le N.
\end{equation}
Use the same $h,T$, with $R$ large. Only the sites $|v_j|\le2q$ will receive particles. The Gaussian estimates out to $R$ concern only the weights, so their proof can use an auxiliary population $N^7$. There is no requirement $q^2R^5\le N$ in this construction.

Truncate the base Gaussian weights to $|v_j|\le q$ and set $b_0=q^2/8$. The omitted mass is $O(e^{-q^2/4})$ by the preceding Gaussian bound, and the omitted first moment is $O(1/q)$ by the second moment estimate. Thus the truncated mass differs from one by at most $2/q$, its second moment is at most $1+10/q$ and its cosine transform is bounded by $3e^{-s}$ on $[0,b_0]$.

\lead{Extending the transform bound}
For each $b=2^jb_0\le T$, $j\ge0$, take $m_b=\lfloor256b\rfloor$ independent symmetric signs of amplitude
\[
 d_b=h\left\lfloor\frac{1}{2bh}\right\rfloor,\qquad
 \frac1{4b}\le d_b\le\frac1{2b}.
\]
The lower bound follows from $bh\le Th\le1/4$. For $b\le s\le2b$ one has $1/4\le sd_b\le1$, so $|\cos(sd_b)|\le e^{-1/100}$ and $|\cos(sd_b)|^{m_b}\le e^{-s}$. Each group adds at most 128 to the support radius and $64/b$ to the variance. The sum $Y$ of these independent increments therefore satisfies
\[
 |Y|\le256\log T+128\le q,\qquad
 \mathbb E Y^2\le128/b_0=1024/q^2 .
\]
Since every increment belongs to $h\Z$, convolution of the truncated weights with the law of $Y$ gives weights $w_j$ on the same lattice. Combine coincident velocities before rounding. Their support is in $[-2q,2q]$, containing at most $5q^2R^2$ lattice sites. Mass is unchanged. Symmetry eliminates the cross term in the second moment, and the transforms multiply. The low interval is covered by the truncated Gaussian, and every higher time lies in one of the doubling intervals. Thus
\begin{equation}\label{eq:dyad}
 |Q(0)-1|\le2/q,\qquad \sum_jw_jv_j^2\le1+11/q,\qquad
 |Q(s)|\le3e^{-s}\quad(0\le s\le T).
\end{equation}

\lead{Uniform cost of the velocity noise}
For fixed $Y=y$, translating the free velocities translates the final test by $(sy,y)$. Haar measure absorbs the first shift in the target. The velocity shift costs at most $|y|$. To apply the base estimate to a translated test, subtract $F(sy,y)$ first. Restoring that constant costs at most $(2/q)(4+|y|)$ from the mass discrepancy. Pairing $y$ with $-y$ handles the sign average in $P_s$. The base error is at most $130/q+136/(1+s)$ by \eqref{eq:mesh} and truncation (the omitted mass and first moment are bounded using $v^2/q^2$ and $v^2/q$). The combined bound at fixed opposite shifts is at most $138/q+136/(1+s)+2|y|$. Since $|y|\le1/q+qy^2$, we have $\mathbb E|Y|\le1025/q$.
\par\Needspace{4\baselineskip}
Averaging now gives
\begin{equation}\label{eq:response}
 \left|\sum_j w_j P_s(v_j)-m_F\right|\le2200/q+136/(1+s).
\end{equation}

\section{Equal masses and the exact level}\label{loc:III.7}\label{sec:packets}
\subsection{Rounding the counts without rounding the first mode}\label{loc:III.7.1}
The direct and dyadic lattices use the same angular rule. Write $V=R$ for the direct cutoff and $V=2q$ for the dyadic cutoff. Set
\[
 S=N/q,\qquad B=N-100S,\qquad
 M_j=B w_j/8,\qquad n_j=\lfloor M_j\rfloor+1.
\]
At every lattice site in $[-V,V]$, including those of zero weight, allocate $n_j$ packets of eight particles. A packet at phase $a$ and velocity parameter $v_j$ uses all independent signs
\[
 z=\pm a\pm\pi/4,\qquad w=\pm v_j .
\]
Its momentum vanishes, its sum of squared velocities is $8v_j^2$, and the unnormalized first and second spatial modes at time $s$ are $8\cos(a)\cos(\pi/4)\cos(sv_j)$ and zero. These identities follow by summing separately over the three signs.

Put $u=\epsilon/\cos(\pi/4)$, so $|u|\le1$. With the phase drawn against $(1+u\cos a)\dd\unif(a)$, the mean test value per particle is exactly $P_s(v_j)$. Indeed averaging over the two shifts by $\pi/4$ reduces the amplitude to $u\cos(\pi/4)=\epsilon$. Partition the circle into at most $9q$ arcs of length at most $1/q$. For arc $i$ let $p_i$ be its probability, and choose a point $a_i$ on its closure with cosine equal to the conditional mean cosine. Zero-mass arcs may be ignored. Then $\sum_i p_i\cos a_i=u/2$.

Assign $m_i=\lfloor M_jp_i\rfloor$ packets to $a_i$ and put $r_j=n_j-\sum_i m_i\ge1$. Since
\[
 \left|M_j u/2-\sum_i m_i\cos a_i\right|
 \le\sum_i (M_jp_i-m_i)\le r_j ,
\]
the remaining $r_j$ packets can all be given a common phase with cosine equal to the signed deficit divided by $r_j$. The resulting first mode, before normalization and terminal correction, is exactly
\begin{equation}\label{eq:signal}
 A(s)=B(\epsilon/2)Q(s).
\end{equation}
The second mode is identically zero at every stage.

\lead{Cost of rounding}
For a test $F$ as in Section~\ref{sec:mesh}, the packet average at phase $a$ has angular oscillation at most $\pi$ and absolute value at most $4+V$. Replacing each arc by its representative changes the sum of the test values by at most $8M_j/q$. To bound integer rounding, subtract the packet average at the residual phase from all arc values. The fractional errors then multiply differences bounded by four. Restoring the constant costs at most $8(4+V)$ since $0<n_j-M_j\le1$. The total error on a site is at most
\[
 400 V^2+8M_j/q,
\]
using $q\le V^2$ and $V\ge10^5$.

The number $J$ of sites obeys $JV^2\le3S$. For the direct lattice, $J\le3qR^3$ and $q^2R^5\le N$. For the dyadic lattice, $J\le5q^2R^2$ and \eqref{eq:design} gives the claim. The total assigned count $P$ and squared speed $E$ therefore satisfy
\[
 N-102S\le P\le N-74S,\qquad E\le N .
\]
Indeed $B\sum w_j\le P\le B\sum w_j+8J$, $|\sum w_j-1|\le2/q$, and
$E\le B(1+11/q)+8JV^2$. The sum of the test values differs from $B\sum w_jP_s(v_j)$ by at most $2000S$.

\subsection{Two correcting packets and stationary polygons}\label{loc:III.7.2}
Since $T\ge\log N$ in both designs,
$|A(T)|\le3N(\epsilon/2)e^{-T}\le1$. Add a stationary packet with unnormalized first Fourier coefficient $-A(T)$, possible because $8\cos(\pi/4)>1$. Add one more packet with phase $\pi/2$ and speed $\sqrt{(N-E)/8}$. This packet brings the sum of squared velocities to $N$ without adding either mode. Fill the remaining slots by stationary equilateral triangles and squares. Every integer at least six is a sum of threes and fours, and both polygon sums vanish for harmonics one and two. The count leaves ample room since $P\le N-74S$.

Let $\eta_s$ be this empirical free law. At time $T$ both modes vanish exactly and the energy is $N/2$. For the whole interval its second mode is zero and
\begin{equation}\label{eq:balanced}
 Z_1(\eta_s)=\frac{A(s)-A(T)}{N},\quad
 Z_1(\eta_0)\ge\frac{99\epsilon}{200},\quad
 |Z_1(\eta_s)|\le3\epsilon e^{-s}.
\end{equation}
Here the lower bound uses $B/N=1-100/q$, $Q(0)\ge1-2/q$ and $|Q(T)|\le3/N$. The added particles contribute at most $4(N-P)+\sqrt{8N}$ in absolute value to the sum, since only eight have nonzero velocity. As $S\ge\sqrt N$, the total error in the sum is at most $3000S$. Finally $|m_F|\le6$ so replacing $B m_F$ by $Nm_F$ costs at most $600S$. Combining these estimates with \eqref{eq:mesh} and \eqref{eq:response} gives
\begin{equation}\label{eq:free}
 \wone(\eta_s,\eq)\le \frac{136}{1+s}+
 \begin{cases}
  3700/q &\text{for the direct lattice},\\
  5800/q &\text{for the dyadic lattice}.
 \end{cases}
\end{equation}

\lead{Sharper constant at the cube root}
For Theorem~\ref{thm:power}, take $r=N^{1/12}$, $R=r^2$ and $q=r$. Thus $h=r^{-5}$ and $T=r^4/8$. The error at a site is bounded by $400r^3+8M_j/r$, even if we bound the rounding error by the absolute values of the packet sums. There are at most $3r^7$ sites. Hence the error in the sum is at most $2r^{11}$ for large $r$, and after the additions at most $500r^{11}$. Including the $600r^{11}$ error from replacing $B$ by $N$ and using \eqref{eq:mesh}, this gives $1200/r+136/(1+s)$.

\section{Backward evolution and open sets}\label{loc:III.8}\label{sec:patch}
\subsection{Terminal comparison}\label{loc:III.8.1}
Let the actual system agree with the free particles $(z_i+s w_i,w_i)$ at time $T$. Conservation keeps it in $\Sigma_N$. In lifts write $x_i(s)=z_i+s w_i+d_i(s)$. Integration backward gives
\begin{equation}\label{eq:terminal}
 d_i(s)=\int_s^T (u-s)\frac1N\sum_j
 K\big(z_i-z_j+u(w_i-w_j)+d_i(u)-d_j(u)\big)\dd u .
\end{equation}
By \eqref{eq:balanced} the force on the free sample is at most $3\kappa\epsilon e^{-s}$. Write $D=\max_{i,s}e^s|d_i(s)|$ over the compact interval. Subtracting the free force in \eqref{eq:terminal} yields $D\le3\kappa\epsilon+10\kappa D$. Integrating once instead of twice yields the same bound on the weighted velocity error, so
\[
 \max_i\max\{|d_i(s)|,|d_i'(s)|\}\le6\kappa\epsilon e^{-s}.
\]
The initial state $X^*$ therefore has $\Re Z_1(0)\ge(99/200-6\kappa)\epsilon\ge\epsilon/3+\epsilon/10$. Each real projection of mode $k$ changes by at most $6k\kappa\epsilon e^{-s}$. The sum of the two absolute projected modes, using any common phase, is at most $5e^{-s}$. The same-label coupling costs at most $12\kappa\epsilon e^{-s}\le1/(1+s)$, increasing the 136 in \eqref{eq:free} to 137.

\subsection{Perturbations, relabeling and rotations}\label{loc:III.8.2}
Set $a=\min(\epsilon/10,e^{-2T})$ and $d=a/N^4$. Project the open sup norm ball of radius $d$ about a lift of $X^*$ to the cylinder. Let $U_N$ consist of configurations that enter the projected ball after some permutation and some common rotation by $|b|\le\pi/N$. The projection is open and each fixed relabeling and rotation is a homeomorphism. The union is open and permutation invariant.

After aligning the labels and angles the initial empirical distance is at most $2d\le a/2$. Applying the coupling argument of \eqref{eq:dob} to the two empirical solutions bounds the distance by $e^{-s}$ up to $T$. Undoing the rotation costs at most $\pi/N$ in transport and preserves both mode moduli. Before undoing it, the two absolute projected modes sum to at most $(5+1+2)e^{-s}$. Taking the maximizing phase separately for each gives the bound $16e^{-s}$ in \eqref{eq:modes}. The initial real part loses at most $a/2+\pi/N<\epsilon/10$ for $600<\epsilon N$. The additional transport costs change \eqref{eq:free} to
\begin{equation}\label{eq:finalfree}
 D_N(s)\le\frac{138}{1+s}+
 \begin{cases}
  1204/r &\text{at the cube root},\\
  3704/q &\text{for the general direct lattice},\\
  5804/q &\text{for the dyadic lattice}.
 \end{cases}
\end{equation}
We used $\pi/N\le4/q$ (and $q=r$ at the cube root).

\subsection{Probability of the same set at every angle}\label{loc:III.8.3}
\lead{Lower bound}
The shell probability of the projected labeled ball is at least $(d/(256N))^{2N}$. To see the volume estimate, use the angular law and the unit-ball direction of Section~\ref{sec:micro}. Require each angle to be within $\delta=d/(16N)$ of its prescribed value and the point in the zero-sum unit ball to be within $\delta$ of the half-unit vector in the prescribed velocity direction. Normalization changes each direction coordinate by at most $4\delta$. The velocity radius is bounded by $2N$ and changes by at most $N\delta$ by the mode Lipschitz bounds and the difference-of-squares identity. Hence the velocity error is at most $9N\delta<d$. The angular event has measure at least $(\delta/8)^N$ by \eqref{eq:density}, since $B_N/\mathbb E_{\tau_N} B_N\ge e^{-N/50}$ and the product mass is $(\delta/\pi)^N$. The direction event has probability $\delta^{N-1}$, proving the stated weaker bound.

For each $\gamma$, $C_\gamma$ sends the entire projected ball into $U_N$, so the same lower estimate holds for every $\nu_N$. Since $d/(256N)\ge(a/(256N))^5$, $T\ge3$ and $\log N\le8T$, taking logarithms gives
\[
 (d/(256N))^{2N}\ge(a/(256N))^{10N}
 \ge\exp\big(-(200+10|\log\epsilon|)NT\big).
\]
Indeed $\log a\ge-|\log\epsilon|-9-2T$ and $\log256\le8$.

\lead{Upper bound}
Enlarge the ball by allowing all common rotations. For a fixed ordering, membership implies that a set of rotations of Haar probability at least $d/\pi$ puts the angles in arcs of radius $2d$ about the prescribed angles. By averaging over rotations and applying the upper density bound from \eqref{eq:density}, the shell probability is at most $\pi(4d)^N/d$. This enlarged event is rotation invariant, so the bound holds under every $\sigma_N^\gamma$. Sum over at most $N^N$ permutations. Substituting $d\le e^{-2T}/N^4$ gives
\[
 \pi N^N 4^N d^{N-1}\le e^{-NT/2}
 \qquad(N\ge4096,\ T\ge3).
\]
The shell and angle laws are supported on the level. This proves \eqref{eq:prob}.

\subsection{Choosing the scales}\label{loc:III.8.4}
For $r=N^{1/12}$ the first case of \eqref{eq:finalfree} implies \eqref{eq:power}. This proves Theorem~\ref{thm:power}.

For any $0<\alpha<2/5$ define $\delta=1/2-5\alpha/4$, $R=N^{\alpha/2}$ and $q=\min(N^\delta,R^2)$. Then $q^2R^5\le N$ and $T=N^\alpha/8\ge\log N$ eventually. If $q=R^2$ then $1/q\le1/(1+s)$ on the window. Thus the middle case of \eqref{eq:finalfree} gives
\[
 D_N(s)\le4000\big((1+s)^{-1}+N^{-\delta}\big).
\]

For any $0<\alpha<1$ take $R=N^{\alpha/2}$ and $q=N^{\beta}/2$, where $\beta=\min(\alpha/2,(1-\alpha)/5)$. Then $q\le R$ and $32q^5R^2=N^{5\beta+\alpha}\le N$. Also $q\ge1024\log N$ eventually. Thus \eqref{eq:design} applies and \eqref{eq:finalfree} gives the exponent $\beta$ with prefactor 16000. Use the direct construction for $\alpha\le2/7$ and the dyadic one for $\alpha\ge2/7$. Equating $\delta$ to $(1-\alpha)/5$ gives the transition $2/7$, where $\beta=\alpha/2$. This gives the maximum in \eqref{eq:twosided}. For $\alpha\le2/9$, $\beta_*\ge\alpha$, so $1+s\le N^{\beta_*}$ eventually and the two terms are each at most $1/(1+s)$.

Finally set $q=1024\log N$ and $R=\sqrt{N/(32q^5)}$. Then $q\le R$ eventually, \eqref{eq:design} holds, and $T=R^2/8$ is the horizon in \eqref{eq:near}. For each $\alpha<1$ its ratio to $N^\alpha$ tends to infinity since $N^{1-\alpha}/(\log N)^5\to\infty$. This proves all construction and upper-bound claims in Theorem~\ref{thm:long}.

\section{How far exponential damping can continue}\label{loc:III.9}\label{sec:ring-bound}
We now start from a bound on the force along the interacting trajectory. No choice of energy, total momentum or initial distribution is needed. The first step is an elementary estimate of Turán type for a sum of powers~\cite{turan}. We give the short proof since the velocities in our application can coincide.

\statement{lem:extra}{}{Lemma 4 - Extrapolation of a power sum (proved)}
\begin{lemma}[Extrapolation from consecutive samples]\label{lem:extra}
Let $P(j)=\sum_{i=1}^m c_i u_i^j$ with complex coefficients and $|u_i|=1$. If $d$ is a nonnegative integer and $|P(j)|\le E$ for all integers $d\le j\le d+m$, where $E\ge0$, then
\[
 |P(0)|\le 4^m2^d E.
\]
\end{lemma}
\begin{proof}
Induct on $m$ and, for fixed $m$, on $d$. An empty sum or a sample starting at zero gives the base cases. For $m,d>0$ the sum $P(j+1)$ has the same number of terms and obeys the bound starting at $d-1$. Thus $|P(1)|\le4^m2^{d-1}E$. The sum $u_mP(j)-P(j+1)$ has at most $m-1$ terms and is bounded by $2E$ on $d\le j\le d+m-1$. Hence its value at zero is bounded by $4^{m-1}2^d(2E)$. Add the two inequalities and use $|u_m|=1$.
\end{proof}

\statement{thm:ceiling}{}{Theorem 5 - Bounds on the time and the distance (proved)}
\begin{theorem}[Linear upper bound and inverse-time lower bound]\label{thm:ceiling}
Let $A>0$, $T\ge0$, and suppose an interacting trajectory satisfies $|Z_1(s)|+|Z_2(s)|\le Ae^{-s}$ on $[0,T]$. Then
\begin{equation}\label{eq:inverse}
 D_N(T)\ge\frac{9|Z_1(0)|^2}{32A(1+T)}.
\end{equation}
If $|Z_1(0)|\ge\delta>0$, then $T\le20N+2\log(A/\delta)$.
\end{theorem}

\begin{proof}
Assume for now that each mode is bounded by $B e^{-s/2}$ on the interval. We may start with $B=A$. Take the free motion with the same positions and velocities as the given trajectory at $T$, and denote its modes by $Z_k^f$. The actual acceleration is bounded by
\[
 \kappa(|Z_1(s)|+2|Z_2(s)|)\le3\kappa B e^{-s/2}\le (B/32)e^{-s/2}.
\]
Each integration from $T$ back to $s$ introduces a factor of at most two. Hence positions differ by at most $(B/8)e^{-s/2}$ and, for $k=1,2$,
\begin{equation}\label{eq:half}
 |Z_k(s)-Z_k^f(s)|\le (B/4)e^{-s/2},\qquad
 |Z_k^f(s)|\le(5B/4)e^{-s/2}.
\end{equation}

\emph{The time bound.}
For $s+20N\le T$, sample $Z_k^f$ at $s+10j$. This gives a sum as in Lemma~\ref{lem:extra}, with $m=N$, $u_i=e^{10ikv_i(T)}$ and coefficients $N^{-1}e^{ik(x_i(T)+(s-T)v_i(T))}$. On $N\le j\le2N$ its modulus is at most $(5B/4)e^{-s/2} e^{-5N}$. Extrapolating to $j=0$ costs $8^N$, and $(8e^{-5})^N\le1/4$. Thus $|Z_k^f(s)|\le(5B/16)e^{-s/2}$. Adding the first error in \eqref{eq:half} gives a coefficient $9B/16\le3B/4$. On the remaining interval the original bound $Ae^{-s}$ gives coefficient $C=Ae^{-(T-20N)/2}$. The improvement is therefore
\[
 B\longmapsto\max(3B/4,C).
\]
Iterating gives valid coefficients $C+(3/4)^j A$ for every $j\ge0$, and then $C$ by passage to the limit. At $s=0$ this gives $\delta\le C$, proving the time bound.

\emph{The distance bound.}
Independently of extrapolation, every free mode at $s$ can be read from the actual terminal positions and velocities by the test
$\cos(k(x+(s-T)v)+\theta)$ with a suitable phase. Its equilibrium expectation is zero and its Lipschitz constant is at most $2(1+T)$. Write $D=2(1+T)D_N(T)$. Then $|Z_k^f(s)|\le D$ and
\[
 |Z_k(s)|\le\min(Ae^{-s},D)+(B/4)e^{-s/2}
 \le (\sqrt{AD}+B/4)e^{-s/2}.
\]
Starting again from $B=A$ and iterating gives the limiting coefficient $4\sqrt{AD}/3$. At time zero this implies \eqref{eq:inverse}.
\end{proof}

Apply \eqref{eq:inverse} with terminal time $s$ at every point of the windows in Theorem~\ref{thm:long}. With $A=16$ and $|Z_1(0)|>\epsilon/3$ it gives $\epsilon^2/[512(1+s)]$. This completes the proof of that theorem.

\statement{prop:quantization}{}{Proposition 6 - The cost of a finite sample (proved)}
\begin{proposition}[A lower bound from the number of particles]\label{prop:quantization}
For every configuration of $N\ge1$ particles, $\wone(\mu_N,\eq)\ge2/(3\sqrt N)$.
\end{proposition}
\begin{proof}
Let $r=N^{-1/2}$. The ball of radius $r$ around a particle lies inside a product of an angular arc of radius $r$ and a velocity interval of radius $r$. Their probabilities are $r/\pi$ and at most $r$ respectively, since $M\le1/2$. Thus the rectangle has target probability at most $r^2/3$. Every probability row of a transport from the labeled sample to $\eq$ is bounded as a measure by $N\eq$. At most a third of that row can travel less than $r$. Average the resulting lower bound $2r/3$ over the rows and take the infimum.
\end{proof}

\Needspace{6\baselineskip}
\subsection{The critical exponent}\label{loc:III.9.1}
Let $\mathcal P_\kappa$ consist of all $\alpha>0$ for which there are constants $c,A,\delta>0$ such that, for arbitrarily large $N$, some $X\in\Sigma_N$ satisfies
\[
 |Z_1(0)|\ge\delta,\qquad
 |Z_1(s)|+|Z_2(s)|\le Ae^{-s}\quad(0\le s\le cN^\alpha).
\]
Only one state for each of those particle counts is required.

\statement{cor:sup}{}{Corollary 7 - Supremum of exponents (proved)}
\begin{corollary}[Exact supremum]\label{cor:sup}
For every $0<\kappa\le1/100$,
\[
 (0,1)\subseteq\mathcal P_\kappa\subseteq(0,1],\qquad
 \sup\mathcal P_\kappa=1.
\]
\end{corollary}
\begin{proof}
Use Theorem~\ref{thm:long} with $\epsilon=1/2$ and take $c=1/8$, $A=16$, $\delta=1/6$. The positive probability in \eqref{eq:prob} ensures that a state on the exact level exists for every sufficiently large $N$. Conversely, if $\alpha>1$ then $cN^\alpha>20N+2\log(A/\delta)$ eventually for any fixed constants. Theorem~\ref{thm:ceiling} excludes such states even along a subsequence. Every real number $b<1$ is exceeded by the admissible exponent $(\max(b,0)+1)/2$.
\end{proof}

\Needspace{6\baselineskip}
\lead{Linear endpoint}
Does $1$ belong to $\mathcal P_\kappa$?
\formalnote{Neither attainment nor exclusion of a window $cN$ with fixed $c,A,\delta>0$ follows from the formal results. The nearly linear horizon divided by $N$ tends to zero. The upper bound concerns exponential damping of the force modes. The maximal duration of Wasserstein equilibration alone is also unresolved.}

\section{Finite observations and equilibrium fluctuations}\label{loc:III.10}\label{sec:end}

\statement{cor:labels}{}{Corollary 8 - Physical observations (proved)}
\begin{corollary}[Physical observations]\label{cor:labels}
Fix $k$, $B\ge0$ and $K>0$. For a test $F$ of $k$ particles bounded by $B$ and $K$-Lipschitz in the sum metric, the error of the ordered distinct-label sample mean from $\int F\dd\eq^{\otimes k}$ is at most
\begin{equation}\label{eq:labels}
 \frac{k(k-1)}{N}B+kK D_N(s) \qquad(k\le N).
\end{equation}
Take a preparation from Theorems~\ref{thm:equi}--\ref{thm:long} and its corresponding upper time $b_N$ in crossing units. If $a_N\to\infty$ and $a_N\le b_N$ eventually, both the empirical distance and the sampling error vanish uniformly on physical times $L[a_N,b_N]$, across the preparation and this test class. The same test conclusion holds in expectation for any fixed distinct labels under either shell or angle law conditioned on the preparation. For unprepared equilibrium draws the fixed-label expectations converge uniformly over every choice of angle and every real time.
\end{corollary}

\begin{proof}
With replacement, the conditional sample law is $\mu_N(s)^{\otimes k}$. Its difference from sampling without replacement costs at most twice $B$ times the collision probability, bounded by $k(k-1)/(2N)$. Taking $k$ independent copies of any coupling to $\eq$ bounds the remaining error by $kK$ times its cost. This proves \eqref{eq:labels}.

On the first window the error contribution from initial data is bounded by $N^{c_0-1/8}$. In the other families the residual terms in \eqref{eq:power}, \eqref{eq:twosided} and \eqref{eq:near} vanish. In all cases $(1+s)^{-1}\le(1+a_N)^{-1}$ and $s=t/L$ gives the physical time assertion. The dynamics commute with relabeling. The preparations and laws are permutation invariant, so after restriction and normalization the expectation for any fixed distinct labels equals the average over ordered distinct labels. The same argument applies to any exchangeable probability supported on the preparation. At equilibrium, split at $D_N(s)=d$ and bound the exceptional contribution by $2B\nu_N\{D_N(0)\ge d\}$ by invariance. Apply concentration at fixed $d$ and then let $d$ decrease to zero.
\end{proof}

\Needspace{6\baselineskip}
\statement{prop:fluct}{}{Proposition 9 - Equilibrium fluctuations (proved)}
\begin{proposition}[Equilibrium fluctuations]\label{prop:fluct}
Let $N\ge3$ and $M_N(s)=\max(|Z_1(s)|,|Z_2(s)|)$. Then
\[
 \mathbb E_{\sigma_N} M_N(0)^2\le64/N,\qquad
 \mathbb E_{\sigma_N}\max_i|v_i'(0)|^2\le576\kappa^2/N .
\]
For each $a>0$ and every law $\nu_N$,
\[
 \nu_N\left\{\exists s\in[0,(a/4)e^{Na^2/16}]\ :\ M_N(s)\ge2a\right\}
 \le256 e^{-Na^2/16}.
\]
\end{proposition}
\begin{proof}
Bound $NM_N(0)^2$ by $48+8\sum_{j\ge0}\one_{\{S_N\ge48+8j\}}$. The tail bound \eqref{eq:tail} makes each indicator's mean at most $2^{-j}$. The acceleration has sup norm at most $3\kappa M_N$. These give the moment estimates. On the shell the mean absolute speed is at most $\sqrt{1+\kappa}\le2$. Thus both modes are 4-Lipschitz in time. An excursion reaching $2a$ implies a value at least $a$ at the preceding grid point of mesh $a/4$. There are at most $2e^{Na^2/16}$ such points. Invariance, \eqref{eq:tail} and the union bound give the result, also for every conditioned law.
\end{proof}

\subsection{An explicit finite-size comparison}\label{loc:III.10.1}
The next result compares trajectories with finite free data. It requires no limiting Gaussian approximation.

\statement{prop:finite}{}{Proposition 10 - Two finite time intervals (proved)}
\begin{proposition}[Two finite windows]\label{prop:finite}
Assume $600<\epsilon N$. For $N\ge4096$ there are $T>0$ and a preparation satisfying \eqref{eq:prob}--\eqref{eq:modes} with
$T^5\le N^2\le131072^2 T^5$. For $N\ge64\,000\,000$ a separate choice satisfies $T^3\le N\le512T^3$. In each case all trajectories from $U_N$ are within empirical distance $e^{-s}+\pi/N$ of one reference trajectory on $\Sigma_N$ throughout $[0,T]$. Each is also within $64\kappa e^{-s}$ of a free sample chosen for that trajectory and matching it exactly at $T$. For comparison with independent draws from this free sample, \eqref{eq:labels} holds with $D_N(s)$ replaced by $64\kappa e^{-s}$.
\end{proposition}

\begin{proof}
Choose the largest integer $r$ with $4096r^5\le N$ in the first case, or $4096r^6\le N$ in the second. In the latter case $r\ge5$. Put $m=2r^4+1$, $b=\sqrt{2m}$ and $T=\pi b/2$, so $3r^2\le T\le5r^2$. The upper endpoint comparisons follow by $N<4096(r+1)^5\le131072r^5$ in the first case and $N<4096(6r/5)^6\le512(3r^2)^3$ in the second. The other comparisons follow from the lower bounds on $N$.

Let $p_j$ be the probabilities of the sum of $m$ independent symmetric signs at $2j-m$, $0\le j\le m$. Replace each frequency outside $[-8r^3,8r^3]$ by $1$, obtaining frequencies $f_j$. The moment generating function $(\cosh u)^m\le e^{mu^2/2}$ bounds the changed mass by $2e^{-6r^2}$. Thus the transform at $s/b$ differs from $\cos^m(s/b)$ by at most $4e^{-6r^2}$. The unchanged transform is bounded by $e^{-s^2/4}\le e^{1-s}$ on the interval. More precisely $T\le(\pi\sqrt6/2)r^2<4r^2$, so the sum of the two bounds is at most $6e^{-s}$. Every $f_j$ is odd, so the transform vanishes at $T$.

Use $\lfloor Np_j/12\rfloor+1$ eight-particle packets at speed parameter $f_j/b$. Their phases can realize coefficient $N(\epsilon/2)p_j$ exactly, since a packet can supply every coefficient in $[0,4]$. There is room for at least 14 additional particles by $8\sum_j(\lfloor Np_j/12\rfloor+1)\le2N/3+8(m+1)$. Also $\sum_j f_j^2\le580r^9$ by counting the at most $9r^3$ inner frequencies and bounding all others by one. As $\sum p_j f_j^2\le m$, the squared speed is at most
\[
 \frac{(2N/3)m+8\cdot580r^9}{2m}\le N .
\]
An energy packet and stationary polygons complete the level. This gives the free mode bound $3\epsilon e^{-s}$ and initial amplitude $\epsilon/2$. The comparison and open-set proof of Section~\ref{sec:patch} applies, since $\log N\le8T$ for these choices. It gives the common reference estimate as well.

For each trajectory in the preparation, choose its own free sample by extrapolating its terminal data backward. Its actual acceleration is at most $32\kappa e^{-s}$ by \eqref{eq:modes}. The position and velocity differences are both bounded by $32\kappa e^{-s}$ by two backward integrations. Coupling equal labels and then using the sampling argument proves the remaining estimates.
\end{proof}

\setlength{\abovedisplayskip}{11pt}
\setlength{\belowdisplayskip}{11pt}
\clearpage
\section{Other proofs of the sampling and approximation estimates}\label{loc:III.11}\label{sec:written}
For comparison we give a second derivation of the change of measure, the scattering map and the sampling estimate. We also give a different choice of the angles in the finite particle construction. These arguments and their additional identities are outside the formal proof. Theorems~\ref{thm:equi}--\ref{thm:long} above use the weighted fixed point, sampling at the terminal time and groups of eight particles.

\subsection{A second-moment change of measure}\label{loc:III.11.1}
We can also prove $\sigma_N(A)\le C\tau_N(A)^{1/2}$ for arbitrary events. For $N\ge5$, $\mathbb E_{\tau_N}B_N\ge1$ by Jensen, since the two modes have equal expected squared modulus and $(N-3)/2\ge1$. Moreover $B_N^2\le\exp(\kappa N|Z_1|^2)$. Integrating the product-law tail of Section~\ref{sec:micro} against the derivative of $e^{\kappa b}$ bounds $\mathbb E_{\tau_N}B_N^2$ uniformly, since $\kappa<1/4$. The claim follows from Cauchy--Schwarz. The strip estimates used for \eqref{eq:transfer} already give the concentration needed above.

\subsection{Continuum conservation and the scattering map}\label{loc:III.11.2}
The mean velocity is constant by oddness of $K$. The derivative of the kinetic term of $\mathcal E$ is $\int v F(s,x)\dd f_s$. Differentiation of the potential term in its symmetric double-integral form gives the negative of that expression. All differentiations are justified by \eqref{eq:as} and the Gaussian moments. At large $s$ the velocities converge in $L^2(m)$ to $w$, while $Z_1,Z_2$ tend to zero by the Gaussian Fourier transform and the vanishing position correction. Thus the mean velocity is exactly zero and $\mathcal E(f_0)=1/2$.

For this fixed external field $F$, every spatial derivative of fixed order has sup norm $O_k(e^{-s})$. This follows either from its two frequencies or from the integral in \eqref{eq:fixed}. Start a characteristic at arbitrary $(x,v)$, and denote it by $(x_s,v_s)$. The limits
\[
  w=v+\int_0^\infty F(u,x_u)\dd u,\qquad
  z=x-\int_0^\infty u F(u,x_u)\dd u
\]
define a smooth area-preserving diffeomorphism $(x,v)\mapsto(z,w)$ of the cylinder.

In lifted coordinates, $x_s=x+sv+\int_0^s(s-u)F(u,x_u)\dd u$. The first derivative in initial data is bounded by $C(1+s)$ by dividing the differentiated equation by $1+s$ and applying Grönwall with integrable coefficient $C(1+u)e^{-u}$. Higher derivatives satisfy the same linear equation with inhomogeneous terms under the integral bounded by a polynomial times $e^{-u}$, by induction. Hence the limits of $(x_s-sv_s,v_s)$ converge locally in every derivative order. Each finite map has determinant one by divergence zero and the free shear. The limit therefore has determinant one as well.

For any prescribed $(z,w)$, the trajectory must solve \eqref{eq:fixed} with $F$ fixed. The correction belongs to the weighted space by the bound on $F$, and this single-trajectory equation has contraction constant $5\kappa$. Existence and uniqueness give the inverse, exactly the initial data in \eqref{eq:as}. Thus $f_0$ has smooth positive density with respect to $\dd\unif(x)\dd v$ given by $(1+\epsilon\cos z)M(w)$. This gives the likelihood estimate \eqref{eq:likelihood} directly.

\subsection{A separate sampling argument at time zero}\label{loc:III.11.3}
An alternative proof of an $e^{-CN}$ lower bound starts from the density just computed. Sample independent $(x_i,g_i)$ with law $f_0$ and apply the deterministic projection of Section~\ref{sec:micro}, defining $S$ and $\overline g$ from these data. Before projection the empirical measure $\xi_N$ satisfies
\begin{equation}\label{eq:sample}
             \mathbb E\wone(\xi_N,f_0)=o(N^{-1/8}) .
\end{equation}
For general bounds on the expected Wasserstein distance of an empirical measure see Fournier and Guillin~\cite{fg}. For the estimate we need, truncate velocities to $[-R,R]$, $R=\log N$. The expected cost on both measures together is $o(N^{-1})$ by \eqref{eq:likelihood}. Map the truncated rectangle to a grid with mesh $N^{-1/5}$ in each variable at cost $O(N^{-1/5})$. For $m=O(RN^{2/5})$ cells of probabilities $p_j$, the expected sum of absolute empirical cell errors is at most
\[
           \sum_{j=1}^m\sqrt{p_j/N}\le\sqrt{m/N}
\]
by variance and Cauchy--Schwarz. Moving the excess masses over distances at most $2R+\pi$ proves \eqref{eq:sample}.

By the fourth moment bound, the mean absolute errors of the sample first and second velocity moments are $O(N^{-1/2})$. The same holds for $D$ by the two bounded position modes. The identity $\int v^2\dd f_0=1-\kappa D(f_0)$ and the bound $\sqrt{1-\kappa D}\ge\sqrt{1-\kappa}$ give
\[
      \mathbb E\big(|\overline g|+|S-\sqrt{1-\kappa D}|\big)=O(N^{-1/2})
\]
by factoring the difference of the squares. This controls the mean cost of projection. Markov's inequality and \eqref{eq:sample} show that the projected state belongs to $\mathcal A_N$ with probability tending to one, even with half the stated radius.

In addition $\sum_i |g_i|\le C_1N$ with probability tending to one for a sufficiently large $C_1$. On this event the likelihood of the original sample relative to independent $\eq$ samples is bounded by $e^{C_2N}$ by \eqref{eq:likelihood}. Thus the probability under independent $\eq$ samples of projecting into $\mathcal A_N$ is at least $\tfrac12 e^{-C_2N}$ for large $N$. But their projected law is exactly $\tau_N$. By \eqref{eq:transfer} this gives the claimed order of the lower bound. The half-radius event leaves room for the common rotation to any $\gamma$. The explicit $e^{-5N}$ bound of Theorem~\ref{thm:equi} comes from \eqref{eq:termlower}.

\subsection{An alternative angular rule and terminal rescaling}\label{loc:III.11.4}
Here the groups may have arbitrary sizes and we rescale all velocities by the same factor. In the proof of Theorem~\ref{thm:power} we used exact cancellation at time $T$. In the estimates below we leave the constants unspecified.
For every sufficiently large integer $n$ and $0\le b\le1/3$ we need $n$ angles whose empirical probability $\eta$ has
\begin{equation}\label{eq:angular}
    \int e^{ix}\dd\eta=b,\qquad \int e^{2ix}\dd\eta=0,\qquad
    \wone(\eta,(1+2b\cos x)\unif)\le C/n .
\end{equation}
All constants and the threshold $n_*$ are uniform in $b$.

Take the midpoint quantiles of the target density on $[-\pi,\pi]$. They occur in opposite pairs with an additional zero if $n$ is odd. The density is bounded below uniformly, so the error in $\wone$ is at most $C/n$ by moving each interval of mass $1/n$ to its midpoint quantile. Move each angle $x$ to
\[
                x+t_1\sin x+2t_2\sin(2x).
\]
The two sine moments remain zero. The Jacobian of the first and second cosine moments at $t=0$ is the negative Gram matrix of $\sin x,2\sin(2x)$ under the empirical probability. Under the target probability the Gram matrix dominates $1/3$ times that for $\unif$, so for large $n$ the inverse is uniformly bounded. All second derivatives are bounded independently of $n,b$ and the initial moment errors are $O(1/n)$. Thus parameters of size $O(1/n)$ give the two exact moments. Indeed subtract the target vector, multiply by the inverse initial Jacobian and subtract this correction from $t$. The resulting map is a contraction of a sufficiently large fixed multiple of the $1/n$ ball into itself. The transport cost remains $O(1/n)$, proving \eqref{eq:angular}.

\subsection{Discretizing the free velocities}\label{loc:III.11.5}
Set $T=N^{1/3}/8$. Put $h=N^{-5/12}$, $R=N^{1/6}$ and $y_j=jh$ for integers $|j|\le J=\lfloor R/h\rfloor$. Normalize the weights $p_j=h M(y_j)/\sum_{|k|\le J}h M(y_k)$. Put $B=2J+1=O(N^{7/12})$. Choose multiplicities
\[
           n_j=n_*+\lfloor(N-n_* B)p_j\rfloor ,
\]
adding the remaining fewer than $B$ particles to $n_0$ at the central velocity. The resulting counts are symmetric and sum to $N$. With $a_j=n_j/N$ we have $a_j\ge(1-n_* B/N)p_j$ and $\sum_j|a_j-p_j|=O(B/N)$. In group $j$ choose the angles of \eqref{eq:angular} with $b_j=\epsilon p_j/(2a_j)\le1/3$ for large $N$. Assign all members of this group the velocity $c y_j$, with $c$ close to one to be determined. Denote the $N$ labels by $(z_i,w_i)$.

\subsection{An exponentially small free force and exact terminal energy}\label{loc:III.11.6}
The free positions $z_i+s w_i$ have first mode $(\epsilon/2)Q(cs)$, where
\[
              Q(\xi)=\sum_{|j|\le J} p_j e^{i\xi y_j},
\]
and their second mode vanishes identically. For $|\xi|\le 2T$,
\begin{equation}\label{eq:altq}
       Q(\xi)=e^{-\xi^2/2}+O(e^{-3T}).
\end{equation}
Indeed Gaussian Poisson summation gives
\[
      h\sum_{j\in\Z} M(jh)e^{ijh\xi}
           =\sum_{k\in\Z}\exp(-(\xi-2\pi k/h)^2/2).
\]
Since $T h\to0$, the nonzero terms on the right sum to $O(e^{-c_1/h^2})$. The discarded Gaussian tail on the left costs $O(e^{-(R-h)^2/2})=O(e^{-3T})$ by integral comparison. Evaluating at $\xi=0$ handles normalization. The same argument for $y^2M(y)$, allowing polynomial factors, gives
\[
      V_N:=\sum_j a_j y_j^2
       =1+O(R^2 B/N)+O(e^{-2T})=1+O(N^{-1/12}).
\]
The mean free velocity is zero by symmetry. At time $T$ choose $c$ so that
\begin{equation}\label{eq:scale}
              c^2 V_N-\kappa(\epsilon/2)^2 |Q(cT)|^2=1.
\end{equation}
The left side is continuous, at most one at $c=V_N^{-1/2}$ and strictly above one at $c=V_N^{-1/2}+e^{-T}$ by \eqref{eq:altq}. Thus $c=1+O(N^{-1/12})$ and the free terminal state lies exactly on $\Sigma_N$.

\lead{Free distribution at intermediate times}
Write $\xi_s$ for the empirical free law. Uniformly for $0\le s\le T$ we claim
\begin{equation}\label{eq:altfree}
             \wone(\xi_s,\eq)\le C\big((1+s)^{-1}+N^{-1/12}\big).
\end{equation}
First replace each angular quadrature by its target, at total cost $O(B/N)$, unchanged by translation through $c s y_j$. Before translation the new joint weights on group $j$ are $(a_j+\epsilon p_j\cos z)\dd\unif(z)$. Replace $a_j$ by $p_j$. The unmatched total mass is $O(B/N)$ and the diameter after free evolution is at most $\pi+4R$, so the cost is $O(R B/N)$.

It remains to compare the $p_j$ to a Gaussian. Rounding a standard Gaussian to the nearest grid point and truncating gives cost $O(h)$ in velocity. The sum of the absolute errors between the full rounded bin masses and $hM(jh)$ is $O(h^2)$ by Taylor expansion on symmetric cells and the integrable Gaussian derivative bounds. Truncation adds an exponentially small error.

Moving the remaining velocity mass across $[-R,R]$ costs $O(R h^2)=O(h)$. Thus coupling identical initial angles and these velocities costs $O((1+s)h)=O(N^{-1/12})$ after the rescaled free evolution. The continuous free law at speed $c w$ has velocity standard deviation $c$. The same velocity translation as in the sign cancellation argument, now at scale $c$, gives distance $O((1+s)^{-1})$ to its homogeneous Gaussian law, uniformly for $c$ close to one. Coupling $cw$ to $w$ then costs $O(|c-1|)$. This proves \eqref{eq:altfree}. The order of these comparisons matters. Comparing two nearby speeds before removing the angular modulation could cost an extra factor of $s$.

\lead{Dynamics for these data}
Use the free data chosen by \eqref{eq:scale} in the backward equation \eqref{eq:terminal}. This map has contraction factor at most $10\kappa$ in the norm $\sup_{i,s} e^s|d_i(s)|$ as in \eqref{eq:fixed}. At zero correction the force has norm bounded by
\[
  \frac{\kappa\epsilon}{2}
    \sup_{0\le s\le T} e^s |Q(cs)|
    \le\frac{\kappa\epsilon}{2}
                 \big(e^{1/(2c^2)}+O(e^{-2T})\big).
\]
Here the second harmonic is exactly zero and \eqref{eq:altq} controls the first. Thus for large $N$ the fixed point has norm at most $\kappa\epsilon$, since $\tfrac12 e^{1/2}<0.9$ and $c\to1$. Differentiation of \eqref{eq:terminal} gives the same bound on the velocity correction. Uniqueness identifies the trajectory with the actual solution through the terminal data. Conservation keeps it on $\Sigma_N$ throughout.

This state at zero, denoted by $X^*$, satisfies $\Re Z_1\ge(1/2-\kappa)\epsilon$. The corrected first and second modes are bounded by $C e^{-s}$ on the entire interval, and the change to \eqref{eq:altfree} is at most $2\kappa\epsilon e^{-s}$.

For this alternative proof take empirical $\wone$ balls of radius $e^{-2T}$ about common rotations of $X^*$ by less than $2\pi/N$, pulled back to $\Sigma_N$. Permuting labels has no effect on the empirical law. Rotations preserve the mode moduli and the target. Equation~\eqref{eq:dob} for two empirical solutions gives an additional error at most $e^{-T}$ on $[0,T]$. These sets therefore give the same asymptotic orders for the two observables.
For the lower probability bound draw independent uniform positions and normal velocities before projection, requiring every coordinate to lie within $r_N=e^{-3T}$ of its labeled value in $X^*$. This event has probability at least
\[
      (c_2 r_N^2)^N\exp\left(-C_2\sum_i |v_i^*|^2\right)
                 \ge e^{-C_3 N T}
\]
by the Gaussian density and the exact energy bound. The projection of Section~\ref{loc:III.2} changes the sampled velocities by $O(r_N)$ in mean absolute value. Indeed the sampled mean, second moment and $D$ differ from the prescribed ones by $O(r_N)$ by Cauchy--Schwarz and the Lipschitz bounds on the modes.

Consequently the projected state is within $O(r_N)<e^{-2T}$ of the initial empirical law in $\wone$. Transfer by \eqref{eq:transfer} proves the required lower bound. After conditioning on $\gamma$, $C_\gamma$ translates the entire configuration by at most $\pi/N$, which is allowed in the definition of the alternative set. Thus this same event gives the lower bound for every $\sigma_N^\gamma$. For the upper bound set $r=e^{-2T}$. Every position must lie within $Nr$ of a position of some common rotation of $X^*$, or its own mass $1/N$ would already cost more than $r$. Cover all rotations by an $Nr$-net. For each net point all positions must lie in a union of $N$ arcs of radius $2Nr$. Under $\tau_N$ the probability of this necessary condition is at most $(C/(Nr))(CN^2r)^N\le e^{-c NT}$ by independence. This condition permits every rotation and thus includes the preimage under $C_\gamma$. Since $B_N/\mathbb E_{\tau_N} B_N\le e^{N/50}$, this gives an upper bound $e^{-c'NT}$ for some $c'>0$ under the shell and conditional laws.

\lead{Other powers in the alternative construction}
For $0<\alpha<2/5$, take $\delta=1/2-5\alpha/4$, $T=N^\alpha/8$, $R=N^{\alpha/2}$ and $h=N^{-\alpha-\delta}$. Then $B=O(R/h)$ gives $R^2B/N=O(N^{-\delta})$, $Th=O(N^{-\delta})$ and $Rh=o(1)$. The tail exponent is $(R-h)^2/2=4T+o(1)$ and the nonzero terms of the Poisson sum remain negligible. This gives the analogous asymptotic orders with error $N^{-\delta}$. Section~\ref{sec:patch} proves the explicit version through the direct packet construction and extends the exponent range by dyadic increments.

\Needspace{6\baselineskip}
\section{Time scales and the choice of initial conditions}\label{loc:III.12}
For fixed $\epsilon,\kappa,\rho$, the table gives the end time $T$ in crossing units. The physical endpoint is $LT$, and $q_N=1024\log N$ in the last row. The probabilities refer to the shell or any conserved angle and to the chosen preparation at that scale.
\begin{center}
\small
\renewcommand{\arraystretch}{1.35}
\begin{tabular}{@{}lll@{}}
\toprule
Preparation & Upper time $T$ & Lower probability bound\\
\midrule
Fixed $f_0$ & $c_0\log N$, $0<c_0<1/8$ & $e^{-5N}$\\
Cube root & $N^{1/3}/8$ & $\exp(-C_\epsilon N^{4/3}/8)$\\
Fixed $0<\alpha<1$ & $N^\alpha/8$ & $\exp(-C_\epsilon N^{1+\alpha}/8)$\\
Nearly linear & $N/(256q_N^5)$ & $\exp(-C_\epsilon N^2/(256q_N^5))$\\
\bottomrule
\end{tabular}
\end{center}
For $0<\alpha\le2/9$ the inverse-time rate is sharp up to constants throughout the window by \eqref{eq:twosided}. Beyond this range the lower bounds from the drifting test and the finite particle count constrain the possible rates. They do not determine the best rate on every scale.

\lead{What the estimates imply}
The preparations have a nonzero macroscopic first mode and exponentially small probability. The proof gives no relaxation law for arbitrary macroscopic preparations. The shell constraint and the variance of the Gaussian are matched, and the asymptotic velocity law is prescribed in the construction. Deriving Maxwellian velocities from an arbitrary nonequilibrium velocity profile would require a further mechanism. In particular these results show phase mixing over a growing interval of times. They do not prove thermalization by collisions or a bound on the full recurrence time.

The sum of the angles is constant because the total momentum is zero. Conditioning on it changes neither the equilibrium limit nor the conclusions for prepared data. The argument does not decide ergodicity after this conditioning. A fixed-range potential at fixed density, and control on longer times for broad classes of initial data, remain distinct questions in Problem 2B.

\clearpage
\rheadname{The formal proof and index of results}
\pdfbookmark[0]{The formal proof and index of results}{index}
\phantomsection\label{sec:formal}
\section*{The formal proof and index of results}

The \texttt{Lean/} folder in \mbox{\decl{Ergodic-Gases.zip}} contains the proofs and verification
scripts. We use Lean~4.28.0 \cite{lean4} and mathlib v4.28.0 \cite{mathlib}.

The file \mbox{\decl{Gases/PhysicalTheorem.lean}} gives the statement for both physical
models in \mbox{\decl{Gases.theorem_one_physical}}.
The only hypothesis on the parameter is $-3/5\le t\le27/64$.
For any prescribed depth the conclusion holds for all sufficiently
small positive radii and, at each such radius, for all sufficiently late
members of the approximating sequence.

\lead{Using the index}
Each number links to its statement. Of the 56 numbered results, including
lemmas, 35 are \emph{proved}, 16 \emph{partly proved}\someproof\ and 5
\emph{not proved}\noproof\ in Lean. In the first case the formal proof
covers the entire statement under the given hypotheses. For a conditional
statement this proves the implication. In the second case we specify the
restriction or missing step. Some results have alternative arguments
in the text. The status refers to the result itself.

\lead{The two-particle theorem}
In the proof, \code{P} is a function used in the smooth replacement
and \code{Q} is the total momentum. The argument \code{F} of
\code{General.Realized} is $\tfrac12\log A$, called \code{metricLog}
in the smooth case and \code{geoLog} in the analytic case. In
\plink{loc:A.5.1}{Section~5.1 of Part~A} the letter $F$ denotes
the smooth extension of $(A-A_*)/H$.

The two flows are described by \code{General.Physical} in the same file.
Here \code{square_invariant} applies to every momentum,
\code{square_ergodic} gives the countable family of exceptional lines
and \code{momentum_ae} gives the almost-everywhere assertion.
For the interval, \code{regular} excludes grazing and simultaneous wall
contacts almost surely for all real times.

\lead{Source files}
The \code{.lean} files are in \code{Gases/}.
See also \decl{Original-Theorem-One.md}.
\begin{center}
\small
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}p{.243\linewidth}>{\raggedright\arraybackslash}p{.718\linewidth}@{}}
\toprule
Part~A & Modules\\
\midrule
Lemma~\ref{lem:poly} & \code{Checks}, \code{Correctness}, \code{Bounds}, \code{Derivatives}\\
Sections~\ref{loc:A.3.1}--\ref{loc:A.3.2} & \code{Annulus}, \code{Splice}, \code{Radial}, \code{Metric}, \code{Curvature}\\
Section~\ref{loc:A.3.3} & \code{Traversal}, \code{Cone}, \code{Frame}, \code{Liouville}, \code{Saturation}\\
Sections~\ref{loc:A.3.4}--\ref{loc:A.3.5} & \code{Recurrence}, \code{Gaps}, \code{AdaptSplit}, \code{AdaptPerron}, \code{AdaptFiberBall}\\
Sections~\ref{loc:A.3.6}--\ref{loc:A.3.7} & \code{AdaptHolonomy}, \code{ACNull}, \code{AdaptNull}, \code{AdaptCrossHopf}, \code{Hopf}, \code{MarkedBurnsGerber}\\
Section~\ref{loc:A.4} & \code{GeneralMeasure}, \code{RegularShell}, \code{GeneralVolume}, \code{FiberInterval}, \code{FiberSquare}, \code{Resonance}, \code{GeneralJoint}\\
Sections~\ref{loc:A.5.1}--\ref{loc:A.5.2} & \code{AnalyticInterpolation}, \code{AnalyticMatching}, \code{AnalyticConvergence}, \code{AnalyticForces}\\
Sections~\ref{loc:A.5.3}--\ref{loc:A.5.4} & \code{AnalyticDrift}, \code{AnalyticCompact}, \code{AnalyticShape}, \code{AnalyticCone}, \code{AnalyticResult}, \code{AnalyticDepth}\\
Theorem~\ref{thm:main} & \code{SmoothTheorem}, \code{TheoremOne}, \code{DistinctModels}, \code{PhysicalTheorem}\\
\bottomrule
\end{tabular}
\end{center}
\lead{Passage to the physical models}
In \code{Gases} the smooth case uses \code{Surface.geodesic_ergodic}.
For the analytic sequence \code{Approx.Grid.real_models} gives
the geometric criterion and force laws, and \code{Adaptive.ergodic}
gives ergodicity on the cover. The transfer is \code{General.transfer}.
The result \code{theorem_one_family} adds simultaneous depth bounds to
\code{theorem_one}. The flows are explicit in \code{theorem_one_physical}.

\clearpage
\pdfbookmark[1]{A. Ergodic two-particle gases}{idx.A}
\section*{A. Ergodic two-particle gases}

\begingroup\small
\proofindex{thm:main}{Theorem 1}{Two repulsive interactions}{Proved}{\decl{Gases.theorem_one_physical} includes both models and the Burns--Gerber argument for these metrics.}
\proofindex{lem:poly}{Lemma 2}{Polynomial inequalities}{Proved}{\decl{Gases.lemma_two} includes the factorization on the diagonal.}
\proofindex{cor:scale}{Corollary 3}{Prescribed momentum}{Proved}{\decl{Gases.CenterTheory.exceptional_countable} and \decl{Good.necessary} give the countable bound and its converse obstruction. The stronger conclusion for every positive strength is \decl{Gases.Winding.EqualMass}. See also \decl{all_strengths} in \decl{Gases/New/CenterParity.lean}.}
\endgroup

\Needspace{6\baselineskip}\pdfbookmark[1]{I. Changes of time and the mass ratio}{idx.I}
\section*{I. Changes of time and the mass ratio}
The prefix is \decl{Gases}, except for \decl{PairSums}. The joint result \decl{Energy.Window.Ext.Section.Lyapunov.joint} fixes the potential before the masses and momentum on the square.
\begingroup\small
\proofindex{thm:interval}{Theorem 1}{An interval without a wall field}{Partly proved}{For $m_1=m_2=1$, \decl{Bare.family} and \decl{Bare.analytic_interval} give the stated repulsion and accessibility, reflected dynamics, mixing of all orders, and positive entropy at every positive time. The unequal-mass construction and Bernoulli isomorphism have not been formalized. See Section~\ref{sec:interval} for the two different constructions.}
\proofindex{thm:periodic}{Theorem 2}{Periodic gases}{Partly proved}{For $N=2$ on the square of side $\pi$, Part~A gives the force and symmetry data of item 1. For this square the proof gives item 4 and mixing of all orders in the irrational case of item 3 and on the relative cover. See \decl{Winding.AllMasses}, \decl{Mixing.Result} and \decl{Sheets.Decomposition}. The general rectangle, the $N=3$ dynamics and the Bernoulli assertions remain outside the formal proof.}
\proofindex{cor:old}{Corollary 3}{The interval and the square}{Partly proved}{The square classification, including all positive interaction strengths in the equal-mass ergodicity test, follows from \decl{Winding.EqualMass} and \decl{Winding.AllMasses}. For the interval, \decl{Mixing.Result} and \decl{Entropy.PhysicalEntropy} give mixing of all orders and a positive time-one entropy witness. The Bernoulli assertion is outside the formal proof.}
\proofindex{thm:clock}{Theorem 4}{Positive changes of time}{Partly proved}{For the original metrics on finite position covers, \decl{Covers.FiniteCovers} and \decl{Entropy.PositiveClocks} give ergodicity and a positive time-one entropy witness for every positive continuous clock. Dini clocks as in \eqref{eq:Dini} mix to all orders. The full metric class and the Bernoulli conclusion are outside the formal proof.}
\proofindex{lem:middle}{Lemma 5}{Comparison across a passage}{Partly proved}{For Part~A and the wall-free examples the proof uses the cap estimates specific to each construction. In particular \decl{Passage.Transfer} compares endpoints at $u\ge\delta w/4$ if $u\ge-\delta$ in between. The extension to arbitrary disks has not been formalized.}
\proofindex{lem:contraction}{Lemma 6}{Contracting tangents}{Partly proved}{The cubic bound in \decl{Passage.DiniClocks} applies to returning Jacobi data in the metrics of Part A. The larger class of metrics and the assertion for every decaying tangent, including all nonreturning trajectories, are outside the formal proof. See Section~\ref{sec:sharp}.}
\proofindex{prop:phase}{Proposition 7}{Continuous phases}{Not proved}{The assertion for arbitrary $g$ on the entire saturation $\U^*$ is outside the formal proof. The winding argument on our cover needs a continuous representative on a smaller region for the relevant time phases. See Section~\ref{sec:checkedclock}.}
\proofindex{prop:twist}{Proposition 8}{Twisted eigenfunctions}{Partly proved}{For the original metrics on the common relative cover, \decl{Twist.AllTwists} proves exclusion for every positive Dini clock. The argument for a general lattice has not been formalized. The formal proof uses powers of the multiplier and the diagonal, as in Section~\ref{sec:checkedclock}.}
\proofindex{lem:interpolation}{Lemma 9}{Analytic interpolation}{Partly proved}{The stated general isometry-equivariant interpolation on arbitrary lattices is outside the formal proof. The construction in Part~A and \decl{Bare.Patch.interpolate} supply the particular approximants used in the two constructions. The latter interpolates the logarithmic factor and preserves a collision divisor.}
\proofindex{prop:pair}{Proposition 10}{Pair sums}{Proved}{\decl{PairSums.local_obstruction} rules out even third-derivative matching alone at an arbitrary center. \decl{PairSums.Tie.global_obstruction} allows $C^2$ even periodic profiles in the positive Jacobi factor which are strictly increasing on $(0,\pi)$.}
\proofindex{thm:tail}{Theorem 11}{Excursion tails}{Partly proved}{Both limits and a measurable turn measure are checked by \decl{Residence.Turn.FullLaw} on the common cover with reference mechanical clock, for the smooth and sufficiently late analytic examples. The calculation by section flux for an arbitrary disk in \plink{sec:tails}{Section~8} has not been formalized. Section~\ref{sec:checkedtail} gives the argument on the cover.}
\proofindex{thm:rates}{Theorem 12}{Physical rates and deviations}{Partly proved}{\decl{Residence.Physical.PhysicalConclusions} covers the relative cover and the two physical models of Part A, including every positive square mass pair and every momentum. Norms use derivatives of lifted tests. \decl{Departures.smooth_slow} gives the bounds upstairs for positive continuous clocks. Other physical geometries in the statement remain outside the formal proof.}
\proofindex{thm:analyticrate}{Theorem 13}{Analytic tests and slow mixing}{Partly proved}{On the square of side $\pi$, \decl{Slow.result} and \decl{Slow.simultaneous} give the residual rate obstruction for entire position tests. Irrational fractions give all-orders mixing. Bernoulli isomorphism, other rectangles and the three-particle case are outside the formal proof.}
\proofindex{prop:sharp}{Proposition 14}{Cubic contraction}{Partly proved}{The cubic estimate for returning fields, optimality in the smooth model, and the Dini conclusions for the original metrics are given in Section~\ref{sec:sharp}. The generalization to arbitrary disks and all decaying data is outside the formal proof.}
\proofindex{cor:window}{Corollary 15}{Nonergodic energies}{Partly proved}{For the smooth unit-mass interval without wall field, item 1 follows from \decl{Bare.family}. It is also checked for the original smooth square of Part~A with equal masses and every momentum. For the original models, Part IIb proves results on reduced periodic returns. The nonergodicity in item 2 and its measure estimate, analytic nonergodicity in item 1 and the other geometries have not been formalized.}
\par\addvspace{.9em}\Needspace{5\baselineskip}
\noindent{\color{ink}\bfseries Auxiliary results for Part~I}\par\nobreak
\begin{description}[style=multiline,leftmargin=6.9em,labelwidth=6.4em,itemsep=.27em,font=\normalfont\small]
\small\raggedright
\item[{\hyperref[loc:I.3.3]{Section~3.3}}] \decl{Passage.dini_families}, \decl{Covers.families}, \decl{Twist.families}, \decl{Entropy.clock_families}, \decl{Surface.Bundle}, \decl{Twist.Background.exclude}, \decl{Mixing.Patch}, \decl{Mixing.Mean.witness}, \decl{Mixing.rolling_minimum}, \decl{Mixing.decorrelation}.
\item[{\hyperref[loc:I.3.4]{Section~3.4}}] \decl{Entropy.FiniteEntropyWitness}, \decl{Entropy.PositiveClocks}, \decl{Entropy.PhysicalEntropy}.
\item[{\hyperref[loc:I.4.1]{Section~4.1}}] \decl{Winding.AllMasses}, \decl{Mixing.lift_orders}, \decl{Lifted.MassMotion}.
\item[{\hyperref[loc:I.4.2]{Section~4.2}}] \decl{Sheets.decomposition}, \decl{Sheets.Decomposition.norm_limit}.
\item[{\hyperref[loc:I.6.4]{Section~6.4}}] \decl{PairSums.sharp}.
\item[{\hyperref[loc:I.7.1]{Section~7.1}}] \decl{Bare.family}, \decl{Bare.analytic_interval}, \decl{Bare.Conclusions}, \decl{Bare.Threshold}, \decl{Bare.ext_lap}, \decl{Bare.ext_margin}, \decl{Bare.Patch.interpolate}, \decl{Bare.corner_correction}, \decl{Bare.payment}.
\item[{\hyperref[loc:I.8.1]{Section~8.1}}] \decl{Residence.Turn.excursions}, \decl{Residence.excursion_laws}, \decl{Residence.Constants}, \decl{Residence.stay}, \decl{Surface.pairK}, \decl{Bare.Conclusions}, \decl{Departures.ContinuousRates}, \decl{Departures.Tail}.
\item[{\hyperref[loc:I.8.2]{Section~8.2}}] \decl{Residence.Physical.PhysicalConclusions}, \decl{Residence.Physical.SquareGeneric}, \decl{Departures.smooth_schedules}, \decl{Residence.deviations}, \decl{Departures.Rates}.
\item[{\hyperref[loc:I.8.3]{Section~8.3}}] \decl{Slow.rapid_residual}, \decl{Slow.simultaneous}.
\item[{\hyperref[loc:I.9.1]{Section~9.1}}] \decl{Passage.Scale.Patch.global_decay}, \decl{Boundary.sharp}, \decl{Optimal.optimal}, \decl{Passage.Scale.Returning}.
\end{description}
\endgroup

\Needspace{6\baselineskip}\pdfbookmark[1]{II. Varying the energy}{idx.II}
\section*{II. Varying the energy}
Within \decl{Gases} we abbreviate \decl{Energy.Window} by \decl{Window} and \decl{Energy.Window.Ext.Section.Lyapunov} by \decl{Lyapunov}. Theorem~1 has four parts. The separate results S1--S8 specify which conclusions about the two physical models and their returns have been formalized.
\begingroup\small
\proofindex{main}{Theorem 1}{Nonergodicity at other energies}{Partly proved}{Part~1 follows from Theorem~\ref{smoothtrap}. For parts~2--4 see the separate statements on \pagelink{energycases}. The invariant-curve arguments have not been formalized.}
\proofindex{other}{Corollary 2}{Other flat tori}{Not proved}{The argument for an arbitrary flat torus has not been formalized. The mechanical results of Part~II use the original interval and square. The geometric uniqueness theorem has its own hypotheses and gives no dynamical conclusion for this corollary.}
\proofindex{budget}{Proposition 3}{Uniqueness of the energy}{Partly proved}{\decl{Energy.Budget.unique_energy} proves the assertion on the periodic plane with horizontal and vertical periods, explicit polar charts and a one-turn tangent condition. The passage to a general smooth disk and an arbitrary lattice needs an additional geometric argument.}
\proofindex{chart}{Proposition S1}{Curvature on the periodic plane}{Proved}{\decl{Energy.Budget.no_higher_disk}, \decl{Energy.Budget.unique_energy}, \decl{Energy.Budget.smooth_unique} and \decl{Energy.Budget.analytic_unique}. No upper bound on the number of components is required.}
\proofindex{shifts}{Proposition S2}{Shifted levels and measures}{Proved}{\decl{Energy.accessible_interval}, \decl{Energy.regular}, \decl{Energy.intervalLevel_eq}, \decl{Energy.squareLevel_eq}, \decl{Energy.intervalShell_shift}, \decl{Energy.squareShell_shift}, \decl{Energy.wall_motion} and \decl{Energy.two_body}.}
\proofindex{small}{Proposition S3}{Small invariant sets}{Proved}{\decl{Energy.of_small_sets} via \decl{Energy.SmallSets.choose}, \decl{Energy.interval_of_small}, \decl{Energy.square_of_small} and \decl{Energy.obstruction}.}
\proofindex{smoothtrap}{Theorem S4}{The smooth negative range}{Proved}{\decl{Energy.negative}, with the physical conclusions collected in \decl{Energy.Nonergodic}. This is Theorem~\ref{main}(1).}
\proofindex{negativeEll}{Theorem S5}{Negative elliptic return}{Proved}{\decl{Window.elliptic}, \decl{Window.negative_orbits}, \decl{Window.analytic_negative} and \decl{Window.Ext.physical_negative}. The quantifier over negative shifts follows the choice of approximant.}
\proofindex{scattering}{Proposition S6}{Scattering angles}{Proved}{\decl{Window.positive_passages}, \decl{Window.Positive.scattering} and \decl{Window.Positive.long_scattering}. The angles are real lifts of velocity directions.}
\proofindex{channel}{Proposition S7}{The straight closed geodesic}{Proved}{\decl{Window.high_orbits}, \decl{Window.fast_elliptic} and \decl{Window.Ext.fast_both}. The constant may depend on the interaction.}
\proofindex{bracket}{Proposition S8}{Initial conditions on a diagonal}{Proved}{\decl{Window.Ext.exterior_hit}, \decl{Window.Ext.bracket}, \decl{Window.Ext.persistent_row}, \decl{Window.Ext.Row.joint}, \decl{Window.Ext.Row.winds} and \decl{Window.Ext.peak_cont}.}
\proofindex{osc}{Lemma 4}{Cubic twist criterion}{Not proved}{The local cubic normal form, the nonzero twist conclusion and the application of Moser's theorem are outside the formal proof. The finite-order approximate integrals of Part~IIb use a separate area argument.}
\proofindex{excursion}{Lemma 5}{Exterior excursion}{Not proved}{The two prescribed momenta, the sign of the outgoing-to-incoming angular derivative and the graph for arbitrary flat tori are outside the formal statement. \decl{Window.Ext.exterior_hit} concerns a ray from the diagonal to a collar with a derivative in its launch label.}
\proofindex{max}{Lemma 6}{Maximum of the phase}{Partly proved}{\decl{Window.Ext.Radial.shape_equation} and \decl{Window.Ext.Radial.crest_spec} give the limiting shape equation and unique nondegenerate maximum after rescaling. The smooth branch and the differentiated asymptotics for this exterior phase are outside the formal proof. The slope bounds in Part~IIb concern the diagonal shooting construction.}
\proofindex{high}{Proposition 7}{High energy on flat tori}{Not proved}{The arbitrary flat-torus assertion about $N$ invariant sets of positive volume has not been formalized. Proposition~\ref{channel} gives one reduced elliptic channel for the two specified models. Part~IIb describes its statistical consequences in analytic members.}
\par\addvspace{.9em}\Needspace{5\baselineskip}
\noindent{\color{ink}\bfseries Auxiliary results for Part~II}\par\nobreak
\begin{description}[style=multiline,leftmargin=6.9em,labelwidth=6.4em,itemsep=.27em,font=\normalfont\small]
\small\raggedright
\item[{\hyperref[loc:II.1.1]{Section~1.1}}] \decl{Lyapunov.joint}, \decl{Bare.family}.
\item[{\hyperref[loc:II.1.2]{Section~1.2}}] \decl{Energy.negative}, \decl{Energy.smooth_family}, \decl{Lyapunov.windows}, \decl{Window.Ext.models}, \decl{Lyapunov.joint}, \decl{Lyapunov.Windows}, \decl{Window.Ext.fast_both}, \decl{Lyapunov.both_rates}.
\item[{\hyperref[loc:II.2.1]{Section~2.1}}] \decl{Energy.Budget.GeodesicDisk.integral}.
\item[{\hyperref[loc:II.2.3]{Section~2.3}}] \decl{Energy.trapped}, \decl{Energy.stays}, \decl{Energy.trapped_invariant}, \decl{Energy.interval_nonergodic}, \decl{Energy.square_nonergodic}, \decl{Energy.interval_result}, \decl{Energy.square_result}.
\item[{\hyperref[loc:II.2.4]{Section~2.4}}] \decl{Window.narrow}, \decl{Window.CapData}, \decl{Window.smooth_data}, \decl{Window.analytic_data}, \decl{Window.Perturb.force_in}, \decl{Window.Perturb.force_out}, \decl{Window.flight}, \decl{Window.shoot}, \decl{Window.potential_band}, \decl{Window.WeakFocus.trace}, \decl{Window.normal_trace}, \decl{Window.Ext.transverse_change}, \decl{Lyapunov.six}, \decl{Window.Ext.Section.negative_shells}.
\item[{\hyperref[loc:II.2.6]{Section~2.6}}] \decl{Window.ShortFocus.trace}.
\item[{\hyperref[loc:II.2.7]{Section~2.7}}] \decl{Window.Ext.exterior_hit}, \decl{Window.Ext.close}.
\item[{\hyperref[loc:II.3.1]{Section~3.1}}] \decl{Energy.of_return_disks}, \decl{Energy.ReturnDisks}.
\item[{\hyperref[loc:II.7]{Section~7}}] \decl{Lyapunov.Windows}.
\end{description}
\endgroup

\Needspace{6\baselineskip}\pdfbookmark[1]{IIb. Return maps and slow correlations}{idx.IIb}
\section*{IIb. Return maps and slow correlations}
In \decl{Gases.Energy.Window.Ext}, \decl{Radial} concerns the limiting angle and \decl{Tilt} its variation with the energy. The nonlinear estimates and correlation bounds are in the subnamespace \decl{Lyapunov} of \decl{Section}. File names are relative to the project root.
\begingroup\small
\proofindex{r:profile}{Theorem 1}{Angular profile}{Proved}{\decl{Drift/Limit.lean} and \decl{Drift/Result.lean} treat moving turns. See \decl{Radial.shape_equation}, \decl{Radial.crest_spec} and \decl{Radial.profile_laws} for the shape and the maximizing shots.}
\proofindex{r:count}{Theorem 2}{Counting primitive periodic orbits}{Proved}{\decl{ProfileRange/Count.lean}, \decl{Profile/CountLaw.lean}, \decl{ProfileWide/Doubled.lean} and \decl{ProfileClear/Uniform.lean}. The exact count concerns the image of the specified interval. The cycle count is a lower bound for the full flow on the reduced space.}
\proofindex{r:centers}{Theorem 3}{Location and spacing of the centers}{Proved}{\decl{Tilt.WindowAt}, \decl{Tilt.Matched} and \decl{Tilt.match_scales}. The comparison underlying the nonzero shear is in \decl{ProfileWide/Cone.lean} and \decl{ProfileRange/UniformShear.lean}.}
\proofindex{r:strip}{Theorem 4}{Intervals with two periodic orbits}{Proved}{\decl{Tilt.Width.quantitative}, \decl{Tilt.Width.Fits} and \decl{Lyapunov.Windows}. The widths are guaranteed lower bounds on the available ranges. Maximal ranges have not been identified.}
\proofindex{r:mass}{Corollary 5}{Length in the energy parameter}{Proved}{\decl{Lyapunov.MassLaw}, \decl{Tilt.Width.tail_mass} and \decl{cutoff_mass}. The measure here is one-dimensional Lebesgue measure on the energy axis.}
\proofindex{r:section}{Proposition 6}{A section for the two flows}{Proved}{\decl{Section.Realized}, \decl{Section.Matched} and \decl{AreaReturn.canonical}. The separate circulating case uses \decl{ChannelSection} with a lattice translation.}
\proofindex{r:effective}{Theorem 7}{Approximate first integral}{Proved}{\decl{Lyapunov.effective}, \decl{Lyapunov.dynamics} and \decl{Lyapunov.negative}. The small radius and $L$ may depend on the order and on the chosen return.}
\proofindex{r:stays}{Corollary 8}{Volume remaining near the orbit}{Proved}{\decl{Lyapunov.stays}, \decl{Stays.long} and \decl{Lyapunov/Between.lean}. This is a reduced phase-volume estimate.}
\proofindex{r:escape}{Theorem 9}{Two-sided escape}{Proved}{\decl{Lyapunov.escape_asymptotic}. The allowed radius depends on $M,L$. The estimate permits later re-entry.}
\proofindex{r:stats}{Theorem 10}{Lower bounds from long visits}{Proved}{\decl{Lyapunov.statistics} and \decl{Lyapunov.spike_count}. The latter applies to the variance lower bound. The negative analytic case uses \decl{negative_statistics} with $k=4$.}
\proofindex{r:order}{Theorem 11}{Confinement to every finite order}{Proved}{\decl{Lyapunov.Fast}, \decl{Lyapunov.EveryOrder}, \decl{Lyapunov.HighStatistics} and \decl{Lyapunov.NoPower}. The all-orders conclusions in \eqref{r:power} use $E>B$, $E\notin D$.}
\proofindex{r:physical}{Theorem 12}{Physical correlations}{Proved}{\decl{Lyapunov.both_rates}, \decl{WallRates}, \decl{ParticleRates} and \decl{PhysicalSlow}. The physical conclusion is the sampled correlation statement. The variance and continuous-time bounds in Part~IIb are stated on the reduced torus.}
\proofindex{r:area}{Theorem 13}{Persistent area implies nonergodicity}{Proved}{\decl{Lyapunov.returning_criterion}, \decl{Lyapunov.channel_criterion} and \decl{Lyapunov.alternative}. The first assertion is an implication. The two alternatives need not be exclusive.}
\par\addvspace{.9em}\Needspace{5\baselineskip}
\noindent{\color{ink}\bfseries Auxiliary results for Part~IIb}\par\nobreak
\begin{description}[style=multiline,leftmargin=6.9em,labelwidth=6.4em,itemsep=.27em,font=\normalfont\small]
\small\raggedright
\item[{\hyperref[loc:IIb.1]{Section~1}}] \decl{Gases.Energy.Window.Ext.Section.Lyapunov.joint}.
\item[{\hyperref[loc:IIb.2]{Section~2}}] \decl{Drift/Peak.lean}, \decl{Gases/New/WindowPrimitive.lean}.
\item[{\hyperref[loc:IIb.3]{Section~3}}] \decl{Tilt.stationary_eq}, \decl{CurvScale/Compare.lean}, \decl{CurvScale/Feed.lean}, \decl{TiltJacobi/Relative.lean}, \decl{TiltJacobi/RelativeUpper.lean}.
\item[{\hyperref[loc:IIb.4]{Section~4}}] \decl{CurvForce/Result.lean}, \decl{CurvForce/Analytic.lean}, \decl{Width/Correction.lean}, \decl{Lyapunov.Adjacent}, \decl{Tilt.Width.Shared}.
\item[{\hyperref[loc:IIb.5]{Section~5}}] \decl{ReturnArea/CanonicalBase.lean}, \decl{Lyapunov.no_drift}, \decl{Lyapunov.Physical}.
\item[{\hyperref[loc:IIb.7]{Section~7}}] \decl{flat 1}.
\item[{\hyperref[loc:IIb.8]{Section~8}}] \decl{Lyapunov.squareTest}.
\item[{\hyperref[loc:IIb.9]{Section~9}}] \decl{Realized.of_canonical}, \decl{ChannelSection.of_canonical}, \decl{Lyapunov.stable_of_limit}.
\end{description}
\endgroup

\Needspace{6\baselineskip}\pdfbookmark[1]{III. Equilibration on a growing ring}{idx.III}
\section*{III. Equilibration on a growing ring}
The joint statement is \decl{Gases.RingGas.Maxwell.kinetic}. Names in this part are relative to \decl{Gases.RingGas}. We omit \decl{Maxwell} before \decl{Long}, \decl{Dyadic} and \decl{Turan}. The alternative constructions in \plink{sec:written}{Section~11} are separate from the proofs indexed here.
\begingroup\small
\proofindex{thm:equi}{Theorem 1}{Equilibrium and a fixed initial density}{Proved}{Part 1 is \decl{Maxwell.equilibrium_prediction}. Parts 2--4 use \decl{Scattering.fixed_preparation}, \decl{Scattering.Data.echo_particles} for the lower bound and \decl{Maxwell.logarithmic_predictions} for physical time. The density is independent of $N$.}
\proofindex{thm:power}{Theorem 2}{Cube-root window}{Proved}{\decl{Maxwell.power_window} supplies the open sets with both probability bounds. \decl{Maxwell.power_predictions} selects a family for physical observations.}
\proofindex{thm:long}{Theorem 3}{Sublinear powers}{Proved}{\decl{Dyadic.two_sided}, \decl{Dyadic.sharp_window}, \decl{Dyadic.near_predictions} and \decl{Dyadic.dominates}. The lower bound for the last family follows from \decl{Dyadic.necessary}, applicable to every \decl{Long.Relaxation}.}
\proofindex{lem:extra}{Lemma 4}{Extrapolation of a power sum}{Proved}{\decl{Turan.extrapolate} permits repeated roots.}
\proofindex{thm:ceiling}{Theorem 5}{Bounds on the time and the distance}{Proved}{\decl{Turan.inverse_lower} and \decl{Turan.linear_ceiling}. Both use the force of the interacting trajectory.}
\proofindex{prop:quantization}{Proposition 6}{The cost of a finite sample}{Proved}{\decl{Dyadic.quantization} has no dynamical hypotheses.}
\proofindex{cor:sup}{Corollary 7}{Supremum of exponents}{Proved}{\decl{Dyadic.attainable}, \decl{Dyadic.impossible} and \decl{Dyadic.critical_power} refer to the set \decl{Dyadic.exponents}.}
\proofindex{cor:labels}{Corollary 8}{Physical observations}{Proved}{\decl{Maxwell.observations_maxwell}, \decl{Maxwell.equilibrium_labels} and \decl{Maxwell.PhysicalPredictions}, with the latter supplied by \decl{Maxwell.kinetic} for the families stated here.}
\proofindex{prop:fluct}{Proposition 9}{Equilibrium fluctuations}{Proved}{\decl{equilibrium_second_moment}, \decl{acceleration_second_moment}, \decl{exponential_window} and \decl{conditional_exponential_window}.}
\proofindex{prop:finite}{Proposition 10}{Two finite time intervals}{Proved}{\decl{simultaneous_long}, \decl{simultaneous_cube}, \decl{Simultaneous.evolution} and \decl{finite_ring}. In \decl{Evolution} the comparison is with a finite sample of free particles.}
\endgroup
\Needspace{9\baselineskip}
\noindent{\small\color{ink}\bfseries Auxiliary results for Part~III}\par\nobreak
\begin{description}[style=multiline,leftmargin=6.9em,labelwidth=6.4em,itemsep=.27em,font=\normalfont\small]
\small\raggedright
\item[{\hyperref[loc:III.2]{Section~2}}] \decl{shellLaw}, \decl{Maxwell.corrected_law}, \decl{shell_invariant}, \decl{ambient_preserves}, \decl{shell_limit}, \decl{invariant_of_limit}, \decl{equilibrium_tail}, \decl{angle_disintegration}, \decl{conditioned_invariant}, \decl{Maxwell.rotation_covariance}.
\item[{\hyperref[loc:III.3]{Section~3}}] \decl{Scattering.Data.eq}, \decl{Scattering.Data.L_deriv}, \decl{Scattering.Data.V_deriv}, \decl{Scattering.Data.U_smooth}, \decl{Scattering.Data.U_lip}, \decl{Scattering.Data.density}, \decl{Maxwell.freeLaw_mix}, \decl{Scattering.Data.echo}.
\item[{\hyperref[loc:III.4]{Section~4}}] \decl{Maxwell.Transport.lift}, \decl{Maxwell.control_law_iff}, \decl{Scattering.Data.price_grow}, \decl{Scattering.Data.price_back}, \decl{Maxwell.terminal_lower}, \decl{Maxwell.accepted_lower}, \decl{Scattering.Data.mean_zero}.
\item[{\hyperref[loc:III.6]{Section~6}}] \decl{Maxwell.theta}, \decl{Long.profile_error}, \decl{Long.profile_small}, \decl{Long.profile_zero}, \decl{Long.weighted_energy}, \decl{Long.response_lattice}, \decl{Dyadic.realize}, \decl{Dyadic.kernel_exists}, \decl{Dyadic.Design.Noise.response_estimate}.
\item[{\hyperref[loc:III.7]{Section~7}}] \decl{Maxwell.Rule.remainder}, \decl{Long.angular_block}, \decl{Long.terminalBlock}, \decl{Dyadic.terminalBlock}, \decl{Long.freeControl}, \decl{Dyadic.freeControl}, \decl{Maxwell.angular_block}, \decl{Maxwell.freeControl}.
\item[{\hyperref[loc:III.8]{Section~8}}] \decl{free_mode_criterion}, \decl{orbitPatch}, \decl{empirical_stability}, \decl{patch_dynamics}, \decl{shell_lower}, \decl{orbit_bound}, \decl{perm_upper}, \decl{patch_size}, \decl{Long.powers_explicit}, \decl{Dyadic.powers_explicit}.
\end{description}

\Needspace{14\baselineskip}
\pdfbookmark[1]{Verification and use of AI tools}{disclosure}
\lead{Verification}
The file \decl{Verification.md} in the archive lists the dependencies
and gives the commands for reproducing the proofs. The replay checks the declarations in each
of the 25 libraries, rejects local axioms and checks for unfinished
proofs. The 372 recorded axiom reports list only
\decl{propext}, \decl{Classical.choice} and \decl{Quot.sound}.
The separate file \texttt{Lean-references.csv} in the source of this
paper gives the full names and file locations of the cited declarations.

\phantomsection\label{aitools}
\lead{Use of AI tools}
The research, the programs and a draft of this paper were developed
with the assistance of AI models. The main AI contributions to the proof
came from GPT-6.3 Astra. The author is responsible for the content.

\clearpage
\rheadname{References}
\pdfbookmark[0]{References}{references}
\phantomsection\label{sec:references}
\begingroup
\renewcommand{\refname}{References}

\endgroup


\begin{thebibliography}{99}
\fontsize{10.25}{12.5}\selectfont
\setlength{\itemsep}{3.4pt plus .6pt}
\setlength{\parsep}{0pt}
\raggedright
\bibitem{hmf}
M. Antoni and S. Ruffo, \source{10.1103/PhysRevE.52.2361}{Clustering and relaxation in Hamiltonian long-range dynamics}, Phys. Rev. E \textbf{52} (1995), 2361--2374.

\bibitem{bcr}
D. Benedetto, E. Caglioti and S. Rossi, \source{10.3233/ASY-211726}{Comparison between the Cauchy problem and the scattering problem for the Landau damping in the Vlasov-HMF equation}, Asymptotic Analysis \textbf{129} (2022), 215--238.

\bibitem{cones}
K. Burns and M. Gerber, \source{10.1017/S014338570000479X}{Continuous invariant cone families and ergodicity of flows in dimension three}, Ergodic Theory Dynam. Systems \textbf{9} (1989), 19--25.

\bibitem{bg}
K. Burns and M. Gerber, \source{10.1017/S0143385700004806}{Real analytic Bernoulli geodesic flows on $S^2$}, Ergodic Theory Dynam. Systems \textbf{9} (1989), 27--45.

\bibitem{cm}
E. Caglioti and C. Maffei, \source{10.1023/A:1023055905124}{Time asymptotics for solutions of Vlasov--Poisson equation in a circle}, J. Statist. Phys. \textbf{92} (1998), 301--323.

\bibitem{cht}
Y. Coudène, B. Hasselblatt and S. Troubetzkoy, \source{10.1142/S0219493716600030}{Multiple mixing from weak hyperbolicity by the Hopf argument}, Stoch. Dyn. \textbf{16} (2016), 1660003.

\bibitem{lean4}
L. de Moura and S. Ullrich, \source{10.1007/978-3-030-79876-5_37}{The Lean 4 theorem prover and programming language}, in \emph{Automated Deduction -- CADE 28}, Lecture Notes in Comput. Sci. \textbf{12699}, Springer, 2021, 625--635.

\bibitem{dob}
R. L. Dobrushin, \source{10.1007/BF01077243}{Vlasov equations}, Funct. Anal. Appl. \textbf{13} (1979), 115--123.

\bibitem{d1}
V. J. Donnay, \source{10.1017/S0143385700004685}{Geodesic flow on the two-sphere, Part I: Positive measure entropy}, Ergodic Theory Dynam. Systems \textbf{8} (1988), 531--553.

\bibitem{d2}
V. J. Donnay, \source{10.1007/BFb0082827}{Geodesic flow on the two-sphere, Part II: Ergodicity}, in \emph{Dynamical Systems}, Lecture Notes in Math. \textbf{1342}, Springer, 1988, 112--153.

\bibitem{DS}
V. J. Donnay, \source{10.1017/S0143385700010142}{Elliptic islands in generalized Sinai billiards}, Ergodic Theory Dynam. Systems \textbf{16} (1996), 975--1010.

\bibitem{D}
V. J. Donnay, \source{10.1088/0951-7715/19/1/008}{Destroying ergodicity in geodesic flows on surfaces}, Nonlinearity \textbf{19} (2006), 149--169.

\bibitem{dl}
V. Donnay and C. Liverani, \source{10.1007/BF02098044}{Potentials on the two-torus for which the Hamiltonian flow is ergodic}, Comm. Math. Phys. \textbf{135} (1991), 267--302.

\bibitem{fr}
E. Faou and F. Rousset, \source{10.1007/s00205-015-0911-9}{Landau damping in Sobolev spaces for the Vlasov-HMF model}, Arch. Ration. Mech. Anal. \textbf{219} (2016), 887--902.

\bibitem{fg}
N. Fournier and A. Guillin, \source{10.1007/s00440-014-0583-7}{On the rate of convergence in Wasserstein distance of the empirical measure}, Probab. Theory Related Fields \textbf{162} (2015), 707--738.

\bibitem{hoeffding}
W. Hoeffding, \source{10.1080/01621459.1963.10500830}{Probability inequalities for sums of bounded random variables}, J. Amer. Statist. Assoc. \textbf{58} (1963), 13--30.

\bibitem{JZ}
X. Jin and P. Zhang, \source{10.1088/1361-6544/ac7701}{Birkhoff normal form and twist coefficients of periodic orbits of billiards}, Nonlinearity \textbf{35} (2022), 3907--3943.

\bibitem{lls}
F. Ledrappier, Y. Lima and O. M. Sarig, \source{10.4171/CMH/378}{Ergodic properties of equilibrium measures for smooth three dimensional flows}, Comment. Math. Helv. \textbf{91} (2016), 65--106.

\bibitem{mathlib}
The mathlib Community, \source{10.1145/3372885.3373824}{The Lean mathematical library}, in \emph{Proceedings of the 9th ACM SIGPLAN International Conference on Certified Programs and Proofs}, ACM, 2020, 367--381.

\bibitem{Moser}
J. Moser, \emph{On invariant curves of area-preserving mappings of an annulus}, Nachr. Akad. Wiss. Göttingen Math.-Phys. Kl. II (1962), 1--20.

\bibitem{MoserBook}
J. Moser, \source{10.1515/9781400882694}{Stable and Random Motions in Dynamical Systems}, Princeton University Press, Princeton, NJ, 1973, reprinted 2001.

\bibitem{oeb}
H. A. Oliveira, G. A. Emidio and M. W. Beims, \source{10.1063/1.3683465}{Three unequal masses on a ring and soft triangular billiards}, Chaos \textbf{22} (2012), 026111.

\bibitem{orn}
D. S. Ornstein, \source{10.1016/0001-8708(70)90009-5}{Factors of Bernoulli shifts are Bernoulli shifts}, Adv. Math. \textbf{5} (1970), 349--364.

\bibitem{pesin}
Ya. B. Pesin, \source{10.1070/RM1977v032n04ABEH001639}{Characteristic Lyapunov exponents and smooth ergodic theory}, Russian Math. Surveys \textbf{32} (1977), no.~4, 55--114.

\bibitem{RT}
V. Rom-Kedar and D. Turaev, \source{10.1016/S0167-2789(99)00021-4}{Big islands in dispersing billiard-like potentials}, Physica D \textbf{130} (1999), 187--210.

\bibitem{rudolph}
D. J. Rudolph, \source{10.1007/BF02790007}{Classifying the isometric extensions of a Bernoulli shift}, J. Analyse Math. \textbf{34} (1978), 36--60.

\bibitem{ruelle}
D. Ruelle, \source{10.1007/BF02584795}{An inequality for the entropy of differentiable maps}, Bol. Soc. Brasil. Mat. \textbf{9} (1978), 83--87.

\bibitem{ss}
N. Simányi and D. Szász, \source{10.2307/121019}{Hard ball systems are completely hyperbolic}, Ann. of Math. \textbf{149} (1999), 35--96.

\bibitem{sw}
N. Simányi and M. P. Wojtkowski, \source{10.1017/S0143385700004880}{Two-particle billiard system with arbitrary mass ratio}, Ergodic Theory Dynam. Systems \textbf{9} (1989), 165--171.

\bibitem{simon}
B. Simon, \sourceurl{https://math.caltech.edu/SimonPapers/R27.pdf\#page=4}{Fifteen problems in mathematical physics}, in \emph{Perspectives in Mathematics}, Birkhäuser, Basel, 1984, 423--454. See Problems 2A and 2B on p.~428.

\bibitem{teles}
T. N. Teles, F. P. da C. Benetti, R. Pakter and Y. Levin, \source{10.1103/PhysRevLett.109.230601}{Nonequilibrium phase transitions in systems with long-range interactions}, Phys. Rev. Lett. \textbf{109} (2012), 230601.

\bibitem{turan}
P. Turán, \emph{On a New Method of Analysis and Its Applications}, Wiley, New York, 1984.

\bibitem{villani}
C. Villani, \source{10.1090/gsm/058}{Topics in Optimal Transportation}, Grad. Stud. Math. \textbf{58}, Amer. Math. Soc., Providence, RI, 2003.

\bibitem{woj}
M. Wojtkowski, \source{10.1017/S0143385700002807}{Invariant families of cones and Lyapunov exponents}, Ergodic Theory Dynam. Systems \textbf{5} (1985), 145--161.
\end{thebibliography}
\end{document}